\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Tejasvi Singh Tomar},pdftitle={Positive correlation of bond energies in the O(3) and O(4) models},
  pdfkeywords={O(N) model, Griffiths' second inequality, correlation inequalities, bond energies, spin networks, total positivity, transfer operator, computer-assisted proof, formal verification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\KK}{\mathcal{K}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\Jac}{\mathsf{X}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\cP}{\mathcal{P}}
\newcommand{\one}{\mathbf{1}}

\title{Positive correlation of bond energies in the O(3) and O(4) models}
\author{Tejasvi Singh Tomar}
\date{November 2026}

\begin{document}
\begin{abstract}
We study the O($N$) model on a finite graph and ask whether the scalar products $\sigma_x\cdot\sigma_y$ of two pairs of vertices, such as the bond energies of two edges, are positively
correlated, a form of Griffiths' second inequality for scalar products of spins (Simon's Problem~5C). For all couplings we prove the inequality on
several classes of graphs, which at $N=3$ include the class of all graphs that, once the two pairs are joined by edges, have no minor isomorphic to the wheel $W_4$.
For $N=3,4$ and uniform coupling we prove the inequality at every value of the coupling
and for every pair of edges on the strips $P_3\times P_n$, which have a $W_4$ minor once $n\ge3$. The proofs combine two tools. The first consists of expansions of the edge weights into spin networks and, at $N=3$, into powers of $(1+\sigma_x\cdot\sigma_y)/2$; in the latter expansion, total positivity of the label laws is carried along graphs
without a $W_4$ minor. The second is a transfer operator on the strips. Together with strong-coupling expansions on the whole graph of each short
strip, it reduces positivity to finitely many inequalities, which are verified in rigorous computer arithmetic.
\end{abstract}

\maketitle
\noindent\emph{Changes in version 5.} This version differs from version~4 in two phrases of the abstract and in one link. The abstract now says that total positivity of the label laws is carried along graphs without a $W_4$ minor by the expansion at $N=3$, and it places the condition that the two pairs are joined by edges next to the graphs that it concerns. The section on data availability cites the supplement in the record of this version. No result changes, and theorems, lemmas, equations and citations keep the numbers of version~4.

\section{Introduction}

\subsection{The problem}
Let $G=(V,E)$ be a finite graph and let $J=(J_e)_{e\in E}$ be couplings with $J_e\ge 0$.
The O($N$) model on $G$ is the probability measure
\[
\mu_{G,J}(d\sigma)=\frac{1}{Z_{G,J}}\exp\Big(\sum_{xy\in E}J_{xy}\,\sigma_x\cdot\sigma_y\Big)\prod_{x\in V}\omega(d\sigma_x)
\]
on $(S^{N-1})^V$, where $\omega$ is the rotation-invariant probability measure on the unit sphere
$S^{N-1}\subset\R^N$. For an edge $e=xy$ we write $s_e=\sigma_x\cdot\sigma_y$ for its bond energy.
The question studied here is whether
\begin{equation}\label{eq:G2}
\Cov_{G,J}(\sigma_a\cdot\sigma_b,\ \sigma_c\cdot\sigma_d)\ \ge\ 0
\end{equation}
for all vertices $a,b,c,d$. Since $\partial_{J_e}\langle\sigma_c\cdot\sigma_d\rangle=\Cov(s_e,\sigma_c\cdot\sigma_d)$,
inequality \eqref{eq:G2} for all graphs says that every two-point function
$\langle\sigma_c\cdot\sigma_d\rangle$ is nondecreasing in every coupling.
It is Griffiths' second inequality for scalar products of spins.
It holds for $N=1$ by Griffiths' theorem \cite{Gr67} and for $N=2$ by Ginibre's \cite{Gi70}.
For $N\ge 3$ it is a well-known open problem \cite[(1.6)]{Du76}, \cite[Problem 5C]{Si84}, \cite[\S2.3]{PS19}, \cite[\S1]{Ab22}.

It suffices to treat pairs of edges.
If $ab$ is not an edge, add it with coupling $J_{ab}$. Then
$\Cov(\sigma_a\cdot\sigma_b,\sigma_c\cdot\sigma_d)$ is the limit as $J_{ab}\downarrow 0$ of $\partial_{J_{ab}}\partial_{J_{cd}}\log Z$,
and the same applies to $cd$. Thus \eqref{eq:G2} for all pairs of edges of all graphs in a class closed under adding
edges gives \eqref{eq:G2} for all pairs of vertices. For a fixed graph we state results for pairs of edges $e\ne f$.

\subsection{Prior work}
Dunlop \cite{Du76} proved Griffiths-type inequalities for products of single spin components at $N=3$ and $N=4$,
in a nonnegative (possibly zero) field along one component. Kunz, Pfister and Vuillermot announced similar results \cite{KPV75};
the full paper is \cite{KPV76}.
These statements concern components, not scalar products, and Dunlop records \eqref{eq:G2} as open for $N>2$
\cite[(1.6)]{Du76}.

Ginibre's proof for $N=2$ rests on a positive-definiteness property of functions on the cycle group of a graph.
Sylvester \cite{Sy80} showed that this property fails for every $N\ge3$. His counterexamples are nonplanar,
and each needs at least four negative signs. The case with two negative signs, which would give \eqref{eq:G2},
had no counterexample in his survey.

Campbell \cite{Ca01} states \eqref{eq:G2} for every $N\ge3$ on every finite graph; the claim is in the published abstract, and it is
Theorem~2(ii) of Campbell's preprint \cite{Ca01pre}.
The proof uses the identity of his Lemma 1, which fails already for $N=3$ on three sites (Appendix~\ref{app:campbell}).
In an erratum \cite{Ca02}, Campbell states that the proof of Lemma~1 is not correct and that Theorem~2(ii) of \cite{Ca01} is incorrect; the erratum reports that a high-temperature expansion on a four-site graph showed inconsistencies pointing to an error. The erratum gives no corrected form of Lemma~1, and what it retains is conditional. In particular, it retains the implication that if Theorem~2(ii) holds for the O($N-1$) model, then, for the O($N$) model, Theorem~2(ii) holds with each scalar product replaced by the sum of the products of the first $N-1$ components. Our counterexample in Appendix~\ref{app:campbell} applies to Lemma~1 as stated in the preprint \cite{Ca01pre}. We know of no proof that \eqref{eq:G2} holds for every $N\ge3$ on every finite graph.
Lees \cite{Le22} announced Griffiths inequalities for all $N\ge2$, for single components only; the paper was withdrawn.
Peled and Spinka \cite[\S2.3]{PS19} describe the monotonicity question for $N\ge3$ as open.
Abdesselam \cite{Ab22} formulates a coefficientwise strengthening (his Conjecture 1.1). He proves large-power asymptotics, and he shows
that determinantal substitutes for the moments, which include the asymptotic moment map, satisfy these inequalities; for the moments
themselves they remain open.

\subsection{Results}
Our results are of two kinds. The first holds for all couplings on certain classes of graphs.
The second holds for uniform coupling on $3\times n$ grids, where at $N=3,4$ we prove the inequality for every pair of edges at every value of the coupling (Theorem~\ref{thm:D}(i)).

\begin{theorem}[cycles and cacti]\label{thm:A}
Let $N\ge2$ and let every block of $G$ be a cycle or a single edge. Then $\Cov(s_e,s_f)\ge0$ for every pair of
edges $e\ne f$ and all couplings $J\ge0$. The inequality is strict when $e$ and $f$ lie on a common cycle whose couplings are all positive.
\end{theorem}

\noindent A \emph{$2$-edge cut} of a finite graph $G$ is a set $\{e,f\}$ of two edges such that $G-\{e,f\}$ has more connected components
than $G$, while $G-e$ and $G-f$ do not; equivalently, $e$ and $f$ lie in the same component, neither is a bridge, and removing both disconnects that
component. If one of two edges is a bridge, or they lie in different components, then $\Cov(s_e,s_f)=0$, by independence or by
Lemma~\ref{lem:blocks}.

\begin{theorem}[O(4), all couplings]\label{thm:B}
Let $N=4$ and $J\ge0$.
\begin{enumerate}
\item[(a)] If every block of $G$ is an edge, a generalized theta graph, or a $2$-connected outerplanar graph whose weak
dual is a path, then $\Cov(s_e,s_f)\ge0$ for every pair of edges $e\ne f$.
\item[(b)] On every finite graph, $\Cov(s_e,s_f)\ge0$ whenever $e$ and $f$ share a vertex, and whenever $\{e,f\}$ is a $2$-edge cut.
\end{enumerate}
\end{theorem}

\noindent Part (a) contains every $2\times n$ ladder, every fan and every triangulated strip.
Part (b) holds also at $N=3$: for pairs sharing a vertex by Theorem~\ref{thm:shared}, and for $2$-edge cuts by Theorem~\ref{c:thm:bridges} with
$\Gamma_0=\{e,f\}$, whose $\Gamma_0^+$ (defined there) is a subgraph of a $4$-cycle or of a triangle, possibly with parallel edges. At $N=3$ the law of the common label of a $2$-edge
cut is moreover nonnegative, and the inequality is strict when $e$ and $f$ lie on a cycle with positive couplings (Theorem~\ref{thm:cutN3}).

\begin{theorem}[O(3), graphs without a $W_4$ minor]\label{thm:C}
Let $N=3$ and $J\ge0$. If the graph $G\cup\{ab,cd\}$ has no minor isomorphic to the wheel $W_4$ (a $4$-cycle and a hub joined to its four vertices), then \eqref{eq:G2} holds.
\end{theorem}

\noindent In Section~5 we prove Theorem~\ref{thm:C} for all pair weights that are power series in $(1+t)/2$ with nonnegative coefficients, in a form in which
only the part of the graph between the two pairs has to avoid a $W_4$ minor (Theorem~\ref{c:thm:bridges}).

\begin{theorem}[uniform coupling on $3\times n$ grids]\label{thm:D}
Let $N\in\{3,4\}$ and let all couplings of the grid $P_3\times P_n$ equal $J$, where $P_n$ is the path with $n$ vertices; the $n$ copies of $P_3$ are the columns, their edges are called vertical and the other edges horizontal. The three copies of $P_n$ are the top, middle and bottom rows.
\begin{enumerate}
\item[(i)] For every $n\ge1$ and every $J\ge0$, $\Cov(s_e,s_f)\ge0$ for every pair of edges $e\ne f$.
\item[(ii)] For every $n\ge3$ and every $0<J\le20$, $\Cov(s_e,s_f)>0$ for every pair of edges $e\ne f$.
\end{enumerate}
\end{theorem}

\noindent Theorem~\ref{thm:Dparts} in Section~\ref{sec:ts} states six special cases of part~(i) that enter the proof of part~(i), among them the case $n=3$ and the case of the couplings
$0\le J\le300$ ($0\le J\le350$ at $N=4$). Part~(i) follows from parts~(b), (e) and~(f) of that theorem together with Theorem~\ref{ts:thmMR} (Section~\ref{sec:ts}), a theorem
that treats the pairs with a horizontal edge of the middle row at $n\ge6$ and $J\ge300$ ($J\ge350$ at $N=4$).

\noindent For $0<J\le20$ and $n\ge3$ the inequality is strict by part~(ii). For $J>20$ it is strict on the pairs named in Remark~\ref{rem:strict} in
Section~\ref{sec:ts}, among them the pairs of the strict clause of Theorem~\ref{ts:thmMR}.

\noindent The grid $P_3\times P_2$ is the $2\times3$ ladder, which is covered for all couplings by Theorems~\ref{thm:B} and~\ref{thm:C}.
By contrast, the grid $P_3\times P_3$ is the smallest grid with a $W_4$ minor. It is the wheel $W_4$ with its four rim edges subdivided. The end of
Section~\ref{sec:ts} assembles Theorem~\ref{thm:D}.

For $N=4$ one step separates Theorem~\ref{thm:B} from all series-parallel graphs.
It is a statement about zeros of Chebyshev expansions (Conjecture~\ref{conj:U}).

\paragraph{Formal verification.}
Both parts of Theorem~\ref{thm:A} have been checked in Lean~4 with Mathlib for finite simple graphs and every $N\ge2$, with no hypotheses beyond those of the theorem:
the formal statement assumes only $N\ge2$, the block condition and $J\ge0$, and the proof uses only the standard axioms of Lean (\texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}). The reduction of parallel edges in Section~\ref{sec:cutN3} is not formalized. The sources of this check are in
the folder \texttt{leanfull/s1} of the software record. Theorems~\ref{thm:cutN3} and~\ref{thm:B}(b) and Corollary~\ref{cor:cornerN3} have also been checked in Lean~4 with Mathlib for finite simple graphs, with no hypotheses beyond those of the theorems; these checks prove Theorem~\ref{thm:cutN3}, the $2$-edge-cut part of Theorem~\ref{thm:B}(b) and the strict inequality of Corollary~\ref{cor:cornerN3} for every $N\ge2$. Their sources are in the folder \texttt{leanfull/s3} of the software record. Part~(ii) of Theorem~\ref{thm:D} has been formalized in full in Lean~4 with Mathlib, for $N=3$ and $N=4$. The formal statement, which has no hypotheses, is that $\Cov(s_e,s_f)>0$ for every $n\ge3$, every $0<J\le20$ and every pair of distinct edges $e\ne f$ of $P_3\times P_n$ at uniform coupling $J$. In the formal proof, Theorem~\ref{thm:weak}, together with the certified enclosure that its proof uses, is proved for every pair other than a pair of edges meeting at a corner of $P_3\times P_n$, and for such corner pairs the positivity of the covariance is proved for every $0<J\le20$ by a separate argument; both proofs use only the standard axioms. The formal proof also uses the conclusion of Theorem~\ref{thm:stripcover}, which is proved, on the ranges stated there, from $599$ interval checks, $293$ at $N=4$ and $306$ at $N=3$, each a decision procedure that Lean evaluates natively (\texttt{native\char95 decide}). Besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, the formal proof depends, for each of these checks, on one axiom stating that the native evaluation of the check returns true. The trusted base of this formalization is therefore the kernel of Lean, including its built-in arithmetic on natural numbers, together with the native evaluation of these $599$ decision procedures. The sources of this formalization are in a separate record, \url{https://doi.org/10.5281/zenodo.24641021}. In the software record, the deductions behind Theorem~\ref{thm:D} and behind parts (a), (e) and (f) of Theorem~\ref{thm:Dparts}
have also been checked in Lean~4 with Mathlib, as have, for $J\le300$, the deductions behind part (b) of Theorem~\ref{thm:Dparts} and behind Corollary~\ref{cor:rhstrips}. These checks prove
Theorem~\ref{thm:shared} for two edges with a common vertex of a finite simple graph and Lemma~\ref{lem:RP}, and at a corner of $P_3\times P_n$ they prove the factorization over the common label
that Lemma~\ref{lem:cut2} uses and, for $0<J\le20$, the positivity of the covariance of the two corner edges. From Theorem~\ref{thm:shared} and the corner identity of
Lemma~\ref{lem:corner} they also prove, for $N=3$ and $N=4$, that $\Cov(s_e,s_f)\ge0$ for any two edges of $P_3\times P_2$ at uniform coupling, the case of Theorems~\ref{thm:B}(a) and~\ref{thm:C} that these checks use. The rotation invariance of $\omega$ is proved in these checks, and
so are the positivity of $k_\ell(J)$ for $J>0$ and the bounds on $k_\ell$ and its first two derivatives on intervals $[a,b]\subset(0,\infty)$, for $k_\ell$ given by its series in
Section~2.1. In these checks the certified computations and some analytic facts enter as stated hypotheses of the deductions that use them: Theorems~\ref{thm:weak}, \ref{thm:stripcover},
\ref{thm:hubcover} and~\ref{thm:rhcover} and Lemmas~\ref{lem:modes} and~\ref{lem:LBu}; and, for Theorem~\ref{thm:D}(i) and parts (e) and (f) of Theorem~\ref{thm:Dparts},
also Theorem~\ref{ts:thmSV}, parts (a), (c) and (d) of Theorem~\ref{thm:Dparts} for $n\le4$, and Propositions~\ref{ts:S9i}, \ref{ts:S9h}, \ref{ts:NE}, \ref{ts:P35}, \ref{ts:O5},
\ref{ts:M1} and~\ref{ts:M2}. The records of Propositions~\ref{ts:P35}, \ref{ts:O5} and~\ref{ts:M1} enter the check through the inequality that their certified
bounds give, for one pair of each class of pairs. For Proposition~\ref{ts:M2} the hypothesis is the inequality, at every $n$, for one pair of each class with an end exponent of
at least $2$ or with $m\ge5$. The record of Proposition~\ref{ts:M2} certifies the finite checks of its proof; the step from these checks to every such
class at every $n$ uses Lemma~\ref{ts:lemT} and the covering argument in the proof of Proposition~\ref{ts:M2}, neither of which is part of the Lean check. In each case the other pairs of a class are the
images of the chosen pair under the reflections of $P_3\times P_n$ in the middle row and in the vertical midline, and the check proves the step to them from the
invariance of the Gibbs measure at uniform coupling under these reflections, which is itself proved in the check.

\subsection{Methods}
For all couplings we use the expansion of $e^{J\sigma\cdot\sigma'}$ in zonal spherical harmonics.
It writes $Z$ as a sum over labellings of the edges, and every covariance of bond energies becomes a covariance of
increasing functions of the labels (Section~2). At $N=4$ the labelling weights are nonnegative on every graph, since
$S^3=SU(2)$. The covariance then has a sign whenever the law of two labels is totally positive. We obtain total
positivity from two classical facts: tridiagonal matrices with nonnegative entries generate totally nonnegative
semigroups (Karlin and McGregor \cite{KM59}), and Hadamard products of real-rooted polynomials with one-signed zeros are zero or real-rooted (Malo \cite{Ma95}).

For Theorem~\ref{thm:C} we use the Hopf map $S^3\to S^2$, under which $(1+\sigma\cdot\sigma')/2=|\langle\psi|\psi'\rangle|^2$ for unit spinors
$\psi,\psi'\in\C^2$. We show that the moment array $U_G(n)=\int\prod_e\big((1+s_e)/2\big)^{n_e}\prod_x\omega(d\sigma_x)$ is multivariate totally positive of
order two when $G$ has no $W_4$ minor; a total covariance decomposition and the FKG inequality then give the inequality for all pair weights that are power
series in $(1+t)/2$ with nonnegative coefficients. Gaussian integration over spinors shows that every two-terminal kernel is such a series. Cycles and $K_4$
have totally positive transfer densities, for $K_4$ by an $SU(2)$ argument with stretched Clebsch--Gordan coefficients and by a positivity statement for
configurations of bits, and Karlin's composition formula carries total positivity along the tree-like structure of graphs without a $W_4$ minor.

For uniform coupling on $3\times n$ grids we use a transfer operator on the rotation-invariant functions of a column.
Every covariance of two bond energies has an exact spectral expansion. A finite list of inequalities on the leading
eigen-data, together with a direct evaluation of the covariance at small separations, implies positivity for all $n$ at once. We certify
these conditions on a cover of $J\in[0.0099,20]$ with
ball arithmetic and Taylor models in $J$, and a perturbative argument with explicit constants covers $0<J\le1/100$. For $P_3\times P_3$ at $J>20$, symmetry and three identities reduce all pairs
to one covariance. A trace formula over the hub covers $J\in[20,100]$, and a strong-coupling expansion with explicit
remainders covers large $J$. On $P_3\times P_n$ the covariance of two bond energies is a $2\times2$ determinant of matrix elements of the transfer operator. For $n\ge4$ and $20\le J\le300$ ($350$ at $N=4$), we read it as a matrix element of the second exterior power of this operator, written in the frame of the middle spin of each column, and we certify the leading modes of that power on a cover of this range. Above this range, expansions in $1/J$ with explicit remainders give the vertical pairs and the pairs with a top-row or bottom-row edge (Appendix~\ref{app:stb}), and on the whole graph they give $P_3\times P_4$ and $P_3\times P_5$, as well as those rows of $P_3\times P_6$ and $P_3\times P_7$ that Proposition~\ref{ts:S9i} excludes. For a pair with a horizontal edge of the middle row the leading term at strong coupling comes from the second of the even modes just below the vacuum, since the middle-row insertion meets the first of them only at order $1/J$; one inequality for each class of pairs gives every $n$ at once, by monotonicity in the distance to the ends and in the separation (Appendix~\ref{app:stb}). Steps that rest on a computer calculation are marked $\dagger$ and are collected in Section~7.

\subsection{Organization}
We set up the spin-network expansion in Section~2 and treat cycles, cacti, $2$-edge cuts and pairs sharing a vertex in Section~3.
We prove Theorem~\ref{thm:B} and state Conjecture~\ref{conj:U} in Section~4, and prove Theorem~\ref{thm:C} in a more general form in Section~5 (Theorems~\ref{c:thm:gen} and~\ref{c:thm:bridges}).
The proof of Theorem~\ref{thm:D} occupies Section~6, and the computations are described in Section~7. In Appendix~\ref{app:weak} we prove Theorem~\ref{thm:weak}, which is the case $0<J\le1/100$ of Theorem~\ref{thm:D}(ii). In Appendix~\ref{app:stb} we prove Theorem~\ref{ts:thmMR} and the certified steps of parts (e) and (f) of Theorem~\ref{thm:Dparts}, and in Appendix~\ref{app:campbell} we treat the identity in Campbell's Lemma~1.

\section{The spin-network expansion}

\subsection{Zonal harmonics}
Let $N\ge2$ and $\lambda=N/2-1$. Let $\mu_N$ be the law of $\sigma\cdot e$ for $\sigma$ distributed by $\omega$, so
$\mu_N(dt)\propto(1-t^2)^{(N-3)/2}dt$ on $[-1,1]$. Let $\widetilde C_\ell$ be the Gegenbauer polynomial $C^\lambda_\ell$
normalized by $\widetilde C_\ell(1)=1$ (for $N=2$, $\widetilde C_\ell(\cos\theta)=\cos\ell\theta$). Let $H_\ell$ be the space
of spherical harmonics of degree $\ell$ on $S^{N-1}$, of dimension $d_\ell$. The orthogonal projection onto $H_\ell$ in
$L^2(\omega)$ is the integral operator with kernel $\Pi_\ell(\sigma,\sigma')=d_\ell\,\widetilde C_\ell(\sigma\cdot\sigma')$, and
\begin{equation}\label{eq:proj}
\int\Pi_a(\sigma,\tau)\,\Pi_b(\tau,\sigma')\,\omega(d\tau)=\delta_{ab}\,\Pi_a(\sigma,\sigma').
\end{equation}
By the Funk--Hecke formula and Gegenbauer's expansion of $e^{Jt}$ \cite{Wa44},
\begin{equation}\label{eq:FH}
\begin{split}e^{J\sigma\cdot\sigma'}&=\sum_{\ell\ge0}k_\ell(J)\,\Pi_\ell(\sigma,\sigma'),\\
k_\ell(J)&=\int e^{Jt}\widetilde C_\ell(t)\,\mu_N(dt)=\Gamma(N/2)\Big(\frac2J\Big)^{\lambda}I_{\ell+\lambda}(J),\end{split}
\end{equation}
where $I_\nu$ is the modified Bessel function. For $J>0$ every $k_\ell(J)$ is positive, and $k_\ell(J)\le C(J)(J/2)^\ell/\ell!$. More precisely,
$k_\ell(J)=\Gamma(N/2)\sum_{m\ge0}(J/2)^{\ell+2m}/(m!\,\Gamma(\ell+m+N/2))$, so on every interval $[a,b]\subset(0,\infty)$ there is a constant $c$ with
$|k_\ell^{(j)}(J)|\le c\,(\ell+1)^j(J/2)^\ell/\ell!$ for $j=0,1,2$ and every $\ell$, and on every interval $[-R,R]$ the same holds with $(R/2)^\ell$ in place of
$(J/2)^\ell$. Moreover $d_\ell\le(\ell+1)^{N-1}$.

\subsection{Labels and the covariance identity}
Insert \eqref{eq:FH} on every edge. For a labelling $\ell\in\N^E$ put
\[
W(\ell)=\int\prod_{xy\in E}\Pi_{\ell_{xy}}(\sigma_x,\sigma_y)\prod_{x\in V}\omega(d\sigma_x).
\]
Then
\begin{equation}\label{eq:Zlabels}
Z_{G,J}=\sum_{\ell\in\N^E}W(\ell)\prod_{e\in E}k_{\ell_e}(J_e),
\end{equation}
and the series converges absolutely and locally uniformly in $J$, because $|W(\ell)|\le\prod_e d_{\ell_e}$.
Define the label weight $p(\ell)=W(\ell)\prod_ek_{\ell_e}(J_e)/Z_{G,J}$, a signed measure on $\N^E$ of total mass one, and
\[
r_\ell(J)=\partial_J\log k_\ell(J).
\]

\begin{proposition}\label{prop:covid}
For edges $e\ne f$ with $J_e,J_f>0$,
\[
\Cov(s_e,s_f)=\partial_{J_e}\partial_{J_f}\log Z_{G,J}=\Cov_p\big(r_{\ell_e}(J_e),\,r_{\ell_f}(J_f)\big).
\]
\end{proposition}

\begin{proof}
Differentiate \eqref{eq:Zlabels} term by term. This is allowed by the local uniform convergence of the differentiated series.
Then $\partial_{J_e}\log Z=\E_p[r_{\ell_e}(J_e)]$, and differentiating once more in $J_f$ gives the claim.
\end{proof}

\begin{lemma}\label{lem:rmono}
For every $N\ge2$ and $J>0$, $\ell\mapsto r_\ell(J)$ is strictly increasing.
\end{lemma}

\begin{proof}
By \eqref{eq:FH} and $I_\nu'(x)=I_{\nu+1}(x)+\frac{\nu}{x}I_\nu(x)$, we have $r_\ell(J)=\ell/J+R_{\ell+\lambda}(J)$ with $R_\nu=I_{\nu+1}/I_\nu$.
Since $k_{\ell+1}/k_\ell=R_\nu$ with $\nu=\ell+\lambda\ge0$, we have $r_{\ell+1}-r_\ell=\partial_J\log R_\nu(J)$.
The ratio satisfies the Riccati equation $R_\nu'=1-(2\nu+1)R_\nu/x-R_\nu^2$.
Therefore $R_\nu'>0$ if and only if
\[
R_\nu(x)<\frac{x}{\nu+\frac12+\sqrt{(\nu+\frac12)^2+x^2}},
\]
which holds for all $x>0$ and $\nu\ge-\frac12$ by \cite[(16)]{Am74} and \cite[Theorem 2]{RS16}.
\end{proof}

\noindent Equivalently, $k_\ell(J)$ is totally positive of order two in $(\ell,J)$.
For $N=2$ the weights $W(\ell)$ count divergence-free orientations and are nonnegative. For $N=3$, however, they take both signs,
already on the complete graph $K_4$. The case $N=4$ is treated in Section~4.

\subsection{Blocks}

\begin{lemma}\label{lem:blocks}
Let $G=G_1\cup G_2$ with $V(G_1)\cap V(G_2)=\{v\}$. Then every function of the bond energies of $G_1$ is independent
of every function of the bond energies of $G_2$. In particular $\Cov(s_e,s_f)=0$ when $e$ and $f$ lie in different blocks,
and for $e,f$ in the same block $B$ the covariance equals the covariance computed on $B$ alone.
\end{lemma}

\begin{proof}
Given $\sigma_v$, the spins of $G_1$ and of $G_2$ are conditionally independent. By rotation invariance, the conditional
law of the bond energies of $G_i$ does not depend on $\sigma_v$. Removing the parts attached at cut vertices multiplies
$Z$ by a constant and leaves the law of the bond energies of $B$ unchanged.
\end{proof}

\subsection{Two-edge cuts}

\begin{lemma}\label{lem:cut2}
Let $\{e,f\}$ be a $2$-edge cut of $G$, as defined before Theorem~\ref{thm:B}, so that neither edge is a bridge. Then $W(\ell)=0$ unless
$\ell_e=\ell_f$. Let $J_e,J_f>0$. If the law of the common label $c=\ell_e=\ell_f$ under $p$ is nonnegative, then $\Cov(s_e,s_f)\ge0$. If the
law is nonnegative for all small positive values of $J_e$ and $J_f$, the inequality holds also when $J_e=0$ or $J_f=0$.
\end{lemma}

\begin{proof}
By the definition, $e$ and $f$ lie in the same component, and removing both splits it into two sides, each joined to the other by $e$ and by $f$;
the other components only multiply $Z$ by a constant. Integrating out one side, with the endpoints $u$ of $e$ and $w$ of $f$ on the
other side held fixed, gives a function of $(u,w)$ that is invariant under the diagonal action of O($N$) and lies in
$H_{\ell_e}\otimes H_{\ell_f}$. The spaces $H_\ell$ are irreducible and pairwise inequivalent, so this function vanishes
unless $\ell_e=\ell_f$ (Schur's lemma). For $J_e,J_f>0$, by Proposition~\ref{prop:covid} the covariance is the covariance of two functions of the single variable $c$.
 Both are increasing by Lemma~\ref{lem:rmono}, so Chebyshev's sum inequality gives $\Cov(s_e,s_f)\ge0$. The
covariance is continuous in $J$, which gives the last claim.
\end{proof}

\noindent A bridge forces its label to vanish, so its bond energy is independent of all others, as Lemma~\ref{lem:blocks} also shows.

\section{Results on every graph}

\subsection{Cycles and cacti}
On a cycle $C$ with couplings $J_g$, the projections \eqref{eq:proj} force all labels to be equal, and
$Z_C=\sum_{c\ge0}d_c\prod_{g\in C}k_c(J_g)$. This is the classical solution of the ring \cite{St69}.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Lemma~\ref{lem:blocks} it suffices to consider two edges $e\ne f$ of the same cycle $C$. They form a $2$-edge cut of $C$,
and the law of the common label is $p(c)=d_c\prod_{g\in C}k_c(J_g)/Z_C\ge0$. Lemma~\ref{lem:cut2} gives $\Cov(s_e,s_f)\ge0$ when
$J_e,J_f>0$, and continuity in $J$ gives the remaining cases. If all couplings of $C$ are positive, then $p(c)>0$ for every $c$,
and the two functions of $c$ in Lemma~\ref{lem:cut2} are strictly increasing. Chebyshev's inequality is then strict.
\end{proof}

\begin{remark}
Lemma~\ref{lem:cut2} applies on every graph when the law of the common label is nonnegative. This nonnegativity holds for $N=2$ and $N=4$
on every graph, because $W\ge0$ there (Section~2.2 and Lemma~\ref{lem:SU2}), and for $N=3$ on every graph by Theorem~\ref{thm:cutN3}. It holds for
every $N$ when both sides of the cut are two-terminal series-parallel networks, by the nonnegativity of the linearization coefficients of Gegenbauer
polynomials.
\end{remark}

\subsection{Pairs sharing a vertex}

\begin{theorem}\label{thm:shared}
Let $N\in\{3,4\}$, $J\ge0$, $b\in V$, and let $A$ and $B$ be finite multisets of vertices other than $b$. Then
\[
\Cov\Big(\prod_{x\in A}\sigma_x\cdot\sigma_b,\ \prod_{y\in B}\sigma_y\cdot\sigma_b\Big)\ge0.
\]
In particular $\Cov(s_e,s_f)\ge0$ for every two edges $e,f$ with a common vertex.
\end{theorem}

\begin{proof}
Write $F$ and $H$ for the two products. Both are invariant under simultaneous rotation of all spins. It follows that $\E[F\mid\sigma_b]$ and
$\E[H\mid\sigma_b]$ are constant, and $\Cov(F,H\mid\sigma_b)$ does not depend on $\sigma_b$; hence $\Cov(F,H)$ equals the covariance
under the conditional law given $\sigma_b=u$, for a fixed unit vector $u$. That law is the O($N$) model on $G-b$ with couplings $J$
and the field $J_{xb}u$ at every neighbour $x$ of $b$. All fields point along $u$ and have nonnegative strength, and
$F=\prod_{x\in A}\sigma_x\cdot u$, $H=\prod_{y\in B}\sigma_y\cdot u$ are products of components along the field.
Choose $u$ along the third axis. For $N=3$, the inequality $\langle FH\rangle\ge\langle F\rangle\langle H\rangle$ is \cite[Theorem 2, (3.1)]{Du76} with $a=3$.
For $N=4$, in the coordinates of Lemma~\ref{lem:S3dunlop}, the couplings contribute $J_{xy}\varrho_x\varrho_y\cos(\varphi_x-\varphi_y)$ to $h_1$ and $J_{xy}\tau_x\tau_y\cos(\psi_x-\psi_y)$ to $h_2$, the fields contribute $J_{xb}\tau_x\cos\psi_x$ to $h_2$, and $F,H$ are products of the components $\tau_x\cos\psi_x$. Thus $h_1\in Q_1$ and $h_2,F,H\in Q_2$ in the notation of \cite{Du76}, and the inequality is \cite[Theorem 1, (2.14)]{Du76}, which applies by Lemma~\ref{lem:S3dunlop}.
\end{proof}

\begin{lemma}\label{lem:S3dunlop}
The uniform probability measure on $S^3$ satisfies the hypothesis of negative correlation \cite[(2.4)]{Du76}.
\end{lemma}

\begin{proof}
In the coordinates of \cite[(2.1)--(2.3)]{Du76}, a point of $\R^4$ is $S=(\varrho\cos\varphi,\varrho\sin\varphi,\tau\cos\psi,\tau\sin\psi)$ and a single-site
measure has the form $d\mu(S)=d\nu(\varrho,\tau)\,d\varphi\,d\psi$. The hypothesis (2.4) is
\[
\iint\prod_{p\in P}\big(f_p(\varrho)\pm f_p(\varrho')\big)\prod_{q\in Q}\big(f_q(\tau')\pm f_q(\tau)\big)\,d\nu(\varrho,\tau)\,d\nu(\varrho',\tau')\ \ge\ 0
\]
for every finite family $\{f_n:n\in P\cup Q\}$ of positive increasing bounded functions on $[0,\infty)$ and every choice of signs.
For the uniform measure on $S^3$ we have $\varphi,\psi\in[0,2\pi)$ and $d\nu(\varrho,\tau)=\delta(\varrho^2+\tau^2-1)\,d\varrho^2\,d\tau^2$, the analogue of
\cite[Example 3]{Du76}. On the support, $\tau=\sqrt{1-\varrho^2}$ decreases in $\varrho$. Where $\varrho\ge\varrho'$ we therefore have $\tau\le\tau'$, so every factor
with a minus sign is nonnegative and every factor with a plus sign is positive. Exchanging the two copies multiplies the integrand by $(-1)^s$, where
$s$ is the number of minus signs. If $s$ is even, the integrand is nonnegative everywhere. If $s$ is odd, the integral vanishes.
\end{proof}

\subsection{Two-edge cuts at $N=3$}\label{sec:cutN3}
We use $2$-edge cuts as defined before Theorem~\ref{thm:B}.
If $e$ and $f$ are parallel, then $s_e=s_f$ and $\Cov(s_e,s_f)$ is a variance; other parallel edges can be merged by
adding their couplings. Graphs in this subsection are therefore simple. Theorem~\ref{c:thm:bridges} with $\Gamma_0=\{e,f\}$, whose $\Gamma_0^+$ is a
subgraph of a $4$-cycle or of a triangle, possibly with parallel edges, gives $\Cov(s_e,s_f)\ge0$ for every $2$-edge cut at $N=3$, for all weights in the class $\cP$ of Section~\ref{sec:C} (power series in $(1+t)/2$ with nonnegative coefficients). What
follows adds that the law of the common label in Lemma~\ref{lem:cut2} is nonnegative at $N=3$, and
that the inequality is strict on cycles with positive couplings. The corner steps in the proofs of Theorems~\ref{thm:criterion} and~\ref{thm:weak} use
exactly this.

For $N=3$, $\widetilde C_\ell=P_\ell$ is the Legendre polynomial, $d_\ell=2\ell+1$ and $\mu_3(dt)=dt/2$. For bounded measurable $\kappa$ on $[-1,1]$ put
$\rho_c(\kappa)=\frac12\int_{-1}^1\kappa(t)P_c(t)\,dt$. By the Funk--Hecke formula, the integral operator with kernel $\kappa(\sigma\cdot\tau)$ acts on
$H_c$ as multiplication by $\rho_c(\kappa)$.

\begin{lemma}\label{lem:legendre}
For $m,c\in\N$, $\gamma(m,c):=\frac12\int_{-1}^1\big(\frac{1+t}2\big)^mP_c(t)\,dt$ equals $\frac{(m!)^2}{(m-c)!\,(m+c+1)!}$ if $c\le m$, and $0$ if $c>m$.
Hence $\rho_c(\kappa)=\sum_m\kappa_m\gamma(m,c)\ge0$ for every $\kappa=\sum_m\kappa_m\big(\frac{1+t}2\big)^m$ in $\cP$, and $\rho_c(\kappa)>0$ when
$\kappa_m>0$ for some $m\ge c$.
\end{lemma}

\begin{proof}
By Rodrigues' formula $P_c=(2^cc!)^{-1}(d/dt)^c(t^2-1)^c$ and $c$ integrations by parts,
$\int_{-1}^1fP_c=(-1)^c(2^cc!)^{-1}\int_{-1}^1f^{(c)}(t)(t^2-1)^c\,dt$. For $f=((1+t)/2)^m$ the right side vanishes if $c>m$. For $c\le m$, the
substitution $t=2s-1$ and a Beta integral give $\int_{-1}^1fP_c=2(m!)^2/((m-c)!(m+c+1)!)$. The series for $\kappa$ converges uniformly on $[-1,1]$, so
$\rho_c$ can be taken term by term.
\end{proof}

\begin{lemma}\label{lem:kernelLeg}
Let $H$ be a finite graph with distinct vertices $x,y$ and couplings $J_g\ge0$, and let $\kappa_H(\sigma_x\cdot\sigma_y)$ be its kernel, written $K_H$ in Section~5.1. At
$N=3$, $\rho_c(\kappa_H)\ge0$ for every $c$ and $\rho_0(\kappa_H)>0$. If $H$ contains a path from $x$ to $y$ with positive couplings, then $\rho_1(\kappa_H)>0$.
\end{lemma}

\begin{proof}
By Proposition~\ref{c:prop:kernel}, $\kappa_H\in\cP$, so Lemma~\ref{lem:legendre} gives $\rho_c(\kappa_H)\ge0$, and $\rho_0(\kappa_H)=\int\kappa_H\,d\mu_3>0$.
In the proof of Proposition~\ref{c:prop:kernel}, $\kappa_H=\sum_nw(n)K_H(n;\cdot)$ with $w(n)\ge0$ and polynomials $K_H(n;\cdot)$ in $(1+t)/2$ with
nonnegative coefficients. This series converges uniformly on $[-1,1]$, so $\rho_1(\kappa_H)=\sum_nw(n)\rho_1(K_H(n;\cdot))$ with every term $\ge0$. Let $n_P$
be $1$ on the edges of the path $P$, of length $r$, and $0$ elsewhere. Then $w(n_P)>0$, and $K_H(n_P;\cdot)$ is the kernel of $P$ with weight $(1+t)/2$ on
each edge. Since $(1+\sigma\cdot\tau)/2=\frac12\Pi_0+\frac16\Pi_1$, \eqref{eq:proj} gives $\rho_1(K_H(n_P;\cdot))=6^{-r}>0$.
\end{proof}

\begin{proposition}\label{prop:cutfact}
Let $V(G)=V_A\sqcup V_B$, with $e=xy$ and $f=zw$ the only edges between $V_A$ and $V_B$, where $x,z\in V_A$ and $y,w\in V_B$, and let $A,B$ be the graphs
induced on $V_A,V_B$. If $x\ne z$, put $\alpha_c=\rho_c(\kappa_A)$ for the kernel of $A$ with terminals $x,z$; if $x=z$, put $\alpha_c=K_A$ for every $c$, where
$K_A>0$ is the integral of the weight of $A$ over the spins of $V_A\setminus\{x\}$. Define $\beta_c$ from $B$ and $(y,w)$ in the same way. Then, with the
couplings of $A$ and $B$ fixed,
\[
Z_G=\sum_{c\ge0}(2c+1)\,\alpha_c\,\beta_c\,k_c(J_e)\,k_c(J_f)
\]
for all real $J_e,J_f$, and the series and its derivatives up to order two converge absolutely and locally uniformly.
\end{proposition}

\begin{proof}
Integrate first over the spins of $V_A\setminus\{x,z\}$ and of $V_B\setminus\{y,w\}$, and insert \eqref{eq:FH} for $e$ and $f$. If $y\ne w$, the
Funk--Hecke formula and \eqref{eq:proj} give
\begin{multline*}
\iint e^{J_e\sigma_x\cdot\sigma_y}\kappa_B(\sigma_y\cdot\sigma_w)e^{J_f\sigma_w\cdot\sigma_z}\,\omega(d\sigma_y)\,\omega(d\sigma_w)\\
=\sum_ck_c(J_e)k_c(J_f)\beta_c\Pi_c(\sigma_x,\sigma_z),
\end{multline*}
and the case $y=w$ follows from \eqref{eq:proj} alone. Integrating against the side $A$ gives the factor $(2c+1)\alpha_c$. The exchanges of sums and
integrals, and the convergence of the derivatives, follow from $|\Pi_c|\le2c+1$, the boundedness of $\alpha_c$ and $\beta_c$, and the bounds on
$k_c^{(j)}$ on $[-R,R]$ in Section~2.1.
\end{proof}

\begin{theorem}\label{thm:cutN3}
Let $N=3$ and $J\ge0$, and let $\{e,f\}$ be a $2$-edge cut of a finite graph $G$. Then the law of the common label in Lemma~\ref{lem:cut2} is
nonnegative, and $\Cov(s_e,s_f)\ge0$. If $J_e,J_f>0$ and $e,f$ lie on a cycle of $G$ whose couplings are positive, then $\Cov(s_e,s_f)>0$.
\end{theorem}

\begin{proof}
By the definition of a $2$-edge cut, neither $e$ nor $f$ is a bridge, and $e$ and $f$ lie in the same component $G'$ of $G$, since otherwise removing
both would not disconnect anything. Then $f$ is a bridge of $G'-e$, so $G'-\{e,f\}$ has two components with vertex sets $V_A,V_B$, and $e$ joins
them as well,
since otherwise $f$ would be a bridge of $G$. Proposition~\ref{prop:cutfact} applies, with $\alpha_c,\beta_c\ge0$ by Lemma~\ref{lem:kernelLeg}, so
$Z=\sum_cu_ck_c(J_e)k_c(J_f)$ with $u_c=(2c+1)\alpha_c\beta_c\ge0$ independent of $(J_e,J_f)$. Grouping the labellings of Section~2.2 by the common label
gives $Z=\sum_cv_ck_c(J_e)k_c(J_f)$, and this series converges absolutely near $(0,0)$, since $|W(\ell)|\le\prod_gd_{\ell_g}$ gives $|v_c|\le C(2c+1)^2$.
As $k_c(a)=\frac{\sqrt\pi}2(a/2)^c/\Gamma(c+\frac32)+O(a^{c+2})$, comparing coefficients gives $u_c=v_c$. Therefore $q_c=u_ck_c(J_e)k_c(J_f)/Z\ge0$ is the law of
the common label. For $J_e,J_f>0$, Proposition~\ref{prop:covid} and term-by-term differentiation give $\Cov(s_e,s_f)=\Cov_q(r_c(J_e),r_c(J_f))$, which is
nonnegative by Lemma~\ref{lem:rmono} and Chebyshev's inequality, and positive as soon as $q$ charges two labels. Zero couplings follow by continuity.
A cycle through $e$ and $f$ with positive couplings consists of $e$, $f$, a path from $x$ to $z$ in $A$ (empty if $x=z$) and a path from $y$ to $w$ in $B$
(empty if $y=w$), so Lemma~\ref{lem:kernelLeg} gives $q_0,q_1>0$.
\end{proof}

\begin{corollary}\label{cor:cornerN3}
Let $v$ be a vertex of degree two of a finite graph $G$, with edges $e=vx$ and $f=vy$, let all couplings be $\ge0$ with $J_e,J_f>0$, and suppose that $G-v$
contains a path from $x$ to $y$ with positive couplings. Then, at $N=3$ and at $N=4$, the law of the common label of $e$ and $f$ is nonnegative and charges
the labels $0$ and $1$, and $\Cov(s_e,s_f)=\Cov_q(r_c(J_e),r_c(J_f))>0$.
\end{corollary}

\begin{proof}
At $N=3$ this is Theorem~\ref{thm:cutN3}, with $A=\{v\}$, $\alpha_c=1$, and the path closing a cycle through $e$ and $f$. At $N=4$ every label weight is
nonnegative (Lemma~\ref{lem:SU2}), so the law is nonnegative. The labelling with label $0$ everywhere has weight $1$, and the labelling with label $1$ on
a cycle through $e$ and $f$ with positive couplings and $0$ elsewhere has weight $d_1>0$ by \eqref{eq:proj}; both have positive $k$-factors. So $q_0,q_1>0$,
and Lemma~\ref{lem:rmono} with Chebyshev's inequality gives a positive covariance.
\end{proof}

\section{The O(4) model at arbitrary couplings}

Throughout this section $N=4$, so $\lambda=1$, $d_\ell=(\ell+1)^2$ and $\widetilde C_\ell(\cos\alpha)=\sin((\ell+1)\alpha)/((\ell+1)\sin\alpha)$.

\subsection{Positivity of the label weights}

\begin{lemma}\label{lem:SU2}
For $N=4$, $W(\ell)\ge0$ for every graph and every labelling $\ell$.
\end{lemma}

\begin{proof}
Identify $S^3$ with $SU(2)$, so that $\sigma\cdot\sigma'=\frac12\tr(\sigma^{-1}\sigma')$ and $\omega$ is Haar measure.
Let $D^{j}$ be the irreducible unitary representation of spin $j$. Then
$\Pi_\ell(\sigma,\sigma')=(\ell+1)\,\chi_{\ell/2}(\sigma^{-1}\sigma')=(\ell+1)\sum_{m,n}\overline{D^{\ell/2}_{mn}(\sigma)}\,D^{\ell/2}_{mn}(\sigma')$.
Insert this on every edge and integrate each vertex variable. At a vertex the integral of the tensor product of the incident
representations is the orthogonal projection onto its invariant subspace, $\sum_k|\iota_k\rangle\langle\iota_k|$ for an orthonormal
basis of intertwiners. The row indices and the column indices of the matrix entries contract separately. The two contractions are
complex conjugate spin-network evaluations $A_\kappa(\ell)$ and $\overline{A_\kappa(\ell)}$, indexed by the choices $\kappa$ of
intertwiners. Hence $W(\ell)=\prod_e(\ell_e+1)\sum_\kappa|A_\kappa(\ell)|^2\ge0$.
\end{proof}

\noindent It follows that $p$ is a probability measure on $\N^E$. But on the planar graph $K_4$ the analogous weights at $N=3$ take negative values,
so this positivity is special to $N=4$ (and $N=2$).

\subsection{Two-terminal networks}
A two-terminal network $H$ with terminals $x,y$ has the kernel
$K_H(\sigma_x\cdot\sigma_y)=\int\prod_{e\in E(H)}e^{J_e s_e}\prod_{z\ne x,y}\omega(d\sigma_z)$.
Write $K_H(t)=\sum_a\rho^H_a\,d_a\widetilde C_a(t)$. Series composition multiplies the coefficients, $\rho^{H\circ H'}_a=\rho^H_a\rho^{H'}_a$,
by \eqref{eq:proj}. Parallel composition multiplies the kernels. For a path $P$, $\rho^P_a=\prod_{g\in P}k_a(J_g)$.

Let $p_a=\sqrt{d_a}\,\widetilde C_a$, an orthonormal basis of $L^2(\mu_N)$, and let $\Jac$ be the matrix of multiplication by $t$ in
this basis. It is tridiagonal with zero diagonal and positive off-diagonal entries, and its spectrum is $[-1,1]$.
For a function $K$ on $[-1,1]$, $K(\Jac)$ is the matrix of multiplication by $K$.

\begin{lemma}\label{lem:threebranch}
Let $G$ be the parallel composition, between terminals $x$ and $y$, of networks $H_1\ni e$, $H_2\ni f$ and $R$. Then
\[
\Cov(s_e,s_f)=\Cov_q\big(\phi_1(a),\phi_2(b)\big),\quad q(a,b)\propto\rho^{H_1}_a\sqrt{d_a}\;\rho^{H_2}_b\sqrt{d_b}\;[K_R(\Jac)]_{ab},
\]
with $\phi_1(a)=\partial_{J_e}\log\rho^{H_1}_a$ and $\phi_2(b)=\partial_{J_f}\log\rho^{H_2}_b$. If $q\ge0$ is totally positive of
order two on $\N^2$ and $\phi_1,\phi_2$ are nondecreasing, then $\Cov(s_e,s_f)\ge0$.
\end{lemma}

\begin{proof}
Integrate everything except $\sigma_x,\sigma_y$. Then
\[
Z=\int K_{H_1}K_{H_2}K_R\,d\mu_N=\sum_{a,b}\rho^{H_1}_a\rho^{H_2}_b\,d_ad_b\int\widetilde C_a\widetilde C_bK_R\,d\mu_N,
\]
and $\int\widetilde C_a\widetilde C_bK_R\,d\mu_N=(d_ad_b)^{-1/2}[K_R(\Jac)]_{ab}$. Differentiating in $J_e$ and $J_f$ gives the covariance formula.
A probability measure on $\N^2$ that is totally positive of order two is positively associated (FKG), which gives the sign.
\end{proof}

\begin{lemma}\label{lem:nesting}
Let $H$ be built from single edges with positive couplings by series compositions and by parallel compositions with networks $S$ for which $K_S(\Jac)$ is
totally nonnegative. Then for every edge $e$ of $H$ outside the networks $S$, $(J_e,a)\mapsto\rho^H_a$ is totally positive of order two, so
$a\mapsto\partial_{J_e}\log\rho^H_a$ is nondecreasing.
\end{lemma}

\begin{proof}
For an edge this is Lemma~\ref{lem:rmono}. Series composition multiplies $\rho^H_a$ by a positive function of $a$ alone.
Parallel composition with $S$ gives $\rho^{H}_c=\sum_a\rho^{H'}_a\sqrt{d_a}\,[K_S(\Jac)]_{ac}/\sqrt{d_c}$, and the basic composition
formula \cite{Ka68} preserves total positivity of order two.
\end{proof}

\subsection{The class $\KK$}

\begin{definition}
$\KK$ is the class of entire functions $K(t)=Ce^{\sigma t}\prod_n(1+t/\zeta_n)$ with $C>0$, $\sigma\ge0$, $\zeta_n\ge1$ and $\sum_n1/\zeta_n<\infty$:
the Laguerre--P\'olya functions whose zeros are all real and at most $-1$.
\end{definition}

\noindent Five facts are used.
\begin{enumerate}
\item[(K1)] If $K\in\KK$ then $K(\Jac)$ is totally nonnegative. Indeed $I+\Jac/\zeta$ ($\zeta\ge1$) is tridiagonal with nonnegative entries and
positive semidefinite, hence totally nonnegative \cite{FJ11}. The same holds for $e^{\sigma\Jac}=\lim_n(I+\sigma\Jac/n)^n$ and for the norm-convergent product.
This is the semigroup argument of Karlin and McGregor \cite{KM59}.
\item[(K2)] $\KK$ is closed under products.
\item[(K3)] $\KK$ is closed under $d/dt$ for nonconstant $K$. For a nonconstant polynomial in $\KK$ this is Rolle's theorem, by which the zeros of the derivative lie between the smallest and the largest zero;
 in general $K'$ is the locally uniform limit of the derivatives of the polynomials
of (K5) below, and it lies in $\KK$ by (K5). This is Laguerre's theorem \cite[Ch.~VIII]{Lev64}.
\item[(K4)] For a polynomial $K=\kappa_0+2\sum_{n\ge1}\kappa_nT_n$, put $F(z)=K((z+z^{-1})/2)=\sum_{n\in\mathbb Z}\kappa_{|n|}z^n$. Then $K\in\KK$
if and only if $K(1)>0$ and $F$ has only negative real zeros in $\C^*$, because $z+z^{-1}=2t_0$ has negative real roots exactly when $t_0\le-1$.
For $K\in\KK$ of degree $m$, $z^mF$ then has a positive leading coefficient and only negative zeros, so $\kappa_n>0$ for $0\le n\le m$.
\item[(K5)] Every $K\in\KK$ is a locally uniform limit in $\C$ of polynomials in $\KK$: replace $e^{\sigma t}$ by $(1+\sigma t/n)^n$, which lies in
$\KK$ for $n\ge\sigma$, and truncate the product. Conversely, a locally uniform limit in $\C$ of polynomials in $\KK$ that is not identically zero lies
in $\KK$. After the substitution $t=s-1$ this is the theorem of Laguerre and P\'olya on locally uniform limits of polynomials with only real nonpositive
zeros \cite[Ch.~VIII]{Lev64}, whose proof rests on Hurwitz's theorem. The constant $C$ of the limit is positive, since the limit is nonnegative at $t=1$
and does not vanish on $(-1,\infty)$.
\end{enumerate}

\begin{lemma}[Malo]\label{lem:malo}
If $f=\sum a_kx^k$ has only real zeros and $g=\sum b_kx^k$ has only real zeros, all in $(-\infty,0]$ or all in $[0,\infty)$, then
$\sum a_kb_kx^k$ is zero or has only real zeros.
\end{lemma}
See \cite{Ma95} and the survey \cite{CC04}.

\begin{lemma}\label{lem:O2}
If $K_1,K_2\in\KK$, then their O($2$) series composition $K_1\star_2K_2$, whose Chebyshev coefficients are $\kappa_n=\kappa^1_n\kappa^2_n$, lies in $\KK$.
\end{lemma}

\begin{proof}
For polynomials of degree at most $m$, $z^mF_1$ and $z^mF_2$ have only real nonpositive zeros and nonnegative coefficients by (K4), and their
Hadamard product is $z^mF$. It is not zero, since $\kappa_0=\kappa^1_0\kappa^2_0>0$, so it is real-rooted by Lemma~\ref{lem:malo}; its coefficients are
nonnegative, so $F$ has only negative zeros in $\C^*$. As $K(1)=F(1)\ge\kappa_0>0$, (K4) gives $K\in\KK$. In general, approximate $K_1$ and $K_2$ by
polynomials in $\KK$ as in (K5). The approximants are bounded on every ellipse with foci $\pm1$, uniformly in the approximation, so their Chebyshev
coefficients satisfy Cauchy bounds $|\kappa_n|\le M_RR^{-n}$ for every $R>1$, with $M_R$ independent of the approximation. Therefore the compositions of the
approximants converge to that of $K_1$ and $K_2$ locally uniformly in $\C$. The limit is not zero, since $\kappa_0=\kappa^1_0\kappa^2_0>0$ (members of
$\KK$ are positive on $(-1,1]$), so it lies in $\KK$ by (K5).
\end{proof}

\begin{lemma}[dimension raising]\label{lem:raise}
For every path $P$, $\frac{d}{dt}K^{(N)}_P=N\prod_{g\in P}(J_g/N)\,K^{(N+2)}_P$, where $K^{(N)}_P$ is the kernel of $P$ in the O($N$) model.
\end{lemma}

\begin{proof}
Comparing coefficients in $\frac{d}{dt}e^{Jt}=Je^{Jt}$ gives
$\frac{d}{dt}\big[d^{(N)}_\ell\widetilde C^{(N)}_\ell\big]=N\,d^{(N+2)}_{\ell-1}\widetilde C^{(N+2)}_{\ell-1}$ and $k^{(N+2)}_{\ell-1}(J)=(N/J)\,k^{(N)}_\ell(J)$.
\end{proof}

\noindent By Lemmas~\ref{lem:O2} and~\ref{lem:raise} and (K3), every O($4$) path kernel lies in $\KK$. More precisely it lies in
$\DD=\{A':A\in\KK\text{ nonconstant}\}\subset\KK$, the class of derivatives.

\subsection{Theta graphs}

\begin{theorem}\label{thm:theta}
Let $G$ be a generalized theta graph: two vertices $x,y$ joined by internally disjoint paths $P_1,\dots,P_k$, $k\ge2$. For $N=4$ and $J\ge0$,
$\Cov(s_e,s_f)\ge0$ for all edges $e\ne f$, and also for the pair $(x,y)$ against any edge.
\end{theorem}

\begin{proof}
By continuity in $J$ we may assume that all couplings are positive. If $e,f$ lie on the same path, $\{e,f\}$ is a $2$-edge cut, and Lemmas~\ref{lem:cut2}
and~\ref{lem:SU2} apply. If $e\in P_i$ and $f\in P_j$ with
$i\ne j$, let $R$ be the bundle of the other paths. Then $K_R=\prod_{l\ne i,j}K_{P_l}\in\KK$ by (K2), so $K_R(\Jac)$ is totally nonnegative by (K1).
Lemma~\ref{lem:threebranch} applies with $\phi_1(a)=r_a(J_e)$ and $\phi_2(b)=r_b(J_f)$, which increase by Lemma~\ref{lem:rmono}.
For the pair $(x,y)$, add the edge $xy$ with coupling $0^+$ as one more path (Section~1.1).
\end{proof}

\noindent The same proof works for every even $N$, using Lemma~\ref{lem:raise} $N/2-1$ times and, for two edges on the same path, the nonnegativity of the linearization coefficients of Gegenbauer polynomials.

\subsection{Ladders and outerplanar strips}
For a polynomial $K=\sum_c\rho_c\,d_c\widetilde C_c=\sum_c(c+1)\rho_cU_c$, the Weyl numerator is
\[
K(\cos\theta)\sin\theta=\sum_{m\ge1}b_m\sin m\theta,\qquad b_m=m\,\rho_{m-1}=\kappa_{m-1}-\kappa_{m+1},
\]
where $\kappa_n$ are the Chebyshev coefficients of Section~4.3. In the variable $z=e^{i\theta}$ this reads
$G(z):=(z-z^{-1})F(z)=\sum_mb_mz^m$ with $b_{-m}=-b_m$. Series composition at $N=4$, written $K_1\star_4K_2$, multiplies the $\rho_c$, so it acts by
\begin{equation}\label{eq:bm}
b_m=b^1_m\,b^2_m/m.
\end{equation}

\begin{lemma}\label{lem:Lfacts}
\begin{enumerate}
\item[(L0)] If $K\in\KK$ is a polynomial, then $b_m\ge0$ for all $m\ge1$, and $b_1>0$ if $K$ is not constant.
\item[(L1)] $\DD\star_4\DD\subset\DD$.
\item[(L2)] $\KK\star_4\DD\subset\KK$.
\end{enumerate}
\end{lemma}

\begin{proof}
(L0) By (K4), $z^mF$ is a real-rooted polynomial with nonpositive zeros, so $(\kappa_n)$ is symmetric and log-concave without internal zeros
(Newton's inequalities). Hence $\kappa_n$ is nonincreasing for $n\ge0$ and $b_m=\kappa_{m-1}-\kappa_{m+1}\ge0$. Newton's inequalities are
strict at the centre for nonconstant $K$, so $b_1=\kappa_0-\kappa_2>0$.

(L1) If $K=A'$ with $A=\kappa_0+2\sum\kappa_nT_n$, then $\rho_c(K)=2\kappa_{c+1}$. Thus $A_1'\star_4A_2'=2\,(A_1\star_2A_2)'$, and
$A_1\star_2A_2\in\KK$ by Lemma~\ref{lem:O2}.

(L2) Let $K_1\in\KK$ and $K_2=A'$ with $A\in\KK$ nonconstant, and suppose first that $K_1$ and $A$ are polynomials. By \eqref{eq:bm},
$b_m=2b^1_m\kappa^A_{|m|}$, that is $G=2\,G_1\odot F_A$.
The polynomial $z^MG_1$ is real-rooted, with zeros at the zeros of $F_1$, at $\pm1$ and at $0$. The polynomial $z^MF_A$ has only nonpositive zeros.
By Lemma~\ref{lem:malo}, $G$ is real-rooted. Since $G$ is odd under $z\mapsto1/z$, $G=(z-z^{-1})F$ with $F$ symmetric and real-rooted.
For $z>0$, $G(z)=\sum_{m\ge1}b_m(z^m-z^{-m})$ with all $b_m\ge0$ and $b_1>0$, by (L0). Therefore $G$ has no positive zeros except $z=1$, and
$F(1)=\sum_mmb_m>0$; hence $F$ has only negative zeros, and the composition lies in $\KK$ by (K4). In general, approximate $K_1$ and $A$ by
polynomials in $\KK$ as in (K5); the derivatives of the approximants of $A$ converge to $A'$. As in the proof of Lemma~\ref{lem:O2}, uniform Cauchy
bounds on the coefficients make the compositions converge locally uniformly in $\C$, the limit has $\rho_0>0$, and (K5) applies.
\end{proof}

\noindent Single edges with $J>0$ lie in $\DD$, since $e^{Jt}=\frac{d}{dt}(e^{Jt}/J)$. Let $\mathcal N$ be the class of networks generated from single edges by
parallel composition and by series composition with a path on either side. By (K2), (L1) and (L2), $K_X\in\KK$ for every $X\in\mathcal N$,
and so $K_X(\Jac)$ is totally nonnegative by (K1).

\begin{theorem}\label{thm:strips}
Let $G$ be a $2$-connected outerplanar graph whose weak dual is a path. For $N=4$ and $J\ge0$, $\Cov(s_e,s_f)\ge0$ for all edges $e\ne f$.
\end{theorem}

\begin{proof}
By continuity in $J$ we may assume that all couplings are positive. Let $F_0,\dots,F_k$ be the faces in the order of the weak dual, and let the chord
$c_j=p_jq_j$ separate $F_{j-1}$ from $F_j$.
The boundary of $F_j$ consists of $c_j$, $c_{j+1}$ and two outer arcs, whose interior vertices have degree two.
Let $A_j$ be the two-terminal network between $p_j$ and $q_j$ on the side of $F_0$, and $B_j$ the one on the side of $F_k$.
Then $G=c_j\parallel A_j\parallel B_j$, and $A_{j+1}$ is a path, followed by $c_j\parallel A_j$, followed by a path. Thus every $A_j$ and every
$B_j$ lies in $\mathcal N$.

If $e=c_j$ is a chord, apply Lemma~\ref{lem:threebranch} at $c_j$, with $f$ in $A_j$ or $B_j$ and the other part as $R$.
If $e$ and $f$ lie in different faces, apply it at a chord between them, with $R=c_j$.
In both cases $K_R(\Jac)$ is totally nonnegative, and $\phi_1,\phi_2$ increase by Lemma~\ref{lem:nesting}, since every sibling met in the
nesting is a chord or some $A_l$ or $B_l$; at each composition $c_l\parallel A_l$ or $c_l\parallel B_l$ both sides have totally nonnegative kernels, so the nesting can be chosen with $e$, and with $f$, outside the siblings. If $e$ and $f$ lie in the same face, $\{e,f\}$ is a $2$-edge cut, because the interior vertices of
the arcs have degree two. Lemmas~\ref{lem:cut2} and~\ref{lem:SU2} apply.
\end{proof}

\noindent Ladders $P_2\times P_n$, fans and triangulated strips are of this kind. The proof uses only the nesting of the $A_j$,
so it applies unchanged when chords or arcs are subdivided.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Part (a) follows from Lemma~\ref{lem:blocks} and Theorems~\ref{thm:theta} and~\ref{thm:strips}. In part (b), pairs sharing a vertex are covered
by Theorem~\ref{thm:shared}, and $2$-edge cuts by Lemmas~\ref{lem:cut2} and~\ref{lem:SU2}.
\end{proof}

\subsection{Series-parallel graphs}
In a general series-parallel network a series composition may join two networks that are not paths. Such compositions lie outside the scope of Theorem~\ref{thm:strips}.

\begin{conjecture}\label{conj:U}
If $K_1,K_2\in\KK$, then $K_1\star_4K_2\in\KK$.
\end{conjecture}

\noindent By (L1) and the identity $K_1\star_4K_2=2\,(A_1\star_2A_2)'$, which holds for any antiderivatives $A_1,A_2$, the conjecture says that O($2$)
series composition preserves the polynomials whose derivative lies in $\KK$. Together with Duffin's characterization of series-parallel graphs \cite{Duf65}, it
would extend the argument of Theorem~\ref{thm:strips} to every two-terminal series-parallel decomposition, and so give $\Cov(s_e,s_f)\ge0$ on every
series-parallel graph at $N=4$.

\begin{remark}
(L2) proves the conjecture when one factor lies in $\DD$. Every kernel of degree at most two lies in $\DD$, so the first open case is two cubic
kernels outside $\DD$. We verified the conjecture in exact rational arithmetic on $2{,}033$ pairs of polynomials in $\KK$, chosen at random,
with clustered zeros (including kernels outside $\DD$), with zeros at $-1$, with widely spread zeros and mixed degrees, and in a search designed to find
counterexamples, and found no violation. Real-rootedness was decided by Sturm sequences, and the composition was computed in two independent bases.
The analogue for $N=3$, with Legendre coefficients in place of Chebyshev ones, is the subject of a companion paper in preparation.
\end{remark}

\section{The O(3) model on graphs without a $W_4$ minor}\label{sec:C}

In this section $N=3$ and $\N=\{0,1,2,\dots\}$. We prove Theorem~\ref{thm:C} for pair weights that need not be exponential, and in a form in
which only the part of the graph between the two pairs has to avoid a $W_4$ minor. The section does not use Sections~2--4 or~6.

\subsection{Statements}
Let $G=(V,E)$ be a finite graph. In this section graphs may have parallel edges, but no loops. For spins $\sigma\in(S^2)^V$ and an edge $e$
with ends $x,y$ put $s_e=\sigma_x\cdot\sigma_y$ and $u_e=(1+s_e)/2\in[0,1]$. Let $\cP$ be the set of functions $W:[-1,1]\to[0,\infty)$ of the form
\[
W(t)=\sum_{m\ge0}w_m\Big(\frac{1+t}{2}\Big)^m,\qquad w_m\ge0,\qquad\sum_{m\ge0}w_m<\infty,
\]
with $w_m>0$ for at least one $m$. Products of functions in $\cP$ lie in $\cP$, and $e^{Jt}=e^{-J}\sum_m\frac{(2J)^m}{m!}\big(\frac{1+t}{2}\big)^m$
lies in $\cP$ for $J\ge0$. Given weights $W_e\in\cP$, $e\in E$, let $\mu_{G,W}$ be the probability measure on $(S^2)^V$ with density proportional to
$\prod_{e\in E}W_e(s_e)$ with respect to $\prod_{x\in V}\omega(d\sigma_x)$. For $W_e(t)=e^{J_et}$ it is the measure $\mu_{G,J}$ of Section~1.1.

For vertices $a\ne b$ and $c\ne d$, $G\cup\{ab,cd\}$ denotes the graph obtained from $G$ by adding those of the edges $ab$ and $cd$ that are not
edges of $G$. A graph $H$ is a \emph{minor} of $G$ if $H$ can be obtained from a subgraph of $G$ by contracting edges. The wheel $W_4$ consists of
a $4$-cycle and a hub joined to its four vertices.

\begin{theorem}\label{c:thm:gen}
Let $G$ be a finite graph with weights $W_e\in\cP$, and let $a\ne b$ and $c\ne d$ be vertices of $G$. If $G\cup\{ab,cd\}$ has no $W_4$ minor, then
\[
\Cov_{\mu_{G,W}}(\sigma_a\cdot\sigma_b,\ \sigma_c\cdot\sigma_d)\ge0 .
\]
\end{theorem}

\noindent Theorem~\ref{thm:C} is the case $W_e(t)=e^{J_et}$. Let $\Gamma_0$ be a subgraph of a graph $\Gamma$. A \emph{bridge} of $\Gamma_0$ (in Tutte's sense, not a cut edge as in Sections~1--3) in
$\Gamma$ is either an edge of $\Gamma$ that is not in $\Gamma_0$ and has both ends in $V(\Gamma_0)$, or a connected component $K$ of
$\Gamma-V(\Gamma_0)$ together with the edges joining $K$ to $V(\Gamma_0)$ and their ends. The vertices of a bridge that lie in $V(\Gamma_0)$ are its
\emph{vertices of attachment}.

\begin{theorem}\label{c:thm:bridges}
Let $\Gamma$ be a finite graph with weights $W_e\in\cP$, and let $ab$ and $cd$ be edges of $\Gamma$. Let $\Gamma_0\subseteq\Gamma$ be a subgraph that
contains $ab$ and $cd$ and whose bridges in $\Gamma$ have at most two vertices of attachment each. Let $\Gamma_0^+$ be obtained from $\Gamma_0$ by
adding, for each bridge with two vertices of attachment $x,y$, a new edge joining $x$ and $y$. If $\Gamma_0^+$ has no $W_4$ minor, then
$\Cov_{\mu_{\Gamma,W}}(s_{ab},s_{cd})\ge0$.
\end{theorem}

\noindent The bridges are arbitrary graphs; they may contain $W_4$ or any other minor. Theorem~\ref{c:thm:gen} is the case $\Gamma=G\cup\{ab,cd\}$
and $\Gamma_0=\Gamma$, with weight $1$ on the added edges, which does not change the measure.

Both theorems rest on a total positivity property. For $n\in\N^E$ define the \emph{moment array}
\[
U_G(n)=\int\prod_{e\in E}u_e^{n_e}\prod_{x\in V}\omega(d\sigma_x).
\]
The integrand is continuous, nonnegative and equal to $1$ when all spins coincide, so $U_G(n)>0$. A function $f$ on $\N^E$ is \emph{MTP$_2$} if
$f(n\vee n')f(n\wedge n')\ge f(n)f(n')$ for all $n,n'$, where $\vee$ and $\wedge$ are the coordinatewise maximum and minimum.

\begin{theorem}\label{c:thm:mtp2}
If $G$ has no $W_4$ minor, then $U_G$ is MTP$_2$ on $\N^E$.
\end{theorem}

The second ingredient holds on every graph. For a graph $H$ with distinct vertices $x,y$ and weights $W_e\in\cP$, the integral
\[
K_H(\sigma_x,\sigma_y)=\int\prod_{e\in E(H)}W_e(s_e)\prod_{z\in V(H)\setminus\{x,y\}}\omega(d\sigma_z)
\]
is invariant under simultaneous rotations of $\sigma_x$ and $\sigma_y$, so it depends only on $\sigma_x\cdot\sigma_y$ (Lemma~\ref{c:lem:rot}).
We call it the \emph{kernel} of $H$ with \emph{terminals} $x,y$.

\begin{proposition}\label{c:prop:kernel}
For every finite graph $H$ with distinct vertices $x,y$ and weights $W_e\in\cP$, the kernel $K_H$, as a function of $\sigma_x\cdot\sigma_y$,
belongs to $\cP$.
\end{proposition}

\begin{remark}\label{c:rem:class}
The graphs without a $W_4$ minor include the graphs without a $K_4$ minor, $K_4$ and its subdivisions, and every graph obtained from cycles and
copies of $K_4$ by repeatedly gluing two graphs along an edge. By Proposition~\ref{c:prop:class}, a graph has no $W_4$ minor if and only if each of
its blocks with at least three vertices, after parallel edges are merged, is a spanning subgraph of a graph built from cycles and copies of $K_4$
glued along edges in a tree-like way. The grid $P_3\times P_3$ is a subdivision of $W_4$ and is not covered; we treat it at uniform coupling in Section~6.
\end{remark}

\begin{remark}\label{c:rem:scope}
For exponential weights and two edges with a common vertex, Theorem~\ref{thm:shared} gives the inequality on every graph. Its proof conditions on
the common spin and uses Dunlop's inequalities, which require exponential weights. For other weights in $\cP$ the case of a common vertex is covered
only under the hypothesis of Theorem~\ref{c:thm:gen}.
\end{remark}

The proof of Theorem~\ref{c:thm:mtp2} has four steps.
(i) The kernel of a part of the graph attached at two vertices is a nonnegative combination of monomials $u_{xy}^m$ (Proposition~\ref{c:prop:loops}).
(ii) Cycles and $K_4$ have totally positive transfer densities between any two edges, with monomial weights on the other edges (Sections~5.5--5.7).
(iii) Gluing along an edge composes transfer densities, and Karlin's composition formula preserves total positivity (Lemmas~\ref{c:lem:glue}
and~\ref{c:lem:chain}).
(iv) A graph without a $W_4$ minor decomposes into cycles and copies of $K_4$ glued along edges in a tree-like way (Proposition~\ref{c:prop:class}),
and an induction over this tree combines (i) and (iii) (Theorem~\ref{c:thm:tree}).
Theorems~\ref{c:thm:gen} and~\ref{c:thm:bridges} follow from Theorem~\ref{c:thm:mtp2} by the covariance criterion of Lemma~\ref{c:lem:criterion}.
The transfer densities must be taken with monomial weights, because with other weights the transfer density of a triangle can fail to be totally
positive (Remark~\ref{c:rem:general}).

\subsection{Total positivity}\label{c:sec:tp}
A \emph{chain} is a totally ordered set; we use subsets of $\mathbb Z$ and intervals of $\R$. On a product $X=X_1\times\dots\times X_d$ of chains,
$x\vee y$ and $x\wedge y$ denote the coordinatewise maximum and minimum, and $\one_i$ is the $i$-th unit vector when $X_i\subseteq\mathbb Z$.
A function $f:X\to[0,\infty)$ is \emph{MTP$_2$} if $f(x\vee y)f(x\wedge y)\ge f(x)f(y)$ for all $x,y\in X$. For $d=2$ we also say \emph{TP$_2$}; a
kernel $K$ on $X_1\times X_2$ is TP$_2$ if and only if $K(x,y)K(x',y')\ge K(x,y')K(x',y)$ whenever $x<x'$ and $y<y'$.

The following \emph{elementary facts} are immediate from the definition. Products of MTP$_2$ functions are MTP$_2$. A nonnegative function of one
coordinate is MTP$_2$. The restriction of an MTP$_2$ function to a product of subchains is MTP$_2$. If $f$ is MTP$_2$ on $X_1\times\dots\times X_d$
and $\varphi_i:Y_i\to X_i$ are nondecreasing, then $f(\varphi_1(y_1),\dots,\varphi_d(y_d))$ is MTP$_2$, since $\varphi(y\vee y')=\varphi(y)\vee\varphi(y')$
and $\varphi(y\wedge y')=\varphi(y)\wedge\varphi(y')$.

\begin{lemma}[four functions]\label{c:lem:four}
\begin{enumerate}
\item[(a)] Let $Y$ be a finite chain with counting measure, or $Y=\R$ with Lebesgue measure. Let $\varphi_1,\dots,\varphi_4:Y\to[0,\infty)$ be integrable
and such that $\varphi_1(y)\varphi_2(y')\le\varphi_3(y\vee y')\varphi_4(y\wedge y')$ for all $y,y'\in Y$. Then $\int\varphi_1\int\varphi_2\le\int\varphi_3\int\varphi_4$.
\item[(b)] Let $X$ be a product of finitely many finite chains, and let $\alpha,\beta,\gamma,\delta:X\to[0,\infty)$ satisfy
$\alpha(x)\beta(y)\le\gamma(x\vee y)\delta(x\wedge y)$ for all $x,y\in X$. Then $\sum_X\alpha\sum_X\beta\le\sum_X\gamma\sum_X\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $y<y'$ put $a=\varphi_1(y)\varphi_2(y')$, $b=\varphi_1(y')\varphi_2(y)$, $c=\varphi_3(y')\varphi_4(y)$ and $d=\varphi_3(y)\varphi_4(y')$. The
hypothesis for the pairs $(y,y')$ and $(y',y)$ gives $a\le c$ and $b\le c$. For the pairs $(y,y)$ and $(y',y')$ it gives
$\varphi_1(y)\varphi_2(y)\le\varphi_3(y)\varphi_4(y)$ and $\varphi_1(y')\varphi_2(y')\le\varphi_3(y')\varphi_4(y')$, so $ab\le cd$. If $c=0$, then
$a=b=0\le d$. If $c>0$, then $(c-a)(c-b)\ge0$ gives $a+b\le c+ab/c\le c+d$. It follows that $a+b\le c+d$ whenever $y<y'$. Now
\[
\int\varphi_1\int\varphi_2=\iint_{y<y'}\big(\varphi_1(y)\varphi_2(y')+\varphi_1(y')\varphi_2(y)\big)+\int_{\Delta}\varphi_1\varphi_2 ,
\]
where the last term is the integral over the diagonal. It vanishes for Lebesgue measure, and for counting measure it is at most
$\int_\Delta\varphi_3\varphi_4$. The same decomposition of $\int\varphi_3\int\varphi_4$ and the inequality $a+b\le c+d$ give the claim.

(b) Induction on the number $d$ of factors; $d=1$ is (a). Let $d\ge2$, write $x=(x',t)$ with $x'\in X'=X_1\times\dots\times X_{d-1}$ and $t\in X_d$,
and put $\alpha'(x')=\sum_t\alpha(x',t)$, and similarly $\beta',\gamma',\delta'$. For fixed $x',y'\in X'$ the functions $\varphi_1=\alpha(x',\cdot)$,
$\varphi_2=\beta(y',\cdot)$, $\varphi_3=\gamma(x'\vee y',\cdot)$ and $\varphi_4=\delta(x'\wedge y',\cdot)$ satisfy the hypothesis of (a). Therefore
$\alpha'(x')\beta'(y')\le\gamma'(x'\vee y')\delta'(x'\wedge y')$, and the induction hypothesis on $X'$ gives the claim.
\end{proof}

\noindent Part (b) is a case of the four functions theorem of Ahlswede and Daykin \cite{AD78}.

\begin{corollary}[FKG inequality]\label{c:cor:fkg}
Let $p$ be an MTP$_2$ probability measure on a product of finitely many finite chains, and let $F,H$ be nondecreasing real functions. Then
$\E_p[FH]\ge\E_p[F]\,\E_p[H]$.
\end{corollary}

\begin{proof}
Adding constants does not change $\E_p[FH]-\E_p[F]\E_p[H]$, so we may assume $F,H\ge0$. Put $\alpha=pF$, $\beta=pH$, $\gamma=pFH$ and
$\delta=p$. Since $F(x)\le F(x\vee y)$ and $H(y)\le H(x\vee y)$, we have $\alpha(x)\beta(y)\le\gamma(x\vee y)\delta(x\wedge y)$, and
Lemma~\ref{c:lem:four}(b) applies.
\end{proof}

\noindent This is the inequality of Fortuin, Kasteleyn and Ginibre \cite{FKG71}.

\begin{corollary}[marginals]\label{c:cor:marg}
Let $X$ be a product of chains, $Y$ a finite chain or $\R$, and $f:X\times Y\to[0,\infty)$ MTP$_2$ with $y\mapsto f(x,y)$ integrable for every $x$.
Then $x\mapsto\int_Yf(x,y)\,dy$ is MTP$_2$ on $X$.
\end{corollary}

\begin{proof}
For $x,x'\in X$ apply Lemma~\ref{c:lem:four}(a) to $f(x,\cdot)$, $f(x',\cdot)$, $f(x\vee x',\cdot)$ and $f(x\wedge x',\cdot)$. Its hypothesis is the
MTP$_2$ inequality at the points $(x,y)$ and $(x',y')$.
\end{proof}

\noindent This is due to Karlin and Rinott \cite{KR80}.

\begin{lemma}[composition]\label{c:lem:comp}
Let $X,Y,Z$ be chains, where $Y$ is countable with counting measure $\nu$ or an interval of $\R$ with Lebesgue measure $\nu$. Let
$K:X\times Y\to[0,\infty)$ and $L:Y\times Z\to[0,\infty)$ be TP$_2$, and suppose that $M(x,z)=\int_YK(x,y)L(y,z)\,\nu(dy)$ is finite for all $x,z$.
Then $M$ is TP$_2$.
\end{lemma}

\begin{proof}
For $x<x'$ and $z<z'$, symmetrizing in $(y,y')$,
\begin{multline*}
M(x,z)M(x',z')-M(x,z')M(x',z)\\
=\tfrac12\iint\big(K(x,y)K(x',y')-K(x,y')K(x',y)\big)\\
\times\big(L(y,z)L(y',z')-L(y,z')L(y',z)\big)\,\nu(dy)\,\nu(dy').
\end{multline*}
For $y<y'$ both factors are nonnegative, for $y>y'$ both are nonpositive, and for $y=y'$ both vanish.
\end{proof}

\noindent This is the case of order two of Karlin's basic composition formula \cite{Ka68}.

\begin{lemma}[local criterion]\label{c:lem:local}
\begin{enumerate}
\item[(a)] If $f:\N^d\to(0,\infty)$ satisfies $f(x+\one_i+\one_j)f(x)\ge f(x+\one_i)f(x+\one_j)$ for all $x$ and all $i\ne j$, then $f$ is MTP$_2$.
\item[(b)] If $f:\R^d\to(0,\infty)$ is twice continuously differentiable with $\partial_i\partial_j\log f\ge0$ for all $i\ne j$, then $f$ is MTP$_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $g=\log f$. First, for $i\ne j$, a point $x$ and $h,k\ge0$ (integers in case (a)),
\[
g(x+h\one_i+k\one_j)-g(x+h\one_i)-g(x+k\one_j)+g(x)\ge0 .
\]
In case (a) the left side is a sum of the local second differences at the points $x+r\one_i+q\one_j$, $0\le r<h$, $0\le q<k$. In case (b) it equals
$\int_0^h\!\int_0^k\partial_i\partial_jg(x+r\one_i+q\one_j)\,dq\,dr$. Now let $z=x\wedge y$, $\alpha=x-z$ and $\beta=y-z$. The vectors $\alpha$ and $\beta$ have disjoint
supports, and $x\vee y=z+\alpha+\beta$, so we must show $g(z+\alpha+\beta)-g(z+\beta)\ge g(z+\alpha)-g(z)$. Add the coordinates of $\alpha$ one at a
time. At each step the increment of $g$ in a direction $i$ in the support of $\alpha$ is compared at two points that differ by $\beta$, a sum of
multiples of unit vectors $\one_j$, $j\ne i$. Adding these one at a time, the displayed inequality shows that the increment does not decrease.
\end{proof}

\noindent See Topkis \cite{Top78} and \cite{KR80}.

\subsection{Spinors, moment arrays and the covariance criterion}\label{c:sec:spinors}
For $\varphi,\psi\in\C^2$ write $\langle\varphi|\psi\rangle=\overline{\varphi^1}\psi^1+\overline{\varphi^2}\psi^2$, and let $d\psi$ be the uniform
probability measure on $S^3=\{\psi\in\C^2:|\psi|=1\}$. The Hopf map is
$s(\psi)=\big(2\,\mathrm{Re}(\overline{\psi^1}\psi^2),\,2\,\mathrm{Im}(\overline{\psi^1}\psi^2),\,|\psi^1|^2-|\psi^2|^2\big)\in S^2$.

\begin{lemma}\label{c:lem:hopf}
\begin{enumerate}
\item[(a)] For $\varphi,\psi\in S^3$, $|\langle\varphi|\psi\rangle|^2=\frac12\big(1+s(\varphi)\cdot s(\psi)\big)$.
\item[(b)] The image of $d\psi$ under $s$ is $\omega$.
\item[(c)] For $a,a',b,b'\in\N$,
$\displaystyle\int(\psi^1)^a\,\overline{\psi^1}^{\,a'}(\psi^2)^b\,\overline{\psi^2}^{\,b'}\,d\psi=\delta_{aa'}\delta_{bb'}\frac{a!\,b!}{(a+b+1)!}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) With the Pauli matrices $\vec\varsigma=(\varsigma_1,\varsigma_2,\varsigma_3)$, a direct computation gives $|\psi\rangle\langle\psi|=\frac12(I+s(\psi)\cdot\vec\varsigma)$
for $|\psi|=1$. Since $\tr\varsigma_i=0$ and $\tr\varsigma_i\varsigma_j=2\delta_{ij}$, we get
$|\langle\varphi|\psi\rangle|^2=\tr\big(|\varphi\rangle\langle\varphi|\,|\psi\rangle\langle\psi|\big)=\frac12\big(1+s(\varphi)\cdot s(\psi)\big)$.
(b) For $g\in SU(2)$ there is $R_g\in SO(3)$ with $g(v\cdot\vec\varsigma)g^*=(R_gv)\cdot\vec\varsigma$, and $g\mapsto R_g$ is onto $SO(3)$. Thus
$s(g\psi)=R_gs(\psi)$, so the image of the $SU(2)$-invariant measure $d\psi$ is $SO(3)$-invariant and equals $\omega$.
(c) Under $\psi^1\mapsto e^{i\theta}\psi^1$, which preserves $d\psi$, the integrand is multiplied by $e^{i\theta(a-a')}$, so the integral vanishes unless
$a=a'$, and likewise unless $b=b'$. Let $Z=(Z_1,Z_2)$ have independent standard complex Gaussian coordinates. Then $Z/|Z|$ has law $d\psi$ and is
independent of $|Z|^2$, which has the Gamma law with shape $2$. Hence $a!\,b!=\E|Z_1|^{2a}|Z_2|^{2b}=(a+b+1)!\int|\psi^1|^{2a}|\psi^2|^{2b}\,d\psi$.
\end{proof}

\noindent By (a) and (b), $U_G(n)=\int\prod_{e=xy}|\langle\psi_x|\psi_y\rangle|^{2n_e}\prod_xd\psi_x$. By (c), $|\psi^1|^2$ is uniform on $[0,1]$ under
$d\psi$, since its moments are $1/(m+1)$.

\begin{lemma}\label{c:lem:rot}
Let $a$ be a bounded measurable function on $S^2\times S^2$ with $a(R\sigma,R\sigma')=a(\sigma,\sigma')$ for all $R\in SO(3)$. Then
$a(\sigma,\sigma')=\bar a\big((1+\sigma\cdot\sigma')/2\big)$, where $\bar a(w)=a\big(\epsilon_3,(2\sqrt{w(1-w)},0,2w-1)\big)$ and $\epsilon_3=(0,0,1)$. For fixed
$\sigma$, the variable $(1+\sigma\cdot\sigma')/2$ is uniform on $[0,1]$ when $\sigma'$ has law $\omega$.
\end{lemma}

\begin{proof}
$SO(3)$ acts transitively on the pairs of unit vectors with a given scalar product, and the scalar product of $\epsilon_3$ with the second argument of
$a$ in the definition of $\bar a$ is $2w-1$. For the second statement take $\sigma=s((1,0))=\epsilon_3$, write $\sigma'=s(\psi)$ with $\psi$ of law
$d\psi$, and use Lemma~\ref{c:lem:hopf}: $(1+\sigma\cdot\sigma')/2=|\psi^1|^2$.
\end{proof}

\begin{lemma}\label{c:lem:moments}
Let $G$ be a graph.
\begin{enumerate}
\item[(a)] For $F\subseteq E(G)$, $U_{G-F}$ is the restriction of $U_G$ to $\{n:n_f=0\text{ for }f\in F\}$. If $U_G$ is MTP$_2$, so is $U_{G-F}$.
\item[(b)] $U_G(n+2\one_e)\,U_G(n)\ge U_G(n+\one_e)^2$ for all $n$ and $e$.
\item[(c)] Let $e,e'$ be parallel edges. Then $U_G(n)=U_{G-e'}(\bar n)$, where $\bar n$ agrees with $n$ except that $\bar n_e=n_e+n_{e'}$. If
$U_{G-e'}$ is MTP$_2$, so is $U_G$.
\item[(d)] If $G=G_1\cup G_2$ with $E(G_1)\cap E(G_2)=\emptyset$ and $|V(G_1)\cap V(G_2)|\le1$, then $U_G(n)=U_{G_1}(n|_{E(G_1)})\,U_{G_2}(n|_{E(G_2)})$.
Consequently $U_G$ is MTP$_2$ if and only if the moment array of each block of $G$ is MTP$_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An edge with multiplicity $0$ contributes the factor $1$; restrictions preserve MTP$_2$.
(b) This is the Cauchy--Schwarz inequality for the measure $\prod_gu_g^{n_g}\prod_x\omega(d\sigma_x)$ and the function $u_e$.
(c) The identity holds because $u_e=u_{e'}$. We verify Lemma~\ref{c:lem:local}(a) for $U_G$. For a pair of coordinates other than $\{e,e'\}$, the local
inequality for $U_G$ at $n$ is a local inequality for $U_{G-e'}$ at $\bar n$, in which a step in the coordinate $e'$ becomes a step in the coordinate
$e$. For the pair $\{e,e'\}$ it is the inequality (b) for $U_{G-e'}$ at $\bar n$.
(d) If $V(G_1)\cap V(G_2)=\emptyset$, the integral factorizes. If $V(G_1)\cap V(G_2)=\{v\}$, integrate first over the spins of $V(G_2)\setminus\{v\}$. The
result is a rotation-invariant function of $\sigma_v$, hence constant, and equal to $U_{G_2}(n|_{E(G_2)})$. The factorization over blocks follows by
induction on the number of blocks, removing a block that meets the others in at most one vertex. The moment array of a block is a restriction of
$U_G$, and a product of MTP$_2$ functions of disjoint sets of variables is MTP$_2$.
\end{proof}

\begin{lemma}[covariance criterion]\label{c:lem:criterion}
Let $G$ be a graph with weights $W_e\in\cP$ and $\mu=\mu_{G,W}$. If $U_G$ is MTP$_2$ on $\N^{E(G)}$, then $\Cov_\mu(u_a,u_b)\ge0$ for all $a,b\in E(G)$.
\end{lemma}

\begin{proof}
Write $W_e(t)=\sum_mw_{e,m}u^m$ with $u=(1+t)/2$, and $w(n)=\prod_ew_{e,n_e}$. By Tonelli's theorem the normalization is
$Z=\int\prod_eW_e(s_e)\,d\omega^{\otimes V}=\sum_nw(n)\,U_G(n)$, and $0<Z\le\prod_eW_e(1)$. Let $p(n)=w(n)U_G(n)/Z$, and let $\mu_n$ be the
probability measure with density $U_G(n)^{-1}\prod_eu_e^{n_e}$. Then $\mu=\sum_np(n)\mu_n$, and the law of total covariance gives
\begin{gather*}
\Cov_\mu(u_a,u_b)=\sum_np(n)\Cov_{\mu_n}(u_a,u_b)+\Cov_p(R_a,R_b),\\
R_a(n)=\E_{\mu_n}u_a=\frac{U_G(n+\one_a)}{U_G(n)} .
\end{gather*}
For $a=b$ the claim is trivial; let $a\ne b$. Then $\Cov_{\mu_n}(u_a,u_b)=\big(U_G(n+\one_a+\one_b)U_G(n)-U_G(n+\one_a)U_G(n+\one_b)\big)/U_G(n)^2\ge0$.
The function $R_a$ is nondecreasing in each coordinate: in a coordinate $c\ne a$ by the MTP$_2$ property, and in the coordinate $a$ by
Lemma~\ref{c:lem:moments}(b). The measure $p$ is MTP$_2$, since $w$ is a product of functions of single coordinates. For $K$ large,
$p(\{0,\dots,K\}^{E(G)})>0$, and $p$ conditioned on this box is MTP$_2$, so Corollary~\ref{c:cor:fkg} gives a nonnegative covariance of $R_a$ and $R_b$
under it. Since $0\le R_a,R_b\le1$, letting $K\to\infty$ gives $\Cov_p(R_a,R_b)\ge0$.
\end{proof}

\noindent For the next lemma recall that a \emph{circulation} on an oriented graph is an integer vector $f$ on the edges such that at each vertex the
sum of $f$ over the outgoing edges equals the sum over the incoming edges.

\begin{lemma}[latitudes]\label{c:lem:latitude}
Let $G$ be a graph, $o$ a vertex and $n\in\N^{E(G)}$. Orient the edges of $G-o$ arbitrarily. Let $\mathcal S$ be the set of pairs $(k,l)$ of integer
vectors on the edges of $G-o$ with $0\le k_e,l_e\le n_e$ such that $k-l$ is a circulation on $G-o$. For $(k,l)\in\mathcal S$ and $p\ne o$ put
\[
b_p=\tfrac12\sum_{e\ni p,\ e\not\ni o}(k_e+l_e),\qquad d_p=\sum_{e\ni p}n_e,\qquad a_p=d_p-b_p .
\]
Then $b_p$ is an integer with $0\le b_p\le d_p$, and for every bounded measurable $F$ on $[0,1]^{V\setminus\{o\}}$, with $u_{op}=(1+\sigma_o\cdot\sigma_p)/2$,
\begin{gather*}
\int F\big((u_{op})_{p\ne o}\big)\prod_eu_e^{n_e}\prod_x\omega(d\sigma_x)=\int_{[0,1]^{V\setminus\{o\}}}F(w)\,\Psi(w)\,dw,\\
\Psi(w)=\sum_{(k,l)\in\mathcal S}\prod_e\binom{n_e}{k_e}\binom{n_e}{l_e}\prod_{p\ne o}w_p^{a_p}(1-w_p)^{b_p}.
\end{gather*}
\end{lemma}

\begin{proof}
At $p\ne o$, the sum of $k_e+l_e$ over the edges of $G-o$ at $p$ has the parity of the sum of $f_e=k_e-l_e$ over these edges. By the circulation
condition the latter is twice the inflow of $f$ at $p$, so $b_p\in\mathbb Z$, and $b_p\le\sum_{e\ni p,e\not\ni o}n_e\le d_p$.

By Lemma~\ref{c:lem:hopf} the left side equals
\[
\int F\big((|\langle\psi_o|\psi_p\rangle|^2)_{p\ne o}\big)\prod_{e=xy}|\langle\psi_x|\psi_y\rangle|^{2n_e}\prod_xd\psi_x .
\]
The integrand is invariant under $\psi_x\mapsto g\psi_x$ for all $x$, $g\in SU(2)$, and $SU(2)$ acts transitively on $S^3$, so we may put
$\psi_o=(1,0)$. With $Z$ as in the proof of Lemma~\ref{c:lem:hopf}, the arguments of $Z_1,Z_2$ are uniform and independent of each other and of
$(|Z_1|,|Z_2|)$, and $|Z_1|^2/|Z|^2$ is uniform on $[0,1]$. We may therefore write $\psi_p=(\sqrt{w_p}\,e^{i\alpha_p},\sqrt{1-w_p}\,e^{i\beta_p})$ with independent
variables $w_p$ uniform on $[0,1]$ and $\theta_p=\alpha_p-\beta_p$ uniform on $\R/2\pi\mathbb Z$. Then $|\langle\psi_o|\psi_p\rangle|^2=w_p$, and for
$p,q\ne o$
\begin{gather*}
|\langle\psi_p|\psi_q\rangle|^2=\big|A_{pq}+B_{pq}e^{i(\theta_p-\theta_q)}\big|^2,\\
A_{pq}=\sqrt{w_pw_q},\qquad B_{pq}=\sqrt{(1-w_p)(1-w_q)} .
\end{gather*}
For an edge $e$ of $G-o$ oriented from $p$ to $q$ and $\phi=\theta_p-\theta_q$,
\[
\big|A+Be^{i\phi}\big|^{2n_e}=\sum_{k,l=0}^{n_e}\binom{n_e}{k}\binom{n_e}{l}A^{2n_e-k-l}B^{k+l}e^{i(k-l)\phi}.
\]
Multiplying over the edges of $G-o$ gives a sum over pairs $(k,l)$, whose phases combine to $\exp(i\sum_p\theta_p(\partial f)_p)$, where $(\partial f)_p$
is the outflow minus the inflow of $f=k-l$ at $p$. The average of this phase over the $\theta_p$ is $1$ if $f$ is a circulation and $0$ otherwise. For
$(k,l)\in\mathcal S$, an edge $e=pq$ of $G-o$ contributes $(w_pw_q)^{n_e-m_e/2}\big((1-w_p)(1-w_q)\big)^{m_e/2}$ with $m_e=k_e+l_e$, and an edge
joining $o$ and $p$ contributes $w_p^{n_e}$. Collecting the factors at each vertex gives $\prod_pw_p^{a_p}(1-w_p)^{b_p}$. Fubini's theorem completes the proof.
\end{proof}

\subsection{Two-terminal kernels}\label{c:sec:kernels}
A random variable $\zeta$ is standard complex normal if $\zeta=(X+iY)/\sqrt2$ with independent standard real normal $X,Y$.

\begin{lemma}\label{c:lem:wick}
Let $(\zeta_c)_{c\in I}$ be independent standard complex normal variables, and let $a_k,b_k\in I$ for $1\le k\le n$. Then
$\E\big[\prod_{k=1}^n\zeta_{a_k}\overline{\zeta_{b_k}}\big]$ is the number of permutations $\pi$ of $\{1,\dots,n\}$ with $b_{\pi(k)}=a_k$ for all $k$.
\end{lemma}

\begin{proof}
Let $p_c$ and $q_c$ be the numbers of $k$ with $a_k=c$ and with $b_k=c$. By independence the left side is $\prod_c\E[\zeta_c^{p_c}\overline{\zeta_c}^{\,q_c}]$.
The law of $\zeta_c$ is invariant under $\zeta\mapsto e^{i\theta}\zeta$, so a factor vanishes unless $p_c=q_c$, and $\E|\zeta_c|^{2p}=p!$ since
$|\zeta_c|^2$ is exponential with mean $1$. So the left side is $\prod_c\delta_{p_cq_c}p_c!$, which is also the number of the permutations in question.
\end{proof}

Let $H$ be a graph with \emph{terminals} $x\ne y$, let the other vertices be \emph{internal}, let $n\in\N^{E(H)}$ and $d_z=\sum_{e\ni z}n_e$. For each
edge $e$ with ends $p,q$ and each $j\le n_e$ introduce two \emph{arcs}, one from $p$ to $q$ and one from $q$ to $p$, and write $\mathsf t(\alpha)$
and $\mathsf h(\alpha)$ for the tail and the head of an arc $\alpha$. An internal vertex $z$ is the head of the $d_z$ arcs in a set $A^-(z)$ and the
tail of the $d_z$ arcs in a set $A^+(z)$. A \emph{transition system} is a family $\Theta=(\Theta_z)$ of bijections $\Theta_z:A^-(z)\to A^+(z)$, one
for each internal vertex. Following $\alpha\mapsto\Theta_{\mathsf h(\alpha)}(\alpha)$, the arcs split into \emph{closed trails} and \emph{open trails};
an open trail starts with an arc whose tail is a terminal and ends with the first later arc whose head is a terminal. Let $L(\Theta)$ be the number
of closed trails and $k(\Theta)$ the number of open trails from $x$ to $y$. Put
\[
K_H(n;u)=\int\prod_{e\in E(H)}u_e^{n_e}\prod_{z\text{ internal}}\omega(d\sigma_z),
\]
a function of $u=u_{xy}=(1+\sigma_x\cdot\sigma_y)/2$ by Lemma~\ref{c:lem:rot}.

\begin{proposition}[loop expansion]\label{c:prop:loops}
For every graph $H$ with terminals $x\ne y$ and every $n\in\N^{E(H)}$,
\[
K_H(n;u)=\prod_{z\text{ internal}}\frac{1}{(d_z+1)!}\ \sum_{\Theta}2^{L(\Theta)}\,u^{k(\Theta)} ,
\]
the sum running over all transition systems. In particular $K_H(n;\cdot)$ is a polynomial with nonnegative coefficients.
\end{proposition}

\begin{proof}
Fix unit spinors $\psi_x,\psi_y$ with $s(\psi_x)=\sigma_x$ and $s(\psi_y)=\sigma_y$. Since $|\langle\psi_p|\psi_q\rangle|^2=\langle\psi_p|\psi_q\rangle\langle\psi_q|\psi_p\rangle$,
Lemma~\ref{c:lem:hopf} gives $K_H(n;u_{xy})=\int\prod_\alpha\langle\psi_{\mathsf t(\alpha)}|\psi_{\mathsf h(\alpha)}\rangle\prod_{z\text{ internal}}d\psi_z$.

\emph{Gaussian vectors.} Let $\xi_z$, $z$ internal, be independent random vectors in $\C^2$ with independent standard complex normal coordinates, and
put $\xi_x=\psi_x$, $\xi_y=\psi_y$. Then $\xi_z=|\xi_z|\phi_z$ with $\phi_z$ of law $d\psi$, independent of $|\xi_z|^2$, which has the Gamma law with shape
$2$. Each internal $z$ is the tail of $d_z$ arcs and the head of $d_z$ arcs, so
$\prod_\alpha\langle\xi_{\mathsf t(\alpha)}|\xi_{\mathsf h(\alpha)}\rangle=\prod_z|\xi_z|^{2d_z}\prod_\alpha\langle\phi_{\mathsf t(\alpha)}|\phi_{\mathsf h(\alpha)}\rangle$
with $\phi_x=\psi_x$, $\phi_y=\psi_y$. Since $\E|\xi_z|^{2d}=(d+1)!$,
\[
\E\prod_\alpha\langle\xi_{\mathsf t(\alpha)}|\xi_{\mathsf h(\alpha)}\rangle=\prod_z(d_z+1)!\ K_H(n;u_{xy}) .
\]
\emph{Wick expansion.} Write $\langle\xi_p|\xi_q\rangle=\sum_{i=1}^2\overline{\xi_p^i}\xi_q^i$ and expand the product over arcs as a sum over colourings
$c$ of the arcs by $\{1,2\}$. For fixed $c$, the factors containing an internal $\xi_z$ are $\xi_z^{c(\alpha)}$, $\alpha\in A^-(z)$, and
$\overline{\xi_z^{c(\beta)}}$, $\beta\in A^+(z)$. By Lemma~\ref{c:lem:wick} their expectation is the number of transition systems $\Theta$ with
$c(\Theta_z(\alpha))=c(\alpha)$ for all internal $z$ and $\alpha\in A^-(z)$; call such $c$ compatible with $\Theta$. Therefore the left side of the last
display equals
\[
\sum_\Theta\ \sum_{c\text{ compatible with }\Theta}\ \prod_{\alpha:\,\mathsf t(\alpha)\in\{x,y\}}\overline{\psi_{\mathsf t(\alpha)}^{c(\alpha)}}\ \prod_{\alpha:\,\mathsf h(\alpha)\in\{x,y\}}\psi_{\mathsf h(\alpha)}^{c(\alpha)} .
\]
\emph{Trails.} A colouring is compatible with $\Theta$ if and only if it is constant on each trail of $\Theta$. A closed trail has no terminal factor and
contributes $2$ colours. An open trail from a terminal $p$ to a terminal $q$ with colour $i$ contributes $\overline{\psi_p^i}\psi_q^i$, and the sum over $i$
gives $\langle\psi_p|\psi_q\rangle$. It follows that the inner sum is $2^{L(\Theta)}\prod\langle\psi_p|\psi_q\rangle$ over the open trails.

\emph{Counting.} Let $n_{pq}$ be the number of open trails from $p$ to $q$, $p,q\in\{x,y\}$. Each arc with tail $p$ starts one open trail and each arc
with head $p$ ends one. Since $x$ is the tail of $d_x$ arcs and the head of $d_x$ arcs, $n_{xx}+n_{xy}=d_x=n_{xx}+n_{yx}$, so $n_{xy}=n_{yx}$. Since
$\langle\psi_x|\psi_x\rangle=\langle\psi_y|\psi_y\rangle=1$, the product over open trails is $\langle\psi_x|\psi_y\rangle^{n_{xy}}\langle\psi_y|\psi_x\rangle^{n_{yx}}=u_{xy}^{k(\Theta)}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{c:prop:kernel}]
Write $W_e(t)=\sum_mw_{e,m}u^m$ and $w(n)=\prod_ew_{e,n_e}$. By Tonelli's theorem $K_H=\sum_nw(n)K_H(n;u_{xy})$, and by
Proposition~\ref{c:prop:loops} each term is a polynomial in $u_{xy}$ with nonnegative coefficients. Thus $K_H=\sum_m\kappa_mu_{xy}^m$ with $\kappa_m\ge0$,
and the coefficients sum to the value at $u_{xy}=1$, which is at most $\prod_eW_e(1)<\infty$. If $w(n)>0$, then $K_H(n;1)>0$, since the integrand is
continuous, nonnegative and equal to $1$ when all spins equal $\sigma_x=\sigma_y$. Therefore some $\kappa_m$ is positive, and $K_H\in\cP$.
\end{proof}

\subsection{Transfer densities, gluing and cycles}\label{c:sec:transfer}
In this subsection a weight on an edge $g$ is a bounded measurable function $W_g:[0,1]\to[0,\infty)$ of $u_g$.

\begin{definition}\label{c:def:transfer}
Let $H$ be a graph, $e\ne f$ edges of $H$, and $W_g$ weights for $g\in E(H)\setminus\{e,f\}$. A \emph{transfer density} of $(e,f)$ is a bounded measurable
function $D:[0,1]^2\to[0,\infty)$ such that for all bounded measurable $\varphi,\chi\ge0$ on $[0,1]$
\[
\int\varphi(u_e)\,\chi(u_f)\prod_{g\ne e,f}W_g(u_g)\prod_{x\in V(H)}\omega(d\sigma_x)=\int_0^1\!\!\int_0^1\varphi(v)\,\chi(w)\,D(v,w)\,dv\,dw .
\]
It is unique up to null sets. For $n\in\N^{E(H)}$ with $n_e=n_f=0$, $D^H_{e,f}[n]$ denotes the transfer density for the weights $W_g(u)=u^{n_g}$, when
it exists.
\end{definition}

If $D^H_{e,f}[n]$ exists, then $U_H(n+i\one_e+j\one_f)=\iint v^iw^jD^H_{e,f}[n](v,w)\,dv\,dw$ for $i,j\in\N$. Since $(i,v)\mapsto v^i$ is TP$_2$ on
$\N\times(0,1)$, two applications of Lemma~\ref{c:lem:comp} show: \emph{if $D^H_{e,f}[n]$ is TP$_2$ on $(0,1)^2$, then $(i,j)\mapsto U_H(n+i\one_e+j\one_f)$
is TP$_2$ on $\N^2$.}

\begin{lemma}[gluing]\label{c:lem:glue}
Let $G=G_1\cup G_2$, where $G_1\cap G_2$ consists of an edge $f$ and its ends $x,y$. Let $e\in E(G_1)\setminus\{f\}$, $e'\in E(G_2)\setminus\{f\}$, and
let $W_g$ be weights for $g\in E(G)\setminus\{e,e'\}$. Suppose that $(e,f)$ has a transfer density $A$ in $G_1$ and $(f,e')$ has a transfer density $B$
in $G_2$, with respect to the weights of the other edges of $G_1$ and of $G_2$. Then $(e,e')$ has the transfer density
$C(v,v')=\int_0^1A(v,w)\,W_f(w)\,B(w,v')\,dw$ in $G$. If $A$ and $B$ are TP$_2$ on $(0,1)^2$, so is $C$. If $A$, $B$ and $W_f$ are polynomials, so is $C$.
\end{lemma}

\begin{proof}
Let $\varphi_1,\varphi_2\ge0$ be bounded measurable on $[0,1]$. The integral $a(\sigma_x,\sigma_y)$ of $\varphi_1(u_e)\prod_{g\in E(G_1)\setminus\{e,f\}}W_g(u_g)$
over the spins of $V(G_1)\setminus\{x,y\}$ is invariant under simultaneous rotations, so $a=\bar a(u_{xy})$ by Lemma~\ref{c:lem:rot}. Integrating
also over $\sigma_x,\sigma_y$ against $\chi(u_f)$, and using that $u_{xy}$ is uniform on $[0,1]$, the definition of $A$ gives
$\int_0^1\chi(w)\bar a(w)\,dw=\iint\varphi_1(v)\chi(w)A(v,w)\,dv\,dw$ for all $\chi$, so $\bar a(w)=\int\varphi_1(v)A(v,w)\,dv$ for almost every $w$.
In the same way the corresponding integral over $V(G_2)\setminus\{x,y\}$ is $\bar b(u_{xy})$ with $\bar b(w)=\int B(w,v')\varphi_2(v')\,dv'$. The two
sets of internal vertices are disjoint, so by Fubini's theorem
\begin{multline*}
\int\varphi_1(u_e)\varphi_2(u_{e'})\prod_{g\ne e,e'}W_g(u_g)\prod_{z\in V(G)}\omega(d\sigma_z)\\
=\int_0^1\bar a(w)W_f(w)\bar b(w)\,dw=\iint\varphi_1(v)\varphi_2(v')C(v,v')\,dv\,dv'.
\end{multline*}
$C$ is bounded by $\sup A\cdot\sup W_f\cdot\sup B$. If $A$ and $B$ are TP$_2$, then so is $A(v,w)W_f(w)$, and Lemma~\ref{c:lem:comp} applies.
\end{proof}

\noindent For $M\in\N$ and $v,w\in[0,1]$ put
\[
\tau_M(v,w)=\sum_{k=0}^M\binom{M}{k}^2(vw)^{M-k}\big((1-v)(1-w)\big)^k ,
\]
the average over $\phi\in\R/2\pi\mathbb Z$ of $\big|\sqrt{vw}+\sqrt{(1-v)(1-w)}\,e^{i\phi}\big|^{2M}$ (expand as in the proof of Lemma~\ref{c:lem:latitude}).

\begin{lemma}\label{c:lem:tau}
$\tau_M$ is TP$_2$ on $[0,1]^2$.
\end{lemma}

\begin{proof}
On $(0,1)^2$ put $X=v/(1-v)$ and $Y=w/(1-w)$. Then $\tau_M(v,w)=\big((1-v)(1-w)\big)^M\Phi(XY)$ with $\Phi(z)=\sum_{j=0}^M\binom{M}{j}^2z^j$. The function
$g(r)=\log\Phi(e^r)$ is convex, since $g''(r)$ is the variance of $j$ under the weights proportional to $\binom{M}{j}^2e^{jr}$. For $r<r'$ and $q<q'$ the
numbers $r+q'$ and $r'+q$ lie between $r+q$ and $r'+q'$ and have the same sum, so $g(r+q)+g(r'+q')\ge g(r+q')+g(r'+q)$. Hence $(X,Y)\mapsto\Phi(XY)$ is
TP$_2$ on $(0,\infty)^2$. Since $v\mapsto X$ and $w\mapsto Y$ are increasing, the elementary facts show that $\tau_M$ is TP$_2$ on $(0,1)^2$, and
continuity extends this to $[0,1]^2$.
\end{proof}

\begin{lemma}[cycles]\label{c:lem:cycle}
Let $C$ be a cycle with vertices $z_0,\dots,z_{m-1}$ in cyclic order, $m\ge3$, and edges $g_i=z_{i-1}z_i$ for $1\le i\le m-1$ and $g_m=z_{m-1}z_0$.
\begin{enumerate}
\item[(a)] For multiplicities $n_i$ on $g_i$, $2\le i\le m-1$, the pair $(g_1,g_m)$ has the transfer density
\[
D(v,v')=\int_{[0,1]^{m-3}}\prod_{i=2}^{m-1}\tau_{n_i}(w_{i-1},w_i)\,dw_2\cdots dw_{m-2},\quad w_1=v,\ w_{m-1}=v',
\]
which is $\tau_{n_2}$ for $m=3$.
\item[(b)] For any two distinct edges of $C$ and any multiplicities on the other edges, the transfer density exists, is a polynomial, and is TP$_2$ on $[0,1]^2$.
\item[(c)] $U_C$ is MTP$_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply Lemma~\ref{c:lem:latitude} with $o=z_0$ and multiplicity $0$ on $g_1$ and $g_m$. The graph $C-z_0$ is the path $z_1\cdots z_{m-1}$, which carries
no nonzero circulation, so $\mathcal S$ consists of the pairs with $k=l$. An edge $g_i$ with $k_{g_i}=l_{g_i}=k$ contributes
$\binom{n_i}{k}^2(w_{i-1}w_i)^{n_i-k}\big((1-w_{i-1})(1-w_i)\big)^k$, so $\Psi(w)=\prod_{i=2}^{m-1}\tau_{n_i}(w_{i-1},w_i)$ with $w_i=u_{z_0z_i}$. Since
$u_{g_1}=w_1$ and $u_{g_m}=w_{m-1}$, integrating out the other latitudes gives the claim.

(b) If the two edges share a vertex, label $C$ so that they are $g_1$ and $g_m$. By (a) the density is a polynomial, and it is TP$_2$ by
Lemma~\ref{c:lem:tau} and $m-3$ applications of Lemma~\ref{c:lem:comp}. If they are disjoint, label them $g_1$ and $g_j$ with $3\le j\le m-1$, and let
$h$ be a new edge joining $z_0$ and $z_{j-1}$. The cycles $C'=z_0z_1\cdots z_{j-1}$ and $C''=z_{j-1}z_j\cdots z_{m-1}z_0$, each closed by $h$, meet in $h$
and its ends. In $C'$ the edges $g_1,h$ share $z_0$, and in $C''$ the edges $h,g_j$ share $z_{j-1}$. Lemma~\ref{c:lem:glue} with $W_h=1$ gives a polynomial
TP$_2$ transfer density of $(g_1,g_j)$ in $C'\cup C''$, which is the transfer density in $C$, since $h$ carries the weight $1$.

(c) By (b) and the remark after Definition~\ref{c:def:transfer}, $U_C$ is TP$_2$ in each pair of coordinates when the others are fixed. Since $U_C>0$,
Lemma~\ref{c:lem:local}(a) applies.
\end{proof}

\subsection{$K_4$: opposite edges}\label{c:sec:opp}
Let $K_4$ have vertices $0,1,2,3$, write $n=(n_{01},n_{02},n_{03},n_{12},n_{13},n_{23})$, and $U=U_{K_4}$.

\begin{theorem}\label{c:thm:opp}
Fix $n_{02},n_{03},n_{12},n_{13}\in\N$. The pair $(01,23)$, with these multiplicities on the other edges, has a transfer density that is a polynomial and is
TP$_2$ on $[0,1]^2$. In particular $(n_{01},n_{23})\mapsto U(n)$ is TP$_2$ on $\N^2$.
\end{theorem}

\emph{Binary forms.} For $c\in\N$ let $H_c$ be the space of homogeneous polynomials of degree $c$ in $\xi=(\xi^1,\xi^2)$, with the inner product
$\langle p,q\rangle_c=(c+1)\int\overline{p(\psi)}\,q(\psi)\,d\psi$. Put $e_a=(\xi^1)^a(\xi^2)^{c-a}$, $0\le a\le c$, and $K_\varphi(\xi)=\langle\varphi|\xi\rangle^c$
for $\varphi\in\C^2$. For $g\in SU(2)$ let $\rho_c(g)p=p\circ g^{\mathsf T}$. On $H_c$ define $S^+=\xi^1\partial_{\xi^2}$, $S^-=\xi^2\partial_{\xi^1}$,
$S^3=\frac12(\xi^1\partial_{\xi^1}-\xi^2\partial_{\xi^2})$, $S^1=\frac12(S^++S^-)$ and $S^2=\frac1{2i}(S^+-S^-)$.

\begin{lemma}\label{c:lem:forms}
Let $c\in\N$ and $j=c/2$.
\begin{enumerate}
\item[(a)] The $e_a$ are orthogonal, and $\langle e_a,e_a\rangle_c=a!(c-a)!/c!$.
\item[(b)] $\langle K_\varphi,p\rangle_c=p(\varphi)$ for $p\in H_c$, and $\langle K_\varphi,K_\varphi\rangle_c=1$ for unit vectors $\varphi\in\C^2$.
\item[(c)] $\rho_c$ is a unitary representation of $SU(2)$ with $\rho_c(g)K_\varphi=K_{\bar g\varphi}$. Its derived representation maps the matrices $E_{12}$,
$E_{21}$ and $\frac12\mathrm{diag}(1,-1)$ to $S^+$, $S^-$ and $S^3$. We have $S^+e_a=(c-a)e_{a+1}$, $S^-e_a=a\,e_{a-1}$, $S^3e_a=(a-j)e_a$,
$(S^\pm)^*=S^\mp$, $(S^1)^2+(S^2)^2+(S^3)^2=j(j+1)$, and $\rho_c$ is irreducible: it is the representation of spin $j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Lemma~\ref{c:lem:hopf}(c). (b) Since $K_\varphi=\sum_a\binom{c}{a}\overline{\varphi^1}^{\,a}\,\overline{\varphi^2}^{\,c-a}e_a$, (a) gives
$\langle K_\varphi,e_b\rangle_c=(\varphi^1)^b(\varphi^2)^{c-b}=e_b(\varphi)$, and linearity gives the first claim; then $\langle K_\varphi,K_\varphi\rangle_c=|\varphi|^{2c}$.
(c) The map $\psi\mapsto g^{\mathsf T}\psi$ preserves $d\psi$, so $\rho_c(g)$ is unitary, and $\rho_c(gh)=\rho_c(g)\rho_c(h)$. Since
$\langle\bar g\varphi|\xi\rangle=\langle\varphi|g^{\mathsf T}\xi\rangle$, we get $\rho_c(g)K_\varphi=K_{\bar g\varphi}$. Differentiating $p(\exp(tX)^{\mathsf T}\xi)$ at $t=0$
gives $p\mapsto\sum_{i,k}X_{ki}\xi^k\partial_{\xi^i}p$, which sends the three matrices to $S^+,S^-,S^3$. The action on the $e_a$ is direct, and with (a)
it gives $\langle e_{a+1},S^+e_a\rangle_c=(a+1)!(c-a)!/c!=\langle S^-e_{a+1},e_a\rangle_c$, so $(S^+)^*=S^-$. The value of the Casimir operator follows
from $[S^+,S^-]=2S^3$ and $S^-S^+e_a=(a+1)(c-a)e_a$. Each weight $a-j$ has multiplicity one, and every invariant subspace contains a vector of weight
$0$ or $\frac12$, so $H_c$ is irreducible \cite[Ch.~II, \S5]{BtD85}.
\end{proof}

\noindent The vectors $\hat e_a=\binom{c}{a}^{1/2}e_a$ form an orthonormal basis with $S^3\hat e_a=(a-j)\hat e_a$. We identify $H_c\otimes H_{c'}$ with the
polynomials in $(\xi,\eta)$ that are homogeneous of degree $c$ in $\xi$ and $c'$ in $\eta$, with the product inner product and the representation
$\rho_c\otimes\rho_{c'}$, whose spin operators are $S_0+S_1$ with $S_0=S\otimes1$ and $S_1=1\otimes S$. Let
$\Lambda(c,c')=\{\frac{|c-c'|}{2},\frac{|c-c'|}{2}+1,\dots,\frac{c+c'}{2}\}$. By the Clebsch--Gordan decomposition \cite[Ch.~II, \S5]{BtD85},
$H_c\otimes H_{c'}$ is the orthogonal sum of irreducible subspaces $V_L$ of spin $L$, one for each $L\in\Lambda(c,c')$. Let $P_L$ be the orthogonal
projection onto $V_L$, the spectral projection of $(S_0+S_1)^2$ for the eigenvalue $L(L+1)$, and put $P_L=0$ for $L\notin\Lambda(c,c')$.

\emph{The flip.} For $\varphi,\psi\in\C^2$ put $[\varphi,\psi]=\varphi^1\psi^2-\varphi^2\psi^1$ and $\psi^\sharp=(-\overline{\psi^2},\overline{\psi^1})$. Then
$[\psi^\sharp,\varphi]=-\langle\psi|\varphi\rangle$ and $\langle\psi^\sharp|\varphi^\sharp\rangle=\langle\varphi|\psi\rangle$, and $\psi\mapsto\psi^\sharp$ is a real-linear
isometry of $\C^2$, so it preserves $d\psi$. Put
\[
c_0=n_{02}+n_{03},\qquad c_1=n_{12}+n_{13},\qquad c_2=n_{02}+n_{12},\qquad c_3=n_{03}+n_{13},
\]
let $\mathcal H=H_{c_0}\otimes H_{c_1}\otimes H_{c_2}\otimes H_{c_3}$, realized as polynomials in $(\xi_0,\dots,\xi_3)$, with the representation
$\rho=\rho_{c_0}\otimes\dots\otimes\rho_{c_3}$, and $K_\varphi=K_{\varphi_0}\otimes\dots\otimes K_{\varphi_3}$, so that $\langle K_\varphi,G\rangle_{\mathcal H}=G(\varphi)$
for $G\in\mathcal H$. The polynomial
\[
F(\xi_0,\xi_1,\xi_2,\xi_3)=\prod_{x\in\{0,1\},\,y\in\{2,3\}}[\xi_x,\xi_y]^{n_{xy}}
\]
lies in $\mathcal H$, and $\rho(g)F=F$ for $g\in SU(2)$, since $[g^{\mathsf T}\xi,g^{\mathsf T}\eta]=\det(g)[\xi,\eta]$. For $i,c,c'\in\N$ define the positive
operator on $H_c\otimes H_{c'}$
\[
T^{(i)}_{c,c'}=\iint|\langle\varphi|\varphi'\rangle|^{2i}\,|K_\varphi\otimes K_{\varphi'}\rangle\langle K_\varphi\otimes K_{\varphi'}|\,d\varphi\,d\varphi' .
\]

\begin{lemma}\label{c:lem:toep}
$U(n)=\big\langle F,\big(T^{(n_{01})}_{c_0,c_1}\otimes T^{(n_{23})}_{c_2,c_3}\big)F\big\rangle_{\mathcal H}$.
\end{lemma}

\begin{proof}
By the flip identities, $|\langle\psi_x|\psi_y\rangle|=|[\psi_x^\sharp,\psi_y]|$ for $x\in\{0,1\}$, $y\in\{2,3\}$, and $|\langle\psi_0|\psi_1\rangle|=|\langle\psi_0^\sharp|\psi_1^\sharp\rangle|$.
Substituting $\varphi_x=\psi_x^\sharp$ for $x=0,1$ and $\varphi_x=\psi_x$ for $x=2,3$ in the spinor form of $U(n)$ gives
$U(n)=\int|\langle\varphi_0|\varphi_1\rangle|^{2n_{01}}|\langle\varphi_2|\varphi_3\rangle|^{2n_{23}}|F(\varphi)|^2\prod_xd\varphi_x$, and
$|F(\varphi)|^2=\langle F,K_\varphi\rangle_{\mathcal H}\langle K_\varphi,F\rangle_{\mathcal H}$.
\end{proof}

\begin{lemma}\label{c:lem:toepschur}
$T^{(i)}_{c,c'}=\sum_{L\in\Lambda(c,c')}\tau^{(i)}_{c,c'}(L)\,P_L$ with numbers $\tau^{(i)}_{c,c'}(L)\ge0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{c:lem:forms}(c) and the invariance of the measure and of the weight under $\varphi\mapsto\bar g^{-1}\varphi$, $\varphi'\mapsto\bar g^{-1}\varphi'$,
the operator commutes with $\rho_c(g)\otimes\rho_{c'}(g)$. The $V_L$ are irreducible and pairwise inequivalent, so by Schur's lemma it acts on each $V_L$
as a scalar, which is nonnegative because the operator is positive.
\end{proof}

\noindent On $\mathcal H$ let $P^{01}_L=P_L\otimes1$, with $P_L$ acting on $H_{c_0}\otimes H_{c_1}$, and $P^{23}_L=1\otimes P_L$, with $P_L$ acting on $H_{c_2}\otimes H_{c_3}$.

\begin{lemma}[pair spins on invariants]\label{c:lem:singlet}
If $G\in\mathcal H$ satisfies $\rho(g)G=G$ for all $g\in SU(2)$, then $P^{01}_LG=P^{23}_LG$ for every $L$.
\end{lemma}

\begin{proof}
Let $S_x$ be the spin operators of the $x$-th factor. Invariance under the group gives invariance under its Lie algebra, so
$(S_0+S_1)^\alpha G=-(S_2+S_3)^\alpha G$ for $\alpha=1,2,3$. Put $A=(S_0+S_1)^2$ and $B=(S_2+S_3)^2$. Operators on different factors commute, so
\begin{align*}
AG&=\sum_\alpha(S_0+S_1)^\alpha(S_0+S_1)^\alpha G=-\sum_\alpha(S_2+S_3)^\alpha(S_0+S_1)^\alpha G\\
&=\sum_\alpha(S_2+S_3)^\alpha(S_2+S_3)^\alpha G=BG .
\end{align*}
Since $A$ and $B$ commute, $A^kG=B^kG$ for all $k$, so $q(A)G=q(B)G$ for every polynomial $q$. Take $q$ equal to $1$ at $L(L+1)$ and to $0$ at
$L'(L'+1)$ for every other $L'\in\Lambda(c_0,c_1)\cup\Lambda(c_2,c_3)$.
\end{proof}

\begin{proposition}\label{c:prop:rep}
Let $\Lambda'=\Lambda(c_0,c_1)\cap\Lambda(c_2,c_3)$ and $s_L=\|P^{01}_LF\|^2_{\mathcal H}$. Then
$U(n)=\sum_{L\in\Lambda'}s_L\,\tau^{(n_{01})}_{c_0,c_1}(L)\,\tau^{(n_{23})}_{c_2,c_3}(L)$, and $s_L\ge0$ depends only on $n_{02},n_{03},n_{12},n_{13}$.
\end{proposition}

\begin{proof}
By Lemmas~\ref{c:lem:toep} and~\ref{c:lem:toepschur},
\[
U(n)=\sum_{L,L'}\tau^{(n_{01})}_{c_0,c_1}(L)\tau^{(n_{23})}_{c_2,c_3}(L')\langle F,P^{01}_LP^{23}_{L'}F\rangle_{\mathcal H}.
\]
The vector $P^{01}_LF$ is invariant, so Lemma~\ref{c:lem:singlet} gives $P^{23}_{L'}P^{01}_LF=P^{01}_{L'}P^{01}_LF=\delta_{LL'}P^{01}_LF$. Therefore only
$L=L'$ contributes, with $\langle F,P^{01}_LF\rangle=s_L$. Since also $s_L=\|P^{23}_LF\|^2$, $s_L=0$ unless $L\in\Lambda'$.
\end{proof}

\noindent For $c,c'\in\N$, $j=c/2$, $j'=c'/2$, $L\in\Lambda(c,c')$ and $0\le k\le c'$ put $w_L(k)=\|P_L(\hat e_c\otimes\hat e_k)\|^2$, a squared
Clebsch--Gordan coefficient, and
\[
\pi^{(c,c')}_L(u)=\sum_{k=0}^{c'}\binom{c'}{k}u^k(1-u)^{c'-k}\,w_L(k).
\]

\begin{lemma}\label{c:lem:eig}
$\tau^{(i)}_{c,c'}(L)=\dfrac{1}{2L+1}\displaystyle\int_0^1u^i\,\pi^{(c,c')}_L(u)\,du$.
\end{lemma}

\begin{proof}
By Lemma~\ref{c:lem:toepschur},
\[
(2L+1)\tau^{(i)}_{c,c'}(L)=\tr(T^{(i)}_{c,c'}P_L)=\iint|\langle\varphi|\varphi'\rangle|^{2i}\Phi(\varphi,\varphi')\,d\varphi\,d\varphi'
\]
with
$\Phi(\varphi,\varphi')=\|P_L(K_\varphi\otimes K_{\varphi'})\|^2$. For unit vectors $\varphi,\varphi'\in\C^2$ choose $g\in SU(2)$ with $\bar g\varphi=(1,0)$. Since
$\rho_c(g)\otimes\rho_{c'}(g)$ is unitary and commutes with $P_L$, $\Phi(\varphi,\varphi')=\Phi((1,0),\bar g\varphi')$. Write $\bar g\varphi'=(\alpha,\beta)$; then
$|\alpha|=|\langle\varphi|\varphi'\rangle|$ and $|\beta|^2=1-|\alpha|^2$. Now $K_{(1,0)}=\hat e_c$ and $K_{(\alpha,\beta)}=\sum_k\binom{c'}{k}^{1/2}\bar\alpha^k\bar\beta^{\,c'-k}\hat e_k$.
The vectors $\hat e_c\otimes\hat e_k$ have the distinct total weights $j+k-j'$, and $P_L$ commutes with $S^3_0+S^3_1$, so the vectors
$P_L(\hat e_c\otimes\hat e_k)$ are pairwise orthogonal and $\Phi((1,0),(\alpha,\beta))=\pi^{(c,c')}_L(|\alpha|^2)$. Finally $|\langle\varphi|\varphi'\rangle|^2$ is uniform
on $[0,1]$ under $d\varphi\,d\varphi'$.
\end{proof}

\begin{lemma}[stretched Clebsch--Gordan coefficients]\label{c:lem:cg}
Let $a=L+j-j'$, $b=L-j+j'$ and $r=j+j'-L$, which are nonnegative integers. For $0\le k\le c'$,
\[
w_L(k)=\begin{cases}\dfrac{(2L+1)\,c!\,b!}{(j+j'+L+1)!\,a!\,r!}\cdot\dfrac{(c'-k)!\,(a+k)!}{k!\,(b-k)!}, & k\le b,\\[1ex] 0, & k>b .\end{cases}
\]
\end{lemma}

\begin{proof}
If $k>b$, the weight $j+k-j'$ exceeds $L$, so $P_L(\hat e_c\otimes\hat e_k)=0$. Let $k\le b$; note $c-r=a$ and $c'-r=b$. Let $J^\pm=S^\pm_0+S^\pm_1$.

\emph{Highest weight vector.} Let $h=[\xi,\eta]^r(\xi^1)^{a}(\eta^1)^{b}$. Since $J^+$ is a derivation with $J^+[\xi,\eta]=0$ and $J^+\xi^1=J^+\eta^1=0$,
$J^+h=0$, and every monomial of $h$ has total weight $\frac a2+\frac b2=L$. Thus $h$ spans the highest weight space of $V_L$. Expanding,
$h=\sum_{i=0}^r\binom{r}{i}(-1)^i(\xi^1)^{c-i}(\xi^2)^i(\eta^1)^{b+i}(\eta^2)^{r-i}$, and Lemma~\ref{c:lem:forms}(a) gives
\begin{align*}
\|h\|^2&=\sum_{i=0}^r\binom{r}{i}^2\frac{(c-i)!\,i!}{c!}\cdot\frac{(b+i)!\,(r-i)!}{c'!}\\
&=\frac{(r!)^2a!\,b!}{c!\,c'!}\sum_{i=0}^r\binom{c-i}{r-i}\binom{b+i}{i}=\frac{(r!)^2a!\,b!}{c!\,c'!}\binom{c+c'-r+1}{r},
\end{align*}
the last sum being the coefficient of $x^r$ in $(1-x)^{-(a+1)}(1-x)^{-(b+1)}$. The only monomial of $h$ of degree $c$ in $\xi^1$ is the term $i=0$, so
$\langle h,\hat e_c\otimes e_b\rangle=\|e_b\|^2=\binom{c'}{r}^{-1}$, and with $\hat e_b=\binom{c'}{r}^{1/2}e_b$ and $v_L=h/\|h\|$,
\[
|\langle v_L,\hat e_c\otimes\hat e_b\rangle|^2=\frac{\|e_b\|^2}{\|h\|^2}=\frac{c!\,(2L+1)!}{a!\,(j+j'+L+1)!}.
\]
\emph{Lowering.} Let $M=j+k-j'$ and $m=L-M=b-k$. The vector $(J^-)^mv_L$ spans the weight-$M$ space of $V_L$, and $\|(J^-)^mv_L\|^2=m!\,(2L)!/(2L-m)!$,
from $\|J^-v\|^2=(L+M')(L-M'+1)$ for unit vectors $v\in V_L$ of weight $M'$. Since $\hat e_c\otimes\hat e_k$ has weight $M$,
$w_L(k)=|\langle(J^-)^mv_L,\hat e_c\otimes\hat e_k\rangle|^2/\|(J^-)^mv_L\|^2$. Since $(J^-)^*=J^+$ and $S^+_0\hat e_c=0$,
\[
\langle(J^-)^mv_L,\hat e_c\otimes\hat e_k\rangle=\langle v_L,(J^+)^m(\hat e_c\otimes\hat e_k)\rangle=\langle v_L,\hat e_c\otimes(S^+)^m\hat e_k\rangle .
\]
In $H_{c'}$, $S^+\hat e_i=\big((c'-i)(i+1)\big)^{1/2}\hat e_{i+1}$, so $(S^+)^m\hat e_k=\big((c'-k)!\,b!/(r!\,k!)\big)^{1/2}\hat e_b$. Hence
\[
w_L(k)=\frac{(c'-k)!\,b!}{r!\,k!}\cdot\frac{(2L-m)!}{m!\,(2L)!}\cdot\frac{c!\,(2L+1)!}{a!\,(j+j'+L+1)!},
\]
and $2L-m=a+k$, $m=b-k$ give the stated formula.
\end{proof}

\noindent This is the case $m_1=j_1$ of Racah's formula \cite{Rac42}, in which a single term survives.

\begin{lemma}\label{c:lem:tp2tau}
Let $c,c'\in\N$ and $\Lambda=\Lambda(c,c')$.
\begin{enumerate}
\item[(a)] $(L,k)\mapsto w_L(k)$ is TP$_2$ on $\Lambda\times\{0,\dots,c'\}$.
\item[(b)] $(L,u)\mapsto\pi^{(c,c')}_L(u)$ is TP$_2$ on $\Lambda\times(0,1)$.
\item[(c)] $(i,L)\mapsto\tau^{(i)}_{c,c'}(L)$ is TP$_2$ on $\N\times\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $a_L,b_L$ for the numbers $a,b$ of Lemma~\ref{c:lem:cg}; then $a_{L+1}=a_L+1$, $b_{L+1}=b_L+1$, and $w_L$ is positive exactly on
$\{0,\dots,\min(b_L,c')\}$. For $L,L+1\in\Lambda$ and $k$ in this set, $w_{L+1}(k)/w_L(k)=\kappa_L(a_L+1+k)/(b_L+1-k)$ with $\kappa_L>0$ independent of $k$,
which increases with $k$. Let $L<L'$ and $k<k'$. If $k'>b_L$, then $w_L(k')=0$ and the inequality is trivial. Otherwise $w_{L'}(k)/w_L(k)$ is a product of
such ratios, which are positive and increasing on the support of $w_L$, so $w_{L'}(k')/w_L(k')\ge w_{L'}(k)/w_L(k)$.
(b) The kernel $\binom{c'}{k}u^k(1-u)^{c'-k}=\binom{c'}{k}(1-u)^{c'}\big(u/(1-u)\big)^k$ is TP$_2$ in $(k,u)$. Apply Lemma~\ref{c:lem:comp} with counting measure and (a).
(c) The kernel $u^i$ is TP$_2$ in $(i,u)$. Apply Lemma~\ref{c:lem:comp} with Lebesgue measure on $(0,1)$ and (b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:thm:opp}]
Let $\mu'$ be the image of the finite measure $u_{02}^{n_{02}}u_{03}^{n_{03}}u_{12}^{n_{12}}u_{13}^{n_{13}}\prod_x\omega(d\sigma_x)$ under $(u_{01},u_{23})$, and
\[
Q(v,w)=\sum_{L\in\Lambda'}\frac{s_L}{(2L+1)^2}\,\pi^{(c_0,c_1)}_L(v)\,\pi^{(c_2,c_3)}_L(w).
\]
By Proposition~\ref{c:prop:rep} and Lemma~\ref{c:lem:eig}, for all $i,i'\in\N$,
\[
\int v^iw^{i'}\mu'(dv,dw)=U(n)|_{n_{01}=i,\,n_{23}=i'}=\iint v^iw^{i'}Q(v,w)\,dv\,dw .
\]
$Q$ is a polynomial, nonnegative on $[0,1]^2$, and polynomials are dense in $C([0,1]^2)$, so $\mu'=Q(v,w)\,dv\,dw$: $Q$ is the transfer density. By
Lemma~\ref{c:lem:tp2tau}(b), $(v,L)\mapsto\pi^{(c_0,c_1)}_L(v)$ and $(L,w)\mapsto s_L(2L+1)^{-2}\pi^{(c_2,c_3)}_L(w)$ are TP$_2$ on the subchain $\Lambda'$, and
Lemma~\ref{c:lem:comp} with counting measure on $\Lambda'$ shows that $Q$ is TP$_2$ on $(0,1)^2$, hence on $[0,1]^2$ by continuity. The last statement
follows from the remark after Definition~\ref{c:def:transfer}.
\end{proof}

\subsection{$K_4$: adjacent edges}\label{c:sec:adj}
Fix multiplicities $n_{03},n_{12},n_{13},n_{23}$ and orient the triangle $123$ cyclically, with edges $12,23,31$; write $n_{31}=n_{13}$. A
\emph{configuration} $C$ assigns to each of the $n_e$ slots of each triangle edge $e$ a pair of bits $(\kappa,\lambda)\in\{0,1\}^2$. Let $k_e$ and $l_e$ be
the numbers of slots of $e$ with $\kappa=1$ and with $\lambda=1$, and put $f_e=k_e-l_e$ and $m_e=k_e+l_e$. The configuration is \emph{admissible} if
$f_{12}=f_{23}=f_{31}$; let $\mathcal C$ be the set of admissible configurations, and
\begin{gather*}
\nu_1=m_{12}+m_{31},\qquad\nu_2=m_{12}+m_{23},\qquad\nu_3=m_{23}+m_{31},\\
\Omega(\eta)=\sum_{C\in\mathcal C}e^{-\frac12\langle\eta,\nu(C)\rangle},\quad\eta\in\R^3 .
\end{gather*}
Since $m_e=2l_e+f_e$, every $\nu_x$ of an admissible configuration is even. Reversing the orientation of the triangle exchanges $\kappa$ and $\lambda$ in every
slot, which preserves admissibility and every $m_e$. Thus a permutation $\pi$ of $\{1,2,3\}$ induces a bijection between the admissible configurations for
the multiplicities $(n_e)$ and those for the permuted multiplicities, which carries $\nu_x$ to $\nu_{\pi(x)}$. It follows that a statement about a pair $x\ne y$ that is
proved for $(x,y)=(1,2)$ and all multiplicities holds for every pair.

For $\eta\in\R^3$ let $\Pr_\eta$ be the probability measure on $\mathcal C$ proportional to $e^{-\frac12\langle\eta,\nu(C)\rangle}$, with covariance $\Cov_\eta$.

\begin{theorem}\label{c:thm:cS}
For $x\ne y$ in $\{1,2,3\}$ and $S\in\N^3$ let
\[
c^{xy}_S=\sum_{(C,C')\in\mathcal C^2:\ \nu(C)+\nu(C')=S}\big(\nu_x(C)-\nu_x(C')\big)\big(\nu_y(C)-\nu_y(C')\big).
\]
Then $c^{xy}_S\ge0$. Consequently $\Cov_\eta(\nu_x,\nu_y)\ge0$ for all $\eta$, and $\Omega$ is MTP$_2$ on $\R^3$.
\end{theorem}

\begin{proof}
By the relabelling above it suffices to treat $(x,y)=(1,2)$. Then $\Delta_1:=\nu_1(C)-\nu_1(C')=a_{12}+a_{31}$ and $\Delta_2:=\nu_2(C)-\nu_2(C')=a_{12}+a_{23}$,
where $a_e=m_e(C)-m_e(C')$.

\emph{Step 1: profiles.} For an ordered pair $(C,C')$ and a slot, the \emph{slot sum} is $(\kappa+\kappa',\lambda+\lambda')\in\{0,1,2\}^2$, where $(\kappa,\lambda)$
and $(\kappa',\lambda')$ are the bits of $C$ and $C'$ there. The \emph{profile} $\vartheta$ of $(C,C')$ is the family of slot sums. A \emph{position} is a slot
with one of the labels $\kappa,\lambda$; it is \emph{active} if the corresponding entry of the slot sum is $1$. The profile determines $\nu(C)+\nu(C')$, since
$m_e(C)+m_e(C')$ is the sum of the entries of the slot sums on $e$. Hence $c^{12}_S=\sum_\vartheta\sum_{(C,C')\in\mathcal A_\vartheta}\Delta_1\Delta_2$, where
$\vartheta$ runs over the profiles with $\nu(C)+\nu(C')=S$ and $\mathcal A_\vartheta$ is the set of pairs of admissible configurations with profile $\vartheta$. We
fix $\vartheta$ with $\mathcal A_\vartheta\ne\emptyset$ and show that the inner sum is nonnegative.

\emph{Step 2: parametrization.} Let $A$ be the set of active positions. A pair with profile $\vartheta$ is determined by choosing, at each active position,
which of $C,C'$ carries the $1$; we encode the choice by $\varepsilon\in\{\pm1\}^A$, with $\varepsilon=+1$ at an active $\kappa$-position if $C$ carries the $1$,
and $\varepsilon=+1$ at an active $\lambda$-position if $C'$ carries the $1$. Let $A^\kappa_e,A^\lambda_e$ be the active $\kappa$- and $\lambda$-positions on $e$,
$A_e=A^\kappa_e\cup A^\lambda_e$, $\alpha_e=|A_e|$, and $r_e=(|A^\kappa_e|-|A^\lambda_e|)/\alpha_e$, with $r_e=0$ if $\alpha_e=0$. Inactive positions contribute
equally to $C_\varepsilon$ and $C'_\varepsilon$, so
\[
h_e:=f_e(C_\varepsilon)-f_e(C'_\varepsilon)=\sum_{i\in A_e}\varepsilon_i,\qquad a_e=\sum_{i\in A^\kappa_e}\varepsilon_i-\sum_{i\in A^\lambda_e}\varepsilon_i ,
\]
while $g_e:=f_e(C_\varepsilon)+f_e(C'_\varepsilon)$ depends only on $\vartheta$. The pair is admissible if and only if $(g_e+h_e)/2$ and $(g_e-h_e)/2$ do not depend on
$e$. Since $\mathcal A_\vartheta\ne\emptyset$, $g_e$ does not depend on $e$, so $(C_\varepsilon,C'_\varepsilon)\in\mathcal A_\vartheta$ if and only if $h_{12}=h_{23}=h_{31}$.

\emph{Step 3: probabilistic form.} Let $\varepsilon$ be uniform on $\{\pm1\}^A$ and $\mathcal E=\{h_{12}=h_{23}=h_{31}\}$. Then
$\sum_{\mathcal A_\vartheta}\Delta_1\Delta_2=2^{|A|}\Pr(\mathcal E)\,\E[\Delta_1\Delta_2\,|\,\mathcal E]$. The restrictions $\varepsilon|_{A_e}$ are independent, so
conditionally on $\mathcal E$ the common value $h$ of the $h_e$ has the law proportional to $\prod_e\beta_e(h)$ with $\beta_e(h)=\binom{\alpha_e}{(\alpha_e+h)/2}$
(zero unless $\alpha_e+h$ is even and $|h|\le\alpha_e$), and given $\mathcal E$ and $h$ the restrictions $\varepsilon|_{A_e}$ are independent and uniform on the
sign vectors on $A_e$ with sum $h$. Below all expectations are conditional on $\mathcal E$.

\emph{Step 4: one edge.} Fix $e$ and condition on $h$. If $\alpha_e=0$, then $a_e=0$ and $h=0$. If $\alpha_e=1$, then $a_e=r_eh$ with $r_e=\pm1$. Let
$\alpha_e\ge2$ and let $P$ be the number of $i\in A^\kappa_e$ with $\varepsilon_i=+1$. The set $\{i\in A_e:\varepsilon_i=+1\}$ is a uniform random subset of
size $(\alpha_e+h)/2$, so $P$ is hypergeometric with $\E P=|A^\kappa_e|(\alpha_e+h)/(2\alpha_e)$ and
$\Var P=\frac{\alpha_e+h}2\cdot\frac{\alpha_e-h}2\cdot\frac{|A^\kappa_e|\,|A^\lambda_e|}{\alpha_e^2(\alpha_e-1)}$. Since $a_e=4P-2|A^\kappa_e|-h$ and
$1-r_e^2=4|A^\kappa_e||A^\lambda_e|/\alpha_e^2$,
\[
\E[a_e\,|\,h]=r_eh,\qquad\Var(a_e\,|\,h)=(1-r_e^2)\,\frac{\alpha_e^2-h^2}{\alpha_e-1}\quad(\alpha_e\ge2),
\]
and $\E[a_e|h]=r_eh$ holds for $\alpha_e\le1$ as well.

\emph{Step 5: the conditional covariance.} Given $h$, the variables $a_{12},a_{23},a_{31}$ are independent, so
\[
\E[\Delta_1\Delta_2]=\E\big[\Var(a_{12}\,|\,h)\big]+\E[h^2]\,(r_{12}+r_{31})(r_{12}+r_{23}).
\]
If $\alpha_{12}=0$, then $h=0$ and both terms vanish. If $\alpha_{12}=1$, the first term vanishes, $r_{12}=\pm1$, and since $|r_{31}|,|r_{23}|\le1$ both
factors $r_{12}+r_{31}$ and $r_{12}+r_{23}$ have the sign of $r_{12}$ or vanish. Let $\alpha_{12}\ge2$. For $r\in[-1,1]$ the function $(z,z')\mapsto(r+z)(r+z')$ on
$[-1,1]^2$ is affine in each variable, so its minimum is among the vertex values $(r+1)^2$, $(r-1)^2$ and $r^2-1$, and $(r+z)(r+z')\ge r^2-1$. Hence
\[
\E[\Delta_1\Delta_2]\ge(1-r_{12}^2)\Big(\frac{\alpha_{12}^2-\E[h^2]}{\alpha_{12}-1}-\E[h^2]\Big)=(1-r_{12}^2)\,\frac{\alpha_{12}\,(\alpha_{12}-\E[h^2])}{\alpha_{12}-1}.
\]
\emph{Step 6: $\E[h^2]\le\alpha_{12}$.} Since $\mathcal E\ne\emptyset$, the numbers $\alpha_{12},\alpha_{23},\alpha_{31}$ have the same parity. On
$\mathcal H=\{h\in\mathbb Z:|h|\le\alpha_{12},\ h\equiv\alpha_{12}\bmod2\}$ the law of $h$ is proportional to $\beta_{12}\phi$ with $\phi=\beta_{23}\beta_{31}$. On
$\mathcal H$ each $\beta_e$, and hence $\phi$, is an even function of $h$ that is nonincreasing in $|h|$. Under the law proportional to $\beta_{12}$, $h$ is a sum of
$\alpha_{12}$ independent uniform signs, so its second moment is $\alpha_{12}$. Since $h^2$ is nondecreasing and $\phi$ nonincreasing in $|h|$,
Corollary~\ref{c:cor:fkg} on the chain of values of $|h|$ gives $\E_{\beta_{12}}[h^2\phi]\le\E_{\beta_{12}}[h^2]\,\E_{\beta_{12}}[\phi]$, that is, $\E[h^2]\le\alpha_{12}$.
Steps 5 and 6 give $\E[\Delta_1\Delta_2\,|\,\mathcal E]\ge0$, so $c^{12}_S\ge0$.

\emph{The consequences.} Symmetrizing in $C$ and $C'$,
\[
\Cov_\eta(\nu_x,\nu_y)=\frac{1}{2\Omega(\eta)^2}\sum_Sc^{xy}_S\,e^{-\frac12\langle\eta,S\rangle}\ge0 .
\]
Since $\partial_x\partial_y\log\Omega=\frac14\Cov_\eta(\nu_x,\nu_y)$, Lemma~\ref{c:lem:local}(b) shows that $\Omega$ is MTP$_2$.
\end{proof}

\begin{lemma}[adjacent edges]\label{c:lem:adj}
The pair $(01,02)$ of $K_4$, with multiplicities $n_{03},n_{12},n_{13},n_{23}$ on the other edges, has a transfer density that is a polynomial and is
TP$_2$ on $[0,1]^2$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{c:lem:latitude} with $o=0$ and multiplicity $0$ on $01$ and $02$. The graph $K_4-0$ is the triangle $123$, and with the cyclic
orientation $(k,l)\in\mathcal S$ if and only if $k_{12}-l_{12}=k_{23}-l_{23}=k_{31}-l_{31}$. The number of configurations with given $(k,l)$ is
$\prod_e\binom{n_e}{k_e}\binom{n_e}{l_e}$, and $2b_x=\nu_x$. With $w_x=u_{0x}$, $d_1=n_{12}+n_{13}$, $d_2=n_{12}+n_{23}$, $d_3=n_{03}+n_{13}+n_{23}$ and
$\ell(\eta)=(1+e^{-\eta})^{-1}$,
\[
\Psi(w)=\sum_{C\in\mathcal C}\prod_{x=1}^3w_x^{d_x-\nu_x/2}(1-w_x)^{\nu_x/2}=\prod_{x=1}^3w_x^{d_x}\ \Omega(\eta)\qquad\text{for }w_x=\ell(\eta_x),
\]
since $(1-w_x)/w_x=e^{-\eta_x}$. Thus $(u_{01},u_{02})$ has the polynomial transfer density $D(w_1,w_2)=\int_0^1\Psi(w)\,dw_3$. By Theorem~\ref{c:thm:cS} and the
elementary facts, $\eta\mapsto\prod_x\ell(\eta_x)^{d_x}\Omega(\eta)$ is MTP$_2$ on $\R^3$. Composing with the increasing maps $w_x\mapsto\ell^{-1}(w_x)$ shows that
$\Psi$ is MTP$_2$ on $(0,1)^3$, and so is $(w_1,w_2,\eta_3)\mapsto\Psi(w_1,w_2,\ell(\eta_3))\,\ell'(\eta_3)$ on $(0,1)^2\times\R$. Its sections in $\eta_3$ are
integrable with integrals $D(w_1,w_2)$, so Corollary~\ref{c:cor:marg} shows that $D$ is TP$_2$ on $(0,1)^2$, hence on $[0,1]^2$ by continuity.
\end{proof}

\begin{corollary}\label{c:cor:nodes}
Let $H$ be a cycle or $K_4$, and let $e\ne f$ be edges of $H$. For all multiplicities on the other edges, the transfer density of $(e,f)$ exists, is a
polynomial and is TP$_2$ on $[0,1]^2$. Moreover $U_H$ is MTP$_2$.
\end{corollary}

\begin{proof}
For cycles this is Lemma~\ref{c:lem:cycle}. Two distinct edges of $K_4$ are opposite or adjacent, and a permutation of the vertices maps them to $(01,23)$
or to $(01,02)$, so Theorem~\ref{c:thm:opp} and Lemma~\ref{c:lem:adj} apply. The MTP$_2$ property follows as in Lemma~\ref{c:lem:cycle}(c).
\end{proof}

\subsection{Chains and trees}\label{c:sec:trees}
Graphs in this subsection are simple unless stated otherwise. A \emph{cycle} is a connected graph with at least three vertices in which every vertex has
degree two. For subgraphs $G_1,G_2$ of a graph, $G_1\cup G_2$ and $G_1\cap G_2$ have the unions and intersections of the vertex sets and of the edge sets.

\begin{definition}\label{c:def:decomp}
A \emph{$K_4$-cycle decomposition} of a simple graph $G$ is a finite tree $\mathcal T$ together with subgraphs $H_\mu\subseteq G$, $\mu\in V(\mathcal T)$,
each a cycle or a $K_4$, such that:
(D1) $G=\bigcup_\mu H_\mu$;
(D2) for every edge $\mu\nu$ of $\mathcal T$, $H_\mu\cap H_\nu$ consists of one edge and its two ends;
(D3) if $\lambda$ lies on the path of $\mathcal T$ between $\mu$ and $\nu$, then $H_\mu\cap H_\nu\subseteq H_\lambda$.
The $H_\mu$ are the \emph{pieces}.
\end{definition}

\begin{lemma}[splitting]\label{c:lem:split}
Let $(\mathcal T,(H_\mu))$ be a $K_4$-cycle decomposition of $G$, $\mu\nu$ an edge of $\mathcal T$, and $\mathcal T_\mu,\mathcal T_\nu$ the components of
$\mathcal T-\mu\nu$ containing $\mu$ and $\nu$. Put $G_\mu=\bigcup_{\lambda\in\mathcal T_\mu}H_\lambda$ and $G_\nu=\bigcup_{\lambda\in\mathcal T_\nu}H_\lambda$. Then $G=G_\mu\cup G_\nu$,
$G_\mu\cap G_\nu=H_\mu\cap H_\nu$, and the restrictions of the decomposition to $\mathcal T_\mu$ and $\mathcal T_\nu$ are $K_4$-cycle decompositions of $G_\mu$ and $G_\nu$.
\end{lemma}

\begin{proof}
The first identity is (D1). For $\lambda\in\mathcal T_\mu$ and $\lambda'\in\mathcal T_\nu$ the path from $\lambda$ to $\lambda'$ passes through $\mu$ and $\nu$, so
(D3) gives $H_\lambda\cap H_{\lambda'}\subseteq H_\mu\cap H_\nu$; taking unions gives $G_\mu\cap G_\nu\subseteq H_\mu\cap H_\nu$, and the reverse inclusion is clear.
Paths in a subtree are paths in $\mathcal T$, so (D2) and (D3) hold for the restrictions.
\end{proof}

\begin{lemma}[chains]\label{c:lem:chain}
Let $H_0,\dots,H_k$, $k\ge0$, be cycles or copies of $K_4$ with $G=H_0\cup\dots\cup H_k$, such that for $1\le i\le k$ the graph
$(H_0\cup\dots\cup H_{i-1})\cap H_i$ consists of an edge $f_i\in E(H_{i-1})$ and its ends, and $f_i\ne f_{i+1}$ for $1\le i<k$. Let $c\in E(H_0)$ and
$d\in E(H_k)$ be distinct, with $c\ne f_1$ and $d\ne f_k$ if $k\ge1$. Then for every $n\in\N^{E(G)}$ with $n_c=n_d=0$ the transfer density $D^G_{c,d}[n]$
exists, is a polynomial and is TP$_2$ on $[0,1]^2$. Consequently $(i,j)\mapsto U_G(n+i\one_c+j\one_d)$ is TP$_2$ on $\N^2$.
\end{lemma}

\begin{proof}
Induction on $k$; for $k=0$ this is Corollary~\ref{c:cor:nodes}. Let $k\ge1$ and $R=H_1\cup\dots\cup H_k$.

First, $H_0\cap R$ consists of $f_1$ and its ends. Let $p$ be a vertex or an edge of $H_0$ that lies in $R$, and let $j\ge1$ be minimal with $p\in H_j$. If
$j\ge2$, then $p\in(H_0\cup\dots\cup H_{j-1})\cap H_j$, so $p$ is $f_j$ or one of its ends, and $p\in H_{j-1}$ since $f_j\in E(H_{j-1})$, contradicting minimality.
So $j=1$ and $p\in H_0\cap H_1$.

Next, the graphs $H_1,\dots,H_k$, the edges $f_2,\dots,f_k$ and the pair $(f_1,d)$ satisfy the hypotheses. For $2\le i\le k$, $(H_1\cup\dots\cup H_{i-1})\cap H_i$ is
contained in $(H_0\cup\dots\cup H_{i-1})\cap H_i$ and contains $f_i$ and its ends. The edge $f_1$ lies in $H_1$, and $f_1\ne f_2$ if $k\ge2$. Also $f_1\ne d$: for
$k=1$ this is $d\ne f_k$; for $k\ge2$, if $f_1\in E(H_j)$ with $j\ge2$ minimal, then $f_1\in(H_0\cup\dots\cup H_{j-1})\cap H_j$, so $f_1=f_j\in E(H_{j-1})$, which
contradicts minimality for $j\ge3$ and $f_1\ne f_2$ for $j=2$; so $f_1\notin E(H_k)$. Finally $c\notin E(R)$, since $E(H_0)\cap E(R)=\{f_1\}$ and $c\ne f_1$.

By induction $(f_1,d)$ has a polynomial TP$_2$ transfer density $B$ in $R$, and by Corollary~\ref{c:cor:nodes} $(c,f_1)$ has one, $A$, in $H_0$, both with the
multiplicities $n$ on the other edges. Lemma~\ref{c:lem:glue} with $G_1=H_0$, $G_2=R$ and $W_{f_1}(w)=w^{n_{f_1}}$ shows that
$D^G_{c,d}[n](v,v')=\int_0^1A(v,w)\,w^{n_{f_1}}B(w,v')\,dw$ is a polynomial and is TP$_2$. The last statement follows from the remark after
Definition~\ref{c:def:transfer}.
\end{proof}

\begin{lemma}[hanging parts]\label{c:lem:hanging}
Let $G=G'\cup X$ be a graph, not necessarily simple, with $E(G')\cap E(X)=\emptyset$ and $V(G')\cap V(X)=\{x,y\}$, $x\ne y$, and let $G''$ be $G'$ with a new edge
$f$ joining $x$ and $y$. For $n=(n',n^X)\in\N^{E(G')}\times\N^{E(X)}$ write $K_X(n^X;u)=\sum_{m=0}^M\kappa_mu^m$ for the kernel of $X$ with terminals $x,y$. Then
$U_G(n',n^X)=\sum_{m=0}^M\kappa_m\,U_{G''}(n',m)$. If $U_{G''}$ is MTP$_2$, then $n'\mapsto U_G(n',n^X)$ is MTP$_2$ for each $n^X$.
\end{lemma}

\begin{proof}
Integrating first over the spins of $V(X)\setminus\{x,y\}$ gives $U_G(n',n^X)=\int\prod_{e\in E(G')}u_e^{n'_e}K_X(n^X;u_{xy})\prod_{z\in V(G')}\omega(d\sigma_z)$, which is the
identity. By Proposition~\ref{c:prop:loops}, $\kappa_m\ge0$. If $U_{G''}$ is MTP$_2$, then so is $(n',m)\mapsto\kappa_mU_{G''}(n',m)$ on
$\N^{E(G')}\times\{0,\dots,M\}$, and Corollary~\ref{c:cor:marg} with the finite chain $\{0,\dots,M\}$ shows that the sum over $m$ is MTP$_2$ in $n'$.
\end{proof}

\begin{theorem}\label{c:thm:tree}
If a simple graph $G$ has a $K_4$-cycle decomposition, then $U_G$ is MTP$_2$ on $\N^{E(G)}$.
\end{theorem}

\begin{proof}
Induction on the number of nodes of $\mathcal T$. By Lemma~\ref{c:lem:local}(a) it suffices to show that for distinct edges $c,d$ and every $n$ with
$n_c=n_d=0$, the function $(i,j)\mapsto U_G(n+i\one_c+j\one_d)$ is TP$_2$. Choose nodes $\alpha,\beta$ with $c\in E(H_\alpha)$ and $d\in E(H_\beta)$ at minimal
distance in $\mathcal T$, and let $P$ be the path between them.

\emph{Case A: $\mathcal T$ has a node outside $P$.} Then some edge $\mu\nu$ of $\mathcal T$ has $\mu\in P$ and $\nu\notin P$. With the notation of
Lemma~\ref{c:lem:split}, let $f$ be the edge of $H_\mu\cap H_\nu$, with ends $x,y$. Then $P\subseteq\mathcal T_\mu$ and $c,d\in E(G_\mu)$. Put $X=G_\nu-f$; then
$G=G_\mu\cup X$, $E(G_\mu)\cap E(X)=\emptyset$ and $V(G_\mu)\cap V(X)=\{x,y\}$. By induction $U_{G_\mu}$ is MTP$_2$; adding an edge parallel to $f$ preserves this by
Lemma~\ref{c:lem:moments}(c); and Lemma~\ref{c:lem:hanging} with $G'=G_\mu$ shows that $U_G$ is MTP$_2$ in the coordinates of $E(G_\mu)$, in particular TP$_2$
in $(n_c,n_d)$.

\emph{Case B: $\mathcal T=P$.} Write $P=\mu_0\cdots\mu_k$ with $\mu_0=\alpha$, $\mu_k=\beta$. If $k=0$, then $G=H_\alpha$ and Corollary~\ref{c:cor:nodes} applies.
Let $k\ge1$ and let $f_i$ be the edge of $H_{\mu_{i-1}}\cap H_{\mu_i}$.

\emph{Case B1: $f_i=f_{i+1}$ for some $1\le i<k$.} Let $x,y$ be the ends of $f_i$, $G'=\bigcup_{j\ne i}H_{\mu_j}$ and $X=H_{\mu_i}-f_i$. Lemma~\ref{c:lem:split}
for the edges $\mu_{i-1}\mu_i$ and $\mu_i\mu_{i+1}$ gives $G'\cap H_{\mu_i}=(H_{\mu_{i-1}}\cap H_{\mu_i})\cup(H_{\mu_i}\cap H_{\mu_{i+1}})$, which consists of $f_i$ and its
ends. Thus $E(G')\cap E(X)=\emptyset$ and $V(G')\cap V(X)=\{x,y\}$. The path $\mu_0\cdots\mu_{i-1}\mu_{i+1}\cdots\mu_k$ with the pieces $H_{\mu_j}$, $j\ne i$, is a
$K_4$-cycle decomposition of $G'$: (D2) for the new edge $\mu_{i-1}\mu_{i+1}$ holds since $H_{\mu_{i-1}}\cap H_{\mu_{i+1}}\subseteq H_{\mu_{i-1}}\cap H_{\mu_i}$ by (D3) and both
pieces contain $f_i=f_{i+1}$, and (D1), (D3) are inherited. Since $1\le i<k$, $c$ and $d$ lie in $G'$. By induction $U_{G'}$ is MTP$_2$, and
Lemmas~\ref{c:lem:moments}(c) and~\ref{c:lem:hanging} show that $U_G$ is TP$_2$ in $(n_c,n_d)$.

\emph{Case B2: $f_i\ne f_{i+1}$ for $1\le i<k$.} By the minimality of the distance, $c$ lies in no $H_{\mu_i}$ with $i\ge1$ and $d$ in no $H_{\mu_i}$ with $i<k$;
in particular $c\ne f_1$ and $d\ne f_k$. For $1\le i\le k$, Lemma~\ref{c:lem:split} applied to the decomposition of $H_{\mu_0}\cup\dots\cup H_{\mu_i}$ by the path
$\mu_0\cdots\mu_i$ gives $(H_{\mu_0}\cup\dots\cup H_{\mu_{i-1}})\cap H_{\mu_i}=H_{\mu_{i-1}}\cap H_{\mu_i}$, which consists of $f_i\in E(H_{\mu_{i-1}})$ and its ends. Lemma~\ref{c:lem:chain} applies.
\end{proof}

\subsection{Graphs without a $W_4$ minor}\label{c:sec:class}
A graph is \emph{simple} if it has no parallel edges; its \emph{simplification} replaces each class of parallel edges by one edge and has the same simple
minors. A graph is \emph{$2$-connected} if it is connected, has at least three vertices and has no cut vertex. A \emph{block} is a maximal connected subgraph
without a cut vertex. Each block is an isolated vertex, a set of parallel edges between two vertices, or a $2$-connected subgraph; each edge lies in exactly one
block, and two blocks share at most one vertex \cite[Section~3.1]{Die17}. For a simple graph $H$, $H$ is a minor of $G$ if and only if there are disjoint
nonempty sets $B_h\subseteq V(G)$, $h\in V(H)$, each inducing a connected subgraph, such that for each edge $hh'$ of $H$ some edge of $G$ joins $B_h$ and
$B_{h'}$ \cite[Section~1.7]{Die17}. We call them \emph{branch sets}.

\begin{lemma}\label{c:lem:3conn}
A simple $3$-connected graph without a $W_4$ minor is $K_4$.
\end{lemma}

\begin{proof}
Let $G$ be simple and $3$-connected. Then $|V(G)|\ge4$ and $G$ has minimum degree at least $3$; if $|V(G)|=4$, then $G=K_4$. Let $|V(G)|\ge5$. Every
$3$-connected simple graph other than $K_4$ has an edge whose contraction, followed by the deletion of parallel edges, leaves a $3$-connected graph
\cite[Lemma~3.2.1]{Die17}, \cite{Tut61}. Repeating this gives a $3$-connected simple minor $G_5$ of $G$ with five vertices. The minimum degree of $G_5$ is at least
$3$, so its complement is a matching with at most two edges. If the complement has two edges $13$ and $24$, then $G_5$ is $W_4$ with hub $5$ and rim $1234$.
Otherwise $G_5$ is $K_5$ or $K_5$ minus an edge, and both contain $W_4$ as a subgraph.
\end{proof}

\begin{lemma}\label{c:lem:minorsum}
Let $H$ be a simple $3$-connected graph.
\begin{enumerate}
\item[(a)] If $G=G_1\cup G_2$, where $G_1\cap G_2$ consists of an edge $f$ and its ends, and $H$ is a minor of $G$, then $H$ is a minor of $G_1$ or of $G_2$.
\item[(b)] If $G=G_1\cup G_2$ with $E(G_1)\cap E(G_2)=\emptyset$ and $|V(G_1)\cap V(G_2)|\le1$, and $H$ is a minor of $G$, then $H$ is a minor of $G_1$ or of $G_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x,y$ be the ends of $f$, $A_i=V(G_i)\setminus\{x,y\}$, and $(B_h)$ branch sets of $H$ in $G$. No edge joins $A_1$ and $A_2$. Let $S$ be the set of $h$
with $B_h\cap\{x,y\}\ne\emptyset$, so $|S|\le2$. For $h\notin S$, $B_h$ is connected in $G-\{x,y\}$, so it lies in $A_1$ or in $A_2$. The graph $H-S$ is connected
and nonempty, since $H$ is $3$-connected with at least four vertices, and an edge $hh'$ of $H-S$ requires an edge between $B_h$ and $B_{h'}$. Therefore all $B_h$
with $h\notin S$ lie in a common $A_i$, say $A_1$. Put $B'_h=B_h\cap V(G_1)$. For $h\in S$, $B'_h$ contains a vertex of $\{x,y\}$, and it is connected in $G_1$: a
path in $B_h$ between two vertices of $B'_h$ leaves $G_1$ only through $\{x,y\}\cap B_h$, and each excursion into $A_2$ can be removed if it returns to its
starting vertex or replaced by $f$ if it joins $x$ and $y$. Let $hh'$ be an edge of $H$. If $h\notin S$, an edge of $G$ joins $B_h\subseteq A_1$ to $B_{h'}$; it lies
in $G_1$, and its other end lies in $B'_{h'}$. If $h,h'\in S$, then $B_h$ and $B_{h'}$ contain one of $x,y$ each, and $f$ joins $B'_h$ and $B'_{h'}$. Therefore $(B'_h)$
are branch sets of $H$ in $G_1$.

(b) The same argument with $\{x,y\}$ replaced by $V(G_1)\cap V(G_2)$ applies. Now $|S|\le1$, and since $H-S$ is connected with at least three vertices, every
edge of $H$ meets $V(H)\setminus S$, so no edge between two branch sets that meet $V(G_1)\cap V(G_2)$ is needed.
\end{proof}

\begin{proposition}\label{c:prop:class}
For a simple $2$-connected graph $G$ the following are equivalent:
(a) $G$ has no $W_4$ minor;
(b) $G$ is a spanning subgraph of a simple graph that has a $K_4$-cycle decomposition.
Consequently a graph has no $W_4$ minor if and only if the simplification of each of its blocks with at least three vertices satisfies (b).
\end{proposition}

\begin{proof}
\emph{(a)$\Rightarrow$(b).} Induction on $|E(G)|$. If $G$ is $3$-connected, $G=K_4$ by Lemma~\ref{c:lem:3conn}. If $|V(G)|=3$, $G$ is a triangle. Otherwise $G$
has a separating set $\{x,y\}$. Let $C_1$ be a component of $G-\{x,y\}$ and $C_2$ the union of the others. For $i=1,2$ let $G_i$ consist of $C_i$, the vertices
$x,y$ and the edges with an end in $C_i$. Let $e_0$ be the edge $xy$ if it exists in $G$, and a new edge joining $x$ and $y$ otherwise, and put $G_i'=G_i+e_0$,
so that $G_1'\cap G_2'$ consists of $e_0$ and its ends. Since $G$ is $2$-connected, each component of $G-\{x,y\}$ has neighbours at $x$ and at $y$, so $G_i'$ is
$2$-connected: removing $x$ or $y$ leaves $C_i$ attached to the other one, and after removing a vertex $z$ of $C_i$ every other vertex of $C_i$ is joined to
$x$ or $y$ in $G_i-z$ by the initial segment of a path in $G-z$ to $C_{3-i}$, while $x,y$ are joined by $e_0$. Moreover $G_{3-i}$ contains a path from $x$ to $y$
with at least two edges and interior in $C_{3-i}$; contracting it to one edge and deleting the rest of $G_{3-i}$ shows that $G_i'$ is a minor of $G$, so it has
no $W_4$ minor, and $|E(G_i')|<|E(G)|$. By induction $G_i'$ is a spanning subgraph of a simple graph $G_i^+$ with a $K_4$-cycle decomposition
$(\mathcal T_i,(H^i_\mu))$, the added edges of $G_1^+$ and of $G_2^+$ being distinct. Then $G_1^+\cap G_2^+$ consists of $e_0$ and its ends, since a common
edge has both ends in $\{x,y\}$. Choose pieces $H^1_{\mu_1}$ and $H^2_{\mu_2}$ containing $e_0$ and join $\mathcal T_1$ and $\mathcal T_2$ by the edge $\mu_1\mu_2$.
(D2) holds for it, because $H^1_{\mu_1}\cap H^2_{\mu_2}\subseteq G_1^+\cap G_2^+$ and both pieces contain $e_0$. For (D3), let $\mu\in\mathcal T_1$, $\nu\in\mathcal T_2$
and $\lambda$ on the path between them. Each element of $H^1_\mu\cap H^2_\nu$ is one of $x,y,e_0$, and it lies in $H^1_\mu\cap H^1_{\mu_1}$ and in
$H^2_{\mu_2}\cap H^2_\nu$; by (D3) in $\mathcal T_1$ and in $\mathcal T_2$ it lies in $H_\lambda$. Thus $G$ is a spanning subgraph of $G_1^+\cup G_2^+$, which has a
$K_4$-cycle decomposition.

\emph{(b)$\Rightarrow$(a).} A minor of a subgraph is a minor, so it suffices to show that a graph with a $K_4$-cycle decomposition has no $W_4$ minor. We use
induction on the number of pieces. A cycle has no minor with a vertex of degree $3$, and $K_4$ has four vertices, so neither has a $W_4$ minor. With at least
two pieces, by Lemma~\ref{c:lem:split} the graph is $G_\mu\cup G_\nu$ with $G_\mu\cap G_\nu$ an edge with its ends, and Lemma~\ref{c:lem:minorsum}(a)
applies, since $W_4$ is simple and $3$-connected.

The last statement follows from Lemma~\ref{c:lem:minorsum}(b), by which a graph has a $W_4$ minor if and only if one of its blocks has one, since blocks with
at most two vertices have no $W_4$ minor and a graph and its simplification have the same simple minors.
\end{proof}

\subsection{Proofs of the theorems}\label{c:sec:proofs}

\begin{proof}[Proof of Theorem~\ref{c:thm:mtp2}]
Let $G$ have no $W_4$ minor. By Lemma~\ref{c:lem:moments}(c), applied repeatedly, it suffices to treat the simplification of $G$, which has the same simple
minors. By Lemma~\ref{c:lem:moments}(d) it suffices to treat its blocks. A block with at most two vertices has at most one edge, and its moment array
$n\mapsto1/(n+1)$, or the constant $1$, is MTP$_2$. A block $B$ with at least three vertices is $2$-connected and has no $W_4$ minor. By
Proposition~\ref{c:prop:class} it is a spanning subgraph of a simple graph $B^+$ with a $K_4$-cycle decomposition, $U_{B^+}$ is MTP$_2$ by
Theorem~\ref{c:thm:tree}, and so is $U_B$ by Lemma~\ref{c:lem:moments}(a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:thm:bridges}]
Let $\beta_1,\dots,\beta_r$ be the bridges of $\Gamma_0$ in $\Gamma$. They are edge-disjoint from each other and from $\Gamma_0$, two of them share only vertices
of attachment, every vertex of $\Gamma$ outside $V(\Gamma_0)$ lies in exactly one bridge, and every edge of $\Gamma$ lies in $\Gamma_0$ or in exactly one bridge.
Integrate the density $\prod_{e\in E(\Gamma)}W_e(s_e)$ over the spins of the vertices of $\beta_j$ outside $V(\Gamma_0)$, one bridge at a time. If $\beta_j$ has at
most one vertex of attachment, the result is a positive constant by rotation invariance. If it has two vertices of attachment $x_j,y_j$, the result is the
kernel of $\beta_j$ with terminals $x_j,y_j$, which lies in $\cP$ as a function of $\sigma_{x_j}\cdot\sigma_{y_j}$ by Proposition~\ref{c:prop:kernel}. Thus the
law of $(\sigma_x)_{x\in V(\Gamma_0)}$ under $\mu_{\Gamma,W}$ is $\mu_{\Gamma_0^+,W^+}$, where $W^+$ agrees with $W$ on $E(\Gamma_0)$ and is the kernel of $\beta_j$ on the
new edge of $\beta_j$. The observables $s_{ab}$ and $s_{cd}$ are functions of these spins. By Theorem~\ref{c:thm:mtp2}, $U_{\Gamma_0^+}$ is MTP$_2$, and
Lemma~\ref{c:lem:criterion} gives $\Cov(u_{ab},u_{cd})\ge0$. Since $s=2u-1$, the claim follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:thm:gen} and of Theorem~\ref{thm:C}]
Apply Theorem~\ref{c:thm:bridges} to $\Gamma=G\cup\{ab,cd\}$, with weight $1\in\cP$ on the added edges, and $\Gamma_0=\Gamma$. There are no bridges, so
$\Gamma_0^+=\Gamma$, and the added edges do not change $\mu_{G,W}$. Theorem~\ref{thm:C} is the case $W_e(t)=e^{J_et}$, $J_e\ge0$; for $a=b$ or $c=d$ the
covariance in \eqref{eq:G2} vanishes.
\end{proof}

\begin{corollary}\label{c:cor:monotone}
Let $G$ be a finite graph with couplings $J_e\ge0$, and let $a\ne b$ be vertices such that $G\cup\{ab\}$ has no $W_4$ minor. Then
$\langle\sigma_a\cdot\sigma_b\rangle_{G,J}$ is nondecreasing in each coupling $J_e$ on $[0,\infty)^E$.
\end{corollary}

\begin{proof}
For an edge $e$ with ends $c,d$, $G\cup\{ab,cd\}=G\cup\{ab\}$, and $\partial_{J_e}\langle\sigma_a\cdot\sigma_b\rangle=\Cov(\sigma_a\cdot\sigma_b,s_e)\ge0$ by
Theorem~\ref{c:thm:gen}.
\end{proof}

\subsection{Limits of the method}\label{c:sec:limits}
The proof needs total positivity of transfer densities across every piece between the two pairs. Already for $W_4$ this fails.

\begin{proposition}[$\dagger$]\label{c:prop:W4}
Let $W_4$ have hub $0$ and rim $1234$. Give the rim edges $12,23,34,41$ the multiplicities $2,3,2,3$, the spoke $02$ the multiplicity $0$ and the spoke $04$
the multiplicity $1$, and let $\varrho(x,y)$ be the transfer density of the spokes $(01,03)$. Then $\varrho$ is a polynomial of degree $5$ in $x$ and $4$ in $y$, with
\begin{gather*}
\varrho(0,y)=\tfrac{1}{252}-\tfrac{2}{315}y+\tfrac{1}{525}y^2+\tfrac{1}{1050}y^3-\tfrac{1}{2800}y^4,\\
\partial_x\varrho(0,y)=-\tfrac{1}{420}+\tfrac{29}{525}y-\tfrac{59}{700}y^2+\tfrac{13}{350}y^3-\tfrac{11}{2800}y^4 .
\end{gather*}
In particular $\varrho(0,1)=\frac{1}{8400}$ and $\partial_x\partial_y\log\varrho(0,1)=-8$, so $\varrho$ is not TP$_2$; for example
$\varrho(0,\frac{99}{100})\,\varrho(\frac{1}{100},1)-\varrho(0,1)\,\varrho(\frac{1}{100},\frac{99}{100})=-\frac{10524303486251}{30240000000000000000000000}$.
Likewise, with multiplicities $1$ and $4$ on the rim edges $23$ and $34$ and $4,4,0,2$ on the spokes $01,02,03,04$, the transfer density $\varrho'$ of the rim
edges $(12,41)$ has $\varrho'(0,1)=\frac{1}{69300}$ and $\partial_x\partial_y\log\varrho'(0,1)=-\frac{32}{3}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{c:lem:latitude} with $o=0$, $\varrho$ is a polynomial, obtained by integrating out the latitudes of the rim vertices $2$ and $4$. It is computed in
exact rational arithmetic in this way, and independently by inverting the moments $\iint x^iy^j\varrho=U_{W_4}(n+i\one_{01}+j\one_{03})$, $i,j\le5$, which
determine a polynomial of degree at most $5$ in each variable. From the displayed rows, $\partial_y\varrho(0,1)=-\frac{1}{900}$, $\partial_x\varrho(0,1)=\frac{1}{560}$
and $\partial_x\partial_y\varrho(0,1)=-\frac{37}{2100}$, so $\varrho\,\partial_x\partial_y\varrho-\partial_x\varrho\,\partial_y\varrho=-8\varrho^2<0$ at $(0,1)$. A positive TP$_2$
function of class $C^2$ on $(0,1)^2$ has $\partial_x\partial_y\log\varrho\ge0$, so by continuity $\varrho$ is not TP$_2$. The same two computations, with the rim
vertex $1$ frozen, give $\varrho'$.
\end{proof}

\noindent Therefore the argument of Lemma~\ref{c:lem:chain} cannot pass through a $W_4$ piece, between two spokes or between two adjacent rim edges. Whether $U_{W_4}$
itself is MTP$_2$ is open. A positive answer would give the inequality on $W_4$ for all weights in $\cP$, by Lemma~\ref{c:lem:criterion}, but by
Proposition~\ref{c:prop:W4} it would not by itself reach graphs in which a $W_4$ piece lies between the two pairs.

The transfer densities above are taken with monomial weights. For a triangle $xzy$ whose edge $zy$ carries a weight $g(u)=\sum_Mg_Mu^M$ in $\cP$, the proof of
Lemma~\ref{c:lem:cycle}(a) shows that the transfer density of $(xz,xy)$ is $\tau_g=\sum_Mg_M\tau_M$, and sums of TP$_2$ kernels need not be TP$_2$.

\begin{remark}[$\dagger$]\label{c:rem:general}
Let $g(u)=\sum_{m=0}^{40}(4u)^m/m!$, the truncation of $e^2e^{2t}$. Then
$\tau_g(\frac{97}{100},\frac{1}{100})\,\tau_g(\frac{99}{100},\frac{3}{100})-\tau_g(\frac{97}{100},\frac{3}{100})\,\tau_g(\frac{99}{100},\frac{1}{100})<0$, with
relative size $-2.66\times10^{-3}$, while the corresponding minors of every $\tau_M$ are nonnegative by Lemma~\ref{c:lem:tau}. The same holds for the
exponential weight $e^2e^{2t}$ itself: on $[0,1]^2$ we have $0\le\tau_M\le1$ and $\tau_g\ge g_0\tau_0=1$, and by hand estimates the omitted tail $\sum_{m>40}4^m/m!$ is below
$10^{-24}$, so the minor changes by less than $10^{-22}$, while its absolute value exceeds $2.6\times10^{-3}$.
\end{remark}

\noindent This negative minor is why Lemma~\ref{c:lem:hanging} expands every hanging part into monomials, and why Theorem~\ref{c:thm:tree} proves the MTP$_2$ property in all
coordinates rather than total positivity in the two observed ones. The argument uses the Hopf map $S^3\to S^2$ throughout, and it does not apply to other
values of $N$.

\section{Uniform coupling on $3\times n$ grids}

In this section all couplings equal $J$ and $N\in\{3,4\}$. We label the vertices of $P_3\times P_3$ by the hub $C$, the side midpoints $\mathrm N,\mathrm E,\mathrm S,\mathrm W$ and
the corners $\mathrm{NE},\mathrm{SE},\mathrm{SW},\mathrm{NW}$. The rim edges are $b_0=\mathrm S\,\mathrm{SE}$, $b_1=\mathrm{SE}\,\mathrm E$, $b_2=\mathrm E\,\mathrm{NE}$, $b_3=\mathrm{NE}\,\mathrm N$, $b_4=\mathrm N\,\mathrm{NW}$, $b_5=\mathrm{NW}\,\mathrm W$, $b_6=\mathrm W\,\mathrm{SW}$, $b_7=\mathrm{SW}\,\mathrm S$,
and the spokes are $\mathsf s_X=CX$ for $X\in\{\mathrm N,\mathrm E,\mathrm S,\mathrm W\}$.

\subsection{Mirror pairs}

\begin{lemma}\label{lem:RP}
Let $\theta$ be a reflection of the box $P_m\times P_n$ in a horizontal or vertical line, or, if $m=n$, in a diagonal, and let the couplings be
$\theta$-invariant. Then $\Cov(s_e,s_{\theta e})\ge0$ for every edge $e$, for every $N\ge1$.
\end{lemma}

\begin{proof}
If the reflection line passes through vertices, no edge joins the two open half-boxes. Split every edge that lies on the line into two copies with
half its coupling, one in each closed half; then the weight factorizes as $e^{H_+}\,\theta(e^{H_+})$ with
$H_+$ depending only on the spins in one closed half. Thus $\langle F\,\theta F\rangle\ge0$ for every function $F$ of those spins, which is
reflection positivity \cite{FILS78}. If the line passes between two rows, the crossing bonds have the form $J\sigma_x\cdot\sigma_{\theta x}$, and
reflection positivity holds by the standard expansion of $e^{J\sigma_x\cdot\sigma_{\theta x}}$ into products of components \cite{FILS78}.
Apply it to $F=s_e-\langle s_e\rangle$, using $\langle s_e\rangle=\langle s_{\theta e}\rangle$.
\end{proof}

\subsection{The corner identity}

\begin{lemma}\label{lem:corner}
Let $v$ be a vertex of degree two with neighbours $x,y$, and let $J_{vx}=J_{vy}$. Then $\Cov(s_{vx},F)=\Cov(s_{vy},F)$ for every bounded $F$
that does not depend on $\sigma_v$. This holds for every $N\ge2$ and every finite graph.
\end{lemma}

\begin{proof}
Given all spins except $\sigma_v$, the law of $\sigma_v$ has density $\propto\exp(J\sigma_v\cdot(\sigma_x+\sigma_y))$. The reflection of $\R^N$ that
exchanges $\sigma_x$ and $\sigma_y$ fixes $\sigma_x+\sigma_y$, so it preserves this law and exchanges $\sigma_v\cdot\sigma_x$ and $\sigma_v\cdot\sigma_y$.
It follows that $\E[s_{vx}\mid\sigma_{V\setminus v}]=\E[s_{vy}\mid\sigma_{V\setminus v}]$, and $\Cov(s_{vx},F)=\Cov(s_{vy},F)$.
\end{proof}

\subsection{The transfer operator}
Write a column of $P_3\times P_n$ as $(\sigma_T,\sigma_M,\sigma_B)$ and put $X=\sigma_T\cdot\sigma_M$, $Y=\sigma_M\cdot\sigma_B$.
Let $K_1=\sum_\ell k_\ell(J)\Pi_\ell$ be the bond operator of \eqref{eq:FH}, $K=K_1^{\otimes3}$ the three horizontal bonds between consecutive columns,
and $V$ multiplication by $e^{J(X+Y)}$. The operator $T=K^{1/2}VK^{1/2}$ is positive and trace class on $L^2(\omega^{\otimes3})$, and it preserves the
subspace $\mathcal H$ of functions invariant under the diagonal action of O($N$). This subspace has an orthonormal basis $e_s$ indexed by the admissible
label triples $s=(t,h,b)$ of the three horizontal bonds across a cut, with $e_s\in H_t\otimes H_h\otimes H_b$. In this basis
$T(s,s')=(k_sk_{s'})^{1/2}\langle e_s|e^{J(X+Y)}|e_{s'}\rangle$ with $k_s=k_tk_hk_b$, and the matrix elements are rational combinations of recoupling
coefficients. With $\mathbf b=K^{1/2}V\mathbf 1$,
\[
Z(P_3\times P_n)=\langle\mathbf b,\,T^{n-2}\mathbf b\rangle .
\]
A horizontal bond of row $\tau\in\{T,M,B\}$ at a cut acts by $R_\tau=\sum_cr_c(J)\Pi^{(\tau)}_c$, the diagonal multiplication by $r_c(J)$ on its label.
A vertical bond in a column replaces one factor $T$ by $T_X=K^{1/2}XVK^{1/2}$ or $T_Y=K^{1/2}YVK^{1/2}$.

Let $e$ lie to the left of $f$, with $m\ge0$ free transfer steps between them. For a horizontal edge $e$ of row $\tau$ at distance $i$ from the left end put
$L^1=T^i\mathbf b$ and $L^E=R_\tau T^i\mathbf b$. For a vertical edge in column $j$ put $L^1=T^j\mathbf b$ and $L^E=T_XT^{j-1}\mathbf b$ (or $T_Y$). Define $R^1,R^E$ for $f$ in
the mirror way. Then $Z\langle s_es_f\rangle=\langle L^E,T^mR^E\rangle$, and the covariance is a $2\times2$ determinant:
\[
\Cov(s_e,s_f)\,Z^2=\langle L^E,T^mR^E\rangle\langle L^1,T^mR^1\rangle-\langle L^E,T^mR^1\rangle\langle L^1,T^mR^E\rangle .
\]
Let $\lambda_1>\lambda_2\ge\lambda_3\ge\dots\ge0$ be the eigenvalues of $T$ on $\mathcal H$ and $\varphi_l$ unit eigenvectors, with $\varphi_1$ positive.
Put $u^X_l=\langle\varphi_l,L^X\rangle$ and
\[
\varepsilon_L=\frac{L^1-u^1_1\varphi_1}{u^1_1},\qquad c_e=\frac{u^E_1}{u^1_1},\qquad \tilde u=\frac{L^E-c_eL^1}{u^1_1},\qquad \hat a_l=\langle\varphi_l,\tilde u\rangle ,
\]
so that $\tilde u\perp\varphi_1$. Define $\varepsilon_R$, $\tilde v$ and $\hat b_l$ on the right in the same way. The reflection of the column that exchanges top and bottom
commutes with $T$, and each eigenvector is even or odd under it.

\begin{lemma}\label{lem:modes}
With $\mathcal N=Z/(u^1_1v^1_1\lambda_1^m)>0$,
\begin{equation}\label{eq:modes}
\begin{split}
\Cov(s_e,s_f)\,\mathcal N^2&=\sum_{l\ge2}\Big(\frac{\lambda_l}{\lambda_1}\Big)^m\hat a_l\hat b_l+R_{CE},\\
R_{CE}&=\sum_{2\le k<l}\Big(\frac{\lambda_k\lambda_l}{\lambda_1^2}\Big)^m(\hat a_k\varepsilon_{L,l}-\hat a_l\varepsilon_{L,k})(\hat b_k\varepsilon_{R,l}-\hat b_l\varepsilon_{R,k}),
\end{split}
\end{equation}
where $\varepsilon_{L,k}=\langle\varphi_k,\varepsilon_L\rangle$. Moreover $|R_{CE}|\le(\lambda_2/\lambda_1)^{2m}\|\tilde u\|\,\|\varepsilon_L\|\,\|\tilde v\|\,\|\varepsilon_R\|$.
\end{lemma}

\begin{proof}
Expand the determinant by the Cauchy--Binet formula:
\[
\Cov(s_e,s_f)Z^2=\sum_{k<l}(\lambda_k\lambda_l)^m(u^E_ku^1_l-u^E_lu^1_k)(v^E_kv^1_l-v^E_lv^1_k).
\]
Insert $u^E_1=c_eu^1_1$, $u^E_l=u^1_1\hat a_l+c_eu^1_l$ and $u^1_l=u^1_1\varepsilon_{L,l}$ for $l\ge2$, and the same on the right. The terms with $k=1$ give the sum,
and those with $k\ge2$ give $R_{CE}$. The bound follows from the Cauchy--Schwarz inequality.
\end{proof}

\noindent The vectors $\tilde u$ and $\varepsilon_L$ depend only on the type of $e$ (horizontal $t,h,bb$ in the top, middle or bottom row; vertical $a$ between top and
middle, $b$ between middle and bottom) and on its distance $i\ge0$ to the left end. As the distance grows they converge geometrically, with
$\|\varepsilon(i)\|\le(\lambda_2/\lambda_1)^i\|\varepsilon(0)\|$. By the mirror symmetry of the grid, $\tilde v$, $\varepsilon_R$ and $\hat b_l$ are the same
functions of the type of $f$ and its distance to the right end. Top types are $t,a$, bottom types are $bb,b$, and $h$ is neither. A pair of edges is
top--bottom if one of them has a top type and the other a bottom type.

\begin{theorem}\label{thm:criterion}
Fix $J>0$ and an integer $m_0\ge0$. Here a pair consists of a left edge $e$ and a right edge $f$, each of any type and at any distance $i\ge0$ from its
end, with $m\ge0$ free transfer steps between them. For a pair put $p_l=\hat a_l\hat b_l$ ($l=2,3,4$), which does not depend on $m$, and for a
top--bottom pair put $d=-p_3$ and $F(0)=p_2+p_4-d$.
Let $Q_5$ be the spectral projection onto $\mathrm{span}\{\varphi_l:l\ge5\}$. Suppose that:
\begin{enumerate}
\item[(C1)] $\lambda_1>\lambda_2>\lambda_3>\lambda_4>\lambda_5$, and $\varphi_3$ is odd under the top--bottom reflection.
\item[(C2)] $\lambda_2+\lambda_4-2\lambda_3>0$.
\item[(C3)] With suitable signs of $\varphi_2,\varphi_3,\varphi_4$, for every type and every distance: $\hat a_2>0$ and $\hat a_4>0$; $\hat a_3>0$ for
top types, $\hat a_3<0$ for bottom types, and $\hat a_3=0$ for $h$.
\item[(C4)] For every top--bottom pair, $p_2\ge p_4$ and $F(0)>0$.
\item[(C5)] For every pair with $m\ge m_0$,
\[
B(m)>(\lambda_5/\lambda_1)^m\|Q_5\tilde u\|\,\|Q_5\tilde v\|+(\lambda_2/\lambda_1)^{2m}\|\tilde u\|\,\|\varepsilon_L\|\,\|\tilde v\|\,\|\varepsilon_R\|,
\]
where $B(m)=(\lambda_3/\lambda_1)^mF(0)$ for top--bottom pairs and $B(m)=(\lambda_4/\lambda_1)^m(p_2+p_4)$ otherwise.
\item[(C6)] For every pair with $m<m_0$, the determinant above is positive:
\[
\langle L^E,T^mR^E\rangle\langle L^1,T^mR^1\rangle-\langle L^E,T^mR^1\rangle\langle L^1,T^mR^E\rangle>0 .
\]
\item[(C7)] For every interior column,
\[
\langle L_0,T_{XY}R_0\rangle\langle L_0,TR_0\rangle-\langle L_0,T_XR_0\rangle\langle L_0,T_YR_0\rangle>0,
\]
where $T_{XY}=K^{1/2}XYVK^{1/2}$ and $L_0,R_0$ are the plain vectors on the two sides of the column.
\end{enumerate}
Then $\Cov(s_e,s_f)>0$ for every pair of distinct edges of every grid $P_3\times P_n$ with $n\ge2$, at this $J$.
\end{theorem}

\begin{proof}
Pairs of the two vertical edges of an interior column are covered by (C7), whose left side is $\Cov(s_a,s_b)$ times $\langle L_0,TR_0\rangle^2$. A
vertical corner edge is in series with a horizontal corner edge, and Lemma~\ref{lem:corner} replaces it by that edge; in an end column this is done for both
vertical edges. For the two edges at the same corner, Lemma~\ref{lem:cut2} gives the variance of $r_c(J)$ under the law of their common label, which is
nonnegative and charges the labels $0$ and $1$ (Corollary~\ref{cor:cornerN3}, at $N=3$ and $N=4$), so their covariance is positive. The hypothesis of
Corollary~\ref{cor:cornerN3} holds: the two neighbours of a corner $v$ are joined in $G-v$ by the path of length two through the middle vertex of the
adjacent column, and its couplings equal $J>0$. All other pairs are
covered by Lemma~\ref{lem:modes}, where same-cut pairs have $m=0$. If $m<m_0$, the left side of (C6) is $\Cov(s_e,s_f)Z^2$, which is therefore
positive. Let $m\ge m_0$, and write the sum in \eqref{eq:modes} as $S_{cl}+S_\infty$ with $S_{cl}$ the terms $l=2,3,4$.
Since $0\le\lambda_l\le\lambda_5$ for $l\ge5$, the Cauchy--Schwarz inequality gives $|S_\infty|\le(\lambda_5/\lambda_1)^m\|Q_5\tilde u\|\,\|Q_5\tilde v\|$.
If the pair is not top--bottom, (C3) gives $p_2,p_4>0$ and $p_3\ge0$, so $S_{cl}\ge(\lambda_4/\lambda_1)^m(p_2+p_4)$.
If it is top--bottom, $S_{cl}=(\lambda_3/\lambda_1)^mF(m)$ with $F(m)=p_2(1+x)^m+p_4(1-y)^m-d$, $x=\lambda_2/\lambda_3-1$ and $y=1-\lambda_4/\lambda_3\in[0,1)$.
Bernoulli's inequality gives $F(m)-F(0)\ge m(p_2x-p_4y)$, and
$p_2x-p_4y=\big[(p_2-p_4)(\lambda_2-\lambda_3)+p_4(\lambda_2+\lambda_4-2\lambda_3)\big]/\lambda_3\ge0$ by (C2) and (C4). In both cases the right side of \eqref{eq:modes} is positive by (C5).
\end{proof}

\begin{theorem}[weak coupling, $\dagger$]\label{thm:weak}
For $N\in\{3,4\}$, $0<J\le1/100$ and $n\ge3$, $\Cov(s_e,s_f)>0$ for every pair of distinct edges of $P_3\times P_n$.
\end{theorem}

\noindent The proof is in Appendix~\ref{app:weak}. It verifies the conclusion of Theorem~\ref{thm:criterion} with explicit constants. The step marked $\dagger$ is
a certified enclosure of the eigen-data of an explicit $4\times4$ matrix, uniformly in $J\in(0,1/100]$.

\begin{theorem}[$\dagger$]\label{thm:stripcover}
For every $J\in[0.0099,20.064]$ at $N=4$ and every $J\in[0.0099,20.070]$ at $N=3$, the hypotheses of Theorem~\ref{thm:criterion} hold with $m_0=0$ or $m_0=1$.
\end{theorem}

\begin{proof}
The interval is covered by closed subintervals with overlapping ends. On each subinterval the matrix of $T$ on the labels up to a cutoff is enclosed by a
Taylor model in $J$ with ball-arithmetic coefficients and a rigorous remainder. Eigenvalues and eigenvectors are enclosed by residual bounds together with
the Weyl and Davis--Kahan inequalities. The labels above the cutoff enter through a Schur complement, whose norm is bounded through the tail
$\sum_{a>L}(a+1)^2k_a$ of the character expansion and, at larger $J$, through a weighted vector bound of Combes--Thomas type. The conditions are
checked on classes: a class is a type with a distance up to a fixed depth, and one deep class per type encloses all larger distances, through the
geometric convergence of the insertion vectors. On each subinterval an integer $m_0\in\{0,1\}$ is fixed. The inequalities (C1)--(C5) and (C7) are
then checked with a positive margin on the whole subinterval, for every class and, in (C5), for every $m\ge m_0$. Condition (C6) is a direct
evaluation: where $m_0=1$, the determinant at $m=0$ is enclosed from the enclosures of $L^E,L^1,R^E,R^1$ and shown to be positive for every pair of
classes. This is needed on the subintervals where (C5) cannot be certified at $m=0$; elsewhere $m_0=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(ii)]
The ranges $(0,1/100]$ and $[0.0099,20]$ are covered by Theorems~\ref{thm:weak} and~\ref{thm:stripcover}.
\end{proof}

\subsection{The $3\times3$ grid at strong coupling}
The dihedral group of the square acts on the $66$ pairs of edges of $P_3\times P_3$, and the covariance is constant on each orbit.

\begin{proposition}\label{prop:orbits}
For every $J\ge0$ and $N\in\{3,4\}$, $\Cov(s_e,s_f)\ge0$ for every pair of edges outside the orbits of $(b_0,\mathsf s_{\mathrm N})$ and $(b_0,\mathsf s_{\mathrm W})$, and these two orbits
have the common covariance $\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})$.
\end{proposition}

\begin{proof}
Pairs sharing a vertex are covered by Theorem~\ref{thm:shared}: the orbits of $(b_0,b_7)$, $(b_0,b_1)$, $(b_0,\mathsf s_{\mathrm S})$, $(\mathsf s_{\mathrm N},\mathsf s_{\mathrm S})$ and $(\mathsf s_{\mathrm N},\mathsf s_{\mathrm E})$.
The orbits of $(b_0,b_3)$ and $(b_0,b_5)$ consist of mirror pairs for a side reflection and for a diagonal reflection, and Lemma~\ref{lem:RP} applies to them.
The corners have degree two, and by Lemma~\ref{lem:corner} the remaining orbits are identified with covered ones.
At $\mathrm{NE}$ it gives $\Cov(s_{b_0},s_{b_2})=\Cov(s_{b_0},s_{b_3})$. At $\mathrm{NW}$ it gives $\Cov(s_{b_0},s_{b_4})=\Cov(s_{b_0},s_{b_5})$.
At $\mathrm{SE}$, with $F=s_{\mathsf s_{\mathrm E}}$, it gives $\Cov(s_{b_0},s_{\mathsf s_{\mathrm E}})=\Cov(s_{b_1},s_{\mathsf s_{\mathrm E}})$, a pair sharing a vertex.
Finally, at $\mathrm{SE}$ with $F=s_{\mathsf s_{\mathrm N}}$, $\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})=\Cov(s_{b_1},s_{\mathsf s_{\mathrm N}})$, and the reflection in the diagonal through $\mathrm{NW}$, $C$ and $\mathrm{SE}$ maps
$(b_1,\mathsf s_{\mathrm N})$ to $(b_0,\mathsf s_{\mathrm W})$.
\end{proof}

\noindent We now describe the representation in which the remaining covariance is certified. Fix the hub spin $\sigma_C=e$ and decompose
$L^2(S^{N-1})$ under the stabilizer of $e$: the degree-$l$ harmonics split into sectors $m=0,\dots,l$, each sector carrying an irreducible
representation of dimension $D_m$ of the stabilizer, once. Multiplication by a function of $\sigma\cdot e$ acts in sector $m$ by a function of the
Jacobi matrix $\Jac^{(m)}$ of the weight $(1-u^2)^{m+\lambda-1/2}$, and a zonal operator $\sum_lw_l\Pi_l$ acts by $\mathrm{diag}(w_l)_{l\ge m}$.

\begin{lemma}[hub trace]\label{lem:hub}
For couplings $\beta_e\ge0$ on $P_3\times P_3$ and $N\ge3$,
\[
Z=\sum_{m\ge0}D_m\,\tr_{\ell^2(l\ge m)}\big[M_{\mathrm N}W_{\mathrm{NE}}M_{\mathrm E}W_{\mathrm{SE}}M_{\mathrm S}W_{\mathrm{SW}}M_{\mathrm W}W_{\mathrm{NW}}\big],
\]
with $M_X=\exp(\beta_{CX}\Jac^{(m)})$ for each side $X$ and, for each corner $c$ with sides $X,Y$,
\[
W_c=\mathrm{diag}\big(k_l(\beta_{cX})k_l(\beta_{cY})\big)_{l\ge m}.
\]
The series converges absolutely, and every entry of every factor is nonnegative.
\end{lemma}

\begin{proof}
Integrating a corner spin with \eqref{eq:FH} and \eqref{eq:proj} gives the zonal kernel $\sum_lk_l(\beta_{cX})k_l(\beta_{cY})\Pi_l$ between its two sides.
The remaining integral over the four side spins is the trace of a product of multiplication operators and zonal operators, and each factor commutes
with the stabilizer of $e$. By Schur's lemma the trace splits by sectors.
\end{proof}

\noindent Differentiating term by term inserts $\mathrm{diag}(r_l)$ at a corner for a rim edge and $\Jac^{(m)}$ next to $M_X$ for a spoke. At uniform
coupling, with $V=\exp(\beta\Jac^{(m)})\,\mathrm{diag}(k_l^2)$, the pair $(b_0,\mathsf s_{\mathrm N})$ corresponds to the cyclic trace $\tr(V_cVV_sV)$ with one corner
insertion and one spoke insertion three slots apart. Positivity of $\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})$ is equivalent to positivity of
$N_\tau=Z_\tau^0Z-Z_e^0Z_f^0$, where the superscript $0$ denotes insertions centred by arbitrary constants. No division is needed.

\begin{theorem}[$\dagger$]\label{thm:hubcover}
For $N\in\{3,4\}$ and every $J=\beta\in[20,100.68]$, $\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})>0$ on $P_3\times P_3$.
\end{theorem}

\begin{proof}
The interval is covered by closed subintervals. On each, the sector traces of Lemma~\ref{lem:hub} are enclosed by Taylor models in $\beta$. The sectors and labels beyond
explicit cutoffs are bounded by tail lemmas for the powers of $\Jac^{(m)}$ and for the diagonals $k_l$, and the sign of $N_\tau$ is certified with a
positive margin.
\end{proof}

\begin{lemma}[strong coupling, $\dagger$]\label{lem:LBu}
On $P_3\times P_3$, $J^2\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})\ge2.24\cdot10^{-4}$ for every $J\ge80$ at $N=3$, and $J^2\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})\ge4.63\cdot10^{-4}$ for every
$J\ge100$ at $N=4$.
\end{lemma}

\begin{proof}
Put $\xi_e=J(1-s_e)$. Then $J^2\Cov(s_e,s_f)=\Cov(\xi_e,\xi_f)$, which is a rational function of the four expectations $\E[1],\E[\xi_e],\E[\xi_f]$ and
$\E[\xi_e\xi_f]$ relative to a common normalisation. Each is expanded in $t=1/J$ to fourth order in a chart around the aligned configurations. The
coefficients are exact rationals, obtained from Gaussian moments. The remainders are bounded by explicit functions of $J$: a Taylor remainder on
balls of fixed radii, Chernoff bounds for the tails, and bounds for the annulus and far regions. With the radii fixed, each bound is nonincreasing in
$J$, so its value at $J_1$ bounds it for all $J\ge J_1$. The polynomial main part is enclosed on $t\in[0,1/J_1]$ by subdivision, which gives the
lower bound uniformly in $J\ge J_1$. As $J\to\infty$, $J^2\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})$ tends to $1/576$ at $N=3$ and to $1/384$ at $N=4$.
\end{proof}

\begin{proof}[Proof of part~(a) of Theorem~\ref{thm:Dparts}, which is stated in Section~\ref{sec:ts}]
At $J=0$, $\Cov(s_e,s_f)=0$ for $e\ne f$. Pairs with a common vertex have $\Cov(s_e,s_f)\ge0$ at every $J$ by Theorem~\ref{thm:shared}. For the
other pairs and $0<J\le20$, Theorem~\ref{thm:D}(ii) with $n=3$ applies. For $J\ge20$, Proposition~\ref{prop:orbits} reduces the claim to
$\Cov(s_{b_0},s_{\mathsf s_{\mathrm N}})\ge0$, which Theorem~\ref{thm:hubcover} gives on $[20,100.68]$ and Lemma~\ref{lem:LBu} for $J\ge80$ at $N=3$ and $J\ge100$ at $N=4$.
\end{proof}

\subsection{Strips for $20\le J\le300$}\label{sec:rh}

In this subsection $N\in\{3,4\}$ and all couplings of $P_3\times P_n$ equal $J$. We write $\sigma_1,\sigma_2,\sigma_3$ for the top, middle and bottom
spins of a column. The horizontal edges of the three rows have the types th, mh and bh, and the vertical edges the types tv (rows $1,2$) and bv
(rows $2,3$). We prove $\Cov(s_e,s_f)>0$ for $20\le J\le300$ ($20\le J\le350$ when $N=4$), every $n\ge4$ and every pair of distinct edges other than the two vertical edges of the same
column (Theorem~\ref{thm:rhcover}). As in Section~6.3 the covariance is a $2\times2$ determinant of matrix elements of a transfer operator. Here the
operator is written in the hub frame of each column, whose axis is the middle spin, and the determinant is read as a matrix element of the second
exterior power of the operator. Pairs less than two transfer steps apart are evaluated directly. For all other pairs the leading modes of the exterior
power decide the sign, uniformly in the distance between the edges and in their distances to the ends.

\paragraph{The column transfer.}
Let $\mathcal H$ be the space of O($N$)-invariant functions in $L^2(\omega^{\otimes3})$, put $u_1=\sigma_1\cdot\sigma_2$ and $u_3=\sigma_2\cdot\sigma_3$,
let $V$ be multiplication by $e^{J(u_1+u_3)}$, and let $K$ be the integral operator with kernel $\prod_{r=1}^3e^{J\sigma_r\cdot\sigma_r'}$. Then
$T_0=V^{1/2}KV^{1/2}$ is compact, self-adjoint and positive on $\mathcal H$, and $Z(P_3\times P_n)=\langle v,T_0^{n-1}v\rangle$ with $v=V^{1/2}\one$. It
has the same nonzero eigenvalues as the operator $T$ of Section~6.3. A horizontal edge of row $r$ between the columns $c$ and $c+1$ replaces the $c$-th
factor $K$ by its derivative $K_r$ in the coupling of row $r$. A vertical edge of column $c$ inserts multiplication by $s_e$ between the two factors
$V^{1/2}$ of column $c$, and two edges in the same slot insert the product of their insertions.

\paragraph{The hub frame.}
Fix $\sigma_2=e$. As in Section~6.4, the harmonics of degree $l$ in $\sigma_1$ split under the stabilizer O($N-1$) of $e$ into sectors $m=0,\dots,l$, and
those of sector $m$ are $f_{l,m}(u_1)Y_{m,j}(\omega_1)$, $1\le j\le D_m$, where $\omega_1$ is the direction of the part of $\sigma_1$ orthogonal to $e$
and the $Y_{m,j}$ are an orthonormal basis of the sector. For $N-1\in\{2,3\}$ every sector is absolutely irreducible, so by Schur's lemma an invariant
function of $(\sigma_1,\sigma_3)$ pairs equal sectors of $\sigma_1$ and $\sigma_3$ through the canonical pairing. Therefore $\mathcal H$ has the orthonormal
basis
\[
\Phi_{l_1l_3m}=D_m^{-1/2}\sum_{j=1}^{D_m}f_{l_1,m}(u_1)Y_{m,j}(\omega_1)\,f_{l_3,m}(u_3)Y_{m,j}(\omega_3),
\]
with $0\le m\le\min(l_1,l_3)$, and multiplication by $u_1$ (by $u_3$) acts in sector $m$ as $\Jac^{(m)}$ on the label $l_1$ (on $l_3$).

\begin{lemma}\label{lem:rhframe}
Let $l_1,l_3\ge0$, $s=\min(l_1,l_3)+1$ and $\mathcal H_{l_1l_3}=\mathrm{span}\{\Phi_{l_1l_3m}:0\le m<s\}$.
\begin{enumerate}
\item[(i)] The Laplacian $\Delta_2$ in $\sigma_2$ preserves $\mathcal H_{l_1l_3}$, and $-\Delta_2$ acts there by the tridiagonal matrix $C=C^{(l_1,l_3)}$
with, for $N=3$,
\begin{gather*}
C_{mm}=l_1(l_1+1)+l_3(l_3+1)-2m^2,\\
C_{m,m+1}=-\sqrt{(l_1-m)(l_1+m+1)(l_3-m)(l_3+m+1)},
\end{gather*}
the off-diagonal entry multiplied by $\sqrt2$ when $m=0$, and, for $N=4$,
\begin{gather*}
C_{mm}=l_1(l_1+2)+l_3(l_3+2)-2m(m+1),\\
C_{m,m+1}=-2(m+1)\sqrt{\frac{((l_1+1)^2-(m+1)^2)\,((l_3+1)^2-(m+1)^2)}{(2m+1)(2m+3)}}.
\end{gather*}
\item[(ii)] The off-diagonal entries are nonzero, and the eigenvalues of $C$ are $l_2(l_2+N-2)$ for $l_2=|l_1-l_3|+2j$, $0\le j<s$, each simple.
\item[(iii)] Let $Q=Q^{(l_1,l_3)}$ be the orthogonal matrix of unit eigenvectors of $C$, with columns labelled by $l_2$ and $Q^{(l_3,l_1)}:=Q^{(l_1,l_3)}$.
The product singlets $\Psi_{l_1l_2l_3}=\sum_mQ_{m,l_2}\Phi_{l_1l_3m}$ form an orthonormal basis of $\mathcal H$, and
\[
K\Psi_{l_1l_2l_3}=k_{l_1}k_{l_2}k_{l_3}\Psi_{l_1l_2l_3},\qquad K_r\Psi_{l_1l_2l_3}=r_{l_r}k_{l_1}k_{l_2}k_{l_3}\Psi_{l_1l_2l_3},
\]
with $k_l=k_l(J)$ as in \eqref{eq:FH}, $r_l=\partial_J\log k_l(J)$ and $l_r$ the label of row $r$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take $e=e_N$ and write $L^{(i)}_{ab}$ for the generators of rotations of $\sigma_i$ and $B^{(i)}_a=L^{(i)}_{aN}$. On $\mathcal H$,
$L^{(1)}+L^{(2)}+L^{(3)}=0$, so $(L^{(2)}_{ab})^2=(L^{(1)}_{ab}+L^{(3)}_{ab})^2$ there, and
\[
-\Delta_2=-\Delta_1-\Delta_3-2\sum_{a<b<N}L^{(1)}_{ab}L^{(3)}_{ab}-2\sum_{a<N}B^{(1)}_aB^{(3)}_a .
\]
In sector $m$, $\sum_{a<b<N}L^{(1)}_{ab}L^{(3)}_{ab}=m(m+N-3)$, which gives the diagonal. The last sum maps sector $m$ to the sectors $m\pm1$. Write
$f_{l,m}(u)=c_{l,m}(1-u^2)^{m/2}p^{(m)}_{l-m}(u)$ with $c_{l,m}>0$ and $p^{(m)}_n$ orthonormal for the weight $(1-u^2)^{m+\lambda-1/2}$. The component in
sector $m+1$ comes from the three-term rule $tP_m=\alpha'_mP_{m+1}+\gamma'_mP_{m-1}$ of the zonal polynomials of $S^{N-2}$ and from the ladder
$(p^{(m)}_n)'=\kappa\,p^{(m+1)}_{n-1}$, $\kappa>0$, whose size is fixed by the Sturm--Liouville identity of the Gegenbauer equation. This gives
$C_{m,m+1}=-2\alpha'_m\sqrt{D_m/D_{m+1}}\,\rho_{l_1,m}\rho_{l_3,m}$ with $\rho_{l,m}^2=(l-m)(l+m+N-2)$, which are the stated entries. For $m<s-1$ they
are nonzero, so $C$ is an unreduced Jacobi matrix with $s$ simple eigenvalues. Each eigenvalue is $l_2(l_2+N-2)$ for a degree $l_2$ in $\sigma_2$ that
carries an invariant of $H_{l_1}\otimes H_{l_2}\otimes H_{l_3}$. Such an $l_2$ satisfies $l_2\le l_1+l_3$, because $\Phi_{l_1l_3m}$ is a polynomial of
degree $l_1+l_3$ in $\sigma_2$, and by symmetry in the three variables also $l_1\le l_2+l_3$ and $l_3\le l_1+l_2$; and $l_1+l_2+l_3$ is even, because
$-1\in\mathrm O(N)$ acts on $H_l$ by $(-1)^l$. There are exactly $s$ such $l_2$, so each occurs once. For (iii), \eqref{eq:FH} and \eqref{eq:proj} give
$K=k(\Delta_1)k(\Delta_2)k(\Delta_3)$ with $k(-l(l+N-2))=k_l$, and $\Delta_2$ commutes with $\Delta_1$, $\Delta_3$ and O($N$); $K_r$ replaces the
factor $k_{l_r}$ of row $r$ by $\partial_Jk_{l_r}$.
\end{proof}

\noindent The sign of the off-diagonal entries does not depend on choices of sign inside a sector. Computations may use the basis $(-1)^m\Phi_{l_1l_3m}$,
in which these entries are positive; this changes $Q$ by a diagonal of signs and none of the quantities below. For $s\ge2$ a column $Q_{\cdot,l_2}$, with
its sign fixed by $\langle Q_{\cdot,l_2},U\rangle>0$ and the same sign used for $(l_3,l_1)$, is enclosed from a computed vector $U$ by
$\|Q_{\cdot,l_2}-U\|\le\sqrt2\,\|CU-\mu U\|/(g\|U\|)+|\|U\|-1|$, with $\mu=l_2(l_2+N-2)$ and $g\ge4|l_1-l_3|+2N$ its distance to the other eigenvalues;
for $s=1$, $Q=(1)$.

\paragraph{Frames and truncation.}
Put $\hat k_l=c\,k_l$ with a single constant $c>0$ for all $l$, $\tilde E_m=e^{J(\Jac^{(m)}-1)}$, $\hat E=\bigoplus_m\tilde E_m^{1/2}\otimes\tilde E_m^{1/2}$ (on
the labels $l_1$ and $l_3$), $\mathsf D=\mathrm{diag}(\hat k_{l_1}\hat k_{l_2}\hat k_{l_3})$ on the product singlets and $H=Q\mathsf DQ^\top$. Since
$\hat E=e^{-J}V^{1/2}$ and $H$ is a positive multiple of $K$, the operator $T=\hat EH\hat E$ is a positive multiple of $T_0$. With $S=H^{1/2}\hat E$ we
have $T=S^*S$, and we work mostly with $\tilde T=SS^*$, which has the same nonzero eigenvalues. For a cutoff $L$ let $H_L$ be the part of $H$ on the
blocks with $\max(l_1,l_3)\le L$, $S_L=H_L^{1/2}\hat E$, $T_L=S_L^*S_L$, and let
\[
\hat T=\mathsf D^{1/2}Q^\top GQ\,\mathsf D^{1/2},\qquad G=\bigoplus_m(\tilde E_m)_{[m,L]}\otimes(\tilde E_m)_{[m,L]},
\]
on the product singlets with $\max(l_1,l_3)\le L$, where $(\cdot)_{[m,L]}$ is the compression to the labels $m\le l\le L$. A horizontal edge $e$ of row
$r$ acts by $R_e=\mathrm{diag}(r_{l_r})$ on the product singlets. A vertical edge acts by $U_e$, multiplication by $u_1$ (tv) or by $u_3$ (bv); we put
$\tilde T_e=SU_eS^*$ and $\hat T_e=\mathsf D^{1/2}Q^\top G_eQ\,\mathsf D^{1/2}$, where $G_e=\bigoplus_m(\Jac^{(m)}\tilde E_m)_{[m,L]}\otimes(\tilde E_m)_{[m,L]}$
for tv and the two factors are exchanged for bv. The reflection $\rho$ that exchanges $\sigma_1$ and $\sigma_3$ acts by $\rho\Psi_{l_1l_2l_3}=\Psi_{l_3l_2l_1}$;
we write $\pm$ for its two eigenspaces, the parity classes.

\begin{lemma}\label{lem:rhtrunc}
\begin{enumerate}
\item[(i)] $\|T-T_L\|\le\varepsilon_T:=\hat k_{L+1}\hat k_0^2$.
\item[(ii)] $T_L$ and $\hat T$ have the same nonzero eigenvalues, with multiplicities. If $\chi$ (written in the product singlets) is a unit eigenvector
of $\hat T$ with eigenvalue $\nu>0$, then $S_L^*\chi/\sqrt\nu$ is a unit eigenvector of $T_L$. In the same coordinates $S_LU_eS_L^*$ is $\hat T_e$.
\item[(iii)] $T$, $T_L$ and $\hat T$ are positive and commute with $\rho$, and in each parity class the $k$-th eigenvalues satisfy
$|\lambda_k^\pm(T)-\lambda_k^\pm(\hat T)|\le\varepsilon_T$, where $\lambda_k^\pm(\hat T)=0$ beyond the rank.
\item[(iv)] Let $g$ be the distance from an eigenvalue of $T_L$ to the other eigenvalues of $T_L$ in its parity class, zero included. If $g>2\varepsilon_T$,
then $T$ has exactly one eigenvalue of that parity class within $\varepsilon_T$ of it, and the unit eigenvectors, with signs aligned, differ by at most
$\sqrt2\,\varepsilon_T/(g-\varepsilon_T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The coefficients $\hat k_l$ decrease in $l$, since $k_{l+1}/k_l=I_{l+\lambda+1}(J)/I_{l+\lambda}(J)<1$ \cite[(16)]{Am74}. The part of $H$ on the blocks
with $\max(l_1,l_3)\ge L+1$ is positive, with norm at most $\hat k_{L+1}\hat k_0^2$, and $\|\hat E\|\le1$ because $\|\Jac^{(m)}\|\le1$; this gives (i). For
(ii), $S_LS_L^*=H_L^{1/2}P_L\tilde EP_LH_L^{1/2}$, where $\tilde E=\hat E^2$ and $P_L$ projects onto the labels $l_1,l_3\le L$; so $P_L\tilde EP_L$ is the direct
sum of the compressions, and conjugation by $Q$ gives $\hat T$. The same computation with $U_e\tilde E$ in place of $\tilde E$ gives $\hat T_e$: it is the
compression of the product $\Jac^{(m)}\tilde E_m$, not the product of compressions. For (iii), $\hat E$, $H$ and $H_L$ commute with $\rho$, because
$\mathsf D$ is symmetric in $l_1$ and $l_3$ and $Q^{(l_3,l_1)}=Q^{(l_1,l_3)}$, and Weyl's inequality applies in each parity class. For (iv), the eigenvalue $\nu$ of $T$ is isolated by Weyl's inequality.
 If $\psi$ and $\psi^L$ are the eigenvectors and $P_\perp$ projects off $\psi^L$ inside the parity class, then
$(T_L-\nu)P_\perp\psi=-P_\perp(T-T_L)\psi$, and every other eigenvalue of $T_L$ in the parity class is at distance at least $g-\varepsilon_T$ from $\nu$, so
$\sin\angle(\psi,\psi^L)\le\varepsilon_T/(g-\varepsilon_T)$ and $\|\psi-\psi^L\|\le\sqrt2\sin\angle(\psi,\psi^L)$.
\end{proof}

\noindent The truncation thus enters once, through $\varepsilon_T$, in the frame of $T$, where it is linear, while $\hat T$ and $\hat T_e$ need only the
compressions of $\tilde E_m$ and $\Jac^{(m)}\tilde E_m$, which are enclosed with proven tails as in the proof of Theorem~\ref{thm:hubcover}.

\paragraph{Objects.}
Put $w=Sv$ and $w_p=\tilde T^pw$ for $p\ge0$. For a horizontal type $e$ put $w_{e,p}=R_ew_p$; for a vertical type $e$ put $w_{e,0}=SU_ev$ and
$w_{e,p}=\tilde T_ew_{p-1}$ for $p\ge1$. An edge has index $p$ from the left end if it lies between the columns $p+1$ and $p+2$ (horizontal) or in the
column $p+1$ (vertical); its index from the right end is defined in the mirror way, and the mirror symmetry of the strip gives the same vectors at the
right end. For $a,b,c,d\in\mathcal H$ put $\langle a\wedge b,c\wedge d\rangle=\langle a,c\rangle\langle b,d\rangle-\langle a,d\rangle\langle b,c\rangle$, and
let $\Lambda^2\tilde T$ act by $a\wedge b\mapsto\tilde Ta\wedge\tilde Tb$.

\begin{lemma}\label{lem:rhobj}
Let $e$ have index $p$ from the left end and $f$ index $q$ from the right end, with $k\ge0$ complete factors $\tilde T$ between their insertions, so that
$n=p+k+q+2$. Then $Z=\langle w_p,\tilde T^kw_q\rangle$ is a positive multiple of $Z(P_3\times P_n)$, and
\[
\Cov(s_e,s_f)\,Z^2=\big\langle w_p\wedge w_{e,p},(\Lambda^2\tilde T)^k(w_q\wedge w_{f,q})\big\rangle .
\]
The right side does not change if $w_{e,p}$ is replaced by $w'_{e,p}=w_{e,p}-\alpha_ew_p$, or $w_{f,q}$ by $w'_{f,q}=w_{f,q}-\alpha_fw_q$, for any real
$\alpha_e,\alpha_f$. Two horizontal edges of the same junction are the case $k=0$. Every pair of distinct edges of $P_3\times P_n$, $n\ge4$, other than the two
vertical edges of the same column, arises in this way.
\end{lemma}

\begin{proof}
For $m\ge1$, $T^m=S^*\tilde T^{m-1}S$ and $ST^m=\tilde T^mS$, so the partition function is a positive multiple of $\langle w,\tilde T^{n-2}w\rangle$. A
horizontal insertion turns one factor $T$ into $S^*R_eS$, because $R_e$ commutes with $H^{1/2}$; a vertical insertion in a column $c\ge2$ turns one
factor $\tilde T$ into $\tilde T_e$, and in the first column it gives $w_{e,0}$. Collecting the factors on both sides of the insertions gives $Z$,
$Z_e=\langle w_{e,p},\tilde T^kw_q\rangle$, $Z_f=\langle w_p,\tilde T^kw_{f,q}\rangle$ and $Z_{ef}=\langle w_{e,p},\tilde T^kw_{f,q}\rangle$ for the
derivatives of $Z$ in the couplings of $e$ and $f$, and $\Cov(s_e,s_f)Z^2=ZZ_{ef}-Z_eZ_f$ is the stated matrix element of $(\Lambda^2\tilde T)^k$. The
centring holds because $a\wedge(b-\alpha a)=a\wedge b$. For two horizontal edges of the same junction the factor of that junction carries
$R_eR_f$, and $\langle w_p,R_eR_fw_q\rangle=\langle w_{e,p},w_{f,q}\rangle$. Two edges in different slots have their insertions in different factors;
within a slot, the only two distinct edges other than a pair at a junction are the two vertical edges of the same column.
\end{proof}

\paragraph{Spectral enclosures.}
\begin{lemma}\label{lem:rhspec}
\begin{enumerate}
\item[(i)] For $x\ne0$ and real $\mu$, $\hat T$ has an eigenvalue within $\|\hat Tx-\mu x\|/\|x\|$ of $\mu$.
\item[(ii)] If disjoint intervals $I_1,\dots,I_K$ each contain an eigenvalue of $\hat T$ in the parity class $\pm$, then every other eigenvalue of that parity class is
at most $\tr(\hat T\Pi_\pm)-\sum_i\max(\min I_i,0)$, where $\Pi_\pm=(1\pm\rho)/2$, $\tr(\hat T\Pi_\pm)=(\tr\hat T\pm\tr\hat T\rho)/2$ and
\begin{gather*}
\tr\hat T=\sum\mathsf D_{l_1l_2l_3}\sum_mQ_{m,l_2}^2\,\tilde E_m(l_1,l_1)\tilde E_m(l_3,l_3),\\
\tr\hat T\rho=\sum\mathsf D_{l_1l_2l_3}\sum_mQ_{m,l_2}^2\,\tilde E_m(l_1,l_3)^2,
\end{gather*}
the outer sums running over the product singlets with $\max(l_1,l_3)\le L$.
\item[(iii)] Let $x$ lie in a single parity class, let $\nu$ be a simple eigenvalue of $\hat T$ in that parity class with unit eigenvector $\chi_\nu$, and let every other
eigenvalue of the parity class lie at distance at least $\gamma>0$ from $\mu$. Then $\sin\angle(x,\chi_\nu)\le\|\hat Tx-\mu x\|/(\gamma\|x\|)$.
\item[(iv)] The largest eigenvalue of $T$ is simple, its eigenvector $\psi_0$ is positive and $\rho$-even, and $\langle v,\psi_0\rangle>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) and (iii), $\|(\hat T-\mu)x\|$ is at least the distance from $\mu$ to the spectrum times $\|x\|$, and at least $\gamma$ times the norm of the part of
$x$ orthogonal to $\chi_\nu$. (ii) holds because $\hat T\ge0$. The trace formulas hold because $G$ is diagonal in $m$ and $\rho$ maps the entry of $G$ at
$(l_1,l_3,m)$ to the entry at $(l_3,l_1,m)$, while $\tilde E_m$ is symmetric. For (iv), the kernel of $T_0$ on $(S^{N-1})^3$ is continuous and strictly
positive, so by Jentzsch's theorem its largest eigenvalue is simple with a positive eigenvector; by uniqueness this eigenvector is invariant under
O($N$) and under $\rho$, so it lies in $\mathcal H$; and $\langle v,\psi_0\rangle>0$ because $v>0$.
\end{proof}

\paragraph{Certified modes.}
On a subinterval of $J$ we obtain disjoint intervals that contain eigenvalues $\nu_0>\nu_1>\dots>\nu_5$ of $\tilde T$, each simple in its
parity class. We also obtain unit eigenvectors $\chi_0,\dots,\chi_5$ enclosed in angle and a number $u_{\rm rem}$ that bounds every other eigenvalue of $\tilde T$ in both
parity classes. The intervals, the eigenvectors and the number $u_{\rm rem}$ come from Lemma~\ref{lem:rhspec} for $\hat T$ (with mode vectors that lie exactly in a single parity class) and are transferred to $\tilde T$ by
Lemma~\ref{lem:rhtrunc}: every interval and the bounds for both parity classes are widened by $\varepsilon_T$, and the angles carry the Davis--Kahan term of
Lemma~\ref{lem:rhtrunc}(iv) after transport by $\chi_a=S\psi_a/\sqrt{\nu_a}$. We check that the interval of $\nu_0$ lies above all other
bounds, that $\chi_1$ is $\rho$-even, and that
$u_{\rm rem}<\nu_1$.

\begin{lemma}\label{lem:rhinf}
Put $\theta_a=\langle\chi_a,w\rangle$ and $w_\perp=w-\sum_{a\le5}\theta_a\chi_a$, assume $\theta_0\ne0$, and for $P\ge1$ let
\[
\eta(P)=\sum_{a=1}^5\Big(\frac{\nu_a}{\nu_0}\Big)^P\Big|\frac{\theta_a}{\theta_0}\Big|+\Big(\frac{u_{\rm rem}}{\nu_0}\Big)^P\frac{|w_\perp|}{|\theta_0|}.
\]
\begin{enumerate}
\item[(i)] For every $p\ge P$, $w_p=\nu_0^p\theta_0(\chi_0+w^\circ_p)$ with $|w^\circ_p|\le\eta(P)$.
\item[(ii)] Let $e$ be horizontal, $R'=R_e-\alpha_e$ and $z_e=R'\chi_0-\langle\chi_0,R'\chi_0\rangle\chi_0$. The norms $\|R'\chi_a\|$ and $\|R'\tilde T\|$ are
finite, and for every $p\ge P$
\begin{gather*}
w_p\wedge w'_{e,p}=(\nu_0^p\theta_0)^2\big(\chi_0\wedge z_e+\Delta_e(p)\big),\\
|\Delta_e(p)|\le m_e+\eta(P)\|R'\chi_0\|+\eta(P)m_e,\\
m_e=\sum_{a=1}^5\Big(\frac{\nu_a}{\nu_0}\Big)^P\Big|\frac{\theta_a}{\theta_0}\Big|\,\|R'\chi_a\|+\frac{\|R'\tilde T\|\,u_{\rm rem}^{P-1}|w_\perp|}{\nu_0^P|\theta_0|}.
\end{gather*}
\item[(iii)] Let $e$ be vertical and $T'=\tilde T_e-\alpha_e\tilde T$, so that $w'_{e,p}=T'w_{p-1}$. For every $p\ge P\ge2$,
$w_p\wedge w'_{e,p}=\nu_0(\nu_0^{p-1}\theta_0)^2(\chi_0\wedge z_e+\Delta_e(p))$, where $z_e$ is the part of $T'\chi_0$ orthogonal to $\chi_0$ and
$\Delta_e(p)$ obeys the bound of (ii) with $T'$ in place of $R'$ and $P-1$ in place of $P$ in $m_e$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $w_p=\sum_{a\le5}\nu_a^p\theta_a\chi_a+\tilde T^pw_\perp$, and $\tilde T$ maps the orthogonal complement of $\chi_0,\dots,\chi_5$ into itself with norm at
most $u_{\rm rem}$; every term of $w^\circ_p$ decreases in $p$. (ii) The operator $R'$ is unbounded, since $r_l$ grows like $l/J$, but
$\chi_a=\tilde T\chi_a/\nu_a$ lies in the range of $H^{1/2}$, on which $R'$ is bounded because $\hat k_l$ decays faster than any geometric sequence, and
$\|R'\tilde T\|\le\|R'S\|\,\|S^*\|$. Since $R'w^\circ_p=\sum_{a\ge1}(\nu_a/\nu_0)^p(\theta_a/\theta_0)R'\chi_a+(R'\tilde T)\tilde T^{p-1}w_\perp/(\nu_0^p\theta_0)$,
we have $\|R'w^\circ_p\|\le m_e$ for $p\ge P$. Expanding $w_p\wedge R'w_p$ into four terms and using $|a\wedge b|\le|a||b|$ gives the bound; the projection
in $z_e$ does not change the wedge with $\chi_0$. (iii) is the same computation with $w_p=\nu_0\cdot\nu_0^{p-1}\theta_0(\chi_0+w^\circ_p)$ and
$T'w_{p-1}=\nu_0^{p-1}\theta_0(T'\chi_0+T'w^\circ_{p-1})$, where $T'$ is bounded.
\end{proof}

\noindent Let $D_e$ be a bound for $|\Delta_e(p)|$, $p\ge P_e$, as in Lemma~\ref{lem:rhinf}, where $P_e=9$ for mh and $P_e=6$ for the other types. Since
$\|\Lambda^2\tilde T\|=\nu_0\nu_1$, for every $\Upsilon=x\wedge y$ and every $p\ge P_e$ the value $\langle w_p\wedge w'_{e,p},(\Lambda^2\tilde T)^k\Upsilon\rangle$
is a positive multiple of $\langle\chi_0\wedge z_e,(\Lambda^2\tilde T)^k\Upsilon\rangle+E$ with $|E|\le D_e(\nu_0\nu_1)^k|x||y|$. One check of the representative
$\chi_0\wedge z_e$ with this error therefore covers every index $p\ge P_e$. We call $(e,\infty)$ the infinity object of type $e$. When both objects of a
pair are infinity objects, the product of their two errors is added. In the computation $\chi_0$ is replaced by its computed unit direction, and $D_e$
includes the resulting error.

\paragraph{Near and far pairs.}
For object pairs $\Xi=x\wedge y$ and $\Upsilon=x'\wedge y'$, with $x,x'$ plain and $y,y'$ centred inserted objects, put
$S(k)=\langle\Xi,(\Lambda^2\tilde T)^k\Upsilon\rangle$. For $k<2$ it is computed directly as a $2\times2$ determinant of inner products of the objects and of
their images under $\tilde T$. For $k\ge2$ the leading modes of $\Lambda^2\tilde T$ decide its sign.

\begin{lemma}\label{lem:rhnf}
Put $X_{ab}=\langle\chi_a\wedge\chi_b,\Xi\rangle$ and $Y_{ab}=\langle\chi_a\wedge\chi_b,\Upsilon\rangle$ for $0\le a<b\le5$, and let $\Xi^\perp$, $\Upsilon^\perp$ be
the parts of $\Xi$, $\Upsilon$ orthogonal to all $\chi_a\wedge\chi_b$ with $a<b\le5$. Then for $k\ge0$
\[
\frac{S(k)}{(\nu_0\nu_1)^k}=X_{01}Y_{01}+\sum_{(a,b)\ne(0,1)}r_{ab}^k\,X_{ab}Y_{ab}+R_k,\qquad|R_k|\le q^k|\Xi^\perp||\Upsilon^\perp|,
\]
where $r_{ab}=\nu_a\nu_b/(\nu_0\nu_1)<1$ for $(a,b)\ne(0,1)$ and $q=u_{\rm rem}/\nu_1<1$. If $\ell$ is a lower bound for $X_{01}Y_{01}$, then
$g(k)=\ell-\sum_{(a,b)\ne(0,1)}r_{ab}^k|X_{ab}Y_{ab}|-q^k|\Xi^\perp||\Upsilon^\perp|$ is nondecreasing in $k$ and $g(k)\le S(k)/(\nu_0\nu_1)^k$; so $g(k_*)>0$
gives $S(k)>0$ for every $k\ge k_*$. Moreover $|\Xi^\perp|\le|x_C||y_\perp|+|x_\perp||y|$, where $x_C$ and $x_\perp$ are the parts of $x$ in and orthogonal
to $\mathrm{span}\{\chi_0,\dots,\chi_5\}$, and likewise for $y$.
\end{lemma}

\begin{proof}
$\Lambda^2\tilde T$ is compact, self-adjoint and positive, with eigenvectors $\chi_a\wedge\chi_b$, $a<b$, and eigenvalues $\nu_a\nu_b$, where the $\chi_a$ run
over an eigenbasis of $\tilde T$ that extends $\chi_0,\dots,\chi_5$. A pair with an index beyond $5$ has $\nu_a\nu_b\le\nu_0u_{\rm rem}$, so the
Cauchy--Schwarz inequality bounds the sum over these pairs by $(\nu_0u_{\rm rem})^k|\Xi^\perp||\Upsilon^\perp|$. Each $r_{ab}$ and $q$ is less than one, so
every subtracted term in $g$ decreases in $k$. Finally $x\wedge y-x_C\wedge y_C=x_C\wedge y_\perp+x_\perp\wedge y$.
\end{proof}

\noindent For an infinity object the errors of the preceding paragraph, divided by $(\nu_0\nu_1)^k$, are bounded uniformly in $k$ and are subtracted in
$g$ as well. If $\chi_1$ were $\rho$-odd, then $X_{01}$ would vanish for every $\rho$-even object pair, and the check could only fail.

\begin{lemma}\label{lem:rhnp}
\begin{enumerate}
\item[(NORM)] If every object is replaced by a positive multiple, where the factor may depend on $J$ and on the number of factors of the object, then
every value $S(k)$ and every amplitude $X_{ab}$ is multiplied by a positive number. The same holds if $\tilde T$ is replaced by a positive multiple,
which does not change the ratios $\nu_a/\nu_b$.
\item[(PAR)] $\rho$ commutes with $\tilde T$, $\hat T$, $R_{\rm mh}$ and with scalars, exchanges $R_{\rm th}$ with $R_{\rm bh}$ and $\tilde T_{\rm tv}$ with
$\tilde T_{\rm bv}$, and fixes $w$. Hence the plain objects and all objects of type mh are $\rho$-even, and $\langle\chi_a,x\rangle=0$ whenever $\chi_a$ is
$\rho$-odd and $x$ is $\rho$-even.
\end{enumerate}
\end{lemma}

\begin{proof}
(NORM) Each product of two inner products in $S(k)$ contains one plain and one inserted object from each side, and $X_{ab}$ is bilinear in the plain and
the inserted object. (PAR) $\mathsf D$ and $G$ are symmetric under $l_1\leftrightarrow l_3$, the multiplier $r_{l_2}$ of $R_{\rm mh}$ depends only on the middle
label, and $w=e^JH^{1/2}\tilde E\one$, where $\tilde E\one$ lies in sector $m=0$ and is symmetric in $l_1$ and $l_3$; $H^{1/2}=Q\mathsf D^{1/2}Q^\top$ commutes
with $\rho$ by the convention $Q^{(l_3,l_1)}=Q^{(l_1,l_3)}$. For $\rho$-odd $\chi_a$ and $\rho$-even $x$, $\langle\chi_a,x\rangle=\langle\rho\chi_a,\rho x\rangle=
-\langle\chi_a,x\rangle$.
\end{proof}

\paragraph{The computed frame.}
We work on closed subintervals $b_-\le J\le b_+$, $b_\pm=b_0\pm h$, with $t=J-b_0$ and the normalization $\hat k_l=e^{-t}k_l(J)/k_0(b_0)$.
Here $\hat k_0$ decreases in $t$, and $I_{l+\lambda}(J)/I_\lambda(J)$, a product of ratios $I_{\nu+1}/I_\nu$, increases in $J$ (proof of
Lemma~\ref{lem:rmono}). Thus, with $A=\sup\hat k_0$ and $\hat k_{0,\rm lo}=\inf\hat k_0$ over the subinterval,
\begin{gather*}
\varepsilon_T\le A^3\frac{I_{L+1+\lambda}(b_+)}{I_\lambda(b_+)},\\
\varepsilon_e:=A^3\frac{I_{L+\lambda}(b_+)}{I_\lambda(b_+)},\\
\varepsilon_W:=\max\Big(\frac{2A\varepsilon_T}{\hat k_{0,\rm lo}},\Big(1+\frac{L+1}{b_-}\Big)\varepsilon_e\Big),
\end{gather*}
and we put $\varepsilon_*=\max(\varepsilon_T,\varepsilon_e,\varepsilon_W)$. Every object is formed in the truncated frame, with $\hat T$, $\hat T_e$ and $R_e$ on
the labels $\max(l_1,l_3)\le L$ in place of $\tilde T$, $\tilde T_e$ and $R_e$; for an object $x$ of the exact frame we write $x_L$ for the computed one and
$p_x$ for its number of factors $T$ or $S^*R'S$. Let $[\nu_0^-,\nu_0^+]$ be the interval of $\nu_0$, widened by $\varepsilon_T$, and $|\theta_0|^-$ a lower
bound for $|\langle\chi_0^L,w_L\rangle|$, with $\chi_0^L$ the top eigenvector of $\hat T$. The insertion factor $f_x$ of an object is $1$ for plain objects,
$\max(\max_l|r_l-\alpha_e|,1)$, the maximum over the
computed labels, for horizontal ones, and $1+|\alpha_e|$ for vertical ones.

\begin{lemma}\label{lem:rhslack}
Assume $0\le\alpha_e\le1$ for the horizontal types and $p_{\max}^2\varepsilon_*/\nu_0^-\le10^{-6}$, where $p_{\max}=\max_xp_x$. Put
$c=\max_x\big((\nu_0^+/\nu_0^-)(1+\varepsilon_T/\nu_0^-)\big)^{p_x}$, $\kappa=|v|\sqrt{\nu_0^+}/|\theta_0|^-$ and $\varrho=\max_xf_x|w_{p_x,L}|/|x_L|^-$, where
$|x_L|^-$ is a lower bound for $|x_L|$; a mode vector $\chi_a$ enters with $p_x=0$, $x_L:=P_L\chi_a$ and $(\nu_0^+/\nu_a^-)^{1/2}$ in place of
$f_x|w_{p_x,L}|$. Then for all objects $x,y$, the
mode vectors and the representatives of the infinity objects included,
\[
|\langle x,y\rangle-\langle x_L,y_L\rangle|\le\varepsilon_{\rm sl}|x_L||y_L|,\qquad
\varepsilon_{\rm sl}=\frac{\varepsilon_*}{\nu_0^-}\big(2p_{\max}c\kappa\varrho+c^2\kappa^2\varrho^2\big)(1+10^{-6}).
\]
\end{lemma}

\begin{proof}
Each difference between an exact and a truncated operator, $T-T_L$, $S^*R'S-S_L^*R'S_L$ and $S^*R'R''S-S_L^*R'R''S_L$, is $\hat E$ times the tail of an
operator that is diagonal on the product singlets times $\hat E$. Its norm is at most the largest tail entry, a product of three factors $\hat k_{l_r}$ in
which an inserted row carries $r_{l_r}-\alpha_e$ once or twice. We use $|r_l-\alpha_e|\le\max(r_l,1)$, $r_l\hat k_l\le\hat k_{l-1}$ and $r_l<1+l/J$, and that
both $\hat k_l$ and $t_l=(1+l/J)\hat k_{l-1}$ decrease in $l$: for $t_l$, $l\ge1$, the Bessel ratio bound $I_{\nu+1}(J)/I_\nu(J)<J/(\nu+\frac12+J)$ from the
proof of Lemma~\ref{lem:rmono} and $\lambda\ge\frac12$ give $t_{l+1}/t_l<(J+l+1)J/(J+l)^2<1$. It follows that these entries are at most $\varepsilon_T$,
$\varepsilon_e$ and $\varepsilon_W$, and the tails satisfy
$\|P_\perp S\|^2\le\varepsilon_T$ and $\|R'P_\perp S\|^2\le\varepsilon_W$, where $P_\perp$ projects onto the labels with $\max(l_1,l_3)>L$. The factors satisfy
$\|T\|,\|T_L\|\le\nu_0^+$ and $\|U_e-\alpha_e\|\le f_x$; since $|r_l-\alpha_e|\le f_x$ on the computed labels, $\|S_L^*R'S_L\|\le f_x\nu_0^+$, and the tail adds at
most $\varepsilon_e$, so that $\|S^*R'S\|\le f_x\nu_0^++\varepsilon_e$. Telescoping the
word of an object, with the computed factors to the left of each difference, gives $|P_Lx-x_L|\le p_x(\varepsilon_*/\nu_0^-)\kappa c_xf_x|w_{p_x,L}|$
with $c_x=((\nu_0^+/\nu_0^-)(1+\varepsilon_T/\nu_0^-))^{p_x}$: an inserted factor $S^*R'S$ is the first factor of every word that contains it, so only exact factors $T$
and $U_e-\alpha_e$ stand to the right of a difference. The tail is $R'P_\perp S$ or $P_\perp S$ applied to the rest of the word. Where the rest begins with an exact
factor $S^*R'S$, as in the image $S(S^*R'S)T^pv$ of a horizontal object, that factor contributes $1+\varepsilon_e/(f_x\nu_0^+)\le1+\varepsilon_*/\nu_0^-$, which is not
part of $c_x$; it is absorbed because $\|P_\perp S\|\le\varepsilon_T^{1/2}$ while the bound carries $\varepsilon_*^{1/2}$, and
$\varepsilon_*/\varepsilon_T\ge\varepsilon_e/\varepsilon_T\ge I_{L+\lambda}(b_+)/I_{L+1+\lambda}(b_+)>1+(L+\lambda+\frac12)/b_+>(1+\varepsilon_*/\nu_0^-)^2$, by the
Bessel ratio bound above and the assumption on $\varepsilon_*$. Hence the tail gives $|P_\perp x|\le(\varepsilon_*/\nu_0^-)^{1/2}\kappa c_xf_x|w_{p_x,L}|$; the factor
$\kappa$ converts $(\nu_0^+)^{p_x}|v|$ into the norm of the computed plain object, since $|w_{p,L}|\ge(\nu_0^-)^p|\theta_0|^-$. Then
$\langle x,y\rangle=\langle P_Lx,P_Ly\rangle+\langle P_\perp x,P_\perp y\rangle$ gives the claim. For a mode vector $x_L=P_L\chi_a$, so only its tail enters:
$\chi_a=S\psi_a/\sqrt{\nu_a}$ and $\|P_\perp S\|^2\le\varepsilon_T$ give $|P_\perp\chi_a|\le(\varepsilon_T/\nu_a^-)^{1/2}\le(\varepsilon_*/\nu_0^-)^{1/2}\kappa\,
(\nu_0^+/\nu_a^-)^{1/2}$, since $\kappa\ge1$: indeed $|\theta_0|^-\le|w_L|\le\|S_L\|\,|v|\le\sqrt{\nu_0^+}\,|v|$.
\end{proof}

\noindent The coefficient of an object $x$ along a certified mode is enclosed from a computed mode vector $u_a$ by
\[
\langle\chi_a,x\rangle\in\frac{\langle u_a,x_L\rangle}{|u_a|}\pm\sqrt2\,s_a|x_L|\pm\varepsilon_{\rm sl}|x_L|,
\]
where $\sqrt2\,s_a$ bounds $|P_L\chi_a-u_a/|u_a||$. The number $s_a$ is the Krylov--Weinstein and Davis--Kahan bound for the angle between $u_a$ and the
eigenvector of $\hat T$, plus the transport of Lemma~\ref{lem:rhtrunc}(iv) to $\tilde T$, namely
$(\nu_0^+/\nu_a^-)^{1/2}\big(\sqrt2\,\varepsilon_T/(g_a-\varepsilon_T)+\varepsilon_T/(2\nu_a^-)\big)/\sqrt2$ with $g_a$ the gap of Lemma~\ref{lem:rhtrunc}(iv)
for $\nu_a$.

\noindent Vectors depending on $J$ are carried as Taylor models in $t$ of degree four, with exact floating-point coefficients and a rigorous bound for the
remainder in the $2$-norm; each operator step, multiplication by a polynomial in $t$ and linear combination adds its truncation and rounding errors to
the remainder. The inner products of the coefficient vectors come from a single Gram matrix product in floating point. The product is formed by a classical algorithm (not a
Strassen-type one), and the error of each entry $\langle x,y\rangle$ is at most
$\gamma_{n+2}\|x\|\|y\|+(n+2)\eta$ for $n$ states and the underflow unit $\eta$. This holds for every order and grouping of the summation, as in blocked, vectorized and
multithreaded kernels, with or without fused multiply--add, because each product $x_iy_i$ is rounded at most once and each addition once, so that the error is at most
$\gamma_n|x|^{\mathsf T}|y|\le\gamma_n\|x\|\|y\|$ plus, with gradual underflow, one absolute error $\eta$ per product, each enlarged by at most a factor $1+\gamma_n$
\cite[Ch.~2, \S\S3.1, 3.5]{Hi02}, \cite{JR13}. The bound assumes IEEE double precision with rounding to nearest and gradual underflow, without flush-to-zero or
denormals-are-zero modes; it also assumes no overflow, which holds because the Gram entries are bounded. The resulting polynomials in $t$ are evaluated on subballs of the
subinterval in ball arithmetic. With $\varepsilon_{\rm sl}|x_L||y_L|$ added to every inner product, every computed value of Lemmas~\ref{lem:rhinf}
and~\ref{lem:rhnf}, and every direct value $S(k)$ for $k<2$, has a lower end that bounds the true value from below on the subball.

\begin{theorem}[$\dagger$]\label{thm:rhcover}
For $N=3$ and every $J\in[20,300]$, for $N=4$ and every $J\in[20,350]$, every $n\ge4$ and every pair of distinct edges $e,f$ of $P_3\times P_n$
other than the two vertical edges of the same column, $\Cov(s_e,s_f)>0$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:rhobj} and (NORM) it suffices to prove $S(k)>0$ for every pair of objects, where an object is $(e,p)$ with $p<P_e$ or the infinity object
$(e,\infty)$, which stands for every $p\ge P_e$. The interval $[20,300]$ ($[20,350]$ for $N=4$) is covered by closed subintervals. On each of them, separately for $N=3$ and
$N=4$, the following is certified.
\begin{enumerate}
\item[(a)] Inputs: Taylor models of degree four in $J$ with rigorous remainders for $\hat k_l$, $\hat k_l^{1/2}$, $r_l$, $\tilde E_m$ and $\Jac^{(m)}\tilde E_m$
(built with the enclosures used for Theorem~\ref{thm:hubcover}), and the blocks $Q$ with the radius bound above.
\item[(b)] Spectral data: the modes $\chi_0,\dots,\chi_5$ and $u_{\rm rem}$, with the checks listed above and the gap condition of
Lemma~\ref{lem:rhtrunc}(iv); the coefficients that vanish by (PAR) are set to zero.
\item[(c)] Objects: $w_p$ and $w'_{e,p}$ for $p<P_e$, the representatives of the infinity objects with their errors $D_e$, and the images of all of these
under $\tilde T$. Every propagation step is multiplied by a polynomial $\varpi(t)$ close to $1/\nu_0$, with a rigorous lower bound $\varpi>0$ on the
subinterval, as (NORM) allows; upper bounds of $\varpi$ enter only the error terms.
\item[(d)] Checks: for every unordered pair of objects and every $k\ge0$ with $p+q+k\ge2$, the direct value $S(k)$ for $k<2$. For $k\ge2$, the lower
bound for $S(k)/(\nu_0\nu_1)^k$ from the expansion of Lemma~\ref{lem:rhnf} must be positive at $k=2,\dots,k_*-1$, and the monotone bound must satisfy
$g(k_*)>0$ for some $k_*\le60$, which covers every $k\ge k_*$. An infinity object paired with itself stands for all indices
$p,q\ge P_e$, unequal ones included, and is checked like every other pair. The pairs at $k=0$ of the same horizontal type, which are not pairs of distinct
edges, are checked as well.
\end{enumerate}
The checks are divided into part A, the checks for $k\ge2$, and part B, the checks for $k<2$. Part B may also be carried out as two parts, Bh and Bv, which
together contain its checks. A range of $J$ is covered when each of its points meets two conditions. First, the point lies in a closed subinterval on which every check of part A holds.
Second, it lies in a closed subinterval on which every check of part B holds, or else both in one on which every check of Bh holds and in one on which every check of Bv holds. Every centring constant
$\alpha_e$ of a horizontal type used on such a subinterval lies in $[0,1-10^{-9}]$, so that Lemma~\ref{lem:rhslack} applies. For $N=3$ and $N=4$
the range $[20,300]$ is covered, and for $N=4$ the range $[300,350]$ is covered as well. The controls of the runs and the program that formed the unions of these subintervals are described in the supplementary
document.
\end{proof}

\begin{corollary}\label{cor:rhstrips}
For $N=3$ and every $J\in[20,300]$, for $N=4$ and every $J\in[20,350]$, and every $n\ge1$, $\Cov(s_e,s_f)\ge0$ for every pair of distinct edges
of $P_3\times P_n$. For $n\ge4$ the inequality is strict for every pair other than the two vertical edges of the same column.
\end{corollary}

\begin{proof}
For $n\ge4$ this is Theorem~\ref{thm:rhcover}, together with Theorem~\ref{thm:shared} for the two vertical edges of the same column, which share the middle
vertex. For $n=3$ it is Theorem~\ref{thm:Dparts}(a). For $n=2$ the graph $P_3\times P_2$ is the ladder with three rungs, a $2$-connected outerplanar graph
whose weak dual is a path: Theorem~\ref{thm:B}(a) applies at $N=4$, and Theorem~\ref{thm:C} at $N=3$, since an outerplanar graph has no $K_4$ minor,
hence no $W_4$ minor, and $G\cup\{e,f\}=G$ for edges $e,f$ of $G$. For $n=1$ the graph is a path, whose two edges lie in different blocks, so
$\Cov(s_e,s_f)=0$ by Lemma~\ref{lem:blocks}.
\end{proof}

\noindent Part~(b) of Theorem~\ref{thm:Dparts} follows from Corollary~\ref{cor:rhstrips} together with the case $J=0$, Theorem~\ref{thm:D}(ii) for $0<J\le20$
and, for $n\le2$, Theorems~\ref{thm:B}, \ref{thm:C} and~\ref{thm:shared}. The assembly of the theorem is at the end of Section~\ref{sec:ts}.

\subsection{Strips at strong coupling}\label{sec:ts}

In this subsection $N\in\{3,4\}$, all couplings of $P_3\times P_n$ equal $J\ge300$, and $t=1/J$. We prove Theorem~\ref{ts:thmSV}, state
Theorem~\ref{ts:thmMR} for the pairs with a horizontal edge of the middle row, and assemble Theorem~\ref{thm:D}(i) as well as parts (e) and (f) of Theorem~\ref{thm:Dparts}. The steps
S1--S8 below are computations in rigorous arithmetic, and so are the steps S4(c) and S9 of Appendix~\ref{app:stb}, as well as the certificates of the
middle row in that appendix.

\begin{theorem}[$\dagger$]\label{ts:thmSV}
For $N\in\{3,4\}$, every $n\ge2$ and every $J\ge300$, $\Cov(s_e,s_f)\ge0$ for every pair of distinct vertical edges of $P_3\times P_n$.
\end{theorem}

\begin{theorem}[middle row, $\dagger$]\label{ts:thmMR}
Let $N\in\{3,4\}$ and $n\ge6$, let all couplings equal $J$, and let $J\ge300$ at $N=3$ and $J\ge350$ at $N=4$. Then $\Cov(s_e,s_f)\ge0$ for every pair
of distinct edges $e,f$ of $P_3\times P_n$ at least one of which is a horizontal edge of the middle row. $\Cov(s_e,s_f)>0$ for every such pair that has no common vertex, is not
a pair of mirror images in the vertical midline, and is not one of the end pairs $(h_1,t_1)$, $(h_1,bb_1)$, $(h_{n-1},t_{n-1})$ and
$(h_{n-1},bb_{n-1})$, where $t_i$, $h_i$ and $bb_i$ are the horizontal edges of the top, middle and bottom row between columns $i$ and $i+1$.
\end{theorem}
\noindent The proof is in Appendix~\ref{app:stb}.

\begin{remark}\label{ts:remSTB}
With parts (b), (e) and (f) of Theorem~\ref{thm:Dparts}, Theorem~\ref{ts:thmMR} gives Theorem~\ref{thm:D}(i): at $N=3,4$ the inequality holds for every
pair of edges of every strip $P_3\times P_n$ and for every $J\ge0$. For $J>20$, strict inequality is proved for the pairs named in
Remark~\ref{rem:strict}; for the other pairs it is not proved here. The case $N\ge5$, wider grids $P_m\times P_n$ with $m\ge4$, and nonuniform
couplings are not treated here.
\end{remark}

For $n\ge4$, the proof of Theorem~\ref{ts:thmSV} uses S0 (pairs with a common vertex), S7 (vertical pairs away from the ends) and S8 (vertical pairs near the
ends), with the inputs S1--S3 (Laplace bounds and the vacuum), S4(a) and S4(b) (twisted traces), S5 and S6 (flip pairs in the bulk). It does not
use S4(c) or any part of S9. At $N=4$ and $300\le J\le350$, S8 is replaced by Corollary~\ref{cor:rhstrips}. For $n\le3$ the theorem follows from
Theorems~\ref{thm:Dparts}(a), \ref{thm:B}(a) and~\ref{thm:C}.

\paragraph{The middle-row pairs.}
The pairs of Theorem~\ref{ts:thmMR} contain a horizontal edge of the middle row. For such a pair the leading term of the covariance comes from the
second of the two flip-even cluster modes of the transfer operator, since the middle-row edge meets the first of them only at order $t$ (Lemma~\ref{ts:lemH0F} and Proposition~\ref{ts:M2}). The first mode carries the pairs
with a top-row or bottom-row edge. Appendix~\ref{app:stb} bounds each class of pairs in the strict clause of Theorem~\ref{ts:thmMR} by one inequality in these two modes and in the
rest of the flip-even spectrum, and it covers every $n$ by monotonicity in the end exponents and in the separation.
\paragraph{Setting.}
We use the column transfer operator $T=K^{1/2}VK^{1/2}$ of Section~6.3, with $K$ and $V$ divided by $e^{3J}$ and $e^{2J}$, on the O($N$)-invariant column space $\mathcal H$, its top eigenvalue
$\lambda_0$ with unit eigenvector $\Omega_0$, and $S=T/\lambda_0$. The flip $F$ exchanging the top and bottom rows commutes with $T$ and splits
$\mathcal H$ into an even and an odd part. In the bond variables $\xi_{uv}=J(1-\sigma_u\cdot\sigma_v)$ the kernel of $K$ is $e^{-(\xi_T+\xi_M+\xi_B)}$, one horizontal bond in each row, and $V=e^{-(\xi_a+\xi_b)}$, with $\xi_a,\xi_b$ the vertical bonds of the column, so that $0<V\le1$. An edge $e$ has the centred insertion
vector $v_e=Q_0T_e\Omega_0/\lambda_0^{w_e}$, where $Q_0$ projects off $\Omega_0$, $T_e$ is $T$ with the insertion of $\xi_e$, and $w_e=2$ for a
horizontal and $w_e=1$ for a vertical edge. In the bulk of the infinite strip, $J^2\Cov(s_{e_0},s_{f_m})=\langle v_e,S^kv_f\rangle$ with
$k=m-w_e$ for the edges $e_0$ and $f_m$ at offset $m$. Near the ends the vacuum on one side is replaced by the end vector of Section~6.3.

We name the edges by type: the horizontal edges $t_i$, $h_i$ and $bb_i$ of the top, middle and bottom row join columns $i$ and $i+1$, and
the vertical edges $a_j$ (top--middle) and $b_j$ (middle--bottom) lie in column $j$. For a pair of edges whose columns lie in
$\{j,\dots,j'\}$ with $2\le j\le j'\le n-1$, the end exponents are $d_L=j-2$ and $d_R=n-1-j'$. An edge with a vertex in column $1$ or $n$
lies inside an end vector, and the pairs containing such an edge are treated with the ends.

\paragraph{S0. Pairs with a common vertex, and mirror pairs.} By Theorem~\ref{thm:shared}, $\Cov(s_e,s_f)\ge0$ at every $J$ for every pair of
edges with a common vertex. This includes the two vertical edges $a_j,b_j$ of the same column, which share the middle vertex, and two consecutive
horizontal edges of the same row. The reflection in the middle row maps $t_i$ to $bb_i$, and Lemma~\ref{lem:RP} gives $\Cov(s_{t_i},s_{bb_i})\ge0$
at every $J$, every $n$ and every $N$; these mirror pairs have no common vertex.
Lemma~\ref{lem:RP} with the reflection $\theta$ in the vertical midline gives $\Cov(s_e,s_{\theta(e)})\ge0$ for the left-right mirror pairs $e,\theta(e)$
at every $J$, every $n$ and every $N$.

\paragraph{S1--S2. Laplace bounds with insertions.}
Every finite-volume quantity below is an integral over the spins of a graph of two to four columns, normalised by its Gaussian main term. For
such an integral $I$ with insertion $F$ and fixed radii $\rho_v\in(0,1)$, put $\Omega=\{tX_v\le\rho_v^2\text{ for all }v\}$, where $X_v=|\varphi_v|^2$ and $\varphi_v=\sqrt J\,\pi_v$ is the scaled chart coordinate of $\sigma_v$ in the centre-of-mass gauge ($\sum_v\varphi_v=0$), so that $tX_v=|\pi_v|^2$; here $\pi_v$ is the component of $\sigma_v$ orthogonal to the unit vector along $\sum_w\sigma_w$, on the hemisphere around that vector.

\begin{proposition}[S1: Laplace bounds, $\dagger$]\label{ts:S1}
For every integral $I$ of this form that S5--S8 and S9(i) use and every $K\ge0$, $I/\mathrm{main}=\sum_{k\le K}a_kt^k+R$, where the $a_k$ are
exact Gaussian moments and
$|R|\le B_{\rm rem}+B_{\rm tail}+B_{\rm ann}+B_{\rm far}$: a remainder of order $t^{K+1}$ built from derivative majorants and a tilted Gaussian,
the Gaussian mass of the complement of $\Omega$, an annulus term at an outer radius $\rho'>\max_v\rho_v$, and a far term for the configurations
outside the outer radius or with a spin in the lower hemisphere.
\end{proposition}

\begin{proposition}[S2: third-order exactness, $\dagger$]\label{ts:S2}
For the same integrals the same holds with $K=3$ and a refined quartic remainder: $I/\mathrm{main}=\sum_{k\le3}a_kt^k+R$, with
$a_k=\sum_{i+j=k}E_\gamma[F_iE_j]$ exact
and $|R|\le B_{\rm rem}+B_{\rm tail}+B_{\rm ann}+B_{\rm far}$, where $B_{\rm rem}$ now uses the expansion of $e^H$ to third order with the bound
$|\rho_4(x)|\le x^4e^{x_+}/24$ on its remainder.
\end{proposition}

\paragraph{S3. The vacuum.}
Let $\hat\psi=K^{1/2}\varphi$ be the explicit trial vector of the vacuum, with $\varphi$ a Gaussian weight times a polynomial of degree three
in $t$, let $\lambda_h$ be the Gaussian main term of the column, and put $\hat\mu=\lambda_h\hat m$ with $\hat m=1+m_1t+m_2t^2+m_3t^3$, whose
coefficients are fixed together with those of $\hat\psi$. The residual $g=VK\varphi-\hat\mu\varphi$ satisfies $(T-\hat\mu)\hat\psi=K^{1/2}g$.
More generally, $K^{1/2}wVK^{1/2}\hat\psi=\hat\mu K^{1/2}w\varphi+K^{1/2}wg$ for every multiplication $w$; we call this the residual identity.
It replaces a transfer step that acts on the trial vacuum by $\hat\mu$ and a term in $g$.

\begin{proposition}[S3: vacuum, $\dagger$]\label{ts:S3}
For $N\in\{3,4\}$ and every $J\ge300$:
(a) $\tr_{\mathcal H}T\le R_{\rm tr}\,\hat\mu$ with a single constant $R_{\rm tr}$;
(b) $\|K^{1/2}|g|\|\le\varepsilon_r\hat\mu\|\hat\psi\|$, which implies $\|(T-\hat\mu)\hat\psi\|\le\varepsilon_r\hat\mu\|\hat\psi\|$ because $K$ has a
positive kernel;
(c) $\lambda_0\ge(1-\varepsilon_r)\hat\mu$ and $\lambda_1\le\gamma\hat\mu$ with $\gamma<1-\varepsilon_r$, so $\lambda_0$ is simple;
(d) $\|\hat\psi-\Omega_0'\|\le s\|\hat\psi\|$, where $\Omega_0'$ is the projection of $\hat\psi$ onto the $\lambda_0$-eigenline.
\end{proposition}
Part (b) bounds $|g|$ rather than $g$, because S5--S7 apply it to the products $wg$ with their weights $w$, through $|wg|\le|w|\,|g|$.
The certificate of Proposition~\ref{ts:S9h} uses Proposition~\ref{ts:S3}(b) in the same way.

\begin{lemma}[S3(c$+$)]\label{ts:S3cplus}
Let $c=|\langle\Omega_0,\hat\psi\rangle|/\|\hat\psi\|$ and suppose that $c>0$. If $\lambda_1\le(1-\varepsilon_r/c)\hat\mu$, then
$|\lambda_0-\hat\mu|\le\varepsilon_r\hat\mu$; in particular $\lambda_0\le(1+\varepsilon_r)\hat\mu$.
\end{lemma}

\begin{proof}
Write $\hat\psi=a\Omega_0+e$ with $e\perp\Omega_0$, so that $|a|=c\|\hat\psi\|>0$. Since $T$ is self-adjoint and $T\Omega_0=\lambda_0\Omega_0$, $T$
maps the orthogonal complement of $\Omega_0$ into itself, and $(T-\hat\mu)\hat\psi=a(\lambda_0-\hat\mu)\Omega_0+(T-\hat\mu)e$ is an orthogonal
sum. By S3(b),
\[
\varepsilon_r^2\hat\mu^2\|\hat\psi\|^2\ge|a|^2(\lambda_0-\hat\mu)^2+\|(T-\hat\mu)e\|^2.
\]
If $\varepsilon_r=0$, this gives $a(\lambda_0-\hat\mu)=0$, hence $\lambda_0=\hat\mu$. Let $\varepsilon_r>0$. Dropping the last term gives
$|\lambda_0-\hat\mu|\le\varepsilon_r\hat\mu/c$. On the complement of $\Omega_0$ the spectrum of $T$ lies in $[0,\lambda_1]$, and $\lambda_1<\hat\mu$
by the hypothesis, so $\|(T-\hat\mu)e\|\ge(\hat\mu-\lambda_1)\|e\|\ge(\varepsilon_r\hat\mu/c)\|e\|\ge|\lambda_0-\hat\mu|\,\|e\|$. Inserting this
into the display gives $\varepsilon_r^2\hat\mu^2\|\hat\psi\|^2\ge(\lambda_0-\hat\mu)^2(|a|^2+\|e\|^2)=(\lambda_0-\hat\mu)^2\|\hat\psi\|^2$.
\end{proof}

For $J\ge300$ the hypothesis holds. By the proof of S3(c), $\lambda_1\le(R_{\rm tr}-1+\varepsilon_r)\hat\mu$, and S3(d) holds with
$s=\varepsilon_r/(2-R_{\rm tr}-\varepsilon_r)$, which gives $c\ge(1-s^2)^{1/2}$. The hypothesis therefore follows from
\[
2-R_{\rm tr}-\varepsilon_r-\varepsilon_r(1-s^2)^{-1/2}>0. \tag{H}
\]
The left side decreases as $\varepsilon_r$ increases, and $\varepsilon_r$ is nonincreasing in $J$; so (H) at $J=300$ gives (H) for every
$J\ge300$, and it is certified ($\dagger$). S6 and S7 use the upper bound $\lambda_0\le(1+\varepsilon_r)\hat\mu$.

\paragraph{S4. The twisted traces.}
Let $P_4$ be the span of $\hat\psi$ and the three cluster trial states $e_1,e_2,e_3$, $Q_4=1-P_4$ and $\tau_\infty=\|Q_4TQ_4\|$. Of these states
$e_2$ is flip-odd; $\hat\psi$, $e_1$ and $e_3$ span the trial space $P$ of S9 in the flip-even parity class. Let $\Pi$ project onto $P$ and
$Q=1-\Pi$ within the flip-even parity class, let $\tilde u_k$ be the Ritz vectors of $S$ on $P$ and $s_x$ the top cluster eigenvalue of $S$ in this
parity class, and put $\bar c=(\sum_k\|QS\tilde u_k\|^2)^{1/2}$, which bounds $\|QS\Pi\|$.

\begin{proposition}[S4: twisted traces, $\dagger$]\label{ts:S4}
For $N\in\{3,4\}$ and every $J\ge300$:
(a) $\tr_{\mathcal H}T^2\le U_N\lambda_h^2$ with a single constant $U_N$, and $\tr_{\mathcal H}T^2\le\big(U^{(3)}_N(t)+R_N\big)\lambda_h^2$, where
$U^{(3)}_N$ is a polynomial of degree three in $t$ with certified coefficient enclosures and $R_N$ bounds a sum of remainders, each
nonincreasing in $J$, by their values at $J=300$; both bounds come from the two-column twisted trace $\tr_{\mathcal H}T^2$;
(b) the one-column twisted trace with the insertion $\xi_a$ of a vertical edge, that is, the trace on $\mathcal H$ of the operator $T_{\xi_a}$ defined before Lemma~\ref{ts:lemOp}, is at most ${\rm TRB}_N\lambda_h$, with ${\rm TRB}_N$ independent of $J\ge300$;
(d) for a horizontal edge $e$ of the top row, the two-column twisted trace with the insertion $p_L(\xi_e)$, that is, the trace on $\mathcal H$ of the operator obtained from $T^2=(VK^{1/2})^*K(VK^{1/2})$ by multiplying the kernel $K$ by $p_L(\xi_e)$, is at most ${\rm TRB}^H_N\lambda_h^2$, with ${\rm TRB}^H_N$ independent of $J\ge300$; here
$p_L(\xi)=\tfrac{N-1}{2}-\xi+\tfrac{\xi^2-(N-1)\xi}{2J}$.
\end{proposition}
\noindent Step S4(c), a bound on $\|QSQ\|$ in this notation, is Proposition~\ref{ts:S4c} in Appendix~\ref{app:stb}, where it is used.
Part (d) is stated for the top row only; the bottom-row case follows by the flip.

\paragraph{S5--S7. Vertical pairs.}
For the vertical edges $a$ and $b$, $v_a$ and $v_b=Fv_a$ split into flip-even and flip-odd parts $v^\pm$. Two vertical edges of the same type at
offset $m$ have $J^2\Cov=\langle v,S^{m-1}v\rangle\ge0$ in the bulk, exactly, since $S\ge0$. The following statements concern the flip pairs, an edge
$a_j$ and an edge $b_{j'}$. S5 and S6 are statements about the infinite strip; S7 carries them to $P_3\times P_n$ away from the ends, and S8
treats the remaining vertical pairs.

\begin{proposition}[S5: the binding pair, $\dagger$]\label{ts:S5}
For $N\in\{3,4\}$ and every $J\ge300$, in the bulk, the edges $a_j$ and $b_{j+1}$ satisfy $J^2\Cov(s_{a_j},s_{b_{j+1}})\ge c_5(N)$ for a
constant $c_5(N)>0$.
\end{proposition}
\noindent We call the flip pair $(a_j,b_{j+1})$ at offset one the binding pair: by S6, a lower bound on its covariance gives a lower bound on the covariance of the flip pairs at every offset $m\ge2$. Here $c_5$ is the minimum, over the certified subintervals of $J$, of the Bessel lower bound on $\|v^+\|^2/t^2$ minus the bound from
the residual identity on $\|v^-\|^2/t^2$ and the vacuum correction.

\begin{proposition}[S6: flip pairs in the bulk, $\dagger$]\label{ts:S6}
For $N\in\{3,4\}$, every $J\ge300$ and every offset $m\ge2$, with $R^+=\langle v^+,Sv^+\rangle/\|v^+\|^2$ and $\rho\ge\lambda_1^{\rm odd}/\lambda_0$:
the certified lower bound for $R^+$ is at least $\rho$, and therefore $J^2\Cov_m\ge J^2\Cov_1\,\rho^{m-1}>0$.
\end{proposition}

\begin{proposition}[S7: vertical pairs away from the ends, $\dagger$]\label{ts:S7}
For $N\in\{3,4\}$, every $J\ge300$ and every $n$, every vertical pair of $P_3\times P_n$ without a common vertex whose two end exponents are at least $d_N=3$ (flip pairs)
or at least $d_N'=1$ (pairs of the same type) has $\Cov>0$.
\end{proposition}
\noindent The proof uses Jensen's inequality at the offsets $1\le m\le m_J$ and the top even mode at $m\ge m_M$, the two ranges overlapping.

\paragraph{The data of S6 and S7.}
On a piece with left end $J_{\rm lo}$, the Ritz data come from the certified Gram and transfer matrices $G$ and $T$ of the flip-even trial
functions $(\hat\psi,e_1,e_3)$, taken in a fixed basis. The floating-point eigenvector matrix $U$ of $Tu=\mu Gu$ at $t_c=1/J_{\rm lo}$ is
computed from the midpoints of the certified coefficients and used as an exact matrix, and the Ritz matrix is $A'=L^{-1}(U^{\mathsf T}TU)
L^{-\mathsf T}$ with $L$ the Cholesky factor of $U^{\mathsf T}GU$. All Ritz quantities are in units of $\lambda_h$, so that $\hat\mu$ becomes
$\hat m$. With $\mu_0$ the largest lower end of the diagonal of $A'$ on the piece, the lower bound for $\lambda_0$ is
$\lambda_{0,\rm lo}=\max(\mu_0,(1-\varepsilon_r/c)\hat m)$. The even bound on the complement of $\Omega_0$ is
\[
L_1^{\rm even}=\big(U^{(3)}_N(t)+R_N-A'^2_{i_0i_0}-(A'_{i_yi_y}-R_y)^2-A'^2_{zz}\big)^{1/2},
\]
where $U^{(3)}_N(t)+R_N$ is the trace bound of S4(a), $i_0$ and $i_y$ are the rows with the largest and the smallest diagonal entry at the
midpoint of the piece (the vacuum and the lowest even cluster state), row $i_y$ is certified to have the smallest Gershgorin lower end on the
whole piece, $R_y$ is a Gershgorin radius of row $i_y$ valid on the whole piece and for every admissible input, and $A'_{zz}$ is the Ritz value
of the flip-odd trial function. The odd bound is the Hilbert--Schmidt bound
\[
L_1^{\rm odd}=\big(U^{(3)}_N(t)+R_N-A'^2_{i_0i_0}-A'^2_{i_xi_x}-A'^2_{i_yi_y}\big)^{1/2},
\]
with $i_x$ the remaining even row. Each of the two arguments is the smaller of its interval value on the piece and a mean-value form about the
midpoint (Lemma~\ref{ts:lemM}); where the condition on row $i_y$ fails, the even bound is replaced by the minimum over rows, each with its own
radius. With $L_1=\max(L_1^{\rm even},L_1^{\rm odd})$, $\rho_1=L_1/\lambda_{0,\rm lo}$ bounds $S$ on the complement of $\Omega_0$ and
$\rho=L_1^{\rm odd}/\lambda_{0,\rm lo}$ bounds it on the odd parity class. The amplitude $a_x$ and the Rayleigh bound $q_x'$ of the top even mode are
computed instead in the raw Cholesky basis of $G$, and $q_x'$ uses the upper bound $(1+\varepsilon_r)\hat m$ of Lemma~\ref{ts:S3cplus}.

In $P_3\times P_n$ the covariance of two vertical edges $X$ and $Y$ at offset $m$ is an exact identity in the centred insertions
$B_X=(T_{\xi_X}-c_bT)/\lambda_0$, $c_b$ the bulk mean, between the end states $\Omega_0+\varepsilon_L$ and $\Omega_0+\varepsilon_R$, with
$\|\varepsilon_L\|\le e=R_w\rho_1^{d_L}$, $R_w$ the relative size of the end vector off $\Omega_0$, and likewise on the right. For two edges of
the same type the Jensen step bounds the main term below by $P(P-2\eta)-\eta^2$, where $P$ is the Jensen lower bound for $\|B_X\Omega_0\|_m$,
$\|z\|_m^2=\langle z,S^{m-1}z\rangle$, and
\[
\eta=\rho_1^{(m-1)/2}\,n_B\,e,\qquad n_B\ge\|B_X\|,
\]
a bound on the whole insertion, both parity parts: since $-c_bT\le T_{\xi_X}-c_bT\le T_{\xi_X}$, $\|B_X\|\le\max(\|T_{\xi_X}\|/\lambda_0,c_b)$.
The step requires $P\ge\eta$ and $P(P-2\eta)-\eta^2-t_2>0$, where $t_2$ collects the second-order terms of the identity.

\paragraph{S8. Vertical pairs near the ends.}
\begin{proposition}[S8: vertical pairs near the ends, $\dagger$]\label{ts:S8}
For $N=3$ and every $J\ge300$, for $N=4$ and every $J\ge350$, and every $n\ge4$, a pair of distinct vertical edges of $P_3\times P_n$ without a
common vertex has $\Cov>0$ if one of its edges lies in column $1$ or $n$, or if $\min(d_L,d_R)$ is below the threshold of S7, $d_N$ for flip
pairs and $d_N'$ for pairs of the same type. This includes every such pair of the short strips, in which no pair reaches those thresholds.
\end{proposition}
In S8 we treat the flip pairs with $\min(d_L,d_R)\le2$, for $N=3$ and for $N=4$, and from $\min(d_L,d_R)=3$ on we use S7. The pairs of the same type are treated in S8 at $\min(d_L,d_R)=0$, and in S7 from $\min(d_L,d_R)=1$ on.
On the first piece of its range (near $J=350$ for $N=4$ and near $J=300$ for $N=3$), the certificate of S8
 uses the trace bound of S4(a) as certified and would fail with a slightly larger bound.

\paragraph{The pairs with a top-row or bottom-row edge.}
For $n\ge5$, Appendix~\ref{app:stb} treats the pairs outside S0 with a top-row or bottom-row edge and no middle-row horizontal edge: away from
the ends by S9(h), which rests on the steps in the bulk; near the ends by S9(i) and Proposition~\ref{ts:NE}; and by whole-graph certificates for the
overlapping pairs at $n=5$ and in the rows that S9(i) excludes.

\paragraph{Uniformity in $J$.}
Every certified quantity above has the following form; the steps refer back to this paragraph. On each piece of a partition of $t\in(0,1/300]$ the quantity is
a polynomial in $t$ with certified coefficient enclosures, plus remainders; each remainder is nonincreasing in $J$ for the reason stated with
it (frozen tilts, Chernoff factors, or $J^pe^{-cJ}$ with $J\ge J_0$) and is bounded on the piece by its value at the smallest $J$ of the piece. The
last piece contains $t=0$. Radii, tilts, quadrature tolerances and Chernoff parameters are frozen at $J=300$.
Here and below, a quantity at $t=0$ means its limit as $t\to0$. A statement at $t=0$ about the transfer operator, its eigenvectors, the
insertions or the end vectors is a statement about the Gaussian model of Lemma~\ref{ts:lemG0}. Lemmas~\ref{ts:lemGL} and~\ref{ts:lemLim} show
that the following converge to their counterparts in that model: the rescaled operators $Z^*Z$ and $Z^*M_hZ$, where $Z=K^{1/2}V^{1/2}$; the
eigenvalues $\lambda_0/\kappa_t$, $s_x$ and $s_y$; suitable multiples of the vectors $Z^*\Omega_0$, $Z^*u_x$, $Z^*u_y$ and $V^{1/2}\one$; and the
scalar quantities of Lemma~\ref{ts:lemFrame}. No other convergence is claimed.
Composite quantities, such as $\varepsilon_r$, $s$, $\tau$ and the Ritz data, are evaluated on each piece in interval arithmetic
from these enclosures.
For the centred enclosures of S5--S8 we use the following mean-value lemma.

\begin{lemma}[mean-value form]\label{ts:lemM}
Let $Z\subset\mathbb R^d$ be a box with centre $z_m$ and half-widths $r_1,\dots,r_d$, let $\Theta$ be any set, and let $G:Z\times\Theta\to\mathbb R$
be such that $z\mapsto G(z,\theta)$ is $C^1$ on a neighbourhood of $Z$ for every $\theta\in\Theta$. Let $F$ be an interval that contains
$G(z_m,\theta)$ for every $\theta\in\Theta$, and $D_1,\dots,D_d$ intervals with $\partial G/\partial z_j(z,\theta)\in D_j$ for all $z\in Z$ and
$\theta\in\Theta$. Then $G(z,\theta)\in F+\sum_jD_j[-r_j,r_j]$ for all $z\in Z$ and $\theta\in\Theta$.
\end{lemma}

\begin{proof}
Fix $z$ and $\theta$. The segment from $z_m$ to $z$ lies in $Z$, and $g(\sigma)=G(z_m+\sigma(z-z_m),\theta)$ is $C^1$ near $[0,1]$. By the mean
value theorem $g(1)=g(0)+g'(\sigma_0)$ for some $\sigma_0\in(0,1)$, with $g(0)\in F$ and
$g'(\sigma_0)=\sum_j\partial_jG(\zeta,\theta)(z_j-z_{m,j})\in\sum_jD_j[-r_j,r_j]$ for a point $\zeta\in Z$.
\end{proof}

Since $\theta$ is frozen at the target value of $t$, a true deviation needs only to lie in a single
box valid on the whole piece: if a target $\Phi$ satisfies $\Phi(t)\le G(z^*(t),\theta^*(t))$ with $z^*(t)\in Z$ and $\theta^*(t)\in\Theta$ for
every $t$ in a piece, then $\Phi(t)\le\sup\big(F+\sum_jD_j[-r_j,r_j]\big)$ there. Such deviations include the offset of an input inside the radius of its certified ball or inside an allowance (a certified margin on both sides of a computed value that covers an error with a proven bound). The lemma is applied under the following conditions, tagged (M1)--(M6). Each true
input is a polynomial in $t$ with coefficients in certified balls plus an offset in a single box valid on the piece; the form $G$ bounds the target
at every admissible input; every constant inside $G$ that stands for a bound holds on all of $Z\times\Theta$; and the fixed choices of $G$
(orderings, Gershgorin rows, bases) are part of its definition (M1). $F$ and the $D_j$ are inclusion-isotone interval evaluations of $G$ and of
its derivatives, with the same choices and constants (M2--M4). Every square-root argument and Cholesky pivot is certified positive and every
divisor nonzero, with no absolute value, maximum or minimum at a kink; otherwise the naive bound is used on that piece (M5). For a one-sided target the smaller of the naive and centred bounds is used, and for a two-sided one their intersection; an empty intersection stops the computation (M6).

\begin{theorem}[special cases of Theorem~\ref{thm:D}]\label{thm:Dparts}
Let $N\in\{3,4\}$ and let all couplings of $P_3\times P_n$ equal $J$, with the notation of Theorem~\ref{thm:D}.
\begin{enumerate}
\item[(a)] For $n=3$, $\Cov(s_e,s_f)\ge0$ for every pair of edges $e\ne f$ and every $J\ge0$.
\item[(b)] For every $n\ge1$, $\Cov(s_e,s_f)\ge0$ for every pair of edges $e\ne f$ and every $0\le J\le300$
($0\le J\le350$ at $N=4$).
\item[(c)] For every $n\ge1$ and every $J\ge0$, $\Cov(s_e,s_f)\ge0$ for every pair of vertical edges $e\ne f$, and for every pair of
edges $e\ne f$ if $n\le2$.
\item[(d)] For $n=4$ and every $J\ge0$, $\Cov(s_e,s_f)\ge0$ for every pair of edges $e\ne f$.
\item[(e)] For $n\le5$ and every $J\ge0$, $\Cov(s_e,s_f)\ge0$ for every pair of edges $e\ne f$.
\item[(f)] For every $n\ge1$ and every $J\ge0$, $\Cov(s_e,s_f)\ge0$ for every pair of edges $e\ne f$ neither of which is a horizontal
edge of the middle row.
\end{enumerate}
\end{theorem}
\noindent Theorem~\ref{thm:D}(i) contains parts~(a)--(f). Parts~(e) and~(f) contain parts~(a), (c) and~(d), which enter the proofs of parts~(e) and~(f).

\paragraph{The strips at every coupling.}
Theorem~\ref{thm:D} collects the results on the strips at every coupling, and Theorem~\ref{thm:Dparts} collects the special cases that enter the proof of Theorem~\ref{thm:D}. Part~(b) combines the case $J=0$, Theorem~\ref{thm:D}(ii) and
Corollary~\ref{cor:rhstrips}. Part~(c) adds Theorem~\ref{ts:thmSV}. For $n\le2$ both parts use Theorems~\ref{thm:B}, \ref{thm:C}
and~\ref{thm:shared}. Pairs with a common vertex have $\Cov(s_e,s_f)\ge0$ at every $J$ by Theorem~\ref{thm:shared}. Part~(d) follows for $J\le300$ ($J\le350$ at $N=4$) from part~(b). For larger $J$, Theorem~\ref{ts:thmSV} covers the pairs of $P_3\times P_4$ with two vertical edges, S0 covers the top-bottom and left-right mirror pairs as well as the pairs with a common vertex, and Proposition~\ref{ts:P34} covers every other pair.
Parts~(e) and~(f) follow from part~(b) for $J\le300$ ($J\le350$ at $N=4$). For larger $J$ and $n\le4$, both follow from parts~(a), (c)
and~(d). For $n=5$, part~(e) follows from S0, Theorem~\ref{ts:thmSV} and Proposition~\ref{ts:P35}. For $n\ge5$, part~(f) follows from S0,
Theorem~\ref{ts:thmSV} and the steps for the pairs with a top-row or bottom-row edge. Theorem~\ref{thm:D}(i) follows from part~(b) for $J\le300$
($J\le350$ at $N=4$) and from part~(e) for $n\le5$; for $n\ge6$ and larger $J$ it follows from part~(f) and Theorem~\ref{ts:thmMR}. The
following table lists both the steps for the pairs with a top-row or bottom-row edge and the other proved steps. At $N=4$ the steps S8 and S9(i) start at $J=350$, and so do
Propositions~\ref{ts:NE}, \ref{ts:P35}, \ref{ts:O5}, \ref{ts:M1} and~\ref{ts:M2}; Corollary~\ref{cor:rhstrips} covers $300\le J\le350$.
\begin{center}
\small
\begin{tabular}{p{6.0cm}p{3.0cm}p{2.2cm}}
pairs & steps & statement\\ \hline
a common vertex; the mirror pairs & S0 & Thm.~\ref{ts:thmSV}, Thms.~\ref{thm:D} and~\ref{thm:Dparts}\\
two vertical edges without a common vertex, both end exponents at least the thresholds & S7 (S5, S6) & Thm.~\ref{ts:thmSV}\\
two vertical edges near an end & S8 & Thm.~\ref{ts:thmSV}\\
a top-row or bottom-row edge, no middle-row horizontal edge, $n\ge6$, away from the ends & S9(h) (S4(c), S9 in the bulk) & Thm.~\ref{thm:Dparts}(f)\\
a top-row or bottom-row edge with an edge in overlapping columns, no middle-row horizontal edge, $n\ge6$, near an end, except four rows at $N=4$ (rows in the sense of Appendix~\ref{app:stb}) and their mirror images & S9(i) & Thm.~\ref{thm:Dparts}(f)\\
the four rows at $N=4$ and their mirror images, $n=6,7$ & Prop.~\ref{ts:O5} & Thm.~\ref{thm:Dparts}(f)\\
a top-row or bottom-row edge, no middle-row horizontal edge, separated, $n\ge5$, near an end & Prop.~\ref{ts:NE} & Thm.~\ref{thm:Dparts}(f)\\
a horizontal edge of the middle row, no common vertex, not a mirror pair, not an end pair, $n\ge6$ & Props.~\ref{ts:M1}, \ref{ts:M2} (Props.~\ref{ts:MR}, \ref{ts:PJ}) & Thm.~\ref{ts:thmMR}, Thm.~\ref{thm:D}(i)\\
the end pairs of Theorem~\ref{ts:thmMR}, $n\ge6$ & Lemma~\ref{lem:corner}, S0 & Thm.~\ref{ts:thmMR}, Thm.~\ref{thm:D}(i)\\
$n=5$: a horizontal edge, no common vertex, not a mirror pair & Prop.~\ref{ts:P35} & Thm.~\ref{thm:Dparts}(e), (f)\\
$n=4$: a horizontal edge, no common vertex, not a mirror pair & Prop.~\ref{ts:P34} & Thm.~\ref{thm:Dparts}(d)
\end{tabular}
\end{center}
\begin{remark}\label{rem:strict}
For $J>20$ strict inequality in Theorem~\ref{thm:D} is certified for the following pairs. For $n\ge4$ and $20<J\le300$, or $20<J\le350$
at $N=4$, the inequality is strict for every pair other than the two vertical edges of the same column (Corollary~\ref{cor:rhstrips}). For $n\ge4$ and $J\ge300$, it is strict for every
pair of vertical edges other than the two vertical edges of the same column (Propositions~\ref{ts:S7} and~\ref{ts:S8}, with
Corollary~\ref{cor:rhstrips} in place of Proposition~\ref{ts:S8} at $N=4$ and $300\le J\le350$).
For $J\ge300$ ($J\ge350$ at $N=4$), Propositions~\ref{ts:P34}, \ref{ts:S9i}, \ref{ts:S9h}, \ref{ts:NE}, \ref{ts:P35} and~\ref{ts:O5} give strict
inequality on the pairs they cover, as does the strict clause of Theorem~\ref{ts:thmMR}. The whole-graph certificates bound $J^2\Cov(s_e,s_f)$ below by a positive constant.
\end{remark}
\begin{proposition}[$P_3\times P_4$ at strong coupling, $\dagger$]\label{ts:P34}
For $N=3$ and every $J\ge300$, and for $N=4$ and every $J\ge350$, $\Cov(s_e,s_f)>0$ for every pair of distinct edges of $P_3\times P_4$ that
contains a horizontal edge, has no common vertex and is not a mirror pair for the reflection in the middle row or in the vertical midline.
\end{proposition}
\begin{proof}
The proof is that of Lemma~\ref{lem:LBu}, with the expansion carried to third order on the whole graph and $J_1=300$ ($J_1=350$ at $N=4$).
Both reflections preserve the model with all couplings equal, so $\Cov(s_e,s_f)$ is constant on each orbit of pairs under them, and the $72$
pairs of the statement fall into $19$ orbits. For one pair of each orbit, at $N=3$ and at $N=4$, the certified lower bound for $J^2\Cov(s_e,s_f)$
is positive on every piece of $[J_1,\infty)$; the smallest of these bounds is $8.62\cdot10^{-6}$ at $N=3$ and $1.06\cdot10^{-7}$ at $N=4$.
\end{proof}

\section{The computations}\label{sec:comp}
Every step marked $\dagger$ is a computer calculation in rigorous arithmetic. Recoupling coefficients, series coefficients and Gaussian moments are
exact rationals. Bessel functions, exponentials and square roots are evaluated in midpoint-radius ball arithmetic \cite{Jo17} or in interval arithmetic
\cite{mpm}, and every final scalar is rounded in the direction that keeps the inequality valid. Dependence on the coupling is handled by Taylor models with
rigorous remainders. The certificates of the middle row combine the certified enclosures of their inputs in interval arithmetic, with decimal endpoints rounded outward. For each step the range and the arithmetic are listed in the
table. The controls are deliberately falsified inputs, which the checks must reject and all of which were detected, or
independent recomputations; they are listed step by step in the supplementary document, together with the record and checksum of every certified
run. An interval computation certifies the enclosures of Lemmas~\ref{lem:fourstate} and~\ref{lem:overlaps}, with evaluations at $50$ and $60$ digits as controls; the range of $\nu_k$ and the lower end of $\mu_1$ follow by hand in the proof of Lemma~\ref{lem:fourstate}. A computation in exact rationals certifies Proposition~\ref{c:prop:W4} and the minor for the truncated weight in Remark~\ref{c:rem:general}, and it is also listed in the supplementary document. The passage to the exponential weight in that remark is by hand.

\begin{center}
\small
\begin{tabular}{p{4.2cm}p{3.4cm}p{3.6cm}}
step & range & arithmetic\\ \hline
Lemmas~\ref{lem:fourstate}, \ref{lem:overlaps}, $N=3,4$ & $J\in(0,1/100]$ & intervals, monotone power series\\
Theorem~\ref{thm:stripcover}, $N=4$ & $J\in[0.0099,20.064]$ & balls, Taylor models in $J$\\
Theorem~\ref{thm:stripcover}, $N=3$ & $J\in[0.0099,20.070]$ & balls, Taylor models in $J$\\
Theorem~\ref{thm:hubcover}, $N=3,4$ & $\beta\in[20,100.68]$ & balls, Taylor models in $\beta$\\
Lemma~\ref{lem:LBu}, $N=3$ & $J\ge80$ & exact moments, balls, subdivision in $1/J$\\
Lemma~\ref{lem:LBu}, $N=4$ & $J\ge100$ & exact moments, balls, subdivision in $1/J$\\
Theorem~\ref{thm:rhcover}, $N=3,4$ & $J\in[20,300]$ ($[20,350]$ for $N=4$) & balls, Taylor models in $J$\\
S1, S2 (Props.~\ref{ts:S1}, \ref{ts:S2}), $N=3,4$ & $J\ge300$ & exact moments, balls\\
S3 (Prop.~\ref{ts:S3}), $N=3,4$ & $J\ge300$ & exact moments, balls\\
S4 (Prop.~\ref{ts:S4}), $N=3,4$ & $J\ge300$ & exact moments, balls\\
S5--S8 (Props.~\ref{ts:S5}--\ref{ts:S8}; Theorem~\ref{ts:thmSV}), $N=3,4$ & $J\ge300$ ($J\ge350$ for S8 at $N=4$) & balls, subdivision in $1/J$\\
S9(i) (Prop.~\ref{ts:S9i}), $N=3,4$ & $J\ge300$ ($J\ge350$ at $N=4$) & balls, subdivision in $1/J$\\
S4(c), S9(b), (d$'$), (e), (f), (g), (j) (Props.~\ref{ts:S4c}, \ref{ts:S9bulk}), $N=3,4$ & $J\ge300$ & balls, subdivision in $1/J$\\
S9(h) (Prop.~\ref{ts:S9h}), $N=3,4$ & $J\ge300$ & balls, subdivision in $1/J$\\
separated pairs near the ends (Prop.~\ref{ts:NE}), $N=3,4$ & $J\ge300$ ($J\ge350$ at $N=4$) & end states, balls, subdivision in $1/J$\\
$P_3\times P_5$; the rows of $P_3\times P_6$, $P_3\times P_7$ at $N=4$ (Props.~\ref{ts:P35}, \ref{ts:O5}) & $J\ge300$ ($J\ge350$ at $N=4$) & exact moments, balls, subdivision in $1/J$ (orders three to five)\\
the middle row (Props.~\ref{ts:M1}, \ref{ts:M2}), $N=3,4$ & $J\ge300$ ($J\ge350$ at $N=4$) & balls, outward-rounded intervals, subdivision in $1/J$\\
Lemma~\ref{ts:lemUV} (last claim), $N=3,4$ & $J\ge300$ & products of certified upper ends, rounded up\\
Proposition~\ref{ts:P34} ($P_3\times P_4$), $N=3,4$ & $J\ge300$ ($J\ge350$ at $N=4$) & exact moments, balls, subdivision in $1/J$ (third order)\\
Proposition~\ref{c:prop:W4} & fixed multiplicities & exact rationals\\
Remark~\ref{c:rem:general} & four points & exact rationals\\
\end{tabular}
\end{center}

\section*{Data availability}
The deposit at Zenodo, \url{https://doi.org/10.5281/zenodo.24641019}, contains the programs with their inputs and outputs, the Lean sources of the formal
verification other than the formalization of part~(ii) of Theorem~\ref{thm:D}, which has its own record, \url{https://doi.org/10.5281/zenodo.24641021}, and checksums for every step marked $\dagger$, together with the evidence for Conjecture~\ref{conj:U}. The moment tables read by the
certified computations are deposited separately, at \url{https://doi.org/10.5281/zenodo.24586686}. The supplementary document
\emph{Run protocol, records and controls of the certified computations}, \url{https://doi.org/10.5281/zenodo.24652409}, gives the rules by which the runs of
Theorem~\ref{thm:rhcover} were accepted and by which the unions of their subintervals were formed; the record, checksum, outcome and controls
of every certified run, including the runs of Appendix~\ref{app:stb}; and the scope and assumptions of the formal verification.

\appendix
\section{Proof of Theorem~\ref{thm:weak}}\label{app:weak}

Throughout, $0<J\le J_0:=1/100$ and $n\ge3$. We give the proof for $N=4$ and list the changes for $N=3$ in Section~\ref{app:N3}.
We use the notation of Section~6.3, with $\mathbf b$ the boundary vector.

\subsection{Levels and the four-state block}
The level of $e_s$ is $(t+h+b)/2$. Level $0$ is spanned by $e_0=\mathbf 1$, and level $1$ by $e_{110}=\sqrt NX$, $e_{101}=\sqrt N\,\sigma_T\cdot\sigma_B$ and
$e_{011}=\sqrt NY$. Let $\mathcal H_4$ be their span, $P$ its projection, $Q=1-P$, and $P_0,P_1$ the projections onto levels $0$ and $1$.
Put $T_4=PTP$, $T_\infty=QTQ$ and $C=QTP$, and let $\mu_1\ge\dots\ge\mu_4$ be the eigenvalues of $T_4$ with unit eigenvectors $\psi_k$.

Let $X$ be a coordinate of a uniform point of $S^{N-1}$, and put $k_0=\E e^{JX}$, $k_1=\E Xe^{JX}$, $m_2=\E X^2e^{JX}$, $m_3=\E X^3e^{JX}$,
$A=(k_0-m_2)/(N-1)$, $B=(Nm_2-k_0)/(N-1)$, $\kappa_0=k_0^3$ and $\kappa_1=k_1^2k_0$. Given $\sigma_M$, the variables $X$ and $Y$ are independent,
$\E[\sigma_Te^{JX}\mid\sigma_M]=k_1\sigma_M$ and $\E[\sigma_T\sigma_T^{\mathsf T}e^{JX}\mid\sigma_M]=A\,I+B\,\sigma_M\sigma_M^{\mathsf T}$. Hence, in the basis
$(e_0,e_{110},e_{101},e_{011})$, $T_4=D^{1/2}V_4D^{1/2}$ with $D=\mathrm{diag}(\kappa_0,\kappa_1,\kappa_1,\kappa_1)$ and
\[
V_4=\begin{pmatrix}
k_0^2&\sqrt Nk_0k_1&\sqrt Nk_1^2&\sqrt Nk_0k_1\\
\sqrt Nk_0k_1&Nk_0m_2&Nk_1m_2&Nk_1^2\\
\sqrt Nk_1^2&Nk_1m_2&N(NA^2+2AB+B^2)&Nk_1m_2\\
\sqrt Nk_0k_1&Nk_1^2&Nk_1m_2&Nk_0m_2
\end{pmatrix}.
\]
The blocks of $T_X$ and $T_{XY}$ follow in the same way, with $A'=(k_1-m_3)/(N-1)$ and $B'=(Nm_3-k_1)/(N-1)$:
{\setlength{\arraycolsep}{3pt}
\[
(XV)_4=\begin{pmatrix}
k_0k_1&\sqrt Nk_0m_2&\sqrt Nk_1m_2&\sqrt Nk_1^2\\
\sqrt Nk_0m_2&Nk_0m_3&Nk_1m_3&Nk_1m_2\\
\sqrt Nk_1m_2&Nk_1m_3&N(NAA'+A'B+AB'+BB')&Nm_2^2\\
\sqrt Nk_1^2&Nk_1m_2&Nm_2^2&Nk_1m_2
\end{pmatrix},
\]}
\[
(XYV)_4=\begin{pmatrix}
k_1^2&\sqrt Nm_2k_1&\sqrt Nm_2^2&\sqrt Nm_2k_1\\
\sqrt Nm_2k_1&Nm_3k_1&Nm_3m_2&Nm_2^2\\
\sqrt Nm_2^2&Nm_3m_2&N(NA'^2+2A'B'+B'^2)&Nm_2m_3\\
\sqrt Nm_2k_1&Nm_2^2&Nm_2m_3&Nm_3k_1
\end{pmatrix}.
\]
In the basis $e_0$, $e_+=(e_{110}+e_{011})/\sqrt2$, $e_{101}$, $e_-=(e_{110}-e_{011})/\sqrt2$, the first three vectors are even and $e_-$ is odd under the
top--bottom reflection, and $T_4=E_3\oplus(\mu_3)$ with $\mu_3=\kappa_1h_-$,
\[
E_3=\begin{pmatrix}k_0^5&a&b\\a&\kappa_1h_+&\kappa_1\omega\\b&\kappa_1\omega&\kappa_1h_1\end{pmatrix},
\]
where
\begin{gather*}
a=\sqrt{2N}\,k_0^3k_1^2,\qquad b=\sqrt N\,k_0^2k_1^3,\qquad h_\pm=N(k_0m_2\pm k_1^2),\\
\omega=\sqrt2\,N\,k_1m_2,\qquad h_1=N(NA^2+2AB+B^2).
\end{gather*}

\subsection{Scalar and level bounds}
The coordinate $X$ has density proportional to $(1-x^2)^{(N-3)/2}$, so $\E X^{2p}=C_p/4^p$ at $N=4$, with $C_p$ the Catalan numbers, and $1/(2p+1)$ at $N=3$.
Therefore $k_0-1$, $k_1/J$, $m_2$, $m_3/J$ and $k_2/J^2$ are power series in $J^2$ with nonnegative coefficients, and the ratios of consecutive terms beyond the first
are at most $J^2/19$. For $N=4$ this gives
\begin{gather*}
1+\tfrac{J^2}8\le k_0\le1+\tfrac{J^2}8+\tfrac{J^4}{190},\qquad \tfrac J4\le k_1\le\tfrac J4+\tfrac{J^3}{47},\qquad \tfrac14\le m_2\le\tfrac14+\tfrac{J^2}{15.9},\\
\tfrac J8\le m_3\le\tfrac J8+\tfrac{J^3}{76},\qquad k_2\le\tfrac{J^2}{24}\big(1+\tfrac{J^2}{15.9}\big).
\end{gather*}
Since $k_\ell=(J/2)^\ell\sum_ja_jJ^{2j}$ with $a_j\ge0$, we have $\ell/J\le r_\ell\le\ell/J+J(1+J^2)/(2(\ell+2))$, and $\rho:=r_1-r_0\in[1/J-J/12-J^3,\,1/J-J/12+J^3]$.
Also $e^{2J}\le1.0203$ and $\rho_2:=e^{2J}-1-2J\le2.014J^2$.

Let $\kappa_2=\sup\{k_s:\ s\text{ of level}\ge2\}$. The triples $(2,1,1)$ and their permutations give $k_1^2k_2$. For $(2,2,0)$ and its permutations,
$k_2^2k_0<(J/2)^4/24\le k_1^2k_2$, and every triple of level at least $3$ has $k_s\le(J/2)^{2\cdot\mathrm{level}}e^{3J^2/8}/216<(J/2)^4/24$. Hence
\[
\kappa_0\le1+0.3751J^2,\quad \kappa_1\in\big[\tfrac{J^2}{16},\tfrac{J^2}{16}(1+0.3J^2)\big],\quad \kappa_2=k_1^2k_2\le\tfrac{J^4}{384}(1+0.24J^2).
\]
Since $0<V\le e^{2J}$, we have $0\le T\le e^{2J}K$ and $\|P_ATP_B\|\le e^{2J}(\kappa_A\kappa_B)^{1/2}$ for sets $A,B$ of basis states with $\kappa_A=\max_Ak_s$.
Write $V=1+JW+R_2$ with $W=X+Y$ and $|R_2|\le\rho_2$. Multiplication by $W$ changes the level by at most one. Thus
\begin{gather*}
\tau_\infty:=\|T_\infty\|\le\tfrac{J^4}{376},\qquad c_0:=\|CP_0\|\le\rho_2\sqrt{\kappa_0\kappa_2}\le0.1028J^4,\\
c_1:=\|CP_1\|\le(2J+\rho_2)\sqrt{\kappa_1\kappa_2}\le0.0258J^4,
\end{gather*}
and $c:=\|C\|\le0.1286J^4$.

\subsection{Spectral location}
\begin{lemma}\label{lem:schur}
For $\lambda>\tau_\infty$ put $F(\lambda)=T_4+C^*(\lambda-T_\infty)^{-1}C$.
\begin{enumerate}
\item[(i)] The number of eigenvalues of $T$ above $\lambda$ equals the number of eigenvalues of $F(\lambda)$ above $\lambda$. In particular $\lambda_5\le\tau_\infty$.
\item[(ii)] $\lambda_k\ge\mu_k$ for $k\le4$, and if $\mu_k>\tau_\infty$ and $\mu_{k-1}>\mu_k$ (or $k=1$), then $\lambda_k\le\mu_k+c^2/(\mu_k-\tau_\infty)$.
\item[(iii)] If $\lambda_k>\tau_\infty$ is simple with eigenvector $\varphi_k=\hat\psi_k\oplus\chi_k$, $\hat\psi_k\in\mathcal H_4$, then $\chi_k=(\lambda_k-T_\infty)^{-1}C\hat\psi_k$ and
$F(\lambda_k)\hat\psi_k=\lambda_k\hat\psi_k$ with $\|F(\lambda_k)-T_4\|\le g_k:=c^2/(\lambda_k-\tau_\infty)$. If $\delta_k:=\min_{j\ne k}|\mu_j-\mu_k|>|\lambda_k-\mu_k|$, the
component $w_k$ of $\hat\psi_k$ orthogonal to $\psi_k$ satisfies $\|w_k\|\le g_k\|\hat\psi_k\|/(\delta_k-|\lambda_k-\mu_k|)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The lower block $T_\infty-\lambda$ of $T-\lambda$ is negative definite. Congruence by a block-triangular map turns $T-\lambda$ into $(F(\lambda)-\lambda)\oplus(T_\infty-\lambda)$,
and Haynsworth's inertia additivity gives (i). The first part of (ii) is the min--max principle for the compression $T_4$. For the second, $F(\lambda)\le T_4+c^2/(\lambda-\tau_\infty)$,
so at $\lambda=\mu_k+c^2/(\mu_k-\tau_\infty)$ at most $k-1$ eigenvalues of $F(\lambda)$ exceed $\lambda$. Part (iii) is the Schur-complement form of the eigenvalue equation,
projected onto $\psi_k^\perp$, where $|T_4-\lambda_k|\ge\delta_k-|\lambda_k-\mu_k|$.
\end{proof}

\subsection{The four-state eigen-data}
\begin{lemma}[$\dagger$]\label{lem:fourstate}
For $N=4$ and all $J\in(0,J_0]$, with $\hat\mu=\mu/\kappa_1$:
\begin{enumerate}
\item[(a)] $1+0.625J^2\le\mu_1\le1+0.6253J^2$ and $\hat\mu_3-1\in J^2[0.1249,0.1270]$.
\item[(b)] $\hat\mu_2-\hat\mu_3\ge0.3522J$, $\hat\mu_3-\hat\mu_4\ge0.3516J$, $\hat\mu_2,\hat\mu_3,\hat\mu_4\in[1-0.36J,1+0.36J]$, and $\mu_2+\mu_4-2\mu_3\ge0.12\,\kappa_1J^2$.
\item[(c)] $\psi_1=N_1(1,\beta,\gamma,\beta)$ with $N_1=(1+2\beta^2+\gamma^2)^{-1/2}$, $\beta\in\frac{J^2}8[0.9999,1.0001]$ and $\gamma\in\frac{J^3}{32}[0.99986,1.0003]$; $\psi_3=e_-$;
and the even cluster vectors are $\psi_2=(\psi_2(0),\allowbreak\nu_2\cos\theta_2/\sqrt2,\allowbreak\nu_2\sin\theta_2,\allowbreak\nu_2\cos\theta_2/\sqrt2)$ and
$\psi_4=(\psi_4(0),\allowbreak\nu_4\sin\theta_4/\sqrt2,\allowbreak-\nu_4\cos\theta_4,\allowbreak\nu_4\sin\theta_4/\sqrt2)$, with $\theta_k=\pi/4+\epsilon_k$ and $\epsilon_k\in J[0.0866,0.0886]$ for $k=2,4$,
$|\psi_k(0)|\le0.1768J^2$ and $\nu_k=(1-\psi_k(0)^2)^{1/2}\in[1-J^4/63,1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each of $(k_0-1)/J^2$, $k_1/J$, $(k_1/J-1/N)/J^2$, $(m_2-1/N)/J^2$, $m_3/J$ and $k_2/J^2$ is a power series in $J^2$ with nonnegative coefficients. It is therefore
monotone on $(0,J_0]$ and lies between its values at $0$ and at $J_0$. The value at $J_0$ is summed in interval arithmetic \cite{mpm}, with the tail bounded by twice the last
term. The quantities in the lemma are rational expressions in these remainders, in $J\in[0,J_0]$ and in $J^2\in[0,J_0^2]$, treated as independent intervals.
The leading constants are cancelled by hand before evaluation, so no interval that contains zero is a divisor; for instance, the range of $\beta$ in (c) comes from the enclosure of $(8\beta/J^2-1)/J^2$. The even cluster eigenvalues are the
eigenvalues of the Schur complement of $E_3$ onto $(e_+,e_{101})$, evaluated at $z$ with $|z/\kappa_1-1|\le0.6J$, and these eigenvalues satisfy $|z/\kappa_1-1|\le0.6J$ themselves.
For instance, the enclosures give $(\hat\mu_3-1)/J^2\in[0.124995,0.125006]$, $\epsilon_k/J\in[0.088354,0.088425]$ and $(\mu_2+\mu_4-2\mu_3)/(\kappa_1J^2)\in[0.12494,0.12506]$.
Here $\nu_k$ is fixed by normalization, and $1-\nu_k\le\psi_k(0)^2/(2-\psi_k(0)^2)$. The lower end of $\mu_1$ is exact:
$\mu_1\ge\langle e_0,E_3e_0\rangle=k_0^5\ge(1+J^2/8)^5\ge1+5J^2/8$.
\end{proof}

\noindent With $\sigma=N_1^2(\beta^2+\gamma^2)$ and $\sigma_h=2N_1^2\beta^2$, the centred four-state vectors of horizontal edges in the deep interior are
\begin{gather*}
\tilde u^{(t)}=\rho N_1(-\sigma,\beta(1-\sigma),\gamma(1-\sigma),-\sigma\beta),\\
\tilde u^{(bb)}=\rho N_1(-\sigma,-\sigma\beta,\gamma(1-\sigma),\beta(1-\sigma)),\\
\tilde u^{(h)}=\rho N_1(-\sigma_h,\beta(1-\sigma_h),-\sigma_h\gamma,\beta(1-\sigma_h)),
\end{gather*}
and the vertical ones are $\tilde u^{(a)}=(T_{X,4}-c_aT_4)\psi_1/\mu_1$ with $c_a=\langle\psi_1,T_{X,4}\psi_1\rangle/\mu_1$, and its reflection $\tilde u^{(b)}$.
Near an end, the four-state part of $\mathbf b$ is exactly $k_0^{7/2}(1,\beta_b,\gamma_b,\beta_b)$ with $\beta_b=\sqrt N\,k_1^2/k_0^2$ and $\gamma_b=\sqrt N\,k_1^3/k_0^3$.

\begin{lemma}[$\dagger$]\label{lem:overlaps}
In the four-state model, $\hat a_k=\langle\psi_k,\tilde u\rangle=\frac J{16}(\zeta_k+\delta_k)$ for $k=2,3,4$, where $\zeta=(1,\sqrt2,1)$ for $t,a$, $\zeta=(1,-\sqrt2,1)$ for $bb,b$,
and $\zeta=(2,0,2)$ for $h$, and for all $J\in(0,J_0]$:
\begin{enumerate}
\item[(a)] for $t,bb$: $\delta_2/J\in[0.26377,0.26579]$, $\delta_4/J\in[-0.26656,-0.26453]$;\\
for $a,b$: $\delta_2/J\in[0.26313,0.26579]$, $\delta_4/J\in[-0.26719,-0.26453]$;\\
for $h$: $\delta_2/J\in[-0.17902,-0.17670]$, $\delta_4/J\in[0.17454,0.17685]$, and $\hat a_3=0$;
\item[(b)] for every top--bottom pair, deep or at one or both ends,
\[
f(0):=\sum_{k=2}^4\hat a_k\hat b_k=\langle\tilde u,\tilde v\rangle\ge0.9994\,J^4/1024 .
\]
\end{enumerate}
\end{lemma}

\noindent The pairing in (b) is, up to $O(J^8)\rho^2$, the product of the $e_{101}$ components of the two centred vectors, each close to $\rho\gamma\approx J^2/32$.

\subsection{Uniform error bounds}
\begin{lemma}\label{lem:errors}
For $N=4$, every edge type and every position:
\begin{enumerate}
\item[(E0)] $|\lambda_k-\mu_k|\le0.266J^6$ $(k=2,3,4)$, $|\lambda_1-\mu_1|\le0.017J^8$, $\lambda_5\le J^4/376$, $\|w_k\|\le12.3J^3$ and $\|\chi_k\|\le0.415J^2$ $(k=2,3,4)$,
$\|\chi_1\|\le0.103J^4$, and $\varphi_3$ is odd while $\varphi_1,\varphi_2,\varphi_4$ are even.
\item[(E1)] $\|\varepsilon_L\|\le0.102J^4$, and $\|\varepsilon_L\|\le(\lambda_2/\lambda_1)^i\,0.102J^4$ at distance $i\ge1$ from the end. Also $\langle\varphi_1,\mathbf b\rangle\ge0.9999$.
\item[(E2)] The level-$\ge2$ part of $\tilde u$ has norm at most $0.45J^3$.
\item[(E3)] $\|\tilde u\|\le0.181J$.
\item[(E4)] $\|Q_5\tilde u\|\le0.78J^3$.
\item[(E5)] $\hat a_l=\frac J{16}(\zeta_l+\delta_l)$ with $|\delta_l|\le0.29J$ for top and bottom types and $|\delta_l|\le0.20J$ for $h$, $\delta_2-\delta_4\ge0.48J$ for top and bottom
types, and $\hat a_3=0$ for $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(E0) follows from Lemmas~\ref{lem:schur} and~\ref{lem:fourstate} with the constants of Section~A.2. The parities are exact because $T$ commutes with the
reflection. (E1) Write $\varphi_1=c\,K^{1/2}V(e_0+\eta)$ with $\|\eta\|\le(\kappa_1^{1/2}\|P_1\varphi_1\|+\kappa_2^{1/2}\|\chi_1\|)/(\kappa_0^{1/2}\varphi_1(0))\le0.0443J^3$.
Then $\mathbf b=c^{-1}\varphi_1-K^{1/2}V\eta$, and the splitting $V=1+JW+R_2$ gives $\|\mathbf b-\langle\varphi_1,\mathbf b\rangle\varphi_1\|\le0.101J^4$. Each transfer
step multiplies the component orthogonal to $\varphi_1$ by at most $\lambda_2/\lambda_1$. (E2) For a horizontal edge at an end, the level-$\ge2$ part is
$(R_\tau-c_e)Q\mathbf b/\langle\varphi_1,\mathbf b\rangle=(R_\tau-c_e)K^{1/2}QV\mathbf 1/\langle\varphi_1,\mathbf b\rangle$, and $\|R_\tau K^{1/2}Q\|=\sup_{\mathrm{level}\ge2}r(\tau_s)k_s^{1/2}\le J/9.79$ with $\|QV\mathbf 1\|\le\rho_2$;
the part with $c_e$ is $O(J^5)$. At distance $i\ge1$ the level-$\ge2$ part is $(R_\tau-c_e)K^{1/2}QVK^{1/2}g/\lambda_1$ with $g=T^{i-1}\mathbf b/(\lambda_1^{i-1}\langle\varphi_1,\mathbf b\rangle)$,
and by Lemma~\ref{lem:fourstate}, (E0) and (E1), $\|QVK^{1/2}g\|\le\rho_2\kappa_0^{1/2}|g(0)|+(2J+\rho_2)\kappa_1^{1/2}\|P_1g\|+e^{2J}\kappa_2^{1/2}\|Qg\|=\rho_2+O(J^4)$, which gives the same bound.
For a vertical edge it is $K^{1/2}Q(X-c_e)VK^{1/2}g/\lambda_1$, of norm at most $\kappa_2^{1/2}J\|XW\mathbf 1\|+O(J^4)\le0.03J^3$, where $\|XW\mathbf 1\|^2=\E X^2(X+Y)^2=3/16$. (E3) follows from Lemma~\ref{lem:overlaps},
(E0) and (E2). (E4) For $x\in\mathcal H_4$ we have $\|Q_5x\|^2=\|x\|^2-\sum_{l\le4}\langle\hat\psi_l,x\rangle^2$ with $\hat\psi_l=P\varphi_l$, and the Gram matrix of
$\hat\psi_1,\dots,\hat\psi_4$ is $1-(\langle\chi_j,\chi_k\rangle)_{j,k\le4}$. The top--bottom reflection commutes with $P$ and $Q_5$, and by (E0) $\hat\psi_1,\hat\psi_2,\hat\psi_4$
lie in the even part $\mathrm{span}\{e_0,e_+,e_{101}\}$ of $\mathcal H_4$ and $\hat\psi_3$ in the odd part $\mathrm{span}\{e_-\}$. Treating the two parts of $x$ separately gives
\[
\|Q_5x\|\le\max\big(\|\chi_1\|^2+\|\chi_2\|^2+\|\chi_4\|^2,\ \|\chi_3\|^2\big)^{1/2}\|x\|\le0.587J^2\|x\| .
\]
Taking $x=P\tilde u$ and using (E2) and (E3), we get $\|Q_5\tilde u\|\le\|Q_5P\tilde u\|+\|Q\tilde u\|\le0.587J^2\cdot0.181J+0.45J^3\le0.56J^3$. (E5) combines Lemma~\ref{lem:overlaps}(a) with
three shifts, in units of $J/16$. With $\hat\psi_l=\langle\psi_l,\hat\psi_l\rangle\psi_l+w_l$ and $1-\langle\psi_l,\hat\psi_l\rangle\le\|\chi_l\|^2+\|w_l\|^2$, the exact coefficient
is $\hat a_l=\langle\psi_l,\hat\psi_l\rangle\langle\psi_l,P\tilde u\rangle+\langle w_l,P\tilde u\rangle+\langle\chi_l,Q\tilde u\rangle$. The boundary shift of the model is at most
$16\rho\|P\varepsilon_L\|/J\le1.632J^2\le0.0164J$, by (E1) and $\rho\le1/J$. The difference between the model and $T$ at the same position is at most
$16\big((\|\chi_l\|^2+\|w_l\|^2)\|P\tilde u\|+d+\|\chi_l\|\,\|Q\tilde u\|\big)/J\le3.6J^4$, by (E0), (E2) and (E3), where $d\le0.17J^7$ is the distance from
$P\tilde u$ to its model vector, bounded as in Section~A.8; for the three sums below any $d\le0.4J^5$ suffices. The rotation within the cluster gives $16|\langle w_l,P\tilde u\rangle|/J\le16\|w_l\|\,\|P\tilde u\|/J\le35.7J^3\le0.0036J$.
With the values of Lemma~\ref{lem:overlaps}(a), $|\delta_l|\le0.26719J$ for top and bottom types and $0.17902J$ for $h$, and $\delta_2-\delta_4\ge0.52766J$, this
gives $0.2872J$, $0.1991J$ and $0.4876J$.
\end{proof}

\subsection{Pairs at distinct positions}
Let $e$ lie to the left of $f$ with $m\ge0$ free steps, as in Lemma~\ref{lem:modes}, and write $S_{cl}$ for the terms $l=2,3,4$ of \eqref{eq:modes}.
By (E3) and (E4), $|S_\infty|\le(\lambda_5/\lambda_1)^m(0.78J^3)^2$ and $|R_{CE}|\le(\lambda_2/\lambda_1)^{2m}(0.181J)^2(0.102J^4)^2$.

\emph{Pairs that are not top--bottom.} By (E5), $\hat a_l\hat b_l\ge(J/16)^2(1-0.29J)^2\ge0.994(J/16)^2$ for $l=2,4$, and $\hat a_3\hat b_3\ge0$ (it vanishes if
$h$ is involved, and both factors have the same sign otherwise). Hence $S_{cl}\ge1.988(J/16)^2(\lambda_4/\lambda_1)^m$. Since $\lambda_5\le\lambda_4$ and
$\lambda_2^2\le\lambda_1\lambda_4$, the remainder is at most $(\lambda_4/\lambda_1)^m(0.61J^6+3.5\cdot10^{-4}J^{10})$, which is less than $80J^4\,S_{cl}$.

\emph{Top--bottom pairs.} Here $S_{cl}=(\lambda_3/\lambda_1)^mF(m)$ as in the proof of Theorem~\ref{thm:criterion}. By (E0) and Lemma~\ref{lem:fourstate}(b),
$\lambda_2+\lambda_4-2\lambda_3\ge0.12\kappa_1J^2-1.07J^6>0$. By (E5),
$p_2-p_4=(J/16)^2\big[(\delta_2-\delta_4)^{(e)}+(\delta_2-\delta_4)^{(f)}+\delta_2^{(e)}\delta_2^{(f)}-\delta_4^{(e)}\delta_4^{(f)}\big]\ge(J/16)^2(0.96J-0.17J^2)>0$.
Thus $F(m)\ge F(0)$ for every $m$, by Bernoulli's inequality. Next, $F(0)=\langle\tilde u,P_{cl}\tilde v\rangle$, where $P_{cl}$ projects onto $\varphi_2,\varphi_3,\varphi_4$.
By (E0), $\|PP_{cl}P-(1-\psi_1\psi_1^{\mathsf T})\|\le0.54J^4$. The cross terms with the level-$\ge2$ parts are at most $2\cdot0.047J^6$, the product of those parts is at
most $0.21J^6$, and the term $\langle\tilde u,\psi_1\rangle\langle\psi_1,\tilde v\rangle$ is $O(J^{14})$ because $\tilde u\perp\varphi_1$. The four-state value $\langle\tilde u_4,\tilde v_4\rangle$ is $f(0)$
of Lemma~\ref{lem:overlaps}(b), up to $0.0023J^6+0.4J^8$. It follows that $F(0)\ge0.9994J^4/1024-0.33J^6\ge9.3\cdot10^{-4}J^4$, and the remainder is at most
$656J^2\le0.066$ times $S_{cl}$.

\subsection{Pairs at the same position}
\emph{Same cut.} Both energies are diagonal at the cut, so $\Cov(s_e,s_f)$ is the covariance of $r(\tau_s)$ and $r(\tau'_s)$ under the law of the cut triple $s$.
For $(t,h)$ the state $110$ contributes at least $(J^2/8-0.105J^4)^2N_1^2(1/J-J/3)^2\ge0.999J^2/64$, the states $0,011,101$ at least $-J^6/2000$, and the levels
$\ge2$ at most $0.054J^6$ in absolute value, by (E2). Therefore $\Cov(s_t,s_h)\ge0.99J^2/64$, and likewise for $(h,bb)$. For $(t,bb)$ the state $101$ gives
$\Cov(s_t,s_{bb})\ge0.9J^4/1024$.

\emph{Same column.} With $q(M)=\langle\varphi_1+\varepsilon_L,M(\varphi_1+\varepsilon_R)\rangle$,
$\Cov(s_a,s_b)=\big[q(T_{XY})q(T)-q(T_X)q(T_Y)\big]/q(T)^2$. In the four-state model the single-column terms cancel exactly and the value is $J^4/512+O(J^6)$.
Since $\|QT_{XY}P\|\le0.0134J^2$, the difference from $T$ is at most $0.006J^6+0.03J^8$, so $\Cov(s_a,s_b)\ge0.9J^4/512$.

\emph{Corners.} A vertical corner edge is in series with the adjacent horizontal corner edge (Lemma~\ref{lem:corner}), and the covariance of the two is the
variance of $r_c(J)$ under the law of their common label, which is nonnegative and charges the labels $0$ and $1$ (Corollary~\ref{cor:cornerN3}); so it
is positive.

\noindent This proves Theorem~\ref{thm:weak} for $N=4$.

\subsection{The case $N=3$}\label{app:N3}
The structure is unchanged: positivity of $T$, the level selection rules, the exact four-state blocks of Section~A.1 with $N=3$, the top--bottom reflection, and
the Bernoulli step. On three spins the SO($3$)-invariant functions also include $\det[\sigma_T,\sigma_M,\sigma_B]$, but $\mathbf b$ and $T$ are invariant under all of O($3$),
so the dynamics stays in the reflection-even part. At the corners the law of the common label is nonnegative and charges the labels $0$ and $1$ by
Corollary~\ref{cor:cornerN3}, as at $N=4$.
Overlaps are measured in units of $\sqrt3J/18$ instead of $J/16$. As at $N=4$, $\rho\le1/J$: with $x=J^2$, $k_1/(Jk_0)=\sum_px^p\,\E X^{2p+2}/(2p+1)!\big/\sum_px^p\,\E X^{2p}/(2p)!$ has coefficient ratio $1/(N+2p)$, decreasing in $p$, so it decreases in $J$ and $\rho=\partial_J\log(k_1/k_0)\le1/J$. The constants become:

\begin{center}
\small
\begin{tabular}{p{4.3cm}p{3.6cm}p{3.7cm}}
quantity & $N=4$ & $N=3$\\ \hline
$\kappa_2$ & $\le\frac{J^4}{384}(1+0.24J^2)$ & $\le\frac{J^4}{135}(1+0.3J^2)$\\
$\tau_\infty$; $c$ & $\le J^4/376$; $\le0.1286J^4$ & $\le J^4/132$; $\le0.2313J^4$\\
$|\lambda_k-\mu_k|$; $\|w_k\|$; $\|\chi_k\|$ ($k\ge2$) & $0.266J^6$; $12.3J^3$; $0.415J^2$ & $0.484J^6$; $9.3J^3$; $0.53J^2$\\
$\|R_\tau K^{1/2}Q\|$; (E2); $\|\chi_1\|$ & $J/9.79$; $0.45J^3$; $0.103J^4$ & $J/5.80$; $0.35J^3$; $0.174J^4$\\
$\|\varepsilon_L\|$; $\|\tilde u\|$; $\|Q_5\tilde u\|$ & $0.102J^4$; $0.181J$; $0.78J^3$ & $0.215J^4$; $0.28J$; $0.59J^3$\\
$|\delta_l|$ (top, bottom); $\delta_2-\delta_4$ & $0.29J$; $\ge0.48J$ & $0.4J$; $\ge0.67J$\\
$(\mu_2+\mu_4-2\mu_3)/(\kappa_1J^2)$ $\dagger$ & $[0.12494,0.12506]$ & $[0.19990,0.20010]$\\
$f(0)$ $\dagger$; $F(0)$ & $\ge0.9994\frac{J^4}{1024}$; $\ge9.3\cdot10^{-4}J^4$ & $\ge0.9994\frac{J^4}{243}$; $\ge0.99\frac{J^4}{243}$\\
remainder/main: not top--bottom; top--bottom & $80J^4$; $656J^2$ & $19J^4$; $85.5J^2$\\
same column; $\|QT_{XY}P\|$ & $\ge0.9\frac{J^4}{512}$; $0.0134J^2$ & $\ge0.9999\frac{2J^4}{243}-0.02J^6-0.03J^8$; $0.0253J^2$\\
\end{tabular}
\end{center}

\noindent At $N=3$ the supremum in (E2) is attained on the permutations of $(2,1,1)$ with the label $2$ in row $\tau$, where $r_2k_1k_2^{1/2}\le J/5.80$; the
level-$\ge2$ part of $\tilde u$ is therefore at most $0.35J^3$ for horizontal edges (at the ends and in the interior) and, now with $\|XW\mathbf 1\|^2=14/45$, at most $0.05J^3$ for vertical ones. The proof
of (E4) then gives $\|Q_5\tilde u\|\le0.75J^2\cdot0.28J+0.35J^3\le0.56J^3$, within the value $0.59J^3$ used in the table.
At $N=3$ the same-cut leading term $(t,h)$ is $J^2/27$, against corrections of at most $0.2J^6$. The four-state enclosures at $N=3$ are certified in the same
way as Lemmas~\ref{lem:fourstate} and~\ref{lem:overlaps}, for instance $(\hat\mu_3-1)/J^2\in[0.133326,0.133342]$, $\epsilon_k/J\in[0.106020,0.106115]$, for the types $t$ and $bb$, $\delta_2/J\in[0.36323,0.36633]$ and $\delta_4/J\in[-0.36745,-0.36434]$, and, for the
vertical types, $\delta_2/J\in[0.36210,0.36633]$ and $\delta_4/J\in[-0.36856,-0.36433]$.

\emph{The value $F(0)$ at $N=3$.} We follow Section~A.6. Here $\|PP_{cl}P-(1-\psi_1\psi_1^{\mathsf T})\|\le\sum_{k\le4}\|\chi_k\|^2+2\|\hat\psi_1-\psi_1\|\le0.85J^4$,
the cross terms with the level-$\ge2$ parts are at most $2\cdot0.072J^6$, the product of the level-$\ge2$ parts is at most $0.1225J^6$, and the term with $\psi_1$ is $O(J^{14})$. The
four-state value $\langle P\tilde u,P\tilde v\rangle$ is $f(0)$ up to $0.3J^8$, where $f(0)$ is formed in the four-state model, with $T_4$, $T_{X,4}$, $\psi_1$ and
$P\mathbf b$. Indeed, put $g_i=T^i\mathbf b/(\lambda_1^i\langle\varphi_1,\mathbf b\rangle)=\varphi_1+\varepsilon_L(i)$, $g^m_i=T_4^iP\mathbf b/(\mu_1^i\langle\psi_1,P\mathbf b\rangle)$
and $e_i=Pg_i-g^m_i$. The matrix $T_4\ge0$ has positive entries and $\mu_1\ge k_0^5$, so $\psi_1$ is positive, $\mu_2\le\tr T_4-k_0^5\le0.34J^2$ and
$\|P_1\psi_1\|\le\|(T_4-k_0^5)e_0\|/(k_0^5-\mu_2)=(a^2+b^2)^{1/2}/(k_0^5-\mu_2)\le0.273J^2$. Lemma~\ref{lem:schur} then gives $|\lambda_1-\mu_1|\le0.054J^8$,
$\|w_1\|\le0.054J^8$, $\|\chi_1\|\le0.174J^4$ and $\|\hat\psi_1-\psi_1\|\le\|w_1\|+\|\chi_1\|^2+\|w_1\|^2\le0.085J^8$. Since
$\langle\varphi_1,\mathbf b\rangle-\langle\psi_1,P\mathbf b\rangle=\langle\hat\psi_1-\psi_1,P\mathbf b\rangle+\langle\chi_1,Q\mathbf b\rangle$ and $\|Q\mathbf b\|\le\kappa_2^{1/2}\rho_2\le0.174J^4$,
the differences $d_i=P\varepsilon_L(i)-(g^m_i-\psi_1)$ satisfy $\|d_0\|\le0.21J^8$. On $\psi_1^\perp$ they obey $d_i=(T_4d_{i-1}+C^*Q\varepsilon_L(i-1))/\lambda_1+O(J^{14})$,
where $T_4$ has norm $\mu_2$, and $\langle\psi_1,d_i\rangle=\langle\psi_1-\hat\psi_1,P\varepsilon_L(i)\rangle-\langle\chi_1,Q\varepsilon_L(i)\rangle$ because $\varepsilon_L(i)\perp\varphi_1$.
Hence $\|e_i\|\le0.375J^8$ for every $i$, and the same holds for the deep vectors. For a horizontal edge, $P\tilde u$ and the model vector $(R_\tau-c_m)g^m_i$
differ by $(R_\tau-c_m)e_i-(c_e-c_m)Pg_i$, where $c_m=\langle\psi_1,R_\tau g^m_i\rangle$ lies in $[r_0,r_1]$ by positivity and
$c_e-c_m=\langle\hat\psi_1-\psi_1,R_\tau Pg_i\rangle+\langle\psi_1,R_\tau e_i\rangle+\langle\chi_1,R_\tau Qg_i\rangle$. In the last term $\chi_1$ and $Qg_i$ are $K^{1/2}$
applied to vectors of norm at most $2.015J^2$, as in the proof of (E2), and $K^{1/2}R_\tau K^{1/2}\le0.0149J^3$ on the levels $\ge2$. So $|c_e-c_m|\le0.146J^7$, and the
difference between $P\tilde u$ and the model vector is at most $0.53J^7$. For a vertical edge the same splitting of $P(T_X-c_eT)g_{j-1}/\lambda_1$ bounds the difference between $P\tilde u$ and its model vector $(T_{X,4}-c_mT_4)g^m_{j-1}/\mu_1$, where now $c_m=\langle\psi_1,T_{X,4}g^m_{j-1}\rangle/\mu_1$ is $c_a$ with $g^m_{j-1}$ in place of $\psi_1$ (type $b$ by reflection), by $0.1J^7$, using $\|QT_XP\|\le\kappa_2^{1/2}\big(\kappa_0^{1/2}(J\|XW\mathbf 1\|+\rho_2)+\kappa_1^{1/2}e^{2J}\big)\le0.08J^3$ and $\|XW\mathbf 1\|^2=14/45$. With
$\|P\tilde u\|\le0.28J$ this gives $|\langle P\tilde u,P\tilde v\rangle-f(0)|\le0.53J^7(0.56J+0.53J^7)\le0.3J^8$. Altogether $F(0)\ge0.9994J^4/243-0.34J^6\ge0.99J^4/243$.
This proves Theorem~\ref{thm:weak} for $N=3$.

\section{Certified steps for \texorpdfstring{Theorem~\ref{thm:D}(i) and parts~(e) and~(f) of Theorem~\ref{thm:Dparts}}{the strip theorems}}\label{app:stb}
At strong coupling, for Theorem~\ref{thm:D}(i) and for parts~(e) and~(f) of Theorem~\ref{thm:Dparts}, this appendix proves the certified steps not contained in
Section~\ref{sec:ts}. Proposition~\ref{ts:S9i} is S9(i), for the overlapping pairs near the ends. Propositions~\ref{ts:S4c} and~\ref{ts:S9bulk} are the steps
in the bulk: S4(c), and S9(b), (d$'$), (e), (f), (g), (j). Proposition~\ref{ts:S9h} is S9(h), for the pairs away from the ends, and
Proposition~\ref{ts:NE} treats the separated pairs near the ends. Propositions~\ref{ts:P35} and~\ref{ts:O5} are the whole-graph certificates for
$P_3\times P_5$ and for the rows that S9(i) excludes. The last part proves Theorem~\ref{ts:thmMR}: Propositions~\ref{ts:MR} and~\ref{ts:PJ} bound each
pair of a channel class or of an interior same-bond orbit by one inequality, and Propositions~\ref{ts:M1} and~\ref{ts:M2} certify these inequalities for
$6\le n\le11$ and for every $n\ge6$, respectively. The notation is that of Section~\ref{sec:ts}, and every certified quantity below has the form described in that section
under the heading ``Uniformity in $J$''.

\paragraph{Overlapping pairs near the ends.}
Consider a pair of distinct edges of $P_3\times P_n$, $n\ge6$, outside S0, with a top-row or bottom-row edge and no middle-row horizontal
edge. With $k=m-w_e$ as in Section~\ref{sec:ts}, the pair is separated if $k\ge0$ and overlapping if $k<0$. The overlapping pairs form three
families, each together with its image under the flip: D3, the pairs $(t_i,bb_{i\pm1})$; D4, the pairs $(t_i,b_i)$; and D4M, the pairs
$(t_i,b_{i+1})$. The two insertions of such a pair form a single joint centred insertion on a window of two or three columns. We say that these pairs are of the joint kind. Proposition~\ref{ts:S9i} and Proposition~\ref{ts:S9h} each state their threshold on $\min(d_L,d_R)$ for the joint kind. A row is a family,
a value of $N$ and a pair $(d_L,d_R)$ of end exponents, as in the paragraph ``The rows'' below.

\begin{proposition}[S9(i): overlapping pairs near the ends, $\dagger$]\label{ts:S9i}
For $N=3$ and every $J\ge300$, for $N=4$ and every $J\ge350$, and every $n\ge6$, an overlapping pair as above has $\Cov(s_e,s_f)>0$ if one of
its edges has a vertex in column $1$ or $n$, or if $\min(d_L,d_R)$ is below the threshold of the joint kind, $3$ at $N=3$ and $4$ at $N=4$;
at $N=4$ the pairs of the rows $(0,1)$ and $(1,1)$ of D3 and of the rows $(1,1)$ of D4 and D4M are excluded, together with their mirror images.
\end{proposition}
As in S8, the proof near the ends uses exact end states. Away from the ends, S9(h) covers the pairs of the joint kind with $\min(d_L,d_R)\ge3$
at both values of $N$: at $N=3$ these are exactly the joint pairs that Proposition~\ref{ts:S9i} leaves, and at $N=4$ the pairs with
$\min(d_L,d_R)=3$ lie in both steps.
The separated pairs ($k\ge0$) near the ends are treated in Proposition~\ref{ts:NE} by the end-state method
of S8 with horizontal insertions. Step S9(i) itself concerns the overlapping pairs, for which the certificate is organised by rows.

\paragraph{The rows.}
The mirror maps D3 to itself and D4 to D4M, and it exchanges $d_L$ and $d_R$,
so it suffices to take $d_L\le d_R$. A row consists of a family, a value of $N$ and a pair $(d_L,d_R)$ allowed by $n\ge6$, where either
$d_R\le6$ or the row stands for every $d_R\ge7$. For each row and each piece of the partition of S8 a certified ball $\mathrm{lo}$
bounds the covariance of the row from below at every $J$ of the piece. The row is covered on the piece when the lower end of $\mathrm{lo}$
is positive; no margin beyond positivity is required.

\paragraph{The trial vacuum in the windows.}
Near the ends the windows are evaluated with the normalised trial vacuum $\hat u=\hat\psi/\|\hat\psi\|$ of S3 in place of $\Omega_0$, and
$\mu_R=\langle\hat u,T\hat u\rangle$. With the sign of $\Omega_0$ chosen so that $\langle\Omega_0,\hat u\rangle>0$, S3(d) gives
$\hat u-\Omega_0=-\delta\,\Omega_0+d_\perp$ with $d_\perp\perp\Omega_0$, $\|d_\perp\|\le s'$ and $\delta=\|\hat u-\Omega_0\|^2/2\le s'^2/2$,
where $s'=s(1+s)$. These bounds give the cost of replacing $\hat u$ by the vacuum in each window. Call an end of a window modelled if the true end $F_i$ is replaced there by its model $\tilde F_i$ (see below). Each modelled end contributes an
error bound in signed form: by the Cauchy--Schwarz form when no horizontal bond sits at the transfer step of that end, and by Lemma~\ref{ts:lemR} below when one does. These error bounds use
the certified inequalities $\|K^{1/2}|fg|\|\le\varepsilon(f)\hat\mu\|\hat\psi\|$ for the end weights $f$, with the residual $g$ of S3 and
$\varepsilon(1)=\varepsilon_r$.

\paragraph{A bond at a modelled end.}
For a horizontal edge $e$ on row $u$ between two columns, write $K\circ\xi_e$ for the operator with kernel $K(\sigma,\tau)\,J(1-\sigma_u\cdot\tau_u)$.
Put $A=(N-1)/2$, and for real $c$ let $m_c=A+|A-c|$ and $P_c=K\circ(m_c-\xi_e)$.

\begin{lemma}[a bond at a modelled end]\label{ts:lemR}
For every real $c$:
(R1) $P_c\ge0$ and $|K\circ(\xi_e-c)|\le P_c$;
(R2) $|\langle a,K\circ(\xi_e-c)\,b\rangle|\le\langle a,P_ca\rangle^{1/2}\langle b,P_cb\rangle^{1/2}$ for real $a$ and $b$;
(E-R) $\langle v,P_cv\rangle\le(2A+|A-c|)\,\langle|v|,K|v|\rangle$ for real $v$.
\end{lemma}

\begin{proof}
On row $u$ both $K\circ\xi_e$ and $K$ are zonal. On the spherical harmonics of degree $l$ of that row they act by $a_lc_l$ and $c_l$, respectively, times
the kernel of the other two rows, with $c_l>0$ and $a_l=J(1-R_{l+\lambda}(J))-l$, where $R_\mu=I_{\mu+1}/I_\mu$ is the ratio of Lemma~\ref{lem:rmono}. The bound
$R_\mu(J)>1-(\mu+\frac12)/J$ for $\mu\ge\frac12$ gives $a_l<A$ for every $l$; at $N=3$ and $l=0$ it reads $\coth J-1/J>1-1/J$. So
$K\circ\xi_e\le AK$ as forms, and hence $|a_l-c|\le m_c-a_l$ for every $l$: for $c\le A$ by the two signs of $a_l-c$, and for $c\ge A$ with
equality. This is (R1). The operators $K\circ(\xi_e-c)$ and $P_c$ commute, which gives (R2). For (E-R), both kernels are nonnegative, so
$\langle v,P_cv\rangle=m_c\langle v,Kv\rangle-\langle v,(K\circ\xi_e)v\rangle\le m_c\langle|v|,K|v|\rangle+\langle|v|,(K\circ\xi_e)|v|\rangle$,
and $K\circ\xi_e\le AK$ bounds the last term by $A\langle|v|,K|v|\rangle$.
\end{proof}

For an end with weight $f$, (E-R) gives $\langle fg,P_cfg\rangle\le(2A+|A-c|)\,(\varepsilon(f)\hat\mu\|\hat\psi\|)^2$, so no integral beyond those of S3(b) is needed
for Lemma~\ref{ts:lemR}. An uncentred bond is written $\xi_e=(\xi_e-c)+c$, and the constant part $c$ is bounded like a step without a bond.

\paragraph{Operator bounds at a modelled end.}
Let $Z=K^{1/2}V^{1/2}$, so that $T=ZZ^*$, and for a bounded multiplication $f$ that commutes with the rotations put $T_f=ZfZ^*$. Let
$\xi_b$ be the vertical bond between the middle and bottom spins of a column, and let ${\rm A2}_N$ be the bound for
the one-column twisted trace with the insertion $\xi_b^2$, normalised as ${\rm TRB}_N$ in S4(b). The bound is uniform in $J\ge300$; it is certified at $N=3$ and $N=4$ by runs listed in the supplementary document.

\begin{lemma}[operator factors]\label{ts:lemOp}
(a) If $f\ge0$, then $\|T_f\|_{\mathcal H}\le\tr_{\mathcal H}T_f$; in particular $\|T_{\xi_b}\|_{\mathcal H}\le{\rm TRB}_N\lambda_h$ and
$\|T_{\xi_b^2}\|_{\mathcal H}\le{\rm A2}_N\lambda_h$.
(b) For a horizontal bond between two columns that carry $V$, $G(c)=V^{1/2}(K\circ\xi-cK)V^{1/2}$ satisfies $\|G(c)\|\le(A+|c|)\lambda_0$.
(c) $\lambda_0\le\mu_R/(1-s^2)$.
\end{lemma}

\begin{proof}
(a) $T_f=(Zf^{1/2})(Zf^{1/2})^*\ge0$ maps $\mathcal H$ into itself, so its norm there is at most its trace there,
$\int dg\int d\sigma\,f(\sigma)V(\sigma)K(\sigma,g\sigma)$. For $\xi_b$ and $\xi_b^2$ these are the twisted traces of S4(b) and of ${\rm A2}_N$,
since the reflection in the middle row preserves $V$, $K$ and $\mathcal H$ and exchanges $\xi_a$ and $\xi_b$. (b) The kernel of
$V^{1/2}(K\circ\xi)V^{1/2}$ is symmetric and nonnegative, so its norm is its top eigenvalue, and $K\circ\xi\le AK$ (proof of
Lemma~\ref{ts:lemR}) bounds that eigenvalue by $A\|V^{1/2}KV^{1/2}\|=A\lambda_0$; the term $cV^{1/2}KV^{1/2}$ has norm $|c|\lambda_0$.
(c) Write $\hat u=c_0\Omega_0+e$ with $e\perp\Omega_0$. Then $\mu_R\ge c_0^2\lambda_0$, and $c_0^2\ge1-s^2$ by S3(d).
\end{proof}

At a modelled end at column $1$ of a chain of three columns, the rest is $\Theta'=f_2VK_{23}(f_3F)$ with $F=VK\varphi$, where $K_{23}$ is the
step between the second and third columns, with or without a bond. Then $K^{1/2}\Theta'=Zf_2G_{23}f_3Z^*\hat\psi$ with
$G_{23}=V^{1/2}K_{23}V^{1/2}$, and hence
\[
\|K^{1/2}\Theta'\|\le\|T_{f_2^2}\|^{1/2}\,\|G_{23}\|\,\langle\hat\psi,T_{f_3^2}\hat\psi\rangle^{1/2},
\]
with every factor uniform in $J$ by Lemma~\ref{ts:lemOp}. When both ends of a window are modelled, write $F_i=\tilde F_i+\Delta_i$ for the
true end $F_i$, its model $\tilde F_i$ and the residual $\Delta_i$, and $R$ for the middle of the window. The identity
\[
W-\tilde W=\langle\Delta_1,RF_3\rangle+\langle F_1,R\Delta_3\rangle-\langle\Delta_1,R\Delta_3\rangle
\]
is exact. Each first-order term has a rest that ends in a column carrying $V$, so Lemma~\ref{ts:lemOp}(b) applies to every bond inside it.
The last term is of second order. A bond inside it is bounded pointwise by $0\le\xi\le2J$, and we check, for each residual
bound, the rate condition under which the factor $2J$ stays bounded on every piece.

\paragraph{The window $F_A$.}
For D4 and D4M the in-span components of the left chain enter through the window $F_A$ that starts at the trial end states $c_j$ of the chain of S8;
$F_A$ has no bond on its first link. Its rest at $c_j$ is
$\Theta'_j=f_1VK_{01}c_j$, where $K_{01}$ is the plain transfer step. With $g_{jj}=\langle c_j,K_{01}c_j\rangle$,
\[
\|K^{1/2}\Theta'_j\|\le\|T_{f_1}\|\,g_{jj}^{1/2}
\quad\text{and}\quad
\langle\Theta'_j,P_c\Theta'_j\rangle\le(2A+|A-c|)\,\lambda_0\,\|T_{f_1^2}\|\,g_{jj}
\]
at an end without and with a bond at its transfer step, respectively; for an uncentred bond the centre adds $|c|\,\|T_{f_1}\|\,g_{jj}^{1/2}$ to the error bound.
The values $g_{jj}$ for $j=1,2,3$ are two-column integrals in the form of the entries of S8, with certified upper ends on every piece.

\paragraph{The rows with $d_L\ge1$.}
Here $\mathrm{lo}=C_{\rm lo}+T_{\rm end}-B_{\rm end}-P$, where $C_{\rm lo}$ is the certified lower end of the bulk covariance of the pair at the
piece, $T_{\rm end}$ is the sum of the certified end terms, $B_{\rm end}$ is the sum of the error bounds of both ends, and $P$ is the product
of the bounds on $|m_e|$ and $|m_f|$ that the display below gives. The sum $C_{\rm lo}+T_{\rm end}-B_{\rm end}$ bounds from below the window
expectation $E[X_c]$ of the centred insertion $X_c=(\xi_e-c_e)(\xi_f-c_f)$, for every centre
in the certified ball. For D3 the end terms use a certified bound $q$ on the norm of the part of the window orthogonal to the vacuum. We call this use of $q$ route 0, and $q$ the route-0 bound. For
D4 and D4M the end terms use the corresponding bounds for the windows of both sides and the window $F_A$. The two-sided in-span term is at most
$n_Xe_Le_R$, where $e_L$ and $e_R$ bound the in-span components of the chains of S8 on the two sides and
$n_X=\min(n_X^{\rm dir},n_X^{\rm HS})$, with $n_X^{\rm dir}$ a direct certified bound on $\|X_c\|$ and $n_X^{\rm HS}$ the certified bound on
$\|X_c\|$ from the Hilbert--Schmidt bound of the class operator.
Since $E[X_c]=\Cov(\xi_e,\xi_f)+E[\xi_e-c_e]\,E[\xi_f-c_f]$, the covariance of the row is at least $C_{\rm lo}+T_{\rm end}-B_{\rm end}-|m_e||m_f|\ge\mathrm{lo}$, where $m_e=E[\xi_e]-c^*_e$
is the shift of the mean of the bond from its bulk value $c^*_e$, and likewise $m_f$. Write the chains of S8 as $a=\Omega_0+\varepsilon_L+r_L$ and
$b=\Omega_0+\varepsilon_R+r_R$, with in-span parts of norms at most $e_L$, $e_R$ and residuals of norms at most $\rho_L$, $\rho_R$. Then
\[
|m_e|\le\frac{O_e+W_ee_Le_R+(\rho_L+\rho_R)U_e+W_e(\rho_Le_R+e_L\rho_R+\rho_L\rho_R)}{1-(e_L+\rho_L)(e_R+\rho_R)},
\]
where $O_e$ is the one-sided in-span part and, for the window operator $X_e$ of the bond centred at $c^*_e$ in the normalisation of the chain,
$U_e\ge\max(\|Q_0X_e\Omega_0\|,\|Q_0X_e^*\Omega_0\|)$ and $W_e\ge\|X_e\|$. For a horizontal bond $W_e=A+|c^*_e|$ by Lemma~\ref{ts:lemOp}(b),
and $U_e=p_t$, the certified bulk value for the top bond, which serves the bottom bond by the reflection; for a vertical bond
$W_e=a_N+|c^*_e|$ and $U_e=a_N/2$ by Lemma~\ref{ts:lemUV} below. The bound $O_e\le(e_L+e_R)U_e$ is used for every class; for D4 and D4M
the exact values from the single-bond windows of the family of $F_A$ are available but not used.

\paragraph{The base at $d_L\le0$.}
For $d_L\le0$ the windows are evaluated against the exact left end state $a$ and the right chain $b$ of S8. For an insertion $Y$ in the window
put $E[Y]=\langle a,Yb\rangle/\langle a,X_1b\rangle$, where $X_1$ is the window with the insertion $1$. Then
$E[X_c]=\Cov(\xi_e,\xi_f)+E[\xi_e-c_e]\,E[\xi_f-c_f]$, so the base is the truncated covariance
\[
\Cov_{\rm main}=E_{\rm main}[X_c]-m_em_f,
\]
with $m_e=E_{\rm main}[\xi_e-c_e]$ and $m_f=E_{\rm main}[\xi_f-c_f]$, evaluated in this centred form. Here $E_{\rm main}[Y]=N_Y/D$ is computed
exactly on the span of the right chain of S8,
\[
N_Y=W_Y[\mathrm{cp}_0]+\sum_{k\ge1}\alpha_kW_Y[\mathrm{cp}_k],\qquad D=W_1[\mathrm{cp}_0]+\sum_{k\ge1}\alpha_kW_1[\mathrm{cp}_k],
\]
where $W_Y[\mathrm{cp}_k]$ is the window with the insertion $Y$ that ends in the trial state $\mathrm{cp}_k$ of the chain of S8, all windows of a
row share a common normalisation, and the $\alpha_k$ are the components of the chain. No transfer factor enters, since the normalisations cancel in
the ratios. If $R_X$, $R_e$ and $R_f$ bound $|E[X_c]-E_{\rm main}[X_c]|$, $|E[\xi_e-c_e]-m_e|$ and $|E[\xi_f-c_f]-m_f|$, then
\[
|\Cov(\xi_e,\xi_f)-\Cov_{\rm main}|\le R_X+|m_e|R_f+|m_f|R_e+R_eR_f,
\]
and $\mathrm{lo}$ is the lower end of $\Cov_{\rm main}$ less this bound. For $\bullet\in\{X,e,f\}$,
$R_\bullet=R^{\rm ch}_\bullet+R^{\rm id}_\bullet+R^{\rm vac}_\bullet$, where the three terms bound the residual of the chain of S8, the use of the residual identity of S3 at the end of the window and the step
from $\hat u$ to the vacuum, each relative to the vacuum denominator $\langle a,X_1\Omega_0\rangle$. The denominator of each $R_\bullet$ allows for the difference between $D$ and the vacuum denominator, and its
term of second order in $s'$ involves the window with the
vacuum on its right, which the main term does not bound; that term uses a bound on $\|X_c^*\hat a\|$ instead, and on the single-bond windows
in $R_e$ and $R_f$, with $\hat a$ the multiple of $a$ normalised by $\langle\hat a,X_1\Omega_0\rangle=1$. At $d_L=-1$ each window starts at the free
end column and ends in the trial state. At $d_L=0$ the window of D4 or D4M is preceded by the free column, and that of D3 consists of the
free column and two interior columns, and the residual identity of S3 replaces the transfer step at the right end of the window.

\paragraph{Single-bond inputs.}
Write $X_e$ for the window with the insertion $\xi_e-c_e$ alone. The bound $R_e$ needs $q_e=\|Q_0X_e^*\hat a\|$, and $R_f$ the same for $f$.
At $d_L=-1$ both come from single-bond forms of the lemmas that bound the joint window, with the insertion of the other bond removed. At
$d_L=0$, $q_e\le p_e+W_eQ_a$, where $p_e\ge\max(\|Q_0X_e\Omega_0\|,\|Q_0X_e^*\Omega_0\|)$ bounds the bulk parts of the bond, $W_e\ge\|X_e\|$, and
$Q_a$ is the bound of S8 on $\|Q_0\hat a\|$. For a horizontal bond $W_e=A+|c_e|$ by Lemma~\ref{ts:lemOp}(b), and $p_e=p_t$, the certified bulk
value for the top bond, which serves the bottom bond by the reflection; for the
vertical bond the following lemma gives both.

\begin{lemma}[vertical bond, $\dagger$]\label{ts:lemUV}
Let $\xi_b$ be the vertical bond between the middle and bottom spins of a column, $A_b=T_{\xi_b}/\lambda_0$ and
$a_N={\rm TRB}_N\lambda_h/\lambda_0$. Then $0\le A_b\le a_N$ on $\mathcal H$, and $\|Q_0A_b\Omega_0\|\le a_N/2$. For $N=3,4$ and every $J\ge300$, $a_N<2$.
\end{lemma}

\begin{proof}
Since $\xi_b\ge0$, $T_{\xi_b}\ge0$, and Lemma~\ref{ts:lemOp}(a) gives $\|A_b\|_{\mathcal H}\le a_N$. For $0\le B\le\beta$ one has $B^2\le\beta B$,
so with $c=\langle\Omega_0,B\Omega_0\rangle$, $\|Q_0B\Omega_0\|^2=\langle\Omega_0,B^2\Omega_0\rangle-c^2\le c(\beta-c)\le\beta^2/4$. The last claim follows from the certified value of ${\rm TRB}_N$ in S4(b) and a certified bound on $\lambda_h/\lambda_0$, uniform in $J\ge300$, from a Rayleigh quotient of $V^{1/2}KV^{1/2}$.
\end{proof}

By Lemma~\ref{ts:lemUV}, $W_e=a_N+|c_e|$ and $p_e\le a_N/2$ for the vertical bond, at $d_L\le0$ and at $d_L\ge1$ alike. These bounds cover the adjoint windows
too. Since $Z^*ZZ^*\Omega_0=\lambda_0Z^*\Omega_0$, each of $X_e\Omega_0$ and $X_e^*\Omega_0$ is $B\Omega_0$ or $SB\Omega_0$, with $B$ the bond's
operator in the normalisation of the chain; $S=T/\lambda_0$ commutes with $Q_0$ and has norm at most $1$, so both norms are at most $\|Q_0B\Omega_0\|$, which is bounded by $p_t$ and $a_N/2$.
 The allowance $4s'$ of S8 on its centres rests on Lemma~\ref{ts:lemUV} as well: since $a_N<2$ and $s'<1/3$, the shift of a centre is at most $a_Ns'(1+2s')/(1-s'^2)<4s'$. Here $s'<1/3$ because the certified $s$ of S3(d) is below $10^{-5}$ at every $J\ge300$.

\paragraph{D3 at $d_L=0$.}
In this window the trial state $\mathrm{cp}_k$ sits on the last column of the observable, one column further from the right end than in
the other windows. We therefore pair the window $X$ that ends at the right half-gap of the observable with the right chain vector of S8 $b=b(d_R-1)$ at that half-gap, keep only the vacuum part of the main term, and count all of $Q_0b$ in the error.
 Write
$a=\Omega_0+\varepsilon_0$ with $\|\varepsilon_0\|\le R_w$, let $e_1$ and $e_3$ be the bounds of S8 on $\|S\varepsilon_0\|$ and
$\|S^3\varepsilon_0\|$, and put $r_X=\|Q_0b(d_R-1)\|$ and $r'_X=\|Q_0b(d_R)\|$. Since $S\ge0$ and $SQ_0b(d)=Q_0b(d+1)$ along the chain of S8,
\begin{gather*}
\|Z^*\varepsilon_0\|^2=\lambda_0\langle\varepsilon_0,S\varepsilon_0\rangle\le\lambda_0R_we_1,\\
\|Z^*Q_0b\|^2=\lambda_0\langle Q_0b,SQ_0b\rangle\le\lambda_0r_Xr'_X.
\end{gather*}
The window $X=ZG_TG_BZ^*/\lambda_0^3$ has $Z^*$ at both ends. With $F=(A+|c_t|)(A+|c_{bb}|)$, $q_w=(R_we_1)^{1/2}$, $U$ the route-0 bound and
$n_X$ as above, the $Q_0b$ part of the error of the numerator is at most
\[
\min\big(Ur_X,\,F(r_Xr'_X)^{1/2}\big)+\min\big(Fq_w(r_Xr'_X)^{1/2},\,n_XR_wr_X\big),
\]
and the $Q_0b$ part of the error of the denominator is at most $e_3r_X$. The same damping gives $q\le U+\min(Fq_w,\,n_XR_w)$, and $R_e$ and $R_f$ take the same
form with each single bond. The window of D4M also begins with $Z^*$, so its $q$ is damped on the left as well, with a Hilbert--Schmidt bound on $ZM$, where $M$ multiplies by the centred vertical bond, and $A+|c_t|$ in place of $F$.

\paragraph{The residual term at the end of the window.}
For D3 at $d_L=0$ the window meets the trial vacuum through $VK\varphi=\hat\mu\varphi+g$ (S3), and the part that comes from $g$ is
$G=\langle h,K_{(f_{bb})}g\rangle$ with $h=V_1K_{(f_t)}V_0K^{1/2}a$. Here $f_t$ and $f_{bb}$ are the factors of the insertion on the two gaps,
$K_{(f)}$ is the transfer step with the insertion $f$, and $V_0$, $V_1$ are the potentials of the two columns. By Cauchy--Schwarz through
$V_1^{1/2}$, relative to the vacuum denominator,
\begin{gather*}
|G|\le\vartheta\,Y\,T,\qquad\vartheta=\frac1{1-\varepsilon_r},\\
Y=\frac{\|V_1^{1/2}K_{(f_t)}V_0K^{1/2}a\|}{\lambda_0^{3/2}},\qquad T=\frac{\|V_1^{1/2}K_{(f_{bb})}|g|\|}{\lambda_0^{1/2}\hat\mu\|\hat\psi\|}.
\end{gather*}
For $f_t=1$, $Y\le(1+Q_a^2)^{1/2}$. For the centred top bond, Lemma~\ref{ts:lemOp}(b) gives
\[
Y\le Y_c=\big(E2_t-2b_{\rm lo}^2+b_{\rm hi}^2\big)^{1/2}+(A+b_{\rm hi})Q_a,
\]
where $E2_t$ bounds $E_{\Omega_0}[\xi_t^2]$ and the interval $[b_{\rm lo},b_{\rm hi}]$, with $b_{\rm lo}\ge0$, contains $c_t$ and the bulk mean of
$\xi_t$. No tail of the top bond is needed. In the damped form $q_w$ replaces $Q_a$ in $Y_c$, and $Y\le(1+R_we_3)^{1/2}$ for $f_t=1$. On the side of $g$, $T\le\varepsilon_r$ for
$f_{bb}=1$; for the centred bottom bond, $T\le\varepsilon_rL$ on $\{\xi_{bb}\le L\}$ with $L$ at least the upper end of $c_{bb}$, and the part on
$\{\xi_{bb}>L\}$ is bounded as follows.

\begin{lemma}[one-sided tail]\label{ts:lemTailbb}
Let $c_{bb}\in[c_{\rm lo},c_{\rm hi}]$ with $c_{\rm lo}\ge0$, and $L\ge c_{\rm hi}$. Let $c_K$ bound $\|K\|$ through the Schur norms of the
three rows, $\kappa=c_K/((1-\varepsilon_r)\lambda_h)$ at $J=300$, $\Phi_\varepsilon\ge c_K\|\varphi\|^2/\|\hat\psi\|^2$, and let
$\tilde\tau_0(L)$ bound the Schur norm of the kernel $\xi e^{-\xi}$ of the bottom row on $\{\xi>L\}$ relative to that of $e^{-\xi}$, uniformly in
$J\ge300$. Then the part of $G$ from $\{\xi_{bb}>L\}$ is at most $Y\tau_1(L)$, where
$\tau_1(L)=\vartheta\,\kappa^{1/2}(1+\kappa)\,\Phi_\varepsilon^{1/2}\,\tilde\tau_0(L)$.
\end{lemma}

\begin{proof}
On $\{\xi_{bb}>L\}$, $0<\xi_{bb}-c_{bb}\le\xi_{bb}$, and the kernels are nonnegative, so the cut step is dominated by the step with the
insertion $\xi_{bb}\mathbf 1\{\xi_{bb}>L\}$, whose norm is at most $k_1^3\tilde\tau_0(L)$ by Schur's test, with $k_1$ the Schur norm of one row
and $k_1^3\le c_K$. Since $0\le V_1\le1$ and $\|g\|\le(c_K+\hat\mu)\|\varphi\|$, the tail part of $T$ is at most
$\tilde\tau_0(L)\,k_1^3(c_K+\hat\mu)(\Phi_\varepsilon/c_K)^{1/2}/(\lambda_0^{1/2}\hat\mu)$. Finally $c_K/\lambda_0\le\kappa$ and
$c_K/\hat\mu\le\kappa$ for every $J\ge300$, because $c_K/\lambda_h$ does not depend on $J$, $\lambda_0\ge(1-\varepsilon_r)\hat\mu$, $\hat m\ge1$ and $\varepsilon_r$ is nonincreasing
in $J$. This bounds the tail part of $T$ by $\kappa^{1/2}(1+\kappa)\Phi_\varepsilon^{1/2}\tilde\tau_0(L)$, and $|G|\le\vartheta YT$ completes
the proof.
\end{proof}

\paragraph{The rows with $d_R\ge7$.}
In the row that stands for every $d_R\ge7$, the right side enters only through the chain bound $R_w\rho_1^{\,7}$ of S8 on the residual and on the in-span component, and the main term of this row does not depend on $d_R$.
 Each of its certified lower ends therefore holds for every $d_R\ge7$, provided that
this chain bound holds at every chain level from $6$ on. The covariance at $t=0$ is evaluated on $64$ columns. It serves only for comparison and
enters no certified bound; the following lemma bounds its truncation error.

\begin{lemma}[tail]\label{ts:lemTail}
Let $\mu>0$, $\cosh\kappa=1+\mu/2$, and let $G_n$ be the Green's function of $L+\mu$, with $L$ the Laplacian of the path on the columns
$0,\dots,n-1$ with free ends, and $G_\infty$ that of the half-line. For $0\le x,y\le X<n$,
\[
0\le G_n(x,y)-G_\infty(x,y)\le\frac{2e^{-\kappa(2n-2X-1)}}{\sinh\kappa\,(1-e^{-2\kappa n})}.
\]
\end{lemma}

\begin{proof}
Reflection about $-\frac12$ and $n-\frac12$ gives $G_n(x,y)=\sum_{j\in\mathbb Z}\big(g(x-y+2nj)+g(x+y+1+2nj)\big)$ with
$g(z)=e^{-\kappa|z|}/(2\sinh\kappa)$, and $G_\infty$ is the term $j=0$. Each term with $j\ne0$ is positive and at most
$e^{-\kappa(2n|j|-2X-1)}/(2\sinh\kappa)$, and there are four such terms for each $|j|$. Summing over $|j|\ge1$ gives the bound.
\end{proof}

\paragraph{The rows $(1,1)$ of D4 and D4M\@.}
At $d_L=d_R=1$ the two-sided in-span term is $\alpha_L^{\rm T}W\alpha_R$, with $W$ the compression of $X_c$ onto the Gram-orthonormal span
of the chain of S8, and $\alpha_L$, $\alpha_R$ the components of the two sides. Since $\|W\|\le\|X_c\|\le n_X$, the term is at least
$-n_Xe_Le_R$, the form used in every other row. At $N=3$ this crude form covers both rows. At $N=4$ it does not: an evaluation outside the
certificate, at the certified inputs, shows that on the first piece even a two-sided term of zero leaves the lower end negative, so no bound
on that term, the matrix $W$ included, makes the lower ends of these two rows positive there.

\paragraph{Coverage near the ends.}
The overlapping pairs are covered by rows as follows. The rows covered by Proposition~\ref{ts:S9i} are exactly those on which the certified lower end of $\mathrm{lo}$ is positive on every piece, and these rows are marked as \texttt{pass} in the certified record.
They are all the rows with the listed family, $N$ and $d_L$, and with every allowed $d_R\ge d_L$, except four rows at $N=4$: the rows $(0,1)$ and
$(1,1)$ of D3 and the rows $(1,1)$ of D4 and D4M. An evaluation of the same kind
shows that on the first piece the three rows $(1,1)$ keep a negative lower end even with an in-span term of zero, and that the row $(0,1)$ of
D3 would need a route-0 bound below the certified one.
\begin{center}
\small
\begin{tabular}{p{1.6cm}p{0.9cm}p{1.3cm}p{6.2cm}}
family & $N$ & $d_L$ & form\\ \hline
D3 & $3,4$ & $-1$ & end form, window from the free column\\
D3 & $3,4$ & $0$ & end form, residual identity at the end; vacuum main term\\
D3 & $3$ & $1,2$ & bulk form, route 0\\
D3 & $4$ & $1,2,3$ & bulk form, route 0\\
D4, D4M & $3,4$ & $-1$ & end form, window from the free column\\
D4, D4M & $3,4$ & $0$ & end form, free column before the window\\
D4, D4M & $3$ & $1,2$ & bulk form with $F_A$; crude form at $(1,1)$\\
D4, D4M & $4$ & $1,2,3$ & bulk form with $F_A$
\end{tabular}
\end{center}

\paragraph{The steps in the bulk.}
The remaining steps concern a pair of a top-row or bottom-row edge $e$ with an edge $f$ that is not a middle-row horizontal edge.
In the bulk, pairs of two edges of the same row are settled exactly by $\langle v,S^kv\rangle\ge0$, and the flip pairs $(t_i,bb_{i'})$ take the variational
route of S5 and S6. For a vertical edge $f$ the far part is controlled through the flip-even eigenvector $u_x$ of the top cluster eigenvalue
$s_x$ of $S$. Write $v^\pm$ for the flip-even and flip-odd parts of a vector $v$, let $e_x=\langle u_x,v_e\rangle$ and $f_x=\langle u_x,v_f\rangle$, and
write $P_\perp$ for the projection of the flip-even sector off $\Omega_0$ and $u_x$. Since $S$ commutes with the flip, the bulk covariance at $k$
steps is the sum of the $x$ channel, the flip-even remainder and the flip-odd part, without cross terms, so that
\begin{equation}\label{eq:S9split}
J^2\Cov(s_{e_0},s_{f_m})\ \ge\ X_{\rm lo}\,s_{x,\rm lo}^k-\|P_\perp v_e^+\|\,\|P_\perp v_f^+\|\,(s_y^{\rm U})^k-\big|\langle v_e^-,S^kv_f^-\rangle\big|,
\end{equation}
where $X_{\rm lo}\le e_xf_x$, $s_{x,\rm lo}\le s_x$, and $s_y^{\rm U}$ bounds the flip-even spectrum of $S$ below $s_x$ and satisfies $s_y^{\rm U}<s_{x,\rm lo}$. The
amplitudes are computed for the Ritz vectors $\tilde u_k$ of S4, with Ritz values $\tilde s_k$, and are transferred to the eigenvectors by the
following lemma, in which $\Pi$, $Q$ and $s_x$ are as in S4.

\begin{lemma}\label{ts:lemA}
Let $s_x>\tau\ge\|QSQ\|$, $c\ge\|QS\Pi\|$, $r_k=\|QS\tilde u_k\|$, $q=c/(s_x-\tau)$ and $\varepsilon_k=r_kq/|\tilde s_k-s_x|$ for the Ritz values
$\tilde s_k$ other than $\tilde s_x$. If $\langle\tilde u_x,u_x\rangle>0$, then for every $v$ in the flip-even sector
\[
|\langle u_x,v\rangle-\langle\tilde u_x,v\rangle|\le q\|Qv\|+\sum_{k\ne x}\varepsilon_k|\langle\tilde u_k,v\rangle|+\Big(q^2+\sum_{k\ne x}\varepsilon_k^2\Big)|\langle\tilde u_x,v\rangle|.
\]
\end{lemma}
\begin{proof}
Applying $Q$ to $Su_x=s_xu_x$ gives $(s_x-QSQ)Qu_x=QS\Pi u_x$, so $\|Qu_x\|\le q$. Applying $\Pi$ gives $(\tilde s_k-s_x)\langle\tilde u_k,u_x\rangle=
-\langle QS\tilde u_k,Qu_x\rangle$ for $k\ne x$, so $|\langle\tilde u_k,u_x\rangle|\le\varepsilon_k$. The bound follows on expanding $u_x$ in $\tilde u_x$,
the other Ritz vectors and $Qu_x$, and using $1\ge\langle\tilde u_x,u_x\rangle\ge1-q^2-\sum_{k\ne x}\varepsilon_k^2$.
\end{proof}

\begin{proposition}[S4(c), $\dagger$]\label{ts:S4c}
For $N\in\{3,4\}$ and every $J\ge300$, $\|QSQ\|\le\tau$ for a number $\tau<s_x-\bar c$, with $\bar c$ the bound of S4 on $\|QS\Pi\|$, certified in
Proposition~\ref{ts:S9bulk}(b).
\end{proposition}
\begin{proof}
With $Q_{\mathcal H}=1-\Pi$ on $\mathcal H$, $\tr_{\mathcal H}T^2=\tr(\Pi T\Pi)^2+2\tr(\Pi TQ_{\mathcal H}T\Pi)+\tr(Q_{\mathcal H}TQ_{\mathcal H})^2$, so the norm of
$Q_{\mathcal H}TQ_{\mathcal H}$, and hence also the norm of $QTQ$, is at most $\big(\tr_{\mathcal H}T^2-\sum_k\theta_k^2\big)^{1/2}$, the sum running over the
Ritz values $\theta_k$ of $T$ on $P$. Since $\sum_k\theta_k^2\ge\lambda_h^2\sum_iA'^2_{ii}$, the trace bound of S4(a) bounds this square root by
$\lambda_hL_1^{\rm odd}$, with $L_1^{\rm odd}$ of S7, so that $\|QSQ\|\le\lambda_hL_1^{\rm odd}/\lambda_0\le L_1^{\rm odd}/\lambda_{0,\rm lo}=\rho$.
With $\tau=\rho$, the inequality $\tau<s_{x,\rm lo}-\bar c$ is checked on every piece of $[300,\infty)$.
\end{proof}

\begin{proposition}[S9 in the bulk, $\dagger$]\label{ts:S9bulk}
For $N\in\{3,4\}$ and every $J\ge300$, in the bulk:
\begin{enumerate}
\item[(b)] the residuals $r_k=\|QS\tilde u_k\|$, the bound $\bar c$ on $\|QS\Pi\|$ and the norms $\|Qv\|$ of the insertion vectors of the top-row
and vertical edges have certified bounds, with which Lemma~\ref{ts:lemA} bounds the errors of their $x$ amplitudes;
\item[(j)] for a top-row edge $t$ and a vertical edge $a$, $X_{\rm lo}=\tilde t_x\tilde a_x-R_c^{ta}>0$, where $R_c^{ta}$ is the error bound for
$t_xa_x$ that (b) gives;
\item[(d$'$)] for a top-row or bottom-row edge $e$ and a vertical edge $f$, $X_{\rm lo}>\|P_\perp v_e^+\|\,\|P_\perp v_f^+\|$;
\item[(e)] for such $e$ and $f$ and every $k\ge1$, $|\langle v_e^-,S^kv_f^-\rangle|$ is smaller than the lower bound
$X_{\rm lo}s_{x,\rm lo}^k-\|P_\perp v_e^+\|\,\|P_\perp v_f^+\|\,(s_y^{\rm U})^k$ of the flip-even part in~\eqref{eq:S9split};
\item[(g)] for a top-row edge $t$, a lower bound $A_t$ for $|\langle u_x,v_t\rangle|$ and an upper bound $O_t$ for $\|v_t^-\|^2$ satisfy
$A_t^2\ge1.05\,O_t$, and $\rho\le s_{x,\rm lo}$;
\item[(f)] the pairs $(t_i,bb_{i\pm1})$, $(t_i,b_i)$ and $(t_i,b_{i+1})$, together with their images under the flip, have $\Cov(s_e,s_f)>0$, and so has every
pair of a top-row or bottom-row edge with a vertical edge at $k=0$.
\end{enumerate}
\end{proposition}
\noindent The check of (e) is made at $k=1$. It covers every $k\ge1$ because the ratios of $s_y^{\rm U}$ and of $\rho$ to $s_{x,\rm lo}$ are below
$1$, so that in units of $s_{x,\rm lo}^k$ the subtracted terms do not increase in $k$. In the bulk these steps settle the pairs of two
edges of the same row exactly, with $\Cov(s_e,s_f)\ge0$, and give $\Cov(s_e,s_f)>0$ for every other pair of a top-row or bottom-row edge with an edge that is not a
middle-row horizontal edge, outside S0: for the flip pairs $(t_i,bb_{i'})$ with $|i-i'|\ge2$ by (g), since $\langle v_t^+,S^kv_t^+\rangle\ge A_t^2s_x^k\ge
1.05\,O_t\rho^k$ while $|\langle v_t^-,S^kv_t^-\rangle|\le O_t\rho^k$; for a vertical partner at $k=0$ by (f) and at $k\ge1$
by~\eqref{eq:S9split}, (d$'$) and (e); and for the pairs in overlapping columns by (f).

\begin{proposition}[S9(h): away from the ends, $\dagger$]\label{ts:S9h}
For $N\in\{3,4\}$, every $J\ge300$ and every $n\ge6$, $\Cov(s_e,s_f)>0$ for every pair of distinct edges of $P_3\times P_n$ outside S0 with a
top-row or bottom-row edge, no middle-row horizontal edge, no vertex in column $1$ or $n$, and both end exponents at least the threshold of
its kind. For the separated pairs ($k\ge0$) the threshold is $2$ for a top-row and a bottom-row edge, $1$ for two edges of the same row, and, for a
horizontal and a vertical edge, $3$ at $N=4$ and $2$ at $N=3$; for the overlapping pairs ($k<0$) it is $3$.
\end{proposition}
\begin{proof}
For the separated pairs, S9(h) uses the finite-strip identity of S7 with horizontal insertions. The overlapping pairs are those of the families
D3, D4 and D4M; their two insertions form one joint centred insertion on a window of two or three columns, and the step is made for that
insertion, with the bulk covariance of Proposition~\ref{ts:S9bulk}(f) and the norms of the joint insertion as inputs. Each separated kind gives one
inequality, which is checked at $k=0$ and whose subtracted terms do not increase in $k$. The joint kind gives one inequality for each family; in every kind
the slack does not increase in the end factor $e=R_w\rho_1^d$ of S7, so that the threshold of a kind covers every larger end exponent.
\end{proof}

\paragraph{Two operator bounds for a horizontal edge.}
For a horizontal edge $e$ let $H_e=ZV^{1/2}(K\circ\xi_e)V^{1/2}Z^*$, which is $T^2=ZV^{1/2}KV^{1/2}Z^*$ with the bond $\xi_e$ inserted in its middle
kernel, and let $P_L=ZV^{1/2}(K\circ p_L(\xi_e))V^{1/2}Z^*$, the operator of S4(d); $Z$ is as in Lemma~\ref{ts:lemOp} and $A=(N-1)/2$. As in the
proof of Lemma~\ref{ts:lemR}, $K\circ\xi_e$ and $K$ act on the spherical harmonics of degree $l$ of the row of $e$ by $a_lc_l$ and $c_l$, respectively, times the
kernel of the other two rows, with $a_l=J(1-R_{l+\lambda}(J))-l$.

\begin{lemma}[zonal sandwich]\label{ts:lemHB}
Let $N\ge3$, $J>0$ and $c_N=2+(N-1)(N-3)/8$. Then $a_l>A-c_N/J-l(l+N-2)/(2J)$ for every $l\ge0$, and
\[
(A-c_N/J)\,T^2-P_L\ \le\ H_e\ \le\ A\,T^2,\qquad P_L\ge0 .
\]
\end{lemma}
\begin{proof}
Put $\mu=l+\lambda$, $a=\mu+\frac12=l+A$ and $r=R_\mu$. The recurrences of the modified Bessel functions give $r'=F(x,r)$ with
$F(x,y)=1-2ay/x-y^2$, and $r(x)=x/(2a+1)+O(x^3)$ as $x\to0$. If $\varphi'\ge F(x,\varphi)$ on $(0,\infty)$ and $\varphi>r$ near $0$, then $\varphi>r$
on $(0,\infty)$, because $d=\varphi-r$ satisfies $d'\ge-(2a/x+\varphi+r)\,d$. Take $\varphi(x)=x/(a+S)$ with $S=(x^2+a^2+a)^{1/2}$. A direct
computation gives $(\varphi'-F(x,\varphi))(a+S)^2=(a^2+a)/S>0$, and $\varphi(x)=x/(a+(a^2+a)^{1/2})+O(x^3)$ with $a+(a^2+a)^{1/2}<2a+1$; hence
$r(J)<J/(a+S)$, now with $S=(J^2+a^2+a)^{1/2}$. Since $l(l+N-2)=\mu^2-\lambda^2$, the quantity $E_l=A-a_l-l(l+N-2)/(2J)$ equals
$a-J+Jr(J)-(\mu^2-\lambda^2)/(2J)$, so that $E_l<F_J+(\lambda^2-\frac14)/(2J)$ with $F_J=a-J+J^2/(a+S)-(a^2-a)/(2J)$. With $u=S-J>0$, so that
$a^2+a=u(2J+u)$, an exact rearrangement gives
\[
JF_J=2u-\tfrac12u^2-\frac{u^2+au+a}{J+u+a}<2u-\tfrac12u^2\le2 .
\]
Hence $E_l<(2+(\lambda^2-\frac14)/2)/J=c_N/J$, the first claim; the upper bound $a_l<A$ is that of Lemma~\ref{ts:lemR}. Multiplying by $c_l>0$
gives, on the row of $e$, $(A-c_N/J)K_r-L_r^2K_r/(2J)\le K_r\circ\xi_e\le AK_r$, where $K_r$ is the factor of $K$ on that row and $L_r^2=-\Delta$
acts on its harmonics of degree $l$ by $l(l+N-2)$. These operators commute, $L_r^2K_r\ge0$, and the kernel of $L_r^2K_r/(2J)$ is
$p_L(\xi_e)K_r$. Tensoring with the positive factors of the other two rows and conjugating by $V^{1/2}Z^*$ keep the inequalities, which then give
the sandwich and $P_L\ge0$.
\end{proof}

\begin{lemma}[centred bound]\label{ts:lemRC}
For a horizontal edge $e$ and real $c$ put $B_c=(H_e-cT^2)/\lambda_0^2$, $\kappa=A-c$ and $R=\kappa S^2-B_c=(AT^2-H_e)/\lambda_0^2$, which does not
depend on $c$, and let $\tau'=(c_N/J)\rho_1^2+\big(\tr_{\mathcal H}P_L-\langle\Omega_0,P_L\Omega_0\rangle\big)/\lambda_0^2$. Then $X=Q_0RQ_0$ satisfies
$0\le X\le\tau'$ on the complement of $\Omega_0$, and for every $\varepsilon\perp\Omega_0$
\[
Q_0B_c\varepsilon=\kappa S^2\varepsilon-\tfrac{\tau'}2\,\varepsilon-Y\varepsilon,\qquad Y=X-\tfrac{\tau'}2,\qquad\|Y\|\le\tfrac{\tau'}2 .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{ts:lemHB} gives $0\le R\le(c_N/J)S^2+P_L/\lambda_0^2$. Compressing by $Q_0$ gives $0\le X\le\tau'$, since $\rho_1$ bounds $S$ on the complement of $\Omega_0$
(S7) and since the positive operator $Q_0P_LQ_0$ is bounded by its trace $\tr_{\mathcal H}P_L-\langle\Omega_0,P_L\Omega_0\rangle$. The spectrum
of $Y$ therefore lies in $[-\tau'/2,\tau'/2]$. For $\varepsilon\perp\Omega_0$ the identity follows from $Q_0R\varepsilon=X\varepsilon$ and from the fact that
$S^2\varepsilon$ is orthogonal to $\Omega_0$.
\end{proof}
\noindent We bound $\tau'$ above by S4(d) ($\tr_{\mathcal H}P_L\le{\rm TRB}^H_N\lambda_h^2$) and by Jensen's inequality for the vacuum
term: $\langle\Omega_0,P_L\Omega_0\rangle/\lambda_0^2$ is the bulk mean of $p_L(\xi_e)$ and is at least
$A-\bar\xi(1+(N-1)/(2J))+\bar\xi^2/(2J)$ for the bulk mean $\bar\xi$ of $\xi_e$; this lower bound decreases in $\bar\xi$ for $\bar\xi<J+A$ and is taken at a
certified upper bound of $\bar\xi$. The centre $c$ is a fixed rational, so that $\kappa$ is exact, and $Y$ is one operator for each edge, the same
in every use of the lemma.

\begin{proposition}[separated pairs near the ends, $\dagger$]\label{ts:NE}
For every $n\ge5$, at $N=3$ for every $J\ge300$ and at $N=4$ for every $J\ge350$, $\Cov(s_e,s_f)>0$ for every separated pair ($k\ge0$) of
distinct edges of $P_3\times P_n$ outside S0 with a top-row or bottom-row edge and no middle-row horizontal edge, if one of its edges has a
vertex in column $1$ or $n$, or if one of its end exponents is below the threshold of its kind in Proposition~\ref{ts:S9h}.
\end{proposition}
\begin{proof}
The proof follows S8 with horizontal insertions, near one end or both. The chain $l(d)=S^{d+1}l(-1)$ of S8 starts at the end vector, whose part
$\varepsilon(-1)$ off $\Omega_0$ has norm $R_w$, and it has the same component along $\Omega_0$ at every level. Slot $i$, the insertion of a horizontal edge at
end exponent $i$, is $B_c\,l(i-2)$; the chain is read in the frame of S8, in which $B_c$ is replaced by a unitary image that leaves
Lemma~\ref{ts:lemRC} unchanged. Slots $0$ and $1$ come from exact entries in the form of those of S8. Slots $2,\dots,7$ and the limit slot come
from Lemma~\ref{ts:lemRC}: slot $i$ differs from slot $1$ by $B_c(\varepsilon(i-2)-\varepsilon(-1))$, and the lemma gives the part of this vector
off $\Omega_0$ explicitly up to one Euclidean ball of radius $(\tau'/2)\|\varepsilon(-1)-\varepsilon(i-2)\|\le(\tau'/2)R_w$. Each class with separation below
$m_0\le8$ is bounded separately, and classes with larger separations are bounded by the top-mode form of S8. A class whose other end is far is closed
for every larger end exponent by the better of two bounds: a crude perturbation of the end vector at one far exponent $D$ (route A), and the
two-sided chain at the exponents $D$, $D+1$ and $D+2$ with the crude perturbation from $D+3$ on (route B). The classes at infinity use the limit
slot. The certified lower bounds are positive on every piece.
\end{proof}

\begin{proposition}[$P_3\times P_5$ at strong coupling, $\dagger$]\label{ts:P35}
For $N=3$ and every $J\ge300$, and for $N=4$ and every $J\ge350$, $\Cov(s_e,s_f)>0$ for every pair of distinct edges of $P_3\times P_5$ that
contains a horizontal edge, has no common vertex and is not a mirror pair for the reflection in the middle row or in the vertical midline.
\end{proposition}
\begin{proof}
As in the proof of Proposition~\ref{ts:P34}, with the expansion carried to order three, four or five on the whole graph $P_3\times P_5$. The
$138$ pairs of the statement fall into $36$ orbits under the two reflections. For one pair of each orbit, at $N=3$ and at $N=4$, the certified
lower bound for $J^2\Cov(s_e,s_f)$ is positive on every piece of $[J_1,\infty)$; the smallest of these bounds is $2.56\cdot10^{-6}$ at $N=3$ and
$3.77\cdot10^{-6}$ at $N=4$.
\end{proof}

\begin{proposition}[the rows that S9(i) excludes, $\dagger$]\label{ts:O5}
For $N=4$ and every $J\ge350$, $\Cov(s_e,s_f)>0$ for the pairs of the four rows that Proposition~\ref{ts:S9i} excludes and of their mirror
images. These pairs occur only in $P_3\times P_6$ and $P_3\times P_7$.
\end{proposition}
\begin{proof}
A row fixes the family, the window and both end exponents, and so fixes $n$: the row $(0,1)$ of D3 and the rows $(1,1)$ of D4 and D4M lie in
$P_3\times P_6$, and the row $(1,1)$ of D3 lies in $P_3\times P_7$. The proof follows that of Proposition~\ref{ts:P35}, with the expansion carried to third
order on these whole graphs. The $10$ pairs fall into $3$ orbits, and the smallest certified lower bound for $J^2\Cov(s_e,s_f)$ is
$3.74\cdot10^{-3}$.
\end{proof}
\paragraph{Pairs with a horizontal edge of the middle row.}
The rest of this appendix proves Theorem~\ref{ts:thmMR}. Let $n\ge6$, and consider in $P_3\times P_n$ a pair of distinct edges that contains a
horizontal edge of the middle row, has no common vertex and is not a pair of mirror images in the vertical midline. Up to the reflection in
the vertical midline and the flip, the pair is $(h_i,f)$ with $f=t_j$ and $j\ge i$, with $f=a_j$ and $j\ge i+2$, or with $f=h_j$ and $j\ge i+2$.
The top vertex of column $n$ has degree two, so Lemma~\ref{lem:corner} gives $\Cov(s_{h_i},s_{a_n})=\Cov(s_{h_i},s_{t_{n-1}})$, and we take
$j\le n-1$ for $a_j$. The end exponents of Section~\ref{sec:ts} extend to edges with a vertex in column $1$ or $n$: $d=i-2$ for $h_i$, $d'=n-j-2$
for both $t_j$ and $h_j$, and $d'=n-j-1$ for $a_j$, so that $d,d'\ge-1$. Put $m=j-i$ for both $t_j$ and $h_j$, and $m=j-i-1$ for $a_j$. Then
$n=d+m+d'+4$, and $m$ is the number of free transfer steps between the two edges, as in Section~6.3. The pairs with $m\ge1$ form the
\emph{channel classes} $(T,d,m,d')$, where $T\in\{t,a,h\}$ is the type of $f$. The pairs with $m=0$ are the same-bond pairs $(h_i,t_i)$. For
$2\le i\le n-2$ they form the \emph{interior same-bond orbits}. The \emph{end pairs} are $(h_1,t_1)$ and $(h_{n-1},t_{n-1})$ together with their images under the flip,
$(h_1,bb_1)$ and $(h_{n-1},bb_{n-1})$.

\paragraph{The two even modes.}
We use the notation of Section~\ref{sec:ts}: $S=T/\lambda_0$ on $\mathcal H$, its top eigenvector $\Omega_0$, the projection $Q_0$ off $\Omega_0$,
and the flip, which commutes with $S$. The insertion of $\xi_e$ is written $X_e$. For a horizontal edge it is the multiplication $M_e$ by $\xi_e$
at the cut and is diagonal in the labels; for a vertical edge it is the column step $T_{\xi_e}/\lambda_0$, which replaces one factor $S$. Put
$c_e=\langle\Omega_0,X_e\Omega_0\rangle$, $B_e=M_e-c_e$ for a horizontal edge and $B_e=X_e-c_eS$ for a vertical edge, and let $\bar v_e=Q_0B_e\Omega_0$ be
the bulk vector of $e$; for a horizontal edge, $S\bar v_e$ is the vector $v_e$ of Section~\ref{sec:ts}. On the flip-even part of the complement
of $\Omega_0$, let $s_x>s_y$ be the two largest eigenvalues of $S$, with unit eigenvectors $u_x$ and $u_y$, and let $P_{\rm r}$ project onto the
rest of that part. With the trial space $P$, the projection $Q$ and the Ritz vectors $\tilde u_k$ of S4, the signs of $u_x$ and $u_y$ are fixed by
$\langle\tilde u_x,u_x\rangle>0$ and $\langle\tilde u_y,u_y\rangle>0$, where $\tilde u_x$ and $\tilde u_y$ have positive coefficients on the trial
states $e_1$ and $e_3$, respectively. Since $S$ is positive, $\|SP_{\rm r}\|$ is the fourth largest flip-even eigenvalue of $S$, after $1$, $s_x$ and $s_y$. Since $P$ has dimension
three, the min-max principle bounds this fourth largest eigenvalue by $\|QSQ\|$, and $\|QSQ\|$ is bounded by a certified number $\tau<s_y$. A middle-row edge is fixed by the flip,
and at $t=0$ its bulk vector lies along $u_y$ (Lemma~\ref{ts:lemH0F} below). Its component along $u_x$ therefore vanishes at $t=0$;
Proposition~\ref{ts:M2} encloses it as $t$ times a certified coefficient on every piece, while the bulk
vectors of the top-row and vertical edges have components of order one along $u_x$. For a pair with a middle-row edge, the positive term of the
bound below comes from the channel of $u_y$; the channel of $u_x$ enters through the negative part of its contribution, and that negative part vanishes where
the signs of the two components along $u_x$ are certified to agree.

\begin{lemma}[centred identity]\label{ts:lemCI}
Let $e$ lie to the left of $f$ with $m\ge1$ free transfer steps between them, and let $l_L=\Omega_0+p$ and $l_R=\Omega_0+q$, with $p,q\perp\Omega_0$,
be the end states at $e$ and at $f$, normalised as in Section~6.3. For a vertical edge, the end state at the edge is $S$ applied to the end state
$l'$ at the adjacent cut on the side of the end, and $X_el_L$ stands for $X_el'$. Let $a=Q_0X_el_L-\langle\Omega_0,X_el_L\rangle p$ and
$b=Q_0X_fl_R-\langle\Omega_0,X_fl_R\rangle q$ be the centred vectors of $e$ and $f$. Then
\[
J^2\Cov(s_e,s_f)=\frac{F_1}{Z}-\frac{F_2F_3}{Z^2},
\]
where $F_1=\langle a,S^mb\rangle$, $F_2=\langle a,S^mq\rangle$, $F_3=\langle S^mp,b\rangle$ and $Z=1+\langle S^mp,q\rangle$.
\end{lemma}
\begin{proof}
Since $J^2\Cov(s_e,s_f)=\Cov(\xi_e,\xi_f)$, the determinant formula of Section~6.3, divided by the normalisations, gives
$J^2\Cov(s_e,s_f)=N_1/Z-N_2N_3/Z^2$ with $N_1=\langle X_el_L,S^mX_fl_R\rangle$, $N_2=\langle X_el_L,S^ml_R\rangle$, $N_3=\langle l_L,S^mX_fl_R\rangle$
and $Z=\langle l_L,S^ml_R\rangle$. Write $X_el_L=x\Omega_0+a+xp$ and $X_fl_R=y\Omega_0+b+yq$. Then $N_1=F_1+yF_2+xF_3+xyZ$, $N_2=F_2+xZ$ and
$N_3=F_3+yZ$, so that $ZN_1-N_2N_3=ZF_1-F_2F_3$.
\end{proof}

\begin{proposition}[channel bound]\label{ts:MR}
In Lemma~\ref{ts:lemCI} let $e=h_i$. Let $a_x,a_y$ and $b_x,b_y$ be the components of $a$ and $b$ along $u_x$ and $u_y$, and let $b^+$ be the flip-even
part of $b$. Suppose that $a_y\ge\alpha_L>0$, $b_y\ge\alpha_R>0$, $s_x^ma_xb_x\ge-X$, $|\langle P_{\rm r}a,S^mP_{\rm r}b\rangle|\le R$, $\|Sa\|\le N_a$,
$\|Sb^+\|\le N_b$, $\|p\|\le e_L$, $\|q\|\le e_R$ and $\delta=s_x^me_Le_R<1$. If the margin
\[
s_y^m\alpha_L\alpha_R-X-R-\frac{s_x^{2m-2}N_aN_be_Le_R}{1-\delta}
\]
is positive, then $\Cov(s_{h_i},s_f)>0$.
\end{proposition}
\begin{proof}
The vectors $a$, $p$ and $q$ are flip-even and orthogonal to $\Omega_0$, since $M_{h_i}$ commutes with the flip and since the end states are
flip-even. As $S$ commutes with the flip, only $b^+$ meets them. On the flip-even part of the complement of $\Omega_0$,
$S=s_x|u_x\rangle\langle u_x|+s_y|u_y\rangle\langle u_y|+SP_{\rm r}$, so that
$F_1=s_x^ma_xb_x+s_y^ma_yb_y+\langle P_{\rm r}a,S^mP_{\rm r}b\rangle\ge s_y^m\alpha_L\alpha_R-X-R$. On the same space $\|S\|=s_x$, hence
$|F_2|=|\langle Sa,S^{m-1}q\rangle|\le s_x^{m-1}N_ae_R$, $|F_3|\le s_x^{m-1}e_LN_b$ and $Z\ge1-\delta>0$. By Lemma~\ref{ts:lemCI},
$Z^2J^2\Cov(s_{h_i},s_f)=Z(F_1-F_2F_3/Z)$, and $F_1-F_2F_3/Z$ is at least the margin.
\end{proof}

\noindent Since $P_{\rm r}$ commutes with $S$, we take $R=\tau^{m-2}\|SP_{\rm r}a\|\,\|SP_{\rm r}b\|$ for $m\ge2$, and for $m=1$
the smaller of $\|P_{\rm r}a\|\,\|SP_{\rm r}b\|$ and $\|SP_{\rm r}a\|\,\|P_{\rm r}b\|$, taken among the products whose two factors are both bounded. The bound $N_a$ comes from
$\|Sa\|^2=s_x^2a_x^2+s_y^2a_y^2+\|SP_{\rm r}a\|^2$. The $x$ term $X$ is $s_x^m$ times the negative part of the lower end of the certified enclosure of
$a_xb_x$, and $X=0$ where that enclosure is nonnegative. For two middle-row edges, $a_x=v+E$ and $b_x=v+E'$ with the same bulk component
$v=\langle u_x,\bar v_h\rangle$, and the inequality $(v+E)(v+E')\ge-(|E|+|E'|)^2/4$ gives $X$ without any condition on signs.

\begin{proposition}[same bond]\label{ts:PJ}
Let $2\le i\le n-2$, and let $\Omega_0+p$ and $\Omega_0+q$ be the normalised end states from the left and from the right at the bond of
$h_i$ and $t_i$. With $c_h=c_{h_i}$, $c_t=c_{t_i}$, $\bar v_h=\bar v_{h_i}$ and $\bar v_t=\bar v_{t_i}$, put $\Xi=M_{t_i}M_{h_i}$, $A_0=\langle\Omega_0,\Xi\Omega_0\rangle$, $w=Q_0\Xi\Omega_0-c_t\bar v_h-c_h\bar v_t$, $\Xi_c=\Xi-c_tM_{h_i}-c_hM_{t_i}$ and
$\delta=\langle p,q\rangle$. Then, with $Z=1+\delta$,
\begin{multline*}
Z^2J^2\Cov(s_{h_i},s_{t_i})=A_0-c_hc_t+\langle p+q,w\rangle+\big[\langle p,\Xi_cq\rangle+A_0\delta-B_1C_1\big]\\
+\big[\delta A_1-B_1C_2-B_2C_1\big]+\big[\delta A_2-B_2C_2\big],
\end{multline*}
where $A_1=\langle\Xi\Omega_0,p+q\rangle$, $A_2=\langle p,\Xi q\rangle$, $B_1=\langle\bar v_h,p+q\rangle$, $B_2=\langle p,M_{h_i}q\rangle$,
$C_1=\langle\bar v_t,p+q\rangle$ and $C_2=\langle p,M_{t_i}q\rangle$.
\end{proposition}
\begin{proof}
$J^2\Cov(s_{h_i},s_{t_i})=A/Z-BC/Z^2$ with $A=\langle\Omega_0+p,\Xi(\Omega_0+q)\rangle=A_0+A_1+A_2$, $B=c_h+B_1+B_2$ and $C=c_t+C_1+C_2$. Expanding
$ZA-BC$ and collecting the terms of order zero, one, two, three and four in $p$ and $q$ gives the identity.
\end{proof}

\noindent Each term after $A_0-c_hc_t$ is bounded through the components of $p$, $q$ and $w$ along $u_x$ and $u_y$, through the norms of the parts of $p$, $q$ and $w$
in the range of $P_{\rm r}$, and through the norms of $SB_{h_i}S$, $SB_{t_i}S$ and $S\Xi_cS$ on the complement of $\Omega_0$. The certified condition is that
$A_0-c_hc_t$ exceeds the sum of the bounds on these terms.

\paragraph{The inputs.}
The ends of $h_i$ at $d\le0$, of $t_j$ at $d'=-1$ and of $a_j$ at $d'=0$ are \emph{exact}. For these we compute the components of
the centred vectors on the trial states and bound the residual off them; Lemma~\ref{ts:lemA} and Lemma~\ref{ts:lemNP}(b) below then give the
components along $u_x$ and $u_y$, and the norms of the parts in the range of $P_{\rm r}$. At larger exponents the ends are \emph{crude}, and the
following expansion about the bulk vector applies.

\begin{lemma}[end expansion]\label{ts:lemEnd}
Let $e$ have the end state $\Omega_0+\varepsilon$ before its insertion, and put $\varepsilon'=\varepsilon$ for a horizontal edge and
$\varepsilon'=S\varepsilon$ for a vertical edge. Then the centred vector of $e$ is $a=\bar v_e+Q_0B_e\varepsilon-\langle\bar v_e,\varepsilon\rangle\varepsilon'$.
\end{lemma}
\begin{proof}
With $l=\Omega_0+\varepsilon$, $\langle\Omega_0,X_el\rangle=c_e+\langle\bar v_e,\varepsilon\rangle$ and $Q_0X_el=\bar v_e+Q_0B_e\varepsilon+c_e\varepsilon'$.
The centred vector subtracts from $Q_0X_el$ the multiple $\langle\Omega_0,X_el\rangle$ of $\varepsilon'$, which is the part off $\Omega_0$ of the end
state at $e$.
\end{proof}

\noindent At end exponent $d$, $\varepsilon=\varepsilon(d)=S^{d+1}\varepsilon(-1)$ with $\|\varepsilon(-1)\|\le R_w$ and $\|\varepsilon(d)\|\le R_w\rho_1^{d+1}$, as in S7 and S8; a vertical edge
uses $\varepsilon(d-1)$. The components $c_x(d)$ and $c_y(d)$ of $\varepsilon(d)$ along $u_x$ and $u_y$ are $s_x^{d+1}c_x(-1)$ and $s_y^{d+1}c_y(-1)$,
and $\|P_{\rm r}\varepsilon(d)\|\le\tau^{d+1}\|P_{\rm r}\varepsilon(-1)\|$ with $\|P_{\rm r}\varepsilon(-1)\|^2\le R_w^2-c_x(-1)^2-c_y(-1)^2$.
Lemma~\ref{ts:lemEnd} bounds the components of a crude end along $u_x$ and $u_y$, and the norms of its parts in the range of $P_{\rm r}$, through
these numbers for $\varepsilon(d)$, through the matrix elements of $B_e$ between $u_x$ and $u_y$, and through norms of $B_e$ on $u_x$, $u_y$ and the range of $P_{\rm r}$. The matrix
elements come from the trial states with the errors of Lemma~\ref{ts:lemA}, which holds with $u_y$ and $s_y$ in place of $u_x$ and $s_x$ by the
same proof, since $\tau<s_y$; the norms come from the following lemma.

\begin{lemma}[two operator bounds]\label{ts:lemNP}
(a) Let $M$ be a multiplication operator at a cut, with $K$ and $V$ normalised as in Section~\ref{sec:ts}, and $C=\|MK^{1/2}\|\lambda_0^{-1/2}$. Then
$\|QSM\|=\|MSQ\|\le C\|QSQ\|^{1/2}$ for every orthogonal projection $Q$ on $\mathcal H$; in particular $\|Mu_\alpha\|\le Cs_\alpha^{-1/2}$ for
$\alpha\in\{x,y\}$.
(b) Let the Ritz values $\tilde s_k$ of $S$ on $P$ exceed $\tau$, and let $r_k=QS\tilde u_k$. Then
$\|P_{\rm r}w\|\le\|Qw\|+\sum_k|\langle\tilde u_k,w\rangle|\,\|r_k\|/(\tilde s_k-\tau)$ for every flip-even $w$.
\end{lemma}
\begin{proof}
(a) Since $0<V\le1$, $V^2\le V$, and
\[
\|MSy\|^2=\lambda_0^{-2}\|MK^{1/2}VK^{1/2}y\|^2\le C^2\lambda_0^{-1}\langle K^{1/2}y,VK^{1/2}y\rangle=C^2\langle y,Sy\rangle.
\]
With $y=Qz$ this gives $\|MSQz\|^2\le C^2\|QSQ\|\,\|z\|^2$, and $QSM$ is the adjoint of $MSQ$. For $Q=|u_\alpha\rangle\langle u_\alpha|$, $MSQ$ has norm
$s_\alpha\|Mu_\alpha\|$. (b) Write $w=Qw+\sum_k\langle\tilde u_k,w\rangle\tilde u_k$. As $P_{\rm r}$ commutes with $S$ and as $(S-\tilde s_k)\tilde u_k=r_k$, we have
$(S-\tilde s_k)P_{\rm r}\tilde u_k=P_{\rm r}r_k$, and $0\le S\le\tau<\tilde s_k$ on the range of $P_{\rm r}$; hence
$\|P_{\rm r}\tilde u_k\|\le\|r_k\|/(\tilde s_k-\tau)$.
\end{proof}

\noindent The $x$ component of a crude end of $h$ needs more care: like $\langle u_x,\bar v_h\rangle$, it vanishes at $t=0$ (Lemma~\ref{ts:lemH0F} below), and Proposition~\ref{ts:M2} again encloses it as $t$ times a certified coefficient; Lemma~\ref{ts:lemEnd}, by contrast, bounds the terms of this component only by
quantities of order one. Put $E(d)=\langle u_x,a\rangle-\langle u_x,\bar v_h\rangle$ for the end of $h$ at exponent $d$.

\begin{lemma}[order zero]\label{ts:lemH0F}
At $t=0$ the bulk vector of $h$ is a multiple of $u_y$, and $E(d)$ vanishes for every $d\ge-1$.
\end{lemma}
\begin{proof}
As stated under ``Uniformity in $J$'' in Section~\ref{sec:ts}, statements at $t=0$ refer to the Gaussian model of
Lemma~\ref{ts:lemG0}, whose objects carry a superscript $\circ$. The lemma thus asserts that $\bar v_h^\circ$ is a multiple of $u_y^\circ$ and that
$E^\circ(d)=0$ for every $d\ge-1$; the corresponding limits for the strip are given at the end of the proof.

\emph{The bulk vector.} By Lemma~\ref{ts:lemG0}(d) with $f=\omega_1$, $B_h^\circ\Omega_0^\circ=\eta\,\omega_1\otimes y_2=\eta\,u_y^\circ$, where
$\eta=(4A/21)^{1/2}$ with $A=(N-1)/2$. This vector is orthogonal to $\Omega_0^\circ$, so $\bar v_h^\circ=Q_0^\circ B_h^\circ\Omega_0^\circ=\eta\,u_y^\circ$.

\emph{The end term.} The proof of Lemma~\ref{ts:lemEnd} is algebraic and holds in the model. Since $Q_0^\circ u_x^\circ=u_x^\circ$, it gives
\[
E^\circ(d)=\langle u_x^\circ,B_h^\circ\varepsilon^\circ(d)\rangle-c_x^\circ(d)\,\langle\bar v_h^\circ,\varepsilon^\circ(d)\rangle .
\]
The vectors $u_x^\circ$ and $\varepsilon^\circ(d)$ are finite sums of polynomials times Gaussians, on which $M_h^\circ$ is symmetric,
and $B_h^\circ u_x^\circ=\eta\,x_1\otimes y_2$ by Lemma~\ref{ts:lemG0}(d) with $f=x_1$. With $\bar v_h^\circ=\eta\,u_y^\circ$ this gives
\[
E^\circ(d)=\eta\,\big(\langle x_1\otimes y_2,\varepsilon^\circ(d)\rangle-c_x^\circ(d)\,c_y^\circ(d)\big).
\]
By Lemma~\ref{ts:lemG0}(c) the symmetric operator $S^\circ$ has the eigenvectors $u_x^\circ$, $u_y^\circ$ and $x_1\otimes y_2$, with the
eigenvalues $s_x^\circ$, $s_y^\circ$ and $s_x^\circ s_y^\circ$. As $\varepsilon^\circ(d)=(S^\circ)^{d+1}\varepsilon^\circ(-1)$, both terms in
the bracket are $(s_x^\circ s_y^\circ)^{d+1}$ times their values at $d=-1$. By Lemma~\ref{ts:lemG0}(e),
$\Omega_0^\circ+\varepsilon^\circ(-1)=\hat g_1\otimes\hat g_2$ with $\langle\omega_k,\hat g_k\rangle=1$, and since $x_1\perp\omega_1$ and
$y_2\perp\omega_2$,
\[
\langle x_1\otimes y_2,\varepsilon^\circ(-1)\rangle=\langle x_1,\hat g_1\rangle\langle y_2,\hat g_2\rangle,\quad
c_x^\circ(-1)=\langle x_1,\hat g_1\rangle,\quad c_y^\circ(-1)=\langle y_2,\hat g_2\rangle .
\]
The two terms therefore agree at $d=-1$, and $E^\circ(d)=0$ for every $d\ge-1$.

\emph{The strip.} By Lemma~\ref{ts:lemLim}, as $t\to0$, $\langle u_x,\bar v_h\rangle\to\langle u_x^\circ,\bar v_h^\circ\rangle=0$,
$|\langle u_y,\bar v_h\rangle|\to\eta$, $\|S^{1/2}(\bar v_h-\langle u_y,\bar v_h\rangle u_y)\|\to0$ and $E(d)\to E^\circ(d)=0$ for every
$d\ge-1$. None of these statements depends on the signs of $\Omega_0$, $u_x$ and $u_y$. The lemma gives no rate in $t$; the factor $t$
used in Proposition~\ref{ts:M2} comes from the certificate of that proposition, as described below.
\end{proof}

\noindent In Proposition~\ref{ts:M1} the bound of $E(d)$ is that of Lemma~\ref{ts:lemEnd}, with the overlap of $P_{\rm r}B_hu_x$ and $P_{\rm r}\varepsilon(d)$
bounded through the windowed operator $SB_hS$, and with sharper component bounds for $d=1,2,3$. In Proposition~\ref{ts:M2} the bound is
$|E(d)|\le t\,\hat e(d)$, with $\hat e(d)$ bounded on every piece, the last one included. Below a coupling $J_s$, fixed for each $N$, $\hat e(d)$ is
the window bound of Proposition~\ref{ts:M1} divided by $t$. From $J_s$ on, $\hat e(d)$ comes from an expansion of the end vector on the trial
space enlarged by one state, whose part in the range of $P_{\rm r}$ is $x_1\otimes y_2$ at $t=0$. Every term of this expansion carries a factor
$t$. With $Q$ the projection off the enlarged space, each term but one has a factor that vanishes at $t=0$: a component of $B_hu_x$ along
$u_x$ or $u_y$, which vanishes by Lemma~\ref{ts:lemG0}(d) with $f=x_1$, as in the proof of Lemma~\ref{ts:lemH0F}; a component of $\bar v_h$
along $u_x$ or along the added state, which vanishes by Lemma~\ref{ts:lemH0F}; or a part in the range of $Q$ of $B_hu_x$, of $\bar v_h$ or
of $S$ applied to the enlarged space. The certificate encloses each such factor as $t$ times a certified number. The remaining term is the difference between two quantities of order one, namely the product of the components of $B_hu_x$ and of
$\varepsilon(d)$ along the added state, and $c_x(d)\,c_y(d)\,\langle u_y,\bar v_h\rangle$; their values at $t=0$ agree, as in the proof of
Lemma~\ref{ts:lemH0F}. For this term the certificate checks that the enclosure of its value at $t=0$ contains $0$, sets that value to $0$ by
the identity, and encloses the difference as $t$ times a certified number. Lemma~\ref{ts:lemNP}(a) bounds the factors free of $t$. In both
forms $\hat e(d)$ is bounded row by row for $d\le9$ and by a geometric envelope beyond. The component $\langle u_x,\bar v_h\rangle$ and the $x$
components of the exact ends of $h$ vanish at $t=0$ by Lemma~\ref{ts:lemH0F}, since by Lemma~\ref{ts:lemEnd} the $x$ component of an end of
$h$ is $\langle u_x,\bar v_h\rangle+E(d)$. On the last piece the certificate evaluates each of them through a combination of quantities of order
one whose value at $t=0$ is $0$ by Lemma~\ref{ts:lemH0F}, checks that the enclosure of that value contains $0$, and encloses the component as
$t$ times a certified number; on the other pieces $t$ is bounded away from $0$. Every $x$ component of an end of $h$ is then $t$ times a
coefficient with a certified enclosure; for a crude end the enclosure of the coefficient is that of $\langle u_x,\bar v_h\rangle/t$ widened by
$\hat e(d)$.

\begin{proposition}[middle row, $6\le n\le11$, $\dagger$]\label{ts:M1}
Let $N\in\{3,4\}$ and $6\le n\le11$, let all couplings equal $J$, and let $J\ge300$ at $N=3$ and $J\ge350$ at $N=4$. Then every pair of a channel
class or of an interior same-bond orbit has $\Cov(s_e,s_f)>0$.
\end{proposition}
\begin{proof}
The other pairs of a class or an orbit are images of one of its pairs under the reflections in the middle row and in the vertical midline,
which preserve the Gibbs measure. For one pair of each channel class the hypotheses of Proposition~\ref{ts:MR} are checked with a
positive margin, and for one pair of each interior same-bond orbit the inequality that follows Proposition~\ref{ts:PJ} is checked, in both cases with the inputs above
at the outward ends of their enclosures. The checks are made on every piece of the partition at $N=3$, and on every piece that meets
$[350,\infty)$ at $N=4$.
\end{proof}

\paragraph{Every $n$.}
For larger $n$ the classes are infinitely many, and they are covered by monotonicity in the end exponents and in $m$. Every upper bound
given by Lemma~\ref{ts:lemEnd} for a crude end at exponent $d$ is a nondecreasing function of $s_x^{d+1}$, $s_y^{d+1}$, $\tau^{d+1}$ and
$\rho_1^{d+1}$ that does not otherwise depend on $d$, and every lower bound is a nonincreasing one; the four bases $s_x$, $s_y$, $\tau$ and $\rho_1$ are below $1$ on every piece.
So each upper bound is nonincreasing and each lower bound nondecreasing in $d$, and their values at an exponent $D_0\ge1$ bound the end at every
$d\ge D_0$ from the unfavourable side. We call these values the \emph{envelope} at $D_0$. For the $x$ coefficient of an end of $h$ the envelope uses
$\sup_{d\ge D_0}\hat e(d)$. An \emph{envelope class} is a channel class in which the end of $h$, the end of $f$ or both are replaced by their
envelopes at $D_0$; it stands for the classes in which the replaced ends have exponents at least $D_0$. The \emph{sign condition} on a piece is
the following: every $x$ coefficient of an end of $h$, whether exact, crude below $D_0$ or envelope, has one strict sign; every $x$ component of an
end of a top-row or vertical edge has one strict sign; and the two signs agree. Under the sign condition we have $s_x^ma_xb_x\ge0$, and $X=0$ for every
channel class.

\begin{lemma}[envelopes and the tail in $m$]\label{ts:lemT}
Assume the sign condition on a piece.
\begin{enumerate}
\item[(a)] If an envelope class has a positive margin in Proposition~\ref{ts:MR}, every class that it stands for has a positive margin.
\item[(b)] Let $M_0\ge2$, and suppose that $q_R=\tau/s_y<1$ and $q_T=s_x^2/s_y<1$. For each type of end let $A^*$ be the least lower bound of its
$y$ component over all exponents, whether exact, crude or envelope, and let $N'^*$ and $N^*$ be the largest bounds of $\|SP_{\rm r}a\|$ and of $\|Sa\|$; let
$e^*=R_w$ and $\delta^*=s_x^{M_0}e^{*2}<1$. If for every type $T$
\[
A^*_hA^*_T-q_R^{M_0}\tau^{-2}N'^*_hN'^*_T-q_T^{M_0}s_x^{-2}N^*_hN^*_T\,\frac{e^{*2}}{1-\delta^*}>0,
\]
then every channel class with $m\ge M_0$ has a positive margin.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first term of the margin increases with the lower bounds of the $y$ components, while $R$ and the last term increase with the norm bounds
and with $e_L$ and $e_R$; each factor is bounded by the envelope from the unfavourable side at every $d\ge D_0$, and $X=0$. (b) Divide the margin by
$s_y^m$. Then $R/s_y^m\le q_R^m\tau^{-2}N'_LN'_R$, the last term divided by $s_y^m$ is at most $q_T^ms_x^{-2}N_aN_be_Le_R/(1-\delta)$, and
$\delta\le\delta^*$. The first two bounds decrease in $m$, so for $m\ge M_0$ the margin divided by $s_y^m$ is at least the left side of the inequality assumed in (b).
\end{proof}

\noindent A channel class with $d<D_0$, $d'<D_0$ and $m<M_0$ has $n\le n_0=2D_0+M_0+1$. A class with $m\ge M_0$ falls under
Lemma~\ref{ts:lemT}(b), and a class with $m<M_0$ and an end exponent at least $D_0$ falls under Lemma~\ref{ts:lemT}(a), with the other end below
$D_0$ or in its envelope. The lower bound that follows Proposition~\ref{ts:PJ} decreases in each bound of the end states, so for the interior
same-bond orbits with an end exponent at least $D_0$ it suffices to check the orbits with that end in its envelope; the other orbits have
$n\le2D_0+2\le n_0$.

\begin{proposition}[middle row, every $n$, $\dagger$]\label{ts:M2}
Let $N\in\{3,4\}$ and $n\ge6$, let all couplings equal $J$, and let $J\ge300$ at $N=3$ and $J\ge350$ at $N=4$. Then every pair of a channel class
or of an interior same-bond orbit has $\Cov(s_e,s_f)>0$.
\end{proposition}
\begin{proof}
Take $(D_0,M_0)=(2,5)$, so that $n_0=10$. On every piece, with the $x$ component of each crude end of $h$ factored as above into $t$ times a coefficient, the following are
checked:
\begin{enumerate}
\item[(1)] the hypotheses of Proposition~\ref{ts:MR} with a positive margin for every channel class with $6\le n\le10$, and the inequality that
follows Proposition~\ref{ts:PJ} for every interior same-bond orbit with $6\le n\le10$;
\item[(2)] the sign condition;
\item[(3)] a positive margin for every envelope class with $m<M_0$;
\item[(4)] the inequality of Lemma~\ref{ts:lemT}(b);
\item[(5)] the inequality that follows Proposition~\ref{ts:PJ} for the interior same-bond orbits with an end in its envelope.
\end{enumerate}
By Lemma~\ref{ts:lemT} and the covering above, every channel class and every interior same-bond orbit has a positive margin at every $n\ge6$, and
the pairs of a class or an orbit are related by the two reflections, as in the proof of Proposition~\ref{ts:M1}.
\end{proof}

\paragraph{Proof of Theorem~\ref{ts:thmMR}.}
Let $n\ge6$, and let $J\ge300$ at $N=3$ and $J\ge350$ at $N=4$. A pair with a common vertex has $\Cov(s_e,s_f)\ge0$ by Theorem~\ref{thm:shared},
and a pair of mirror images in the vertical midline by Lemma~\ref{lem:RP}. In the end pair $(h_1,t_1)$ the edge $t_1$ ends at the top vertex of
column $1$, which has degree two; Lemma~\ref{lem:corner} replaces $t_1$ by the vertical edge $a_1$, which shares a vertex with $h_1$, so that
$\Cov(s_{h_1},s_{t_1})\ge0$ by Theorem~\ref{thm:shared}. The other end pairs are images of $(h_1,t_1)$ under the two reflections. Every remaining
pair with a horizontal edge of the middle row is, up to the two reflections, a pair of a channel class or of an interior same-bond orbit, or
the pair $(h_i,a_n)$, which has the covariance of $(h_i,t_{n-1})$. Such pairs have $\Cov(s_e,s_f)>0$ by Proposition~\ref{ts:M1} for $n\le11$ and
by Proposition~\ref{ts:M2} for every $n\ge6$.

\paragraph{The Gaussian model.}
The rest of this appendix proves the lemmas used in the proof of Lemma~\ref{ts:lemH0F}. Recall that $A=(N-1)/2$. We use the variables
$(\varphi_T,\varphi_B)\in\R^{N-1}\times\R^{N-1}$, the rescaled positions of the top and bottom spins of a column relative to its middle spin,
and $z_1=(\varphi_T-\varphi_B)/\sqrt2$, $z_2=(\varphi_T+\varphi_B)/\sqrt6$; these are the rescaled normal modes $\pi_1$ and $\pi_2$ of $P_3$, the
uniform mode being absent because positions are taken relative to the middle spin. Let $\mathcal H^\circ$ be the space of functions in
$L^2(\R^{N-1}\times\R^{N-1})$ that are invariant under the diagonal action of $O(N-1)$; the flip acts on it by
$(\varphi_T,\varphi_B)\mapsto(\varphi_B,\varphi_T)$, that is, by $z_1\mapsto-z_1$. Let $V^\circ$ be the multiplication by
$e^{-(|\varphi_T|^2+|\varphi_B|^2)/2}=e^{-(|z_1|^2+3|z_2|^2)/2}$, and let $K^\circ$ and $K^\circ\circ\xi_h^\circ$ be the operators with the kernels
\[
k^\circ=\int_{\R^{N-1}}e^{-\mathcal E/2}\,d\zeta,\qquad k_h^\circ=\int_{\R^{N-1}}\tfrac12|\zeta|^2\,e^{-\mathcal E/2}\,d\zeta,
\]
where $\mathcal E=|\zeta|^2+|\varphi_T-\varphi_T'-\zeta|^2+|\varphi_B-\varphi_B'-\zeta|^2$ collects the three horizontal bonds between two columns,
$\zeta$ being the displacement of the middle spin, and $\frac12|\zeta|^2$ is the bond of $h$. Let $M_h^\circ=A+\frac13\Delta_{z_2}$,
$T^\circ=K^{\circ1/2}V^\circ K^{\circ1/2}$, $Z^\circ=K^{\circ1/2}V^{\circ1/2}$, $\check T^\circ=Z^{\circ*}Z^\circ=V^{\circ1/2}K^\circ V^{\circ1/2}$ and
$\check T_h^\circ=V^{\circ1/2}(K^\circ\circ\xi_h^\circ)V^{\circ1/2}$, let $\lambda_0^\circ$ be the largest eigenvalue of $T^\circ$ on $\mathcal H^\circ$,
and put $S^\circ=T^\circ/\lambda_0^\circ$. The objects $\Omega_0^\circ$, $u_x^\circ$, $u_y^\circ$, $s_x^\circ$, $s_y^\circ$, $Q_0^\circ$, $c_h^\circ$,
$B_h^\circ$, $\bar v_h^\circ$, the end vector $b^\circ=K^{\circ1/2}V^\circ\one$, $\varepsilon^\circ(d)$, $c_x^\circ(d)$, $c_y^\circ(d)$ and $E^\circ(d)$
of the model are defined from $K^\circ$, $V^\circ$ and $M_h^\circ$ as those of Section~\ref{sec:ts} and of Lemma~\ref{ts:lemH0F} are defined
from $K$, $V$ and $M_h$. Let $\mu_1=1$ and $\mu_2=3$, the nonzero eigenvalues of the Laplacian of $P_3$, and for $k=1,2$ let
$q_k=\frac12\big(2+\mu_k-(\mu_k^2+4\mu_k)^{1/2}\big)$, $\beta_k=\frac12(\mu_k^2+4\mu_k)^{1/2}$,
$\alpha_k=\big((\beta_k+\frac{\mu_k}2)^{-1}+\frac12\big)^{-1}$ and $\gamma_k=2\mu_k/(2+\mu_k)$. Thus $q_1=\frac12(3-\sqrt5)$,
$q_2=\frac12(5-\sqrt{21})$, $\alpha_1=2/\sqrt5$, $\alpha_2=2\sqrt{21}/7$, $\gamma_1=\frac23$ and $\gamma_2=\frac65$. Let $G$ be the convolution
with the standard Gaussian density on $\R^{N-1}$. Since $d\varphi_Td\varphi_B=3^{A}dz_1dz_2$, the map $f\mapsto3^{A/2}f$, with $f$ read as a
function of $(z_1,z_2)$, is a unitary change of variables from $\mathcal H^\circ$ onto the $O(N-1)$-invariant part of $L^2(dz_1dz_2)$; in
Lemma~\ref{ts:lemG0} we compute through it, so that norms, unit vectors and inner products there refer to $dz_1dz_2$.

\begin{lemma}[the Gaussian model]\label{ts:lemG0}
With the notation above, the following hold.
\begin{enumerate}
\item[(a)] In the variables $(z_1,z_2)$, $K^\circ=\kappa^\circ\,G\otimes G$ with a constant $\kappa^\circ>0$, and
$K^\circ\circ\xi_h^\circ=K^{\circ1/2}M_h^\circ K^{\circ1/2}$.
\item[(b)] $T^\circ=\kappa^\circ\,T^{(1)}\otimes T^{(2)}$ with $T^{(k)}=G^{1/2}e^{-\mu_k|z|^2/2}G^{1/2}$ on $L^2(\R^{N-1})$. Let $\lambda^{(k)}$
be the largest eigenvalue of $T^{(k)}$. The eigenvalues of $T^{(k)}$ are $\lambda^{(k)}q_k^m$, $m\ge0$, with eigenfunctions
$p(z)e^{-\alpha_k|z|^2/2}$, $p$ a polynomial of degree $m$ and parity $(-1)^m$. The unit vectors $\omega_k$ and $\varrho_k$ that are positive
multiples of $e^{-\alpha_k|z|^2/2}$ and of $(\alpha_k|z|^2-A)e^{-\alpha_k|z|^2/2}$ are eigenfunctions for $m=0$ and $m=2$, $\varrho_k$ spans the
$O(N-1)$-invariant part of the eigenspace for $m=2$, and $\|(\alpha_k|z|^2-A)e^{-\alpha_k|z|^2/2}\|=A^{1/2}\|e^{-\alpha_k|z|^2/2}\|$. Put
$x_1=\varrho_1$ and $y_2=\varrho_2$.
\item[(c)] $\lambda_0^\circ=\kappa^\circ\lambda^{(1)}\lambda^{(2)}$. The eigenvalues of $S^\circ$ on the flip-even part of $\mathcal H^\circ$ are
among the numbers $q_1^{m_1}q_2^{m_2}$ with $m_1$ and $m_2$ even. The three largest, $1>s_x^\circ=q_1^2>s_y^\circ=q_2^2$, are simple, with the unit eigenvectors $\Omega_0^\circ=\omega_1\otimes\omega_2$,
$u_x^\circ=x_1\otimes\omega_2$ and $u_y^\circ=\omega_1\otimes y_2$, and the others are at most $q_1^4<q_2^2$. The vector $x_1\otimes y_2$ is an
eigenvector of $S^\circ$ for $q_1^2q_2^2$.
\item[(d)] $c_h^\circ=A\big(1-\frac2{\sqrt{21}}\big)$, and with $\eta=\frac{\alpha_2}3A^{1/2}=(4A/21)^{1/2}$,
$B_h^\circ(f\otimes\omega_2)=\eta\,f\otimes y_2$ for every $f\in L^2(\R^{N-1})$.
\item[(e)] $b^\circ$ is a positive multiple of $g_1\otimes g_2$, $g_k=e^{-\gamma_k|z|^2/2}$, so that $\Omega_0^\circ+\varepsilon^\circ(-1)=
\hat g_1\otimes\hat g_2$ with $\hat g_k=g_k/\langle\omega_k,g_k\rangle$. Moreover $\langle x_1,\hat g_1\rangle=A^{1/2}q_1^2$ and
$\langle y_2,\hat g_2\rangle=A^{1/2}q_2^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\bar\varphi=\varphi-\varphi'$ and $\bar z_k=z_k-z_k'$. Completing the square,
\[
\mathcal E=3|\zeta-\zeta^*|^2+|\bar z_1|^2+|\bar z_2|^2,\qquad \zeta^*=\tfrac13(\bar\varphi_T+\bar\varphi_B)=(\tfrac23)^{1/2}\bar z_2 .
\]
Hence $k^\circ=(2\pi/3)^{A}e^{-(|\bar z_1|^2+|\bar z_2|^2)/2}$, which with $d\varphi_Td\varphi_B=3^{A}dz_1dz_2$ gives the first statement, with
$\kappa^\circ=(2\pi)^{3A}$. The mean of $\frac12|\zeta|^2$ under the normal law with mean $\zeta^*$ and covariance $\frac13$ is
$\frac12|\zeta^*|^2+\frac A3$, so $k_h^\circ=(\frac13|\bar z_2|^2+\frac A3)\,k^\circ$. The operators $M_h^\circ$ and $K^\circ$ commute, and since
$\Delta_ze^{-|z-z'|^2/2}=(|z-z'|^2-2A)\,e^{-|z-z'|^2/2}$, the kernel of $K^{\circ1/2}M_h^\circ K^{\circ1/2}=M_h^\circ K^\circ$ is
$\big(A+\frac13(|\bar z_2|^2-2A)\big)k^\circ=k_h^\circ$.

(b) The first statement follows from (a), since $V^\circ$ is a product over the two modes. The operator $e^{-\mu|z|^2/4}Ge^{-\mu|z|^2/4}$ has
the kernel $(2\pi)^{-A}\exp\big(-\frac12|z-z'|^2-\frac\mu4(|z|^2+|z'|^2)\big)$. By Mehler's formula this is a constant times the kernel of
$e^{-\vartheta\mathcal O}$, $\mathcal O=\frac12(-\Delta+\beta^2|z|^2)$, with $\cosh\vartheta\beta=1+\frac\mu2$ and $\sinh\vartheta\beta=\beta$; so
$\beta=\frac12(\mu^2+4\mu)^{1/2}$ and $e^{-\vartheta\beta}=q$. The eigenvalues of $e^{-\vartheta\mathcal O}$ are $e^{-\vartheta\beta(m+A)}$,
$m\ge0$, with the eigenfunctions $p(z)e^{-\beta|z|^2/2}$, $p$ of degree $m$ and parity $(-1)^m$. With $Z_k=G^{1/2}e^{-\mu_k|z|^2/4}$ we have
$T^{(k)}=Z_kZ_k^*$ and $e^{-\mu_k|z|^2/4}Ge^{-\mu_k|z|^2/4}=Z_k^*Z_k$, so $T^{(k)}$ has the same nonzero eigenvalues, with the eigenfunctions
$Z_k\big(p\,e^{-\beta_k|z|^2/2}\big)$; a Gaussian convolution shows that these are $\tilde p(z)e^{-\alpha_k|z|^2/2}$, with $\tilde p$ of the
same degree and parity as $p$. The map $Z_k$ is injective and preserves $O(N-1)$-invariance, and the invariant polynomials of degree at most
two are spanned by $1$ and $|z|^2$; so the invariant part of the eigenspace for $m=2$ is spanned by one function
$(c_1|z|^2+c_0)e^{-\alpha_k|z|^2/2}$, orthogonal to $e^{-\alpha_k|z|^2/2}$. Under the density proportional to $e^{-\alpha_k|z|^2}$ on
$\R^{N-1}$, $|z|^2$ has mean $A/\alpha_k$ and variance $A/\alpha_k^2$; so this function is a multiple of
$(\alpha_k|z|^2-A)e^{-\alpha_k|z|^2/2}$, whose norm is as stated.

(c) The invariant flip-even vector $\omega_1\otimes\omega_2$ is an eigenvector of $T^\circ$ for $\kappa^\circ\lambda^{(1)}\lambda^{(2)}$, the
largest eigenvalue of $T^\circ$ on $L^2(\R^{N-1}\times\R^{N-1})$, so $\lambda_0^\circ=\kappa^\circ\lambda^{(1)}\lambda^{(2)}$ and, by (b),
$S^\circ=S^{(1)}\otimes S^{(2)}$ with $S^{(k)}=T^{(k)}/\lambda^{(k)}$; and $L^2(\R^{N-1}\times\R^{N-1})$ is the orthogonal sum of the
eigenspaces $E_{m_1}\otimes E_{m_2}$ for $q_1^{m_1}q_2^{m_2}$. The flip acts on $E_{m_1}\otimes E_{m_2}$ by $(-1)^{m_1}$ and the element $-1$ of
$O(N-1)$ by $(-1)^{m_1+m_2}$, so the flip-even invariant vectors lie in the sums with $m_1$ and $m_2$ even. For $(m_1,m_2)=(2,0)$ the
invariant vectors are $f\otimes\omega_2$ with $f$ invariant in $E_2$ of the first mode, hence multiples of $x_1\otimes\omega_2$ by (b);
likewise $(m_1,m_2)=(0,2)$ gives the multiples of $\omega_1\otimes y_2$. Since $q_1^2=0.1459\ldots$, $q_2^2=0.0435\ldots$ and
$q_1^4=0.0212\ldots$, every other pair of even numbers gives at most $q_1^4$.

(d) Since $\Delta e^{-\alpha|z|^2/2}=(\alpha^2|z|^2-2A\alpha)e^{-\alpha|z|^2/2}$, the moments in (b) give
$c_h^\circ=A+\frac13(\alpha_2^2\frac A{\alpha_2}-2A\alpha_2)=A-\frac{A\alpha_2}3$ and
$(M_h^\circ-c_h^\circ)\,\omega_2=\frac{\alpha_2}3(\alpha_2|z_2|^2-A)\,\omega_2=\eta\,y_2$. As $M_h^\circ$ acts on $z_2$ alone, (d) follows.

(e) $V^\circ\one=e^{-\mu_1|z_1|^2/2}e^{-\mu_2|z_2|^2/2}$, and $G^{1/2}$, the convolution with the normal law of covariance $\frac12$, maps
$e^{-\mu|z|^2/2}$ to a positive multiple of $e^{-\gamma|z|^2/2}$ with $\gamma^{-1}=\mu^{-1}+\frac12$. Next, $\langle x_1,\hat g_1\rangle$ is
$A^{-1/2}$ times the mean of $\alpha_1|z|^2-A$ under the density proportional to $e^{-(\alpha_1+\gamma_1)|z|^2/2}$, that is,
$A^{1/2}(\alpha_1-\gamma_1)/(\alpha_1+\gamma_1)$, and $(\alpha_k-\gamma_k)/(\alpha_k+\gamma_k)=q_k^2$ by direct computation; likewise for
$\langle y_2,\hat g_2\rangle$.
\end{proof}

\begin{lemma}[frame identities]\label{ts:lemFrame}
Let $Z=K^{1/2}V^{1/2}$, so that $T=ZZ^*$, and put $\check S=Z^*Z/\lambda_0=V^{1/2}KV^{1/2}/\lambda_0$ and
$\check S_h=Z^*M_hZ/\lambda_0=V^{1/2}(K\circ\xi_h)V^{1/2}/\lambda_0$, where $K\circ\xi_h$ has the kernel $K(\sigma,\tau)\,J(1-\sigma_M\cdot\tau_M)$.
For $\alpha\in\{0,x,y\}$, with $u_0=\Omega_0$ and $s_0=1$, let $\check u_\alpha=(\lambda_0s_\alpha)^{-1/2}Z^*u_\alpha$. The kernel of
$\check S$ on $(S^{N-1})^3$ is continuous and strictly positive, so by Jentzsch's theorem its largest eigenvalue is simple with a positive
eigenvector; by uniqueness this eigenvector is invariant under O($N$), so it lies in $\mathcal H$ and is $\check u_0$ up to sign. Hence
$\langle\check u_0,V^{1/2}\one\rangle\ne0$;
put $\check b=V^{1/2}\one/\langle\check u_0,V^{1/2}\one\rangle$ and
$\chi_d=\check S^{d+1}(\check b-\check u_0)$. Then the $\check u_\alpha$ are flip-even unit eigenvectors of $\check S$ for $s_\alpha$,
$Z\check u_\alpha=(\lambda_0s_\alpha)^{1/2}u_\alpha$, $\varepsilon(d)=\lambda_0^{-1/2}Z\chi_d$ for $d\ge-1$, and, for $\alpha\in\{x,y\}$,
\[
\begin{aligned}
c_h&=\langle\check u_0,\check S_h\check u_0\rangle,\qquad \langle u_\alpha,\bar v_h\rangle=s_\alpha^{-1/2}\langle\check u_\alpha,\check S_h\check u_0\rangle,\\
\langle u_\alpha,B_hu_x\rangle&=(s_\alpha s_x)^{-1/2}\langle\check u_\alpha,\check S_h\check u_x\rangle-\delta_{\alpha x}\,c_h,\\
\|S^{1/2}(\bar v_h-\langle u_y,\bar v_h\rangle u_y)\|^2&=\|\check S_h\check u_0\|^2-c_h^2-\langle\check u_y,\check S_h\check u_0\rangle^2,\\
c_\alpha(d)&=s_\alpha^{d+3/2}\langle\check u_\alpha,\check b\rangle,\qquad \langle\bar v_h,\varepsilon(d)\rangle=\langle\check u_0,\check S_h\chi_d\rangle,\\
E(d)&=s_x^{-1/2}\langle\check u_x,\check S_h\chi_d\rangle-c_h\,c_x(d)-c_x(d)\,\langle\check u_0,\check S_h\chi_d\rangle .
\end{aligned}
\]
where $\delta_{xx}=1$ and $\delta_{yx}=0$. The same holds in the Gaussian model, with $K^\circ$, $V^\circ$, $M_h^\circ$, $Z^\circ$, $\check T^\circ$ and $\check T_h^\circ$ in place of $K$,
$V$, $M_h$, $Z$, $Z^*Z$ and $Z^*M_hZ$.
\end{lemma}

\begin{proof}
Since $M_h$ multiplies the label $c$ of the middle row at the cut by $J(1-r_c)$ (Section~6.3), $K^{1/2}M_hK^{1/2}=K\circ\xi_h$, which gives the
two expressions for $\check S_h$; and $M_hZ$ is bounded, because $|J(1-r_c)|$ grows at most linearly in $c$ while the label weights of
$K^{1/2}$ decay faster than any power of the label. Thus $\langle Zf_1,Zf_2\rangle=\lambda_0\langle f_1,\check Sf_2\rangle$ and
$\langle Zf_1,M_hZf_2\rangle=\lambda_0\langle f_1,\check S_hf_2\rangle$ for $f_1,f_2\in\mathcal H$, and $\check S$ and $\check S_h$ are symmetric. From
$\|Z^*u_\alpha\|^2=\langle u_\alpha,Tu_\alpha\rangle=\lambda_0s_\alpha$ and $ZZ^*u_\alpha=\lambda_0s_\alpha u_\alpha$ the first assertions follow; $Z$
commutes with the flip. As $\mathbf b=K^{1/2}V\one=Z(V^{1/2}\one)$, $\langle\Omega_0,\mathbf b\rangle=\lambda_0^{1/2}\langle\check u_0,V^{1/2}\one\rangle$,
so that $\Omega_0+\varepsilon(-1)=\mathbf b/\langle\Omega_0,\mathbf b\rangle=\lambda_0^{-1/2}Z\check b$; and since $SZ=Z\check S$,
$\varepsilon(d)=S^{d+1}\varepsilon(-1)=\lambda_0^{-1/2}Z\chi_d$. Now $c_h=\langle\Omega_0,M_h\Omega_0\rangle$, $\bar v_h=M_h\Omega_0-c_h\Omega_0$,
$B_hu_x=M_hu_x-c_hu_x$, $c_\alpha(d)=\langle u_\alpha,\varepsilon(d)\rangle$, $\langle\Omega_0,\varepsilon(d)\rangle=0$ and
$\langle\check u_0,\check b\rangle=1$ give the expressions for $c_h$, $\langle u_\alpha,\bar v_h\rangle$, $\langle u_\alpha,B_hu_x\rangle$,
$c_\alpha(d)$ and $\langle\bar v_h,\varepsilon(d)\rangle$. For the norm,
$\langle\bar v_h,S\bar v_h\rangle=\langle M_h\Omega_0,SM_h\Omega_0\rangle-c_h^2=\|\check S_h\check u_0\|^2-c_h^2$ and
$\langle\bar v_h,Su_y\rangle=s_y\langle\bar v_h,u_y\rangle$. Finally, Lemma~\ref{ts:lemEnd} with $\varepsilon'=\varepsilon$ gives
$E(d)=\langle u_x,Q_0B_h\varepsilon(d)\rangle-\langle\bar v_h,\varepsilon(d)\rangle\,c_x(d)$, and
$\langle u_x,Q_0B_h\varepsilon(d)\rangle=\langle u_x,M_h\varepsilon(d)\rangle-c_hc_x(d)=s_x^{-1/2}\langle\check u_x,\check S_h\chi_d\rangle-c_hc_x(d)$. In
the model the same computation applies, with Lemma~\ref{ts:lemG0}(a) in place of the first sentence; there $M_h^\circ Z^\circ$ is bounded
because $K^{\circ1/2}$ is a Gaussian convolution, and $\langle\Omega_0^\circ,b^\circ\rangle>0$.
\end{proof}

\paragraph{Rescaled coordinates.}
Fix $o\in S^{N-1}$, and let $O(N-1)\subset O(N)$ be its stabilizer. A function $f\in\mathcal H$ is determined by
$f_o(\sigma_T,\sigma_B)=f(\sigma_T,o,\sigma_B)$, which is $O(N-1)$-invariant, and $\|f\|=\|f_o\|_{L^2(\omega\otimes\omega)}$. For $\pi\perp o$ with
$|\pi|<1$ put $\sigma(\pi)=(1-|\pi|^2)^{1/2}o+\pi$; on the hemisphere $\sigma\cdot o>0$, $\omega(d\sigma)=|S^{N-1}|^{-1}(1-|\pi|^2)^{-1/2}d\pi$,
where $|S^{N-1}|$ is the area of the sphere. Write $\pi=t^{1/2}\varphi$, put $j_t(\varphi)=(1-t|\varphi|^2)^{-1/4}$, and define
$\mathcal U_t:\mathcal H\to\mathcal H^\circ$ by
\[
(\mathcal U_tf)(\varphi_T,\varphi_B)=|S^{N-1}|^{-1}t^{A}j_t(\varphi_T)j_t(\varphi_B)\,f_o\big(\sigma(t^{1/2}\varphi_T),\sigma(t^{1/2}\varphi_B)\big)
\]
for $|\varphi_T|,|\varphi_B|<\frac12t^{-1/2}$, and $(\mathcal U_tf)(\varphi_T,\varphi_B)=0$ otherwise. Then $\mathcal U_t$ commutes with $O(N-1)$ and
with the flip; $\mathcal U_t\mathcal U_t^*=P_t$ is the multiplication by the indicator of $\{|\varphi_T|,|\varphi_B|<\frac12t^{-1/2}\}$, and
$\mathcal U_t^*\mathcal U_t$ is the multiplication by the indicator $1_D$ of the set $D$ of columns in which $\sigma_T$ and $\sigma_B$ lie in the
hemisphere around $\sigma_M$ with chart coordinates of length below $\frac12$. For $f_t\in\mathcal H$ and $f\in\mathcal H^\circ$ we write
$f_t\to f$ if $\|f_t-\mathcal U_t^*f\|\to0$ as $t\to0$. For $\nu\in S^{N-1}$, $\nu\ne-o$, let $g_\nu$ be the rotation in the plane of $o$ and
$\nu$ that maps $o$ to $\nu$ and fixes the orthogonal complement of that plane. The map $(\nu,R)\mapsto g_\nu R$ carries $\omega\otimes dR$,
with $dR$ the Haar probability measure of $O(N-1)$, to the Haar probability measure $dg$ of $O(N)$.

\begin{lemma}[column variables]\label{ts:lemCol}
Let $\sigma=(\sigma(\pi_T),o,\sigma(\pi_B))$ and $\tau=g_\nu R\,(\sigma(\pi_T'),o,\sigma(\pi_B'))$ with $R\in O(N-1)$ and $\nu=\sigma(a)$, and
write $\varphi=J^{1/2}\pi$, $\varphi'=J^{1/2}\pi'$ and $\zeta=J^{1/2}a$. As $J\to\infty$ with $\varphi_T,\varphi_B,\varphi_T',\varphi_B',\zeta$ and
$R$ fixed, the vertical bonds of $\sigma$ and the horizontal bonds between $\sigma$ and $\tau$ satisfy
\[
\begin{gathered}
\xi_a\to\tfrac12|\varphi_T|^2,\qquad \xi_b\to\tfrac12|\varphi_B|^2,\qquad \xi_M\to\tfrac12|\zeta|^2,\\
\xi_T\to\tfrac12|\varphi_T-R\varphi_T'-\zeta|^2,\qquad \xi_B\to\tfrac12|\varphi_B-R\varphi_B'-\zeta|^2 .
\end{gathered}
\]
For every $J$, $\xi_a\ge\frac12|\varphi_T|^2$, $\xi_b\ge\frac12|\varphi_B|^2$ and $\xi_M\ge\frac12|\zeta|^2$. If $\sigma_T$ lies outside the
hemisphere around $o$ or $|\pi_T|\ge\frac12$, then $\xi_a\ge\frac J8$; the same holds for $\xi_b$ with $\sigma_B$, and for $\xi_M$ with $\nu$.
\end{lemma}

\begin{proof}
Every bond variable is $\xi_{uv}=\frac J2|\sigma_u-\sigma_v|^2$, and $|\sigma(\pi)-o|^2=2-2(1-|\pi|^2)^{1/2}$ lies between $|\pi|^2$ and
$|\pi|^2+|\pi|^4$; a point outside the hemisphere has distance at least $\sqrt2$ from $o$. This gives the statements for $\xi_a$, $\xi_b$
and $\xi_M$. For $v\in\R^N$, $g_\nu v=v+(v\cdot o)\,a-(v\cdot a)\,o+O(|a|^2|v|)$, so that $g_\nu R\,\sigma(\pi_T')=o+R\pi_T'+a+O(|\pi_T'|^2+|a|^2)$ and
$\sigma_T-\tau_T=\pi_T-R\pi_T'-a+O(|\pi_T|^2+|\pi_T'|^2+|a|^2)$, which gives the limit of $\xi_T$; likewise for $\xi_B$.
\end{proof}

\begin{lemma}[Gaussian limit of the transfer operators]\label{ts:lemGL}
Let $\check T=Z^*Z$, $\check T_h=Z^*M_hZ$ and $\kappa_t=|S^{N-1}|^{-3}t^{3A}$. As $t\to0$:
\begin{enumerate}
\item[(a)] $\kappa_t^{-1}\langle\mathcal U_t^*\Phi_1,\check T\,\mathcal U_t^*\Phi_2\rangle\to\langle\Phi_1,\check T^\circ\Phi_2\rangle$ and
$\kappa_t^{-1}\langle\mathcal U_t^*\Phi_1,\check T_h\,\mathcal U_t^*\Phi_2\rangle\to\langle\Phi_1,\check T_h^\circ\Phi_2\rangle$ for all continuous
$\Phi_1,\Phi_2\in\mathcal H^\circ$ of compact support;
\item[(b)] $\kappa_t^{-1}\tr_{\mathcal H}\check T\to\tr_{\mathcal H^\circ}\check T^\circ$ and $\kappa_t^{-1}\tr_{\mathcal H}\check T_h\to\tr_{\mathcal H^\circ}\check T_h^\circ$;
\item[(c)] $\|\kappa_t^{-1}\check T-\mathcal U_t^*\check T^\circ\mathcal U_t\|_1\to0$ and $\|\kappa_t^{-1}\check T_h-\mathcal U_t^*\check T_h^\circ\mathcal U_t\|_1\to0$, where
$\|\cdot\|_1$ is the trace norm on $\mathcal H$;
\item[(d)] $|S^{N-1}|\,t^{-A}\,V^{1/2}\one\to V^{\circ1/2}\one$.
\end{enumerate}
\end{lemma}

\begin{proof}
The kernel of $\check T$ is $\check t(\sigma,\tau)=V(\sigma)^{1/2}K(\sigma,\tau)V(\tau)^{1/2}=\exp\big(-\frac12(\xi_a+\xi_b)(\sigma)-(\xi_T+\xi_M+\xi_B)(\sigma,\tau)
-\frac12(\xi_a+\xi_b)(\tau)\big)$, and that of $\check T_h$ is $\check t\,\xi_M$.

(a) Write $\tau\in(S^{N-1})^3$ as $g(\tau_T',o,\tau_B')$ with $g\in O(N)$ and $\tau'\in(S^{N-1})^2$; this carries $dg\otimes\omega\otimes\omega$ to
$\omega^{\otimes3}$. By the invariance of the functions in $\mathcal H$, $\check T$ acts on $f_o$ through the kernel
$\int\check t\big((\sigma_T,o,\sigma_B),g(\tau_T',o,\tau_B')\big)\,dg$, in which we put $g=g_\nu R$. In the variables of Lemma~\ref{ts:lemCol}, the
kernel of $\kappa_t^{-1}\mathcal U_t\check T\,\mathcal U_t^*$ at $(\varphi,\varphi')$ with $|\varphi_T|,|\varphi_B|,|\varphi_T'|,|\varphi_B'|<\frac12t^{-1/2}$ is
\[
j_t(\varphi_T)j_t(\varphi_B)j_t(\varphi_T')j_t(\varphi_B')\int_{|\zeta|<t^{-1/2}}(1-t|\zeta|^2)^{-1/2}\int_{O(N-1)}\check t(\sigma,\tau)\,dR\,d\zeta+\delta_t,
\]
where $\delta_t$, the part with $\nu$ outside the hemisphere around $o$, is at most $\frac43|S^{N-1}|t^{-A}e^{-J}$ by Lemma~\ref{ts:lemCol}.
By the same lemma, the part of the integral with $|\zeta|\ge\frac12t^{-1/2}$ is at most $\frac43t^{-A}e^{-J/8}\int_{|a|<1}(1-|a|^2)^{-1/2}da$,
while on $|\zeta|<\frac12t^{-1/2}$ the integrand converges to
$V^\circ(\varphi)^{1/2}V^\circ(\varphi')^{1/2}\exp\big(-\frac12(|\varphi_T-R\varphi_T'-\zeta|^2+|\zeta|^2+|\varphi_B-R\varphi_B'-\zeta|^2)\big)$ and is at most
$(\frac43)^{1/2}e^{-|\zeta|^2/2}$. By dominated convergence the kernel converges, boundedly on compact sets, to the average over $R$ of the
kernel of $\check T^\circ$ at $(\varphi,R\varphi')$, which acts on $\mathcal H^\circ$ as $\check T^\circ$. Since $\Phi_1$ and $\Phi_2$ have compact
support, this proves the first statement. The second follows in the same way, since $\xi_M\to\frac12|\zeta|^2$ and
$\xi_Me^{-\xi_M}\le e^{-\xi_M/2}\le e^{-|\zeta|^2/4}$.

(b) As in the proof of Lemma~\ref{ts:lemOp}(a), the trace on $\mathcal H$ of a positive operator with a continuous invariant kernel $x$ is
$\int\!\int x(\sigma,g\sigma)\,dg\,\omega^{\otimes3}(d\sigma)$. This applies to $\check T$, so that
\[
\tr_{\mathcal H}\check T=\int\!\!\int\check t(\sigma,g\sigma)\,dg\,\omega^{\otimes3}(d\sigma),\qquad \check t(\sigma,g\sigma)=V(\sigma)K(\sigma,g\sigma).
\]
The operator $\check T_h$ is not positive, but $A\check T-\check T_h=V^{1/2}(AK-K\circ\xi_h)V^{1/2}$ is positive, since $K\circ\xi_h\le AK$ by the
proof of Lemma~\ref{ts:lemR}, and its kernel is $\check t\,(A-\xi_M)$; hence $\tr_{\mathcal H}\check T_h$ is the same integral as
$\tr_{\mathcal H}\check T$ with the factor $\xi_M(\sigma,g\sigma)$. The integrand is invariant under
$(\sigma,g)\mapsto(k\sigma,kgk^{-1})$, $k\in O(N)$, so we may fix $\sigma_M=o$ and put $g=g_\nu R$, so that
$g\sigma=(g_\nu R\,\sigma_T,\nu,g_\nu R\,\sigma_B)$. In the variables $\varphi_T,\varphi_B,\zeta$ this gives
$\kappa_t^{-1}\tr_{\mathcal H}\check T=I_t+O(t^{-3A}e^{-J/8})$, the error term coming from Lemma~\ref{ts:lemCol}, with
\[
I_t=\int_{|\varphi_T|,|\varphi_B|,|\zeta|<\frac12t^{-1/2}}w_t\int_{O(N-1)}V(\sigma)K(\sigma,g\sigma)\,dR\,d\varphi\,d\zeta ,
\]
$w_t=j_t(\varphi_T)^2j_t(\varphi_B)^2j_t(\zeta)^2$ and $d\varphi=d\varphi_Td\varphi_B$. By Lemma~\ref{ts:lemCol} with $\varphi'=\varphi$, the
integrand converges to
\[
e^{-\frac12(|\varphi_T|^2+|\varphi_B|^2)}\,e^{-\frac12(|\varphi_T-R\varphi_T-\zeta|^2+|\zeta|^2+|\varphi_B-R\varphi_B-\zeta|^2)}
\]
and is at most $(\frac43)^{3/2}e^{-(|\varphi_T|^2+|\varphi_B|^2+|\zeta|^2)/2}$. With $\check t^\circ$ the kernel of $\check T^\circ$, the limit
$\int dR\int\check t^\circ(\varphi,R\varphi)\,d\varphi$ is $\tr_{\mathcal H^\circ}\check T^\circ$, because the projection onto $\mathcal H^\circ$ is the
average of the rotations by $R$ and $\check T^\circ=Z^{\circ*}Z^\circ$ with $Z^\circ$ of Hilbert--Schmidt class. The same argument, with the
factor $\xi_M$ bounded as in (a), gives the second statement; in the model the trace formula holds for $\check T_h^\circ$ because
$A\check T^\circ-\check T_h^\circ=Z^{\circ*}(A-M_h^\circ)Z^\circ$ with $A-M_h^\circ=-\frac13\Delta_{z_2}\ge0$ and $(-\Delta_{z_2})^{1/2}Z^\circ$ of
Hilbert--Schmidt class.

(c) We use the following fact: if $X_t$ and $X$ are positive trace-class operators, $\langle\Phi_1,X_t\Phi_2\rangle\to\langle\Phi_1,X\Phi_2\rangle$
for $\Phi_1$ and $\Phi_2$ in a dense set, and $\limsup\tr X_t\le\tr X$, then $\|X_t-X\|_1\to0$. Indeed, $\|X_t\|\le\tr X_t$ is bounded, so
$X_t\to X$ weakly and $\tr X\le\liminf\tr X_t$. Given $\epsilon>0$, let $P'$ be a finite-rank projection with $\tr((1-P')X)<\epsilon$. Then
$\tr(P'X_t)\to\tr(P'X)$, so $\tr((1-P')X_t)<\epsilon$ for small $t$, and $\|P'(X_t-X)P'\|_1\to0$. For positive $Y$,
$\|P'Y(1-P')\|_1\le(\tr Y)^{1/2}(\tr((1-P')Y))^{1/2}$ and $\|(1-P')Y(1-P')\|_1=\tr((1-P')Y)$; with $Y=X_t$ and $Y=X$ this gives
$\limsup\|X_t-X\|_1\le2\epsilon+4(\epsilon\tr X)^{1/2}$.

Apply this fact to $X_t=\kappa_t^{-1}\mathcal U_t\check T\,\mathcal U_t^*$ and $X=\check T^\circ$. The first hypothesis is (a), and
$\tr X_t=\kappa_t^{-1}\tr(1_D\check T)\le\kappa_t^{-1}\tr_{\mathcal H}\check T\to\tr\check T^\circ$ by (b). Hence $\|X_t-\check T^\circ\|_1\to0$, and
$\kappa_t^{-1}\tr((1-1_D)\check T)=\kappa_t^{-1}\tr_{\mathcal H}\check T-\tr X_t\to0$, so that
\[
\begin{aligned}
\kappa_t^{-1}\|\check T-1_D\check T1_D\|_1&\le\kappa_t^{-1}\tr\big((1-1_D)\check T\big)\\
&\quad+2\big(\kappa_t^{-1}\tr_{\mathcal H}\check T\big)^{1/2}\big(\kappa_t^{-1}\tr((1-1_D)\check T)\big)^{1/2}\to0 .
\end{aligned}
\]
As $1_D\check T1_D=\kappa_t\,\mathcal U_t^*X_t\mathcal U_t$ and $\|\mathcal U_t^*(X_t-\check T^\circ)\mathcal U_t\|_1\le\|X_t-\check T^\circ\|_1$, the first statement
follows. By (b), $A\check T-\check T_h$ is positive, and so is its weak limit $A\check T^\circ-\check T_h^\circ$. The same argument applies to these two operators, by (a) and (b), and the second statement
follows by subtraction.

(d) With $v_t=|S^{N-1}|t^{-A}V^{1/2}\one$, $\mathcal U_tv_t=j_t(\varphi_T)j_t(\varphi_B)\,e^{-\frac12(\xi_a+\xi_b)}$ on its support, which converges
to $e^{-\frac14(|\varphi_T|^2+|\varphi_B|^2)}=V^{\circ1/2}\one$ in $L^2$ by Lemma~\ref{ts:lemCol} and dominated convergence; and
$\|(1-1_D)v_t\|^2\le|S^{N-1}|^2t^{-2A}e^{-J/8}\to0$ by the same lemma. Since $1_Dv_t=\mathcal U_t^*\mathcal U_tv_t$,
$\|v_t-\mathcal U_t^*V^{\circ1/2}\one\|\le\|(1-1_D)v_t\|+\|\mathcal U_tv_t-V^{\circ1/2}\one\|\to0$.
\end{proof}

\begin{lemma}[limits of the order-zero data]\label{ts:lemLim}
As $t\to0$, $\lambda_0/\kappa_t\to\lambda_0^\circ$, $s_x\to s_x^\circ$ and $s_y\to s_y^\circ$. Let $\check u_\alpha^\circ=(\lambda_0^\circ s_\alpha^\circ)^{-1/2}
Z^{\circ*}u_\alpha^\circ$ for $\alpha\in\{0,x,y\}$, with $u_0^\circ=\Omega_0^\circ$ and $s_0^\circ=1$, and $\check b^\circ=V^{\circ1/2}\one/\langle\check
u_0^\circ,V^{\circ1/2}\one\rangle$. With the signs of $\Omega_0$, $u_x$ and $u_y$ chosen so that $\langle\check u_\alpha,\mathcal U_t^*\check u_\alpha^\circ\rangle
\ge0$, $\check u_\alpha\to\check u_\alpha^\circ$ and $\check b\to\check b^\circ$. Every quantity displayed in Lemma~\ref{ts:lemFrame} converges to the
same expression in the model; in particular $c_h\to c_h^\circ$, $\langle u_\alpha,\bar v_h\rangle\to\langle u_\alpha^\circ,\bar v_h^\circ\rangle$ and
$\langle u_\alpha,B_hu_x\rangle\to\langle u_\alpha^\circ,B_h^\circ u_x^\circ\rangle$ for $\alpha\in\{x,y\}$,
$\|S^{1/2}(\bar v_h-\langle u_y,\bar v_h\rangle u_y)\|\to\|S^{\circ1/2}(\bar v_h^\circ-\langle u_y^\circ,\bar v_h^\circ\rangle u_y^\circ)\|$,
$c_\alpha(d)\to c_\alpha^\circ(d)$ and $E(d)\to E^\circ(d)$ for every $d\ge-1$.
\end{lemma}

\begin{proof}
All the operators involved commute with the flip, and $\mathcal U_t$ intertwines the two flips, so we may work on the flip-even parts. The
nonzero eigenvalues of $\mathcal U_t^*\check T^\circ\mathcal U_t$, with their eigenvectors, are those of $P_t\check T^\circ P_t$ carried over by $\mathcal U_t^*$,
which is isometric on the range of $P_t$; and $\|P_t\check T^\circ P_t-\check T^\circ\|_1\to0$, since $P_t\to1$ strongly and $\check T^\circ$ is of
trace class. By Lemma~\ref{ts:lemGL}(c) and Weyl's inequality, the ordered eigenvalues of $\kappa_t^{-1}\check T$ on the flip-even part of
$\mathcal H$ converge to those of $\check T^\circ$, which are $\lambda_0^\circ$ times the numbers of Lemma~\ref{ts:lemG0}(c), as $\check T^\circ$ and
$T^\circ$ have the same nonzero eigenvalues. The three largest flip-even eigenvalues of $\check T$ are $\lambda_0$, $\lambda_0s_x$ and
$\lambda_0s_y$, which gives the first assertions. The three largest of $\check T^\circ$ are simple and are separated from the rest of its
spectrum by $\lambda_0^\circ\min(1-q_1^2,q_1^2-q_2^2,q_2^2-q_1^4)>0$; so the Davis--Kahan theorem, applied to $P_t\check T^\circ P_t$ and
$\check T^\circ$ and then to $\kappa_t^{-1}\check T$ and $\mathcal U_t^*\check T^\circ\mathcal U_t$, gives $\check u_\alpha\to\check u_\alpha^\circ$ with the stated
signs. By Lemma~\ref{ts:lemGL}(d), $v_t=|S^{N-1}|t^{-A}V^{1/2}\one\to V^{\circ1/2}\one$, hence $\langle\check u_0,v_t\rangle\to\langle\check u_0^\circ,
V^{\circ1/2}\one\rangle$, which is positive since both functions are positive Gaussians; so $\check b=v_t/\langle\check u_0,v_t\rangle\to\check b^\circ$.

If $f_t\to f$ and $f_t'\to f'$, then $\langle f_t,f_t'\rangle\to\langle f,f'\rangle$, since $\langle\mathcal U_t^*f,\mathcal U_t^*f'\rangle=\langle P_tf,f'\rangle$.
Moreover $\check Sf_t\to\check S^\circ f$ and $\check S_hf_t\to\check S_h^\circ f$, where $\check S^\circ=\check T^\circ/\lambda_0^\circ$ and
$\check S_h^\circ=\check T_h^\circ/\lambda_0^\circ$: indeed $\check S=(\kappa_t/\lambda_0)\,\kappa_t^{-1}\check T$ and $\check S_h=(\kappa_t/\lambda_0)\,
\kappa_t^{-1}\check T_h$, Lemma~\ref{ts:lemGL}(c) applies, and $\mathcal U_t^*Y\,\mathcal U_t\mathcal U_t^*f=\mathcal U_t^*YP_tf$ for every bounded operator $Y$
on $\mathcal H^\circ$. Every quantity displayed in Lemma~\ref{ts:lemFrame} is formed from such inner products, from $\langle\check u_\alpha,\check b\rangle$
and from $s_x$ and $s_y$ by finitely many sums, products, powers and square roots, with $s_x,s_y$ bounded away from $0$. It therefore converges
to the same expression in the model, which by Lemma~\ref{ts:lemFrame} for the model is the corresponding quantity of the model.
\end{proof}
\section{The identity in Campbell's Lemma 1}\label{app:campbell}
We quote Lemma 1 from Campbell's preprint \cite{Ca01pre} of \cite{Ca01}. In its notation the Hamiltonian is
$\mathcal H=\mathcal H_0+\mathcal H_l+\mathcal H_m+\mathcal H_{lm}$, with weight $e^{-\beta\mathcal H}$, and for sites $k,l,m,n$ the lemma asserts
\begin{multline*}
I\equiv\langle(\boldsymbol s_k\cdot\boldsymbol s_l)(\boldsymbol s_m\cdot\boldsymbol s_n)\rangle
=\frac1{\mathcal Z}\int_{[0,\pi]^{|\mathbb S|-2}}\prod_{i\ne l,m}d\lambda_i\,e^{-\beta\mathcal H_0^1}\sin\phi_k^N\sin\phi_n^N\\
\times\int d^{|\mathbb S|}t\;e^{-\beta(\mathcal H_0^{N-1}+\mathcal H_l+\mathcal H_m+\mathcal H_{lm})}(\boldsymbol t_k\cdot\boldsymbol T_l)(\boldsymbol T_m\cdot\boldsymbol t_n),
\tag{14}
\end{multline*}
where $\boldsymbol s_i=\cos\phi_i^N\hat{\boldsymbol x}^N+\sin\phi_i^N\boldsymbol t_i$ for $i\ne l,m$, the vectors $\boldsymbol t_i,\boldsymbol T_l,\boldsymbol T_m$ are unit vectors
in $\R^{N-1}$ with the normalized uniform measure, $d\lambda_i=d\phi_i^N\sin^{N-3}(\phi_i^N)$, $\mathcal H_{lm}=-J_{lm}\boldsymbol T_m\cdot\boldsymbol T_l$, and
$\mathcal H_0^1,\mathcal H_0^{N-1},\mathcal H_l,\mathcal H_m$ collect the remaining couplings. The two spins $\boldsymbol s_l,\boldsymbol s_m$ are thus placed in the
plane orthogonal to $\hat{\boldsymbol x}^N$.

The identity fails already for $N=3$ on three sites $k,l,m$, with $n=k$ and $J_{lm}=J>0$ the only nonzero coupling.
The left side is $\frac13\big(\coth\beta J-\frac1{\beta J}\big)$, because $\boldsymbol s_k$ is uniform and independent of $(\boldsymbol s_l,\boldsymbol s_m)$.
On the right side $\mathcal H_0^1=\mathcal H_0^{N-1}=\mathcal H_l=\mathcal H_m=0$, the outer integral over $\phi_k^3$ is a positive constant, and the inner integral over
$\boldsymbol t_k,\boldsymbol T_l,\boldsymbol T_m\in S^1$ equals $\frac12I_1(\beta J)$. Since $\mathcal Z$ is a constant multiple of $\sinh(\beta J)/(\beta J)$, the right side is a
constant multiple of $\beta J\,I_1(\beta J)/\sinh(\beta J)$, which grows like $(\beta J)^{1/2}$. The left side stays below $\frac13$.

\end{document}